\documentclass[11pt]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amssymb}
\usepackage[margin=1.15in,headsep=0.24in]{geometry}
\usepackage[hidelinks,pdfauthor={Hao Liang},
  pdftitle={Shifted Pell equations with small radicals}]{hyperref}

\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem*{indexheight}{Uniform index and height bounds}
\newtheorem*{weightedindex}{Corollary for weighted powers}
\DeclareMathOperator{\rad}{rad}

\title{Shifted Pell equations with small radicals}
\author{Hao Liang}
\dedicatory{\textup{December 26, 2026}}

\begin{document}
\begin{abstract}
We study the integer solutions of the shifted Pell equations
\[
 x^2-1=(y^2+\varepsilon q)(bz^k+s)^2,\qquad \varepsilon=\pm1.
\]
Shorey and Stewart obtained bounds for each fixed discriminant.
We allow the discriminant \(y^2+\varepsilon q>0\) and the exponent
\(k\) to vary together. For positive integers \(q,b\) and an
integer \(s\), we prove that outside four explicit families all
solutions with \(x>1\), \(y\ge1\) and \(z,k\ge2\) satisfy
\[
 \max(x,y,z^k)\le (2+q+b+|s|)^A
\]
for an absolute constant \(A\). Thus for fixed \(q,b,s\) there
are only finitely many solutions outside the four families.

For \(q=b=1\) and \(s=\pm1\), we determine every solution,
including those with \(z=1\). For all four sign choices and
every \(k\ge3\), each solution satisfies \(z^k+s=2y\) or, when
\(\varepsilon=s=-1\), \(z^k=4y^2\). For \(k=2\) the same list
holds with exactly one exception, Walsh's solution
\[
 (x,y,z)=(2177,4,23)\qquad\text{for }(\varepsilon,s)=(1,-1).
\]
This settles both equations left open by Hai and Walsh in 2010.

We also extend the polynomial bound to integers with small radical
in place of \(bz^k\) and prove that the threshold for the radical
is sharp.
\end{abstract}
\maketitle
\markboth{Shifted Pell equations with small radicals}{Shifted Pell equations with small radicals}

\section{Introduction}

We study the integer solutions of
\[
 x^2-1=D(bz^k+s)^2,\qquad x>1,\quad z,k\ge2,
\]
for a fixed positive integer \(b\) and a fixed integer \(s\).
For each fixed positive nonsquare integer \(D\), Shorey and Stewart
\cite[Theorem~1, p.~326]{shoreystewart} give effectively computable
bounds even when the exponent \(k\) varies. We allow \(D\) to vary
with a further unknown \(y\ge1\). For a fixed positive integer
\(q\), we take \(D=y^2+q\) or \(D=y^2-q>0\).

Even at distance one, infinitely many solutions can occur for
each exponent. Indeed, the identity
\[
 (2y^2+\varepsilon)^2-1=(y^2+\varepsilon)(2y)^2,
 \qquad \varepsilon=\pm1,
\]
gives a solution for \(b=1\) and \(s=\pm1\) whenever
\(2y=z^k+s\). We can take any odd \(z\ge3\), so these solutions
have unbounded discriminant.

Our first result identifies four families that account for all
but finitely many solutions. A single polynomial in \(2+q+b+|s|\)
bounds every remaining solution, independently of \(D\) and \(k\).
Our second result determines the exceptions when \(q=b=1\) and
\(s=\pm1\). Across all four choices of signs and all exponents
\(k\ge2\), there is exactly one.

\subsection*{The two equations of Hai and Walsh}

In 2010 Hai and Walsh \cite[Theorems~1.1 and 1.2]{hai-walsh}
classified the solutions of \(x^2-1=(y^2-1)(z^2\pm1)^2\) and
\(x^2+1=(y^2+1)(z^2\pm1)^2\). They left open the two equations
\cite[p.~131]{hai-walsh}
\[
 x^2-1=(y^2+1)(z^2+s)^2,\qquad s=\pm1,\quad x>1,\quad y,z\ge1.
\]
The identity above gives a family for each sign. Searching up to
\(x=20000\), Walsh \cite[problem 017:17, part 2]{walsh2017}
found one further solution
\[
 2177^2-1=(4^2+1)(23^2-1)^2.
\]
The first version of this paper \cite{liang-v1} proved that only
finitely many solutions lie outside the two families. We now
prove that Walsh found the only exception
(Theorem~\ref{thm:hw-signs}). For \(s=1\) every solution satisfies
\(z^2+1=2y\). For \(s=-1\) every solution except \((2177,4,23)\)
satisfies \(z^2-1=2y\). To our knowledge, this is the first
complete solution of both equations.

In particular, \(y=4\) is the only value of \(y\) for which the
two equations together have more than one solution. Both solutions
have \(s=-1\). The family gives \((x,z)=(33,3)\), and Walsh's
example gives \((x,z)=(2177,23)\) (Corollary~\ref{cor:hw-unique}).

\subsection*{All four sign choices and all exponents}

Theorem~\ref{thm:all-powers} gives the complete list for
\[
 x^2-1=(y^2+\varepsilon)(z^k+s)^2,\qquad
 \varepsilon,s\in\{-1,1\},\quad k\ge2.
\]
Here \(x>1\), \(y,z\ge1\) and \(y^2+\varepsilon>0\).
Apart from Walsh's solution at \(k=2\), the solutions are
exactly the members of the two families
\[
\begin{array}{lll}
 z^k+s=2y, & x=2y^2+\varepsilon & \text{for all four sign choices},\\
 z^k=4y^2, & x=4y^3-3y & \text{when }\varepsilon=s=-1.
\end{array}
\]

For even \(k\), writing \(z^k=(z^{k/2})^2\) reduces the problem
to the square cases proved here and by Hai and Walsh
\cite[Theorem~1.1]{hai-walsh}. Since \(23\) is prime, Walsh's
solution cannot recur at a higher even exponent. Odd exponents
require a separate argument. We prove that they give no further
exceptions, even when \(k\) varies with \(y\).

For example, all solutions with \(k=3\) and \(\varepsilon=s=-1\)
can be written down directly. In the first family take any odd
\(z\ge3\) and put \(y=(z^3-1)/2\). In the second, the equality
\(z^3=(2y)^2\) forces \(z\) to be the square of an even integer,
so \(z=4t^2\) and \(y=4t^3\) for any integer \(t\ge1\).

\subsection*{The uniform bound for varying discriminants}

The exponent in the bound is independent of \(q,b,s\).
We impose no divisibility condition on \(q\) and \(y\).

\begin{theorem}\label{thm:weighted}
Fix positive integers \(q,b\) and an integer \(s\). Consider the solutions
\begin{equation}\label{eq:weighted}
 x^2-1=(y^2+\varepsilon q)(bz^k+s)^2,\qquad \varepsilon\in\{-1,1\},
\end{equation}
in integers \(x>1\), \(y\ge1\), and \(z,k\ge2\). Put
\(D=y^2+\varepsilon q\) and \(v=|bz^k+s|\), and require \(D>0\).
There are finitely many solutions, jointly in \(\varepsilon\) and
\(k\), outside the following families.
\begin{enumerate}
\item[(i)] If \(q=1\), \(\varepsilon=-1\), and \(v=1\), then \(x=y\).
\item[(ii)] If \(v=2y/q\), then \(x=2y^2/q+\varepsilon\).
\item[(iii)] Suppose \(\varepsilon=-1\) and \(q=h^2\) for a positive integer \(h\).
  Put \(t=2y/h\) and require \(t\in\mathbb Z\). The equations
  \[
   t^2-hbz^k=1+hs,\qquad x=(t^3-3t)/2
  \]
  give a family when \(1+hs=0\), or when \(k=2\) and \(hb\) is nonsquare.
\item[(iv)] Suppose \(q=1\), \(\varepsilon=-1\), \(s=1\), \(k=2\), and
  \(b=b_0c^2\) with \(b_0>1\) squarefree and \(c\) a positive integer.
  For a positive integer \(u\), the family has
  \[
   4y^2-b_0u^2=3,\qquad cz=2yu,\qquad x=16y^5-20y^3+5y.
  \]
\end{enumerate}
For each solution \(v>0\) and \(D\) is nonsquare. Let
\(\lambda_1\) be the least unit of norm one greater than one
in \(\mathbb Z[\sqrt D]\). The Pell index \(m\ge1\) is defined by
\(x+v\sqrt D=\lambda_1^m\). There is an absolute constant \(A\)
such that each remaining solution satisfies
\[
 \max(x,y,z^k,v)\le(2+q+b+|s|)^A,\qquad
 \max(m,k)\le A\log(2+q+b+|s|).
\]
\end{theorem}

For \(q=b=1\) and \(s=\pm1\), only families (ii) and (iii)
can occur. Theorem~\ref{thm:weighted} leaves \(A\) unspecified,
so even in this case it gives no numerical limit for a search.
We determine the exceptions by a separate argument.

\subsection*{Beyond perfect powers}

For a positive integer \(w\), its radical \(\rad(w)\) is the product
of its distinct prime divisors. For example, \(\rad(72)=6\).
The inequality \(\rad(z^k)\le z\) explains why perfect powers
have small radical. We replace \(bz^k\) by an integer \(w\ge2\)
and determine how fast its radical can grow while a uniform
polynomial bound still holds. Section~\ref{sec:uniform} gives the
sharp threshold for fixed \(q,\varepsilon,m,s\), except at the
first index for \(D=y^2-1\). There \(v=1\), and we specify exactly
which shifts admit solutions.

One consequence concerns \emph{powerful} integers, in which every
prime factor occurs at least twice. With \(q\) and \(s\) fixed,
the solutions of
\[
 x^2-1=(y^2+\varepsilon q)(w+s)^2
\]
with \(w\) powerful can form unbounded families only at Pell
indices \(1,2,3,5\). Each of the four indices occurs, even with
\(w\) a fixed powerful integer times a square.

\subsection*{The proofs}

The general proof uses the small radical twice. First it bounds
the Pell index when \(y\) is large. At each remaining index
the Pell equation makes \(w\) a polynomial value, up to a known
factor. The second use bounds \(y\) itself, except for a few
polynomials of low degree. These give the four families.
Sections~\ref{sec:quartic}--\ref{sec:weighted-proof} carry out
these steps using the moving binary form estimate proved in
OpenAI's preprint \cite[Theorem B and \S\S14--16]{openaiabc}.
For \(s=0\), ordinary \(abc\) suffices (Appendix~\ref{app:zeroshift}).
Section~\ref{sec:applications} gives the applications.

For the complete classification we use the spectral height
inequalities of \cite[Theorems~2.1, 10.2 and Lemma~10.3]{abspectral}
to obtain numerical bounds on
the Pell index independently of \(y\).
For \(D=y^2+1\) we need only the first \(23\) positions for squares
and the first \(16\) for higher powers. This still leaves \(y\) unbounded.
For example, at the second position the square problem with
\(s=-1\) asks when \(4y(2y^2+1)+1\) is a square. We show that
the only positive \(y\) is \(4\), which gives Walsh's solution.
Sections~\ref{sec:hw} and~\ref{sec:all-powers} treat the remaining
indices. For several of them, descent on a curve restricts the
possible values of \(y\). When \(z^2-1\) is the Pell coefficient,
the arguments at indices three and six also use the integrality
of \(y\). The class number calculations in Appendix~\ref{app:hw-fields}
use the result for finite-order Hecke characters in
\cite[Corollary~1.2]{hw-erh}.

For general shifts, Lean takes the rational specialization of
Theorem B as a hypothesis. From it Lean derives the uniform index
and height bounds, Theorems~\ref{thm:weighted} and~\ref{thm:rad},
and the finiteness of the Hai--Walsh exceptions. Lean checks the complete proof of the
zero-shift bounds in Corollary~\ref{cor:zeroshift}, using the public
Lean proofs of ordinary \(abc\) and the Belyi polynomial construction
\cite{openaiabc}. Lean also checks the constructions that prove
sharpness of the radical threshold and the list of exceptional indices.

Lean checks the reduction of Theorem~\ref{thm:all-powers} to the
square and odd prime cases. The formal proofs of these cases
are partial. Sections~\ref{sec:hw} and~\ref{sec:all-powers} specify
which results Lean still takes as hypotheses.

\section{The moving quartic and a divisibility criterion}
\label{sec:quartic}

Fix integers \(q\ge1\) and \(s\), a sign \(\varepsilon\in\{-1,1\}\),
and real numbers \(B\ge1\) and \(0\le\theta<1\). Let \(x>1\),
\(y\ge1\), and \(w\ge2\) be integers, put
\(D=y^2+\varepsilon q>0\) and \(v=|w+s|\), and suppose
\[
 x^2-Dv^2=1,\qquad \rad(w)\le B w^\theta,\qquad
 M=2+q+|s|+B.
\]
We write \(\ll_\theta\) and \(O_\theta\) for bounds with constants
depending only on \(\theta\).
When \(w+s<0\), both \(w\) and \(v\) are bounded by \(|s|\).
The identity
\[
 (x-yv)(x+yv)=1+\varepsilon qv^2
\]
then bounds \(x+yv\) by \(1+qv^2\) whenever the right side is nonzero,
because the other factor is a nonzero integer. Since \(v\ge1\), this
bounds \(x\) and \(y\) by a power of \(M\). A zero on the right requires
\(q=v=1\) and \(\varepsilon=-1\), and then \(x=y\).
The value \(w+s=0\) forces \(x=1\). We now assume \(v=w+s>0\).

Let \(F\) be a primitive squarefree integral binary form of degree
\(R\ge3\), let \(t\ge1\) be an integer with \(F(t,1)\ne0\), and
fix a real \(\eta>0\). Over \(\mathbb Q\),
\cite[Theorem B, \S1.1, p.~2]{openaiabc} gives
\begin{equation}\label{eq:height}
 (R-2-\eta)\log t
 \le \log\rad(|F(t,1)|)+C_{R,\eta}(1+\log\|F\|_\infty).
\end{equation}
Here \(\|F\|_\infty\) is the maximum coefficient magnitude and
\(C_{R,\eta}>0\) depends only on \(R,\eta\). The heights
of \([t:1]\) and of the primitive coefficient vector are respectively
\(\log t\) and \(\log\|F\|_\infty\). Both tuples are primitive at every
prime, so a prime contributes to the truncated count exactly when it
divides \(F(t,1)\). The field discriminant term vanishes over
\(\mathbb Q\).

We want a form whose value at \([v:1]\) has small radical.
The factors \(v-s=w\) and \(Dv^2+1=x^2\) provide such a value.
Adding a root at infinity raises the degree by one without
changing that value. Granville uses the same homogenization for
a fixed polynomial \cite[p.~995, Corollary~1]{granville}.
This extra degree makes the coefficient
of \(\log v\) on the left of \eqref{eq:height} large enough
to give an upper bound. We therefore take
\[
 F(A,W)=W(A-sW)(DA^2+W^2).
\]
Its coefficient of \(AW^3\) is \(1\), so the coefficient vector is
primitive. The quadratic factor has two simple roots and is nonzero
at both zeros of the linear factors, since \(D>0\) and \(Ds^2+1>0\).
At \([v:1]\) the value is \((v-s)(Dv^2+1)=wx^2>0\).
As \(\rad(x^2)=\rad(x)\le x\), we have
\[
 \log\rad(F(v,1))\le\log x+\log B+\theta\log w.
\]
At this stage \(D\) can be any positive nonsquare integer.
Use \(x\le\sqrt{D+1}\,v\), \(w\le(1+|s|)v\) and
\(\|F\|_\infty=D\max(1,|s|)\) in \eqref{eq:height}, with
\(R=4\) and \(\eta=(1-\theta)/2\). This gives
\[
 (1-\theta-\eta)\log v
 \le\tfrac12\log(D+1)+\log B+\theta\log(1+|s|)
   +C_{4,\eta}\bigl(1+\log D+\log\max(1,|s|)\bigr).
\]
Since \(1-\theta-\eta>0\), it follows that
\begin{equation}\label{eq:fixed-discriminant-bound}
 \log v,\ \log w\ll_\theta\log(D+2+|s|+B).
\end{equation}
This also holds for \(w+s<0\), when \(v,w\le |s|\).
Now take \(D=y^2+\varepsilon q\). Since
\(D\le(y+q+1)^2\) and \(y+q+1\le(2y)M\), we have
\begin{equation}\label{eq:logv}
 \log v\ll_\theta\bigl(\log(2y)+\log M\bigr).
\end{equation}
As \(y\) varies, \(D=y^2+\varepsilon q\) changes even for fixed \(q,s\).
The coefficient term in \eqref{eq:height} allows the same constant in
\eqref{eq:logv} throughout this range. When \(y<M\) the estimate
bounds \(v\), and the preceding
inequalities for \(w\) and \(x\) bound them by powers of \(M\) as well.

The remaining obstacle is the term \(\log(2y)\) in
\eqref{eq:logv}. For large \(y\) the Pell unit grows at most
as a fixed power of \(y\). Dividing it by the nearest power of
\((y+\sqrt D)^2/q\) leaves a small quotient. The next lemma
shows that its norm forces either a bound on \(y\) or the
divisibility needed to express the Pell coordinates as polynomials.

The same condition occurs in Schinzel's study of the continued
fraction of \(\sqrt{y^2+\varepsilon q}\)
\cite[Theorem~4, (51)--(52)]{schinzel}. For fixed \(q,\varepsilon\)
and positive nonsquare \(D=y^2+\varepsilon q\), the periods are
bounded on \(q\mid4y^2\) and tend to infinity as \(y\to\infty\)
off this set. For effective lower bounds on the period, see
Louboutin \cite{louboutin}, Dubois and Paysant-Le Roux
\cite{dubois-paysant} and Farhane \cite{farhane-cr,farhane}.
For \(D=y^2+q\) and \(q\nmid4y^2\), Farhane
\cite[Lemmas~1 and~3]{farhane} bounds the fundamental unit
from below using reduced powers of \(y+\sqrt D\).
We use a direct norm argument for both signs to obtain the explicit
cutoff \(5q^{2N}\) below.

\begin{lemma}\label{lem:unit}
Let \(y,q,x,v\) be integers with \(y\ge q\ge2\), \(x>1\), and \(v>0\).
Let \(D=y^2+\varepsilon q\) with \(\varepsilon\in\{-1,1\}\) and suppose
that \(x^2-Dv^2=1\).
Set
\[
 \lambda=x+v\sqrt D,\qquad
 \beta=\frac{y+\sqrt D}{\sqrt q},\qquad \gamma=\beta^2.
\]
If \(N\ge0\) is an integer with \(\beta^{-1}\le\lambda/\gamma^N\le\beta\)
and \(y>5q^{2N}\), then \(q\mid4y^2\).
\end{lemma}

\begin{proof}
The equation with \(v>0\) implies that \(D\) is nonsquare.
Indeed, for square \(D\) the two positive integer factors
\(x-v\sqrt D\) and \(x+v\sqrt D\) would have product one,
which would force \(v=0\).
Write \(u=y+\sqrt D\), \(\bar u=y-\sqrt D\), and
\(\tau=\lambda/\gamma^N\). The norm of an element is its product
with its conjugate. Since \(u\bar u=-\varepsilon q\) and \(\lambda\)
has norm one, the element \(\alpha=\lambda\bar u^{2N}\) has norm
\(q^{2N}\). Write \(\alpha=X+V\sqrt D\) with \(X,V\in\mathbb Z\).
Using \(\bar u^2=q/\gamma\) gives \(\alpha=q^N\tau\), so its conjugate
is \(q^N/\tau\). The hypothesis on \(\tau\) puts both conjugates in
\((0,q^N\beta]\), and their sum is \(2X>0\).
Their difference is \(2V\sqrt D\). Since \(D\ge y^2-q\ge y^2/2\),
\[
 |V|\le\frac{q^N\beta}{2\sqrt D}\le 2q^{N-1/2}.
\]
If \(V\ne0\), then \(X+y|V|\ge y\), whereas
\[
 |(X-y|V|)(X+y|V|)|=|q^{2N}+\varepsilon qV^2|
 \le5q^{2N}<y .
\]
The integer \(X-y|V|\) must vanish, and the norm identity then gives
\(-\varepsilon qV^2=q^{2N}\). This forces \(\varepsilon=-1\) and
\(N\ge1\), since \(qV^2\ge q>1\). We obtain \(|V|=q^N/\sqrt q\),
so \(\alpha/q^N=(y\pm\sqrt D)/\sqrt q\), which is \(\beta\) or
\(\beta^{-1}\) because \(y^2-D=q\). Thus \(\lambda^2\) is
\(\gamma^{2N+1}\) or \(\gamma^{2N-1}\). If \(V=0\), then \(X=q^N\)
and \(\lambda=\gamma^N\), with \(N\ge1\) since \(\lambda>1\).
In both cases
\(\lambda^2=\gamma^j\) for a positive integer \(j\).

Put \(T_0=\gamma+\gamma^{-1}=4y^2/q+2\varepsilon\), using
\(\gamma=u^2/q\) and \(\gamma^{-1}=\bar u^2/q\). Define polynomials
in the indeterminate \(T\) by \(C_0(T)=2\), \(C_1(T)=T\), and
\(C_{j+2}(T)=T C_{j+1}(T)-C_j(T)\). Each \(C_i\) with \(i\ge1\) is
monic of degree \(i\). For the exponent \(j\) just obtained,
the recurrence gives
\[
 C_j(T_0)=\gamma^j+\gamma^{-j}
 =\lambda^2+\lambda^{-2}=(\lambda+\lambda^{-1})^2-2=4x^2-2,
\]
where the last equality uses the norm-one equation for \(\lambda\).
Write a rational root \(p_*/q_*\) of any monic integral polynomial of
degree \(j\) in lowest terms with \(q_*>0\). Clearing denominators
gives \(q_*\mid p_*^j\), hence \(q_*=1\). Apply this to
\(C_j(T)-(4x^2-2)\) to see that \(T_0\)
is an integer and gives \(q\mid4y^2\).
\end{proof}

Assume \(y\ge M\) and \(q\nmid4y^2\), so \(q\ge2\) and \(y\ge q\).
In Lemma~\ref{lem:unit}, \(\gamma\ge y^2/q\ge y\).
Since \(\lambda<2x\le2(y+q+1)v\), \eqref{eq:logv} gives
\(\log\lambda\ll_\theta\log y\). Take a nonnegative integer \(N\)
nearest to \(\log\lambda/\log\gamma\). Then
\(\left|\log(\lambda/\gamma^N)\right|\le (\log\gamma)/2=\log\beta\),
and the bound on \(\log\lambda\) shows that \(N\) is bounded solely
in terms of \(\theta\). The contrapositive of Lemma~\ref{lem:unit} gives
\(y\le5q^{2N}\). Since \(q\le M\), this bounds \(y\) by a power
of \(M\) with exponent depending only on \(\theta\). Equation~\eqref{eq:logv}
then bounds \(v\), and the bounds on \(x\) and \(w\) give the same conclusion
for those variables.

\section{Pell coefficients in the divisibility range}
\label{sec:coeff}

We now describe the polynomials used when \(q\mid4y^2\). Write \(T\)
for the indeterminate and \(U_j(T)\) for the Chebyshev polynomial
of the second kind of index \(j\ge0\)
\cite[\S18.9(i)]{dlmf}, with \(U_0=1\), \(U_1=2T\), and
\(U_{j+2}=2T U_{j+1}-U_j\). Write \(S_j(T)=U_j(T/2)\).
The recurrence gives degree \(j\) and leading coefficient \(2^j\) for
\(U_j\), and gives a monic integral polynomial \(S_j\) with
\(S_j(-T)=(-1)^j S_j(T)\).

We write the coefficient \(v\) of \(\sqrt D\) in the form
\(hv=P_d(t)\), where \(h,t\) are positive integers and \(P_d\) is
an integer polynomial of degree \(d\). The index \(n\) will be the
exponent in the unit group used to obtain \(P_d\).

\subsection*{Unit offsets}

Suppose \(q=1\), and set \(h=1\) and \(t=y\). The positive
integer Pell solutions for nonsquare \(D>0\) are the positive powers
of the least unit of norm one greater than one in \(\mathbb Z[\sqrt D]\)
\cite[Theorem 5.3]{conrad}. Thus in this case \(n\) is the Pell
index \(m\) of Theorem~\ref{thm:weighted}. Since \(x=\sqrt{1+Dv^2}\),
the unit \(x+v\sqrt D\) increases with \(v>0\). The fundamental unit
therefore has the smallest positive second coordinate.
For \(\varepsilon=-1\), the unit \(y+\sqrt{y^2-1}\) is fundamental
because its second coordinate is \(1\), the least positive integer.
Write its \(j\)-th power as \(x_j+v_j\sqrt D\). The unit
\(u=y+\sqrt D\) satisfies \(u^2-2yu+1=0\). Taking
second coordinates gives \(v_0=0\), \(v_1=1\), and
\(v_{j+2}=2yv_{j+1}-v_j\). Thus \(v_n=U_{n-1}(y)\) and
\(P_d=U_{n-1}\), with \(d=n-1\).
For \(\varepsilon=1\), the unit \((y+\sqrt{y^2+1})^2\) has norm
one and second coordinate \(2y\). If \(0<v<2y\), then
\(v^2<2yv\) and \((yv)^2<1+(y^2+1)v^2<(yv+1)^2\), so this
unit is fundamental. Define polynomials by \(W_0=0\), \(W_1=1\),
and \(W_{j+2}=2T W_{j+1}+W_j\). Since \(u=y+\sqrt D\) satisfies
\(u^2-2yu-1=0\), the second coordinate of its \(j\)-th power is
\(W_j(y)\). For the \(n\)-th power of the fundamental norm-one
unit we therefore have \(v=W_{2n}(y)\) and \(P_d=W_{2n}\).
The recurrence gives \(\deg W_j=j-1\) for \(j\ge1\), so \(d=2n-1\).
For the minus sign, multiplication by the fundamental unit gives
\(v_{n+1}=x_n+yv_n\ge yv_n\) and \(v_1=1\).
For the plus sign \(W_{j+1}(y)\ge 2yW_j(y)\) for \(j\ge1\)
by the recurrence and nonnegativity. These inequalities give
\(v\ge y^d\) at \(y\ge2\) in both cases.
The case of degree zero is \(v=1\) with \(\varepsilon=-1\).

\subsection*{Offsets of magnitude at least two}

Suppose \(q\ge2\) and \(q\mid4y^2\). Write \(q=a h^2\) with
\(a\) a positive squarefree integer and \(h\) a positive integer.
If \(p\) is prime, let \(\operatorname{ord}_p\) denote the exponent
of \(p\) in a positive integer and put
\(j=\operatorname{ord}_p(h)\) and \(i=\operatorname{ord}_p(a)\in\{0,1\}\).
Then \(2\operatorname{ord}_p(2y)\ge2j+i\) holds exactly when
\(\operatorname{ord}_p(2y)\ge j+i\). Thus \(q\mid4y^2\) is
equivalent to \(ah\mid2y\). For the change of variables below,
compare Schinzel \cite[(62), p.~410]{schinzel}. For units in
related quadratic families, see Williams \cite[p.~199]{williams}
and Cheng and Williams \cite[Theorem~5.1]{cheng-williams}.
Set \(t=2y/(ah)\), which is a positive integer, and put
\(\Delta=(at)^2+4\varepsilon a\). Since \(D=h^2\Delta/4\) and
\(D\) is positive and nonsquare, \(\Delta\) is as well. Define
\(\ell=(at+\sqrt\Delta)/2\), with conjugate
\(\bar\ell=(at-\sqrt\Delta)/2\). We have \(\ell=(y+\sqrt D)/h\),
so \(\ell^2/a\) is the unit \(\gamma\) of Lemma~\ref{lem:unit}.
Its coefficient \(2y/q\) of \(\sqrt D\) need not be integral.
We work in \(\mathbb Z[\ell]\) to include this unit and then
determine which powers give integer Pell solutions. The identity
\(\ell^2-at\ell-\varepsilon a=0\) gives
\(\mathbb Z[\ell]=\mathbb Z+\mathbb Z\ell\). An element \(K+V\ell\)
has the form \((X+V\sqrt\Delta)/2\) with \(X=2K+atV\).
Thus \(X,V\in\mathbb Z\) describe an element of this order exactly
when \(X\equiv atV\pmod2\). We claim that its least unit of norm
one greater than one is
\[
 u=\begin{cases}
 \ell & a=1,\ \varepsilon=-1,\\
 \ell^2/a=t\ell+\varepsilon & \text{otherwise}.
 \end{cases}
\]
The norm of \(\ell\) is \(-\varepsilon a\), so both candidates have
norm one. They are positive, and their respective differences from
their conjugates are \(\sqrt\Delta\) and \(t\sqrt\Delta\). Thus each
exceeds its reciprocal and is greater than one. For any norm-one
unit \(\xi=(X+V\sqrt\Delta)/2>1\) of this order, we have
\(X=\xi+\xi^{-1}>0\) and \(V=(\xi-\xi^{-1})/\sqrt\Delta>0\).
This numerator strictly increases with \(\xi\). In the first case
the positive numerator \(V=1\) is minimal.
In the other cases put \(Y=at\). The candidate has numerator \(V=t\).
If a norm-one element of this order with \(X,V>0\) had \(V<t\), then
\(X^2=Y^2V^2+4\varepsilon aV^2+4\).
For the plus sign, \(4aV^2+4<4YV+4\), so \(X^2\) lies strictly
between \((YV)^2\) and \((YV+2)^2\). For the minus sign in this
case \(a\ge2\). Thus \(4aV^2>4\) and \(YV\ge2\), and
\(X^2-(YV-2)^2=4V(Y-aV)>0\). This puts \(X^2\) strictly
between \((YV-2)^2\) and \((YV)^2\).
Neither case is consistent with \(X\equiv YV\pmod2\).
The inverse of a norm-one element is its conjugate, which belongs to
the same order. Dividing a positive norm-one unit greater than one by
the largest power of \(u\) that does not exceed it gives a norm-one
element in \([1,u)\). Minimality of \(u\) forces the quotient to equal one.

For \(n\ge0\), write \(u^n=(X_n+V_n\sqrt\Delta)/2\). The integer
Pell unit \(x+v\sqrt D\) has numerators \(2x,hv\), which satisfy
the parity condition because \(at h=2y\). Hence it lies in this
order and equals one of the powers \(u^n\) with \(n\ge1\).
Conversely, for \(n\ge1\), \(h\mid V_n\)
implies that \(atV_n\) is even, so \(X_n\) is even. We then obtain
the integer Pell solution \((x,v)=(X_n/2,V_n/h)\). This auxiliary
index \(n\) may differ from the index \(m\) in \(\mathbb Z[\sqrt D]\).
In fact the fundamental integer unit \(\lambda_1\) equals \(u^e\)
for \(e=\min\{j\ge1:h\mid V_j\}\). Comparing \(\lambda_1^m\) with \(u^n\) gives
\(n=em\). In the case \(a=1,\ \varepsilon=-1\) we have \(e\ge2\),
since \(h\ge2\) does not divide \(V_1=1\).
Write \(\tau=u+\bar u\) for the trace of \(u\). The equation
\(u^2-\tau u+1=0\) gives
\(V_{n+2}=\tau V_{n+1}-V_n\). The initial values are \(V_0=0\) and
\(V_1=1\) or \(t\), respectively. Thus \(P_d(t)=V_n=hv\), with
\begin{equation}\label{eq:coeff}
 P_d(T)=\begin{cases}
 S_{n-1}(T),& a=1,\ \varepsilon=-1,\ d=n-1,\\
 T U_{n-1}\bigl((aT^2+2\varepsilon)/2\bigr),
    &\text{otherwise},\ d=2n-1 .
 \end{cases}
\end{equation}
The traces are \(t\) and \(at^2+2\varepsilon\), respectively.
The degrees follow from the monicity of \(S_{n-1}\), applied at
\(T\) in the first case and \(aT^2+2\varepsilon\) in the second.
In the first case \(h\ge2\), so \(h\nmid V_1=1\) and the
constant polynomial gives no integer Pell solution.
If \(y\ge M\), then \(q\le y\), and the first coordinate of \(u\)
is at least \(\sqrt y\). In the first case it is \(y/h\), where
\(h\le\sqrt q\le\sqrt y\). Otherwise it is \(2y^2/q+\varepsilon\ge2y-1\).
For \(n\ge1\), multiplying \(u^n\) by \(u\) gives
\(2V_{n+1}=X_nV_1+X_1V_n\ge X_1V_n\), since both terms are positive.
Since \(V_1\ge1\), this yields \(V_n\ge y^{(n-1)/2}\) and
\(v=V_n/h\ge y^{(n-2)/2}\). For \(y\ge M\), \eqref{eq:logv}
gives \(\log v\ll_\theta\log y\). Comparing with either
\(v\ge y^d\) for \(q=1\) or \(v\ge y^{(n-2)/2}\) and \(d\le2n-1\)
for \(q\ge2\) bounds \(d\) solely in terms of \(\theta\).

\par\vskip 0pt plus 18pt
\section{The squarefree part and the radical bound}
\label{sec:smallrad}

The polynomial equation \(P_d(t)-hs=hw\) gives a second way
to use \eqref{eq:height}. If \(P_d-hs\) has \(r\) distinct roots,
adding the root at infinity gives a form of degree \(r+1\).
The resulting lower bound for the logarithm of the radical has
leading coefficient \(r-1-\eta\) in \(\log t\). The upper bound
from \(w\) has coefficient \(\theta d\). To decide when
\(r-1>\theta d\), we must therefore find exactly which shifts
produce a repeated root.

\begin{lemma}\label{lem:roots}
Let \(s\in\mathbb Z\), and let \(h\) and \(P_d\) be as in
Section~\ref{sec:coeff}, with \(d\ge1\). Then \(P_d-hs\) is squarefree except
when \(q=1\), \(\varepsilon=-1\), \(d\) is even, and \(s=(-1)^{d/2}\).
In that case \(0\) is its unique multiple root and has multiplicity two.
\end{lemma}

\begin{proof}
The identity \(U_d(\cos\phi)\sin\phi=\sin((d+1)\phi)\)
\cite[eq.~18.5.2]{dlmf} gives the \(d\) distinct roots
\(\cos(j\pi/(d+1))\), \(1\le j\le d\). Rolle's theorem
\cite[\S4.4]{openstax} gives a root of the derivative between each
consecutive pair. These \(d-1\) roots exhaust the degree of the
derivative, so they are all simple and lie in \((-1,1)\).
Let \(i=\sqrt{-1}\). For \(q=1\) and the plus sign, the recurrences
give \(W_{d+1}(iT)=i^d U_d(T)\). For \(q\ge2\) in the second case of
\eqref{eq:coeff}, define \(G_0(T)=0\), \(G_1(T)=1\), and
\(G_{j+2}(T)=T G_{j+1}(T)+\varepsilon G_j(T)\). Put
\(\rho=\ell/\sqrt a\) and \(\rho'=\bar\ell/\sqrt a\).
Then \(\rho+\rho'=\sqrt a\,t\) and \(\rho\rho'=-\varepsilon\).
The quotient \((\rho^j-(\rho')^j)/(\rho-\rho')\) satisfies the
recurrence of \(G_j\) at the argument \(\sqrt a\,t\). As
\(u=\rho^2\) and \(\rho-\rho'=\sqrt\Delta/\sqrt a\), we get
\(V_n=a^{-1/2}G_{2n}(\sqrt a\,t)\). This computation holds for all
sufficiently large real \(t\), so it gives a polynomial identity
with \(2n=d+1\). The recurrence of \(U_d\) gives
\(G_{d+1}(T)=U_d(T/2)\) for \(\varepsilon=-1\) and
\(G_{d+1}(T)=i^d U_d(T/(2i))\) for \(\varepsilon=1\). Hence
\[
 P_d(T)=
 \begin{cases}
 a^{-1/2}U_d(\sqrt a\,T/2)&\varepsilon=-1,\\
 a^{-1/2}i^d U_d(\sqrt a\,T/(2i))&\varepsilon=1 .
 \end{cases}
\]
In the plus cases \(d\) is odd. The derivative roots lie on the
imaginary axis, and an odd real polynomial takes only purely
imaginary values there. No nonzero real shift is a critical value.
The zero shift is separable by the distinct roots of \(U_d\).

For the minus cases, rescaling the variable and multiplying by a
nonzero constant reduces \(P_d-hs\) to \(U_d-c\). Here \(c=s\) for
\(q=1\), \(c=hs\) for \(q\ge2\) and \(a=1\), and
\(c=\sqrt a\,hs\) for \(q\ge2\) and \(a>1\). In all cases
\(L=c^2\) is an integer. The case \(c=0\) has only simple roots,
and the case \(d=1\) has degree one. Suppose now that \(c\ne0\),
\(d>1\), and \(t_0\) is a repeated root of \(U_d-c\). The derivative
vanishes at \(t_0\), so \(t_0=\cos\phi\) for some \(0<\phi<\pi\).
Put \(j=d+1\). Evaluating the sine identity and its derivative
with respect to \(\phi\), and using \(U_d'(t_0)=0\), gives
\[
 \sin(j\phi)=c\sin\phi,\qquad j\cos(j\phi)=c\cos\phi.
\]
Squaring these equalities and using
\(\sin^2(j\phi)+\cos^2(j\phi)=1\) gives
\(1=L(1-t_0^2)+L t_0^2/j^2\). Hence
\begin{equation}\label{eq:critical}
 4t_0^2=\frac{4j^2(L-1)}{L(j^2-1)}.
\end{equation}
Since \(S_d(2t_0)=U_d(t_0)=c\), the even polynomial
\(S_d(T)^2-L\) vanishes at \(2t_0\). Its coefficients are integral
and its leading coefficient is one. Equivalently, \(4t_0^2\) is a
root of a monic integral polynomial, so it is an integer by the
rational root argument in Lemma~\ref{lem:unit}.
Because \(|t_0|<1\), that integer is less than four. For \(L\ge4\),
the right side of \eqref{eq:critical} exceeds \(4(L-1)/L\ge3\).
Values \(L\in\{2,3\}\) can occur only in the third minus case
\(c=\sqrt a\,hs\), where \(d\) is odd. Since \(d>1\), we have
\(j\ge4\), and the right side of \eqref{eq:critical} exceeds two
and is at most \(128/45<3\). Both ranges contradict the integrality
of \(4t_0^2\). This leaves \(L=1\), which forces \(t_0=0\).
For \(q\ge2\), the nonzero shift has \(L\ge4\) if \(a=1\) and
\(L=qs^2\ge2\) if \(a>1\). Hence \(L=1\) occurs only for \(q=1\),
and the recurrence \(U_{j+2}(0)=-U_j(0)\) gives the condition
\(d\) even and \(s=U_d(0)=(-1)^{d/2}\). In this case \(U_d\) is
even, so \(0\) is a root of its derivative. That root is simple by
the Rolle argument, which gives multiplicity exactly two in \(U_d-s\).
\end{proof}

\begin{theorem}\label{thm:rad}
Fix \(0\le\theta<1\). For integers \(q\ge1\), \(s\), and
\(\varepsilon=\pm1\), and real \(B\ge1\), consider
\[
 x^2-1=(y^2+\varepsilon q)(w+s)^2,\qquad
 \rad(w)\le B w^\theta,
\]
in integers \(x>1,\ y\ge1,\ w\ge2\) with \(y^2+\varepsilon q>0\).
Set aside the family \(q=1\), \(\varepsilon=-1\), and
\(|w+s|=1\). When \(w+s>0\) and \(q\mid4y^2\), also set aside
the positive degrees \(d\) of Section~\ref{sec:coeff} for which
\(r-1\le\theta d\), where \(r\) is the degree of the squarefree part
of \(P_d-hs\). Then
\[
 \max(x,y,w,|w+s|)\le(2+q+|s|+B)^{A_\theta}
\]
for a constant \(A_\theta\) depending only on \(\theta\).
\end{theorem}

\begin{proof}
Put \(M=2+q+|s|+B\) and \(v=|w+s|\). Section~\ref{sec:quartic}
treats \(w+s<0\), \(y<M\), and the range \(q\nmid4y^2\).
In the remaining range \(v=w+s>0\), \(y\ge M\), and \(q\mid4y^2\).
Use the positive integers \(h,t\) and the coefficient polynomial
\(P_d\) from Section~\ref{sec:coeff}, so \(P_d(t)=hv\).
The degree-zero case is the family already set aside, so \(d\ge1\). Set
\(f=P_d-hs\), which satisfies \(f(t)=hw>0\). By Lemma~\ref{lem:roots}
the only possible multiple factor of \(f\) is a double factor at zero.
Take \(p=f\) if \(f\) is squarefree and \(p=f/T\) in the double-root
case. Then \(p\) is squarefree, its degree is \(r=d\) or \(r=d-1\),
and its value at \(t\ge1\) is a nonzero integer divisor of \(hw\).

For polynomials \(F,G\), write \(\|F\|_1\) for the sum of the
magnitudes of the coefficients of \(F\), so \(\|FG\|_1\le\|F\|_1\|G\|_1\).
The second-coordinate recurrences in Section~\ref{sec:coeff} have
the form \(Q_{j+2}=LQ_{j+1}\pm Q_j\) with initial values \(0,1\)
or \(0,T\). The coefficients \(L\) are \(2T\) for the unit offsets
and \(T\) or \(aT^2+2\varepsilon\) for the larger offsets. Hence
\(\|L\|_1\le a+2\), using \(a=1\) for \(q=1\). If two consecutive
norms are at most \(K\), then the next is at most \((a+2)K+K\).
At most \(d\) steps are needed, so
\(\|f\|_1\le(a+3)^d+h|s|\). Section~\ref{sec:coeff} bounds \(d\)
in terms of \(\theta\) alone. Since \(a\le q\le M\) and
\(h|s|\le M^2\), this gives the required power of \(M\). We have
\(\|p\|_\infty\le\|f\|_1\), since dividing by \(T\) leaves the sum
of the coefficient magnitudes unchanged. As \(t\ge1\), we also have
\(w=f(t)/h\le\|f\|_1t^d\). Therefore
\begin{equation}\label{eq:polyheight}
 \log\|p\|_\infty\ll_\theta\log M,\qquad
 \log w\le d\log t+O_\theta(\log M).
\end{equation}

For the degrees retained in the theorem, \(r-1>\theta d\), so
\(r\ge2\). Let \(p_0\) be \(p\) divided by the positive greatest
common divisor of its coefficients. The integral form
\(W^{r+1}p_0(A/W)\) is primitive and squarefree of degree \(r+1\).
Indeed \(W^r p_0(A/W)\) has the simple affine roots of \(p_0\),
and the leading coefficient of \(p_0\) is nonzero, so the extra
factor \(W\) contributes one distinct root at infinity. At \([t:1]\)
the form takes the nonzero value \(p_0(t)\), which divides \(hw\).
Its count in \eqref{eq:height} is consequently at most
\[
 \log\rad(h w)\le\log h+\log B+\theta\log w .
\]
The coefficient norm of the form is \(\|p_0\|_\infty\le\|p\|_\infty\).
The positive margins \(r-1-\theta d\) range over a finite set because
the possible degrees are bounded in terms of \(\theta\) and
\(r\in\{d,d-1\}\). Choose \(\eta>0\) smaller than half of every
positive margin. Using \eqref{eq:polyheight} and \eqref{eq:height}
with \(R=r+1\) then gives
\[
 (r-1-\eta-\theta d)\log t\ll_\theta\log M .
\]
The coefficient on the left has a positive lower bound depending
only on \(\theta\), so \(t\) is bounded by a power of \(M\).
Since \(y=t\) or
\(y=aht/2\) with \(ah\le q\), the same holds for \(y\).
Equation~\eqref{eq:logv} then bounds \(v\), and the preceding
inequalities for \(x\) and \(w\) give the asserted height bound.
\end{proof}

For fixed \(q,s,\varepsilon\), the bounded auxiliary index \(n\) leaves
only finitely many choices of \(p_0\). For those forms, the fixed-form
consequence of ordinary \(abc\) in \eqref{eq:fixedform} suffices in
the second step. The coefficient-height term of \eqref{eq:height}
is what bounds the constant when \(q,s\) also vary. The exponents in
the resulting height bounds depend on the constants in Theorem B.

\section{Uniform bounds and the sharp threshold for the radical}
\label{sec:uniform}

We first bound the solution in terms of the discriminant \(D\).
When \(D=y^2+\varepsilon q\), the second part gives the precise
range of \(\theta\) in which we can replace \(D\) by \(q\) in
the bound.

\begin{indexheight}
Fix \(0\le\theta<1\). Let \(D\) be a positive nonsquare integer,
\(s\) an integer, and \(B\ge1\). Consider \(x^2-1=D(w+s)^2\) in
integers \(x>1\), \(w\ge2\) with \(\rad(w)\le B w^\theta\).
Put \(M_0=2+|s|+B\) and \(v=|w+s|\), and let
\(m\) be the index of \(x+v\sqrt D\) in the powers of the fundamental
unit \(\lambda_1\). There is a constant \(A_\theta\) depending only
on \(\theta\) with the following properties.
\begin{enumerate}
\item[(1)] For every such \(D\) and every solution,
\[
 \max(\lambda_1^m,w)\le(D+M_0)^{A_\theta}.
\]
In particular \(m\ll_\theta\log(D+M_0)/\log\lambda_1\).
\item[(2)] If \(D=y^2+\varepsilon q\) with integers \(y,q\ge1\) and
\(\varepsilon=\pm1\), set \(d_0=2m-1\) except when
\((q,\varepsilon)=(1,-1)\), in which case \(d_0=m-1\).
Set \(\kappa=2\) for the exceptional shift
\((q,\varepsilon)=(1,-1)\), \(m>1\) odd, and \(s=(-1)^{(m-1)/2}\).
Otherwise put \(\kappa=1\). Then
\[
 \max(x,y,w,v)\le(q+M_0)^{A_\theta}
 \qquad\text{when }(1-\theta)d_0>\kappa.
\]
For each fixed \((q,\varepsilon,m,s)\) with \(d_0>0\), this threshold
is sharp. At \(\theta=1-\kappa/d_0\) there is a fixed \(B\) and an
unbounded family with these parameters. If \(d_0=0\) and
\(s\le-1\), an unbounded family exists at \(\theta=0\) with
\(B=\rad(1-s)\). If \(d_0=0\) and \(s\ge0\), there are no solutions.
\end{enumerate}
\end{indexheight}

\begin{proof}
Part (1) follows from \eqref{eq:fixed-discriminant-bound} and
\(\lambda_1^m=x+v\sqrt D<2x\le2\sqrt{D+1}\,v\).

For part (2), first suppose \(d_0=0\). Then \(q=1\),
\(\varepsilon=-1\) and \(m=1\), so \(x=y\) and \(v=1\).
For \(s\le-1\), take any \(y\ge2\) and set \(w=1-s\).
This gives the asserted family. For \(s\ge0\), \(w\ge2\)
makes \(v=1\) impossible.

Now suppose \(d_0>0\). Section~\ref{sec:quartic} already bounds
the solutions with \(w+s<0\), \(y<M\) or \(q\nmid4y^2\).
In the remaining range Lemma~\ref{lem:roots} gives
\(r=d+1-\kappa\). For \(q=1\) we have \(d=d_0\).
For \(q\ge2\) use \(n=em\) from Section~\ref{sec:coeff}.
In the scaled case \(d=2n-1\ge d_0\). For a negative square
offset we have \(e\ge2\), so \(d=n-1\ge d_0\) as well.
Consequently \((1-\theta)d_0>\kappa\) implies \(r-1>\theta d\),
so the height bound follows from Theorem~\ref{thm:rad}.

To prove sharpness, take \(y=qT\) with \(T\) a sufficiently large
positive integer. For \(T\ge2\) we have \(q<2y-1\), so \(D\)
lies strictly between consecutive squares. Outside \((q,\varepsilon)=(1,-1)\), the fundamental
integer unit has coordinates \(2qT^2+\varepsilon,\,2T\).
For a larger offset, the auxiliary parameter in
Section~\ref{sec:coeff} is \(t=2hT\). The auxiliary fundamental
unit in the scaled branch has numerator \(t\), divisible by \(h\).
In the negative square-offset branch its numerator is \(1\), while
its square has numerator \(t\), so the square is fundamental in
the integer order. The coefficient at index \(m\) is therefore
\(2T U_{m-1}(2qT^2+\varepsilon)\). For
\((q,\varepsilon)=(1,-1)\) it is \(U_{m-1}(T)\).
Subtract \(s\) from this coefficient to obtain \(f(T)\), an integral
polynomial of degree \(d_0\) with positive leading coefficient.

If \(\kappa=2\), then \(T^2\mid f(T)\) as polynomials.
Taking \(T=2^j\) gives \(\rad(f(T))\le2 f(T)/T^2\).
If \(\kappa=1\), Lemma~\ref{lem:roots} gives squarefreeness.
Indeed, for \(q\ge2\) we have \(h f(T)=P_d(2hT)-hs\), and
for \(q=1\) the argument of \(P_d\) is \(T\). The polynomial is
nonconstant since \(d_0>0\). We follow the construction after
Corollary~1 of \cite[p.~995]{granville} to make the radical small.
To find a simple root modulo some prime \(p\), we use Schur's
prime-divisor argument \cite[p.~41]{schur} in the form given by
Murty and Thain \cite[Theorem~2]{murtythain}. Clear denominators in a
Bézout identity for \(f,f'\) to obtain a nonzero integer \(R\)
in their integral polynomial ideal. Choose an integer \(a\) with
\(F=f(a)\ne0\) and let \(P\) be the product of primes dividing
\(FR\). The nonconstant integer polynomial
\(f(a+FPJ)/F\) takes values congruent to \(1\) modulo every prime
dividing \(P\). A prime divisor of a value of magnitude greater
than one thus divides a value of \(f\) and does not divide \(R\).
This gives a simple root, which lifts by Hensel's lemma
\cite[Theorem 2.1 and Remark 2.4]{conradhensel}. If \(T_j\) is a lift modulo \(p^j\),
then \(f(T_j+c p^j)\equiv f(T_j)+c p^j f'(T_j)\pmod{p^{j+1}}\)
gives a lift modulo \(p^{j+1}\). Choose a representative \(T\)
of the root modulo \(p^j\) with \(p^j\le T<2p^j\). Then
\(\rad(f(T))\le p f(T)/p^j\le2p f(T)/T\).
Taking \(w=f(T)\) and the first coordinate of the same Pell power
gives the claimed families, since \(w\) grows as a positive constant
times \(T^{d_0}\).
\end{proof}

For a powerful integer \(w\) we have \(\rad(w)\le\sqrt w\).
Taking \(\theta=1/2\) in part (2) leaves only the indices
\(1,2,3,5\) at which unbounded families can occur. The next
corollary shows that all four occur among weighted squares.

\begin{weightedindex}
For \(w=bz^k\) with \(b\ge1\) and \(z,k\ge2\) integers, take
\(\theta=1/2\) and \(M_0=2+|s|+\rad(b)/\sqrt b\) in both bounds,
after enlarging the absolute constant. The height bound in (2) holds
outside \(m\in\{1,2,3,5\}\). For \((q,\varepsilon)\ne(1,-1)\),
only \(m=1\) is excluded. In the case \((q,\varepsilon)=(1,-1)\),
index one requires \(s\le-1\), and at index five the bound holds
unless \(s=1\).
In particular, at fixed \(q,s\) there are finitely many solutions
outside these four indices, jointly over all powerful multipliers \(b\),
both signs, and all exponents. Each of the indices \(1,2,3,5\) admits an
unbounded family with \(q,b,s,k,\varepsilon\) fixed and \(b\) powerful.
\end{weightedindex}

\begin{proof}
Since \(w=bz^k\) and \(k\ge2\), we have
\[
 \rad(w)\le\rad(b)z\le\rad(b)\sqrt{w/b}.
\]
Take \(B=\max(1,\rad(b)/\sqrt b)\) and absorb the maximum into
the absolute constant. If \(b\) is powerful then \(\rad(b)\le\sqrt b\).
For fixed \(q,s\) the bound outside the listed indices then controls
\(b\le w\) and \(k\le\log w/\log 2\) as well as \(x,y,z\).

To see sharpness, take \(q=b=1\) and \(k=2\). For \(s=1\) and
odd \(z\ge3\), set \(y=(z^2+1)/2\). The coefficient \(2y=z^2+1\)
occurs at \(m=1\) for \(\varepsilon=1\) and at \(m=2\) for
\(\varepsilon=-1\). For \(\varepsilon=s=-1\), take \(z=2y\)
with \(y\ge2\). The coefficient \(4y^2-1=z^2-1\) occurs at \(m=3\).
All of these values \(w=z^2\) are powerful.
For \(m=5\), take \(q=1\), \(\varepsilon=-1\), \(s=1\), \(k=2\),
and \(b=13^3\). Define integers \(R_j,H_j\) by
\[
 R_j+H_j\sqrt{13}=(4+\sqrt{13})(649+180\sqrt{13})^j .
\]
The norm is \(3\). The second factor is \(1\) modulo four and is
\(-1-2\sqrt{13}\) modulo \(13\). In the latter reduction
\((\sqrt{13})^2=0\), so \(H_j\equiv(-1)^j(1+8j)\pmod{13}\).
Take \(j\equiv8\pmod{13}\). Then \(4\mid R_j\) and \(13\mid H_j\),
so \(y=R_j/2\) and \(z=R_jH_j/13\) are integers.
The norm equation gives \(bz^2=13R_j^2H_j^2=4y^2(4y^2-3)\).
Thus \(bz^2+1=U_4(y)\), the fifth coefficient on the minus side.
The corresponding first Pell coordinate gives the solution, and \(y\)
is unbounded along this progression.
\end{proof}

\section{The low degrees for weighted powers}
\label{sec:weighted-proof}

\begin{proof}[Proof of Theorem~\ref{thm:weighted}]
It remains to identify the solutions left out of
Theorem~\ref{thm:rad}. We use the stronger radical bound available
for \(k\ge3\) to reduce this task to degrees zero, one, two and
four. We then read off the families in increasing order of degree.

Put \(w=bz^k\), \(v=|w+s|\), and \(M=2+q+b+|s|\).
If \(v=0\), the equation gives \(x=1\). If \(D\) is a square,
\((x-v\sqrt D)(x+v\sqrt D)=1\) has positive integer factors and
forces \(v=0\). Thus every solution has a positive Pell coefficient
and a nonsquare \(D\), so the fundamental unit and positive index
are defined by the Pell parametrization \cite[Theorem 5.3]{conrad}.
Since \(k\ge2\),
\(\rad(w)=\rad(bz)\le\rad(b)\rad(z)\le b z\le b w^{1/k}\). This
allows Theorem~\ref{thm:rad} with \(B=b\) and \(\theta=1/2\) if
\(k=2\), or \(\theta=1/3\) if \(k\ge3\). Case (i) is the family
with \(q=1\), \(\varepsilon=-1\) and \(v=1\), including the
degree-zero polynomial. When \(P_d-hs\) is squarefree, the condition
\(r-1\le\theta d\) becomes \(d(1-\theta)\le1\). This leaves
\(d=1,2\) for \(k=2\) and \(d=1\) for \(k\ge3\). In the
repeated-root case the condition becomes \(d(1-\theta)\le2\).
Only even degrees occur there, so this leaves \(d=2,4\) for \(k=2\)
and \(d=2\) for \(k\ge3\), all with \(q=1\) and \(\varepsilon=-1\).

In degree one the Pell unit is \((y+\sqrt D)^2/q\). This is seen
by taking \(n=1\) in the scaled case of \eqref{eq:coeff} or
\(n=2\) for a negative square offset. The same choices apply to
the corresponding unit offsets. Expanding the unit gives second
coordinate \(2y/q\) and first coordinate \(2y^2/q+\varepsilon\),
as in (ii). The norm directly verifies each integral member of (ii).

Degree two occurs only for a negative square offset \(q=h^2\).
Put \(t=2y/h\) and use the cube of \((t+\sqrt{t^2-4})/2\).
Its coefficient in the integer Pell equation is \(v=(t^2-1)/h\)
and its first coordinate is \((t^3-3t)/2\). The equation
\(h(bz^k+s)=t^2-1\) is equivalent to \(t^2-hbz^k=1+hs\).
Conversely, an integral member of (iii) has \(t>2\) since \(y>h\).
The displayed equation gives \(bz^k+s=(t^2-1)/h>0\), and the
norm of the cube verifies the Pell equation. The zero right side
in \(t^2-hbz^k=1+hs\) gives the first case of (iii).
For nonzero right side, Lemma~\ref{lem:roots} gives a squarefree
shifted polynomial, so
only \(k=2\) needs to be treated. If \(hb\) is nonsquare, this is
also (iii). If \(hb\) is square, then
\[
 (t-\sqrt{hb}\,z)(t+\sqrt{hb}\,z)=1+hs\ne0.
\]
The first factor has absolute value at least one, so
\(t+\sqrt{hb}\,z\le|1+hs|\). As \(h\le\sqrt q\), this bounds
\(t,z\) by a power of \(M\) with \(B=b\). The formulas for \(x,y,v\)
then bound those coordinates as well.

The remaining degree-four case has \(q=1\), \(\varepsilon=-1\),
\(s=1\), and \(k=2\). There \(b z^2=U_4(y)-1=4y^2(4y^2-3)\).
Write \(b=b_0 c^2\) with \(b_0\) squarefree and \(c>0\). For every
prime \(p\), the divisibility \((2y)^2\mid b_0(cz)^2\) gives
\(2\operatorname{ord}_p(2y)\le1+2\operatorname{ord}_p(cz)\),
so \(\operatorname{ord}_p(2y)\le\operatorname{ord}_p(cz)\). Thus
\(2y\mid cz\), and we can put \(u=cz/(2y)\). We obtain
\(4y^2-b_0 u^2=3\). If \(b_0=1\), the factorization
\((2y-u)(2y+u)=3\) has positive factors with \(2y+u\ge5\), which
is impossible.
If \(b_0>1\), we obtain (iv). Conversely, the two equations for
\(y,u,z\) in (iv) imply \(bz^2=4y^2(4y^2-3)\). The first and
second coordinates of the fifth power of \(y+\sqrt{y^2-1}\) are
\(16y^5-20y^3+5y\) and \(U_4(y)=bz^2+1\), which proves the
Pell equation for these members.

Outside these families, the bounds for \(\theta=1/2,1/3\) from
Theorem~\ref{thm:rad} and the degree-two factorization together
bound \(x,y,w,v\) by a single power of \(M\). We have
\(2^k\le z^k\le w\). Write the fundamental integer Pell unit as
\(\lambda_1=x_1+v_1\sqrt D\) with \(x_1>1\) and \(v_1>0\),
so \(\lambda_1>2\). Therefore \(2^m<\lambda_1^m=x+v\sqrt D<2x\).
These inequalities give the index and exponent bounds after
increasing the absolute constant. For fixed \(q,b,s\), the height
bound ranges over finitely many \(x,y,z\), and the logarithmic
bound ranges over finitely many \(k\). This gives finiteness
jointly in the two signs and all exponents.
\end{proof}

\par\vskip 0pt plus 18pt
\section{Applications}
\label{sec:applications}

\subsection*{The Hai--Walsh equation}

Set \(q=b=1\), \(\varepsilon=1\), \(k=2\), and \(s=\pm1\).
For \(z\ge2\), we have \(v=z^2+s>0\) and may take \(B=1\) for
\(w=z^2\). Part (1) of the uniform bounds in
Section~\ref{sec:uniform} bounds the Pell index uniformly in \(y\),
since \(\lambda_1=(y+\sqrt{y^2+1})^2>4y^2\) and hence
\(\log(D+4)/\log\lambda_1\) is bounded.
Part (2), with \(\varepsilon=1\), excludes only \(m=1\) from the
height bound. Hence in each shift the solutions with \(m\ge2\) are
finite. At \(m=1\), the coefficient is \(2y\), giving
\(z^2+s=2y\) and \(x=2y^2+1\), exactly family (ii) in
Theorem~\ref{thm:weighted}. For \(z=1\), the shift \(s=-1\)
gives \(x=1\). When \(s=1\), we have \((x-2y)(x+2y)=5\), so
the positive factors are \(1,5\), giving the elementary solution
\((x,y)=(3,1)\).

The general argument also explains where an unspecified constant
enters. Put \(C=C_{4,1/4}\) in \eqref{eq:height} and \(T=\log(2y)\).
For the Hai--Walsh equation the quartic has norm \(D=y^2+1\) and
value \(z^2x^2\) at \([v:1]\). Since \(v\ge(2y)^{2m-1}\ge2y\),
\[
 \frac{x}{v}\le y+\frac1{2y},\qquad
 \frac z{\sqrt v}\le\sqrt{1+\frac1{2y}}.
\]
Their product is at most \(y(3/2)^{3/2}<2y\).
Thus \((2m-1)T/4\le\tfrac14\log v\le T+C(1+\log D)\).
For \(y\ge2\) we have \(eD<4y^2\), so \(1+\log D<2T\) and
\[
 m\le\tfrac52+4C.
\]
Theorem B leaves the error constant unspecified
\cite[p.~4]{openaiabc}. Section~\ref{sec:hw} obtains a numerical
bound by a separate argument that does not require the value of \(C\).

\subsection*{Unit offsets and arbitrary exponents}

Taking \(q=b=1\) in Theorem~\ref{thm:weighted} covers
\[
 x^2-1=(y^2+\varepsilon)(z^k+s)^2,
 \qquad \varepsilon,s\in\{-1,1\},\qquad z,k\ge2,
\]
with independent signs and \(y^2+\varepsilon>0\). Here
\(v=z^k+s\ge3\), which excludes family (i), and \(b=1\) excludes
family (iv). Family (ii) gives \(z^k+s=2y\) and \(x=2y^2+\varepsilon\).
In family (iii), \(h=b=1\), so \(hb\) is a square and the only
possibility is \(1+s=0\) with \(\varepsilon=-1\). This gives
\(z^k=4y^2\) and \(x=4y^3-3y\). In full, the families are
\[
\begin{array}{ccl}
 \varepsilon & s & \text{Families set aside}\\
 \hline
 +1 & +1 & z^k+1=2y,\quad x=2y^2+1\\
 +1 & -1 & z^k-1=2y,\quad x=2y^2+1\\
 -1 & +1 & z^k+1=2y,\quad x=2y^2-1\\
 -1 & -1 & z^k-1=2y,\quad x=2y^2-1\\
    &    & z^k=4y^2,\quad x=4y^3-3y .
\end{array}
\]
Every solution outside these families satisfies the same absolute
bounds, simultaneously for all four sign choices and all \(k\ge2\).
At \(k=2\), Theorem~\ref{thm:hw-signs} shows that the first two rows
have exactly one exception between them, namely Walsh's point.
For the last two rows with \(k=2\), the earlier theorem of Hai and Walsh
shows that the displayed families exhaust the solutions
\cite[Theorem 1.1]{hai-walsh}. Li \cite[p.~826, (5)]{li2024}
also discusses the case \(x^2-1=(y^2-1)(z^2-1)^2\).
For even exponents the classification follows from
Corollary~\ref{cor:hw-even}. Theorem~\ref{thm:all-powers} proves
that these families exhaust the solutions for every \(k\ge3\).

For \(\varepsilon=1\) and any \(k\ge2\), the quartic argument above
gives a stronger bound as the exponent increases. Indeed,
\(z/v^{1/k}\le(1+1/(2y))^{1/k}\), and multiplying by \(x/v\)
again gives a bound of \(2y\). The quartic value is \(z^k x^2\),
whose radical is at most \(xz\). Thus
\[
 (3/4-1/k)(2m-1)\le 1+C(1+1/\log 2),
\]
with right side \(1+2C\) when \(y\ge2\). The error constant
\(C=C_{4,1/4}\) is the same for all \(k\).

For \(\varepsilon=s=1\) and \(2^a\mid k\) with \(a\ge1\),
Corollary~\ref{cor:hw-even} gives \(m=1\) and \(2y=z^k+1\).
The equation forces \(z\) to be odd. Then \(z^k\equiv1\pmod4\),
so \(y\) is odd as well.
For each odd prime \(p\mid y\), the residue of \(z^{k/2^a}\)
has order \(2^{a+1}\) modulo \(p\), so \(p\equiv1\pmod{2^{a+1}}\)
by Lagrange's theorem \cite[Theorem~1.26]{milne-gt}.

For example, Theorem~\ref{thm:all-powers} gives every solution of
\(x^2-1=(y^2-1)(z^3+1)^2\) with \(x>1\), \(y\ge2\) and \(z\ge1\).
Take any odd \(z\ge3\), put \(y=(z^3+1)/2\) and \(x=2y^2-1\).
The lower bound on \(z\) follows from \(y\ge2\).

For \(q=1\), \(\varepsilon=-1\), \(k=2\), \(s=\pm1\), and even
\(b\), Walsh proves at most one solution for each \((y,b)\) and bounds the
Pell index by \(m<b\), apart from an explicit case with two solutions
\cite[Theorem 1.1]{walsh2003}. In this setting our four families
have indices at most five, as seen from their units in
Section~\ref{sec:weighted-proof}. Theorem~\ref{thm:weighted}
therefore gives \(m\ll\log(b+4)\) for all solutions with \(z\ge2\)
in this subfamily, and bounds the heights of solutions outside
the four families by a power of \(b+4\).
For odd \(b>1\), Hai and Walsh \cite[Theorem~1.1]{hai-walsh} prove
that there is at most one solution for each \((y,b)\) across both shifts.

The case \(y=3\) below a square has also been studied for arbitrary
exponents. Here \(D=8\) and the Pell coefficients are the balancing
numbers \(B_0=0,\ B_1=1,\ B_{m+2}=6B_{m+1}-B_m\).
For \(z,k\ge2\), choose a prime \(p\mid k\) and write
\(z^k=(z^{k/p})^p\). Sahukar and Panda
\cite[Theorems~3.1 and~3.2]{sahukar-panda} then imply that
\(B_m=z^k-1\) requires \(m=3\), while \(B_m=z^k+1\)
would require \(m=1\), where \(B_1=1\).
Thus the only possibility is \(B_3=35=6^2-1\), the second family of
Theorem~\ref{thm:all-powers} at \(y=3\).

\subsection*{Other shifts, offsets, and powerful values}

The bound in Theorem~\ref{thm:rad} also covers \(q\nmid4y^2\).
The solution \(8^2-1=(2^2+3)(2^2-1)^2\) occurs in this range
at \(q=3\), \(y=2\), \(w=4\), and \(s=-1\). Here \(y<M\),
so the quartic estimate in Section~\ref{sec:quartic} already
bounds the solution.

Every powerful integer \(w\), meaning that each prime divisor has
valuation at least two, satisfies \(\rad(w)\le w^{1/2}\). Thus
Theorem~\ref{thm:rad} applies with \(B=1\) and \(\theta=1/2\).
For example, \(w=72=2^3 3^2\) is powerful and
\(161^2-1=(2^2+1)72^2\) is a solution at degree \(3\) with
a squarefree Pell coefficient polynomial.

For a fixed squarefree polynomial of degree at least three,
Granville \cite[p.~996]{granville} deduced finiteness of powerful
values from ordinary \(abc\). Ribenboim and Walsh
\cite{ribenboimwalsh} and Ribenboim \cite[(2.21), p.~465]{ribenboim2001}
studied powerful terms of fixed binary recurrences under \(abc\).
Yabuta \cite[Theorem~2.3]{yabuta} used \(abc\) to treat the case of
nondegenerate Lucas sequences of negative discriminant with coprime
parameters.
Pineda Montoya gives explicit height bounds for powerful Lucas terms
under two height comparisons, and explicit index bounds for sequences
with positive discriminant under the Gaussian comparison alone
\cite[Theorem D and \S4.5]{pinedamontoya}. Under a spectral height
comparison, He shows that a square second coordinate in a Pell equation
with nonsquare \(D>1\) has index at most three unless \(D=1785\)
or \(28560\). In those two cases the indices are exactly one and four
\cite[Theorem 2 and Hypothesis 15]{he2026}.
For generalized Pell equations of negative norm, Voutier
\cite[Theorems~1.7 and~1.8]{voutier} bounds the number of large
square terms in certain orbits. His sequel \cite{voutier-iii}
allows any negative norm when the initial second coordinate
is a positive square.
These recurrence results apply when the sequence term itself is powerful or a
square. In Theorem~\ref{thm:rad}, the Pell coefficient is \(v=|w+s|\)
and the restriction on the radical is imposed on \(w\). This allows
nonzero shifts and gives a polynomial height bound outside the listed
exceptions as \(D=y^2+\varepsilon q\) varies with \(y\).

As an example of family (iv), take \(b=13\), \(q=1\),
\(\varepsilon=-1\), \(s=1\), \(y=2\), \(u=1\), and \(z=4\).
The first coordinate is \(362\), and the equation reads
\[
 362^2-1=(2^2-1)(13\cdot4^2+1)^2.
\]

\subsection*{Fixed Pell discriminants}

Fix a nonsquare integer \(D\ge2\), a positive integer \(b\) and an
integer \(s\). Part (1) of the uniform bounds in
Section~\ref{sec:uniform}, applied to \(w=bZ^k\),
gives finiteness of the solutions of
\begin{equation}\label{eq:fixedD}
 X^2-1=D(bZ^k+s)^2,\qquad X>1,\quad Z,k\ge2 .
\end{equation}
Indeed, for \(\theta=1/2\) take \(B=\max(1,\rad(b)/\sqrt b)\).
Then \(\rad(bZ^k)\le\rad(b)Z\le B\sqrt{bZ^k}\), so part (1)
bounds \(X\) and \(bZ^k\) by a power of \(2+D+|s|+B\).
Each bounded positive value of \(bZ^k\)
has only finitely many representations with \(Z,k\ge2\).

This recovers the finiteness assertion for \eqref{eq:fixedD} from
Shorey and Stewart's theorem \cite[Theorem 1, p.~326]{shoreystewart}.
To see the precise overlap, write their equation as
\[
 A Z^{2k}+C Z^k X+E X^2+J Z^k+KX+L=0.
\]
For \eqref{eq:fixedD} take \((A,C,E,J,K,L)=
(-Db^2,0,1,-2Dbs,0,-Ds^2-1)\). Their two nonzero discriminant
conditions hold since \(C^2-4AE=4Db^2\) and
\(4AEL+CJK-AK^2-EJ^2-LC^2=4Db^2\). The extra condition for
\(k=2\) also holds since \(K^2-4EL=4(Ds^2+1)>0\).
Shorey and Stewart therefore give effectively computable bounds for
fixed \(D,b,s\). The uniform bound above has an unspecified absolute
exponent from the quartic estimate. Part (2) of the same result
in Section~\ref{sec:uniform} also treats
\(D=y^2+\varepsilon q\) varying with \(y\) while \(q,b,s\) are fixed.
For \(b=1\) and \(s=0\), Bennett gives an effective bound on the
number of solutions for each nonsquare \(D\) in terms of \(\rad(D)\)
\cite[Corollary~1.7]{bennett2005}. For example, at \(k=2\)
the classical lists in \cite[Lemma~6(c),(e)]{inkeri} exclude
\(Z\ge2\) for both \(D=2\) and \(D=8\).

For each fixed \(y\ge2\), the second coordinates for \(D=y^2-1\)
form the Lucas sequence of the first kind with parameters \((2y,1)\).
For \(D=y^2+1\) and \(y\ge1\), they form the even-indexed subsequence
of the Lucas sequence with parameters \((2y,-1)\). Alekseyev and Tengely
\cite[Theorem~10]{alekseyev-tengely} reduce the search for terms
of the form \(bz^2+s\) in these fixed sequences to finitely many
Thue equations. Hajdu \cite[Theorems~3.4 and~3.5]{hajdu} treats
polynomial values of degree greater than four in fixed Pell
equations and binary recurrences under restrictions on the polynomial.

For shifted powers in individual recurrences, Bugeaud, Luca,
Mignotte and Siksek \cite[Theorem~2 and \S7]{blms} determine
the Fibonacci numbers at distance one from a perfect power.
Bennett, Patel and Siksek \cite[Theorem~1]{bps} treat distance two.
Bennett, Dahmen, Mignotte and Siksek \cite[Theorem~2]{bdms}
use modularity over totally real fields to exclude positive solutions
of \(X^{2n}\pm6X^n+1=8Y^2\) with \(X,n>1\).
In Sections~\ref{sec:hw} and~\ref{sec:all-powers} the recurrence
parameter \(2y\) varies along with the index and exponent.

\section{The two shifts in the Hai--Walsh problem}\label{sec:hw}

We return to
\begin{equation}\label{eq:hw}
 x^2-1=(y^2+1)(z^2+s)^2,\qquad x>1,\quad y,z\ge1,\quad s\in\{-1,1\},
\end{equation}
in integers. Theorem~\ref{thm:weighted} proves finiteness outside the
family of index one. To identify every exception we need two
steps. We first bound the index \(m\) independently of \(y\).
We then fix \(m\) and decide whether the second Pell coordinate
can differ from a square by one as \(y\) varies.

At index \(m\) the coefficient of
\(\sqrt{y^2+1}\) is \(2yU_{m-1}(2y^2+1)\), where \(U_j\) is the
Chebyshev polynomial of the second kind. The factor \(2y\)
prevents a direct application of Walsh's near-square theorem for
an even multiplier of the square \cite[Theorem~1.1]{walsh2003}.
We obtain a numerical cutoff from the spectral height inequality
\cite[Theorem~10.2]{abspectral}, local calculations adapted from
\cite[Lemma~2.7 and Section~15]{emwopenai} and
\cite[\S4, Lemmas~4.1--4.2]{beal}, and a finite sieve.

\begin{theorem}\label{thm:hwbound}
Let \((x,y,z,s)\) satisfy \eqref{eq:hw}, and define \(m\) by
\[
 x+(z^2+s)\sqrt{y^2+1}=(y+\sqrt{y^2+1})^{2m}.
\]
Then \(m\le23\).
\end{theorem}

Appendix~\ref{app:hw-spectral} proves Theorem~\ref{thm:hwbound}.
The analytic argument there already gives \(m\le69\) for all \(y\).
This suffices for the positive shift. The rest of the positive-shift
proof uses only congruences and quadratic reciprocity.

\begin{theorem}\label{thm:hw-signs}
For \(s=1\) the complete list of solutions of \eqref{eq:hw} is
\[
 z=2t+1,\qquad y=2t^2+2t+1,\qquad x=2y^2+1,
 \qquad t\in\mathbb Z_{\ge0}.
\]
For \(s=-1\) the complete list consists of the family
\[
 z=2t+1,\qquad y=2t(t+1),\qquad x=2y^2+1,
 \qquad t\in\mathbb Z_{\ge1},
\]
and the point \((x,y,z)=(2177,4,23)\).
\end{theorem}

We prove Theorem~\ref{thm:hw-signs} in the next two subsections.
First we settle the positive shift and prove that every negative-shift
solution satisfies \(4\mid y\). We then use this divisibility to
restrict the points that need to be considered at the higher indices.

\subsection{Solutions for the positive shift and a restriction for the negative shift}
\label{sub:hw-arithmetic}

For the positive shift the analytic bound \(m\le69\) in the proof of
Theorem~\ref{thm:hwbound} suffices to determine every solution.
We obtain exactly
\[
 y=\frac{z^2+1}{2},\qquad x=2y^2+1,\qquad z\ge1\text{ odd}.
\]
For the negative shift we use the stronger bound \(m\le23\)
from the theorem to show that \(4\mid y\).
To test whether \(W_{2m}(y)-s\) is a square, we use two moduli
obtained from powers of \(y+\sqrt{y^2+1}\) whose exponents divide
\(2m-1\) or \(2m+1\). Related tests for square terms using
congruences and Jacobi symbols appear in the work of Lin and Luo
\cite{lin-luo} and Walsh \cite[\S\S2.1--2.2]{walsh-skolem}.

In this subsection put \(D=y^2+1\) and \(u=y+\sqrt D\). For \(j\in\mathbb Z\) write
\[
 u^j=T_j+W_j\sqrt D,\qquad T_j^2-DW_j^2=(-1)^j.
\]
Here \(W_j=W_j(y)\) for \(j\ge0\), and \(u^{-1}=-y+\sqrt D\).
If \(d\) divides \(2m\pm1\), we can write \(u^{2m}\) as a power of
\(u^d\) times \(u\) or \(u^{-1}\). Modulo \(W_d\) the coefficient
of \(\sqrt D\) in \(u^d\) vanishes. For odd \(y\) we also use
\(T_d/y\) to make the constant term vanish. Dividing by \(y\)
gives a modulus congruent to \(d\) modulo four, as needed below.
By Section~\ref{sec:coeff} we have \(x=T_{2m}\) and
\(V_m=W_{2m}=z^2+s\). The recurrence
\[
 V_0=0,\qquad V_1=2y,\qquad V_{j+2}=(4y^2+2)V_{j+1}-V_j
\]
gives \(V_j\equiv2jy\pmod8\) by induction, since
\(4y^2\cdot2(j+1)y\) is divisible by eight. Thus \(z\) is odd, and
\(z^2\equiv1\pmod8\) gives
\[
 my\equiv1\pmod4\quad(s=1),\qquad
 my\equiv0\pmod4\quad(s=-1).
\]

For \(s=1\), both \(y\) and \(m\) are odd, and every odd prime dividing
\(V_m=z^2+1\) is \(1\) modulo four because \(z\) has order four
modulo that prime \cite[Corollary~1.27]{milne-gt}.
If \(e\mid m\), expanding \((u^{2e})^{m/e}\)
shows that \(V_e\mid V_m\). Taking \(e=1\) gives \(2y\mid V_m\),
so \(y\equiv1\pmod4\). For every prime \(p\mid m\), the integer
\(V_p/2\equiv py\pmod4\) is odd and divides \(V_m\). It follows that
\(V_p/2\equiv1\pmod4\) and hence \(p\equiv1\pmod4\).
In particular, \(m\equiv1\pmod4\) and \(3\nmid m\).

\medskip
\noindent\textit{Reduction modulo \(W_d\).}
Suppose \(2m=\ell d+\eta\), where \(d>1\) is odd and \(\eta=\pm1\).
Then \(\ell\) is odd. Write \(d=2h+1\), \(a=W_{h+1}\) and \(b=W_h\).
The recurrence for \(W_j\) shows that \(a>b>0\) are coprime and have
opposite parity. Since \(T_h=a-yb\) and \(T_{h+1}=ya+b\), multiplying
\(u^h\) by \(u^{h+1}\) gives
\[
 G=W_d=a^2+b^2\equiv1\pmod4.
\]
Modulo \(G\) we have \(u^d\equiv T_d\) and \(T_d^2\equiv-1\).
Comparing the coefficients of \(\sqrt D\) in
\(u^{h+1}=u^d u^{-h}\) gives
\(a\equiv(-1)^{h+1}bT_d\pmod G\).
As \(W_\eta=1\), expanding \(u^{2m}=(u^d)^\ell u^\eta\) now gives
\[
 bW_{2m}\equiv(-1)^{h+1+(\ell-1)/2}a\pmod G.
\]

Write \(\chi_c(t)\) for the Jacobi symbol with numerator \(t\) and
positive odd denominator \(c\), with \(\chi_1(t)=1\).
The integers \(b,a+b,a-b\) are coprime to \(G\), since \(a,b\)
are coprime and \(G\) is odd. By quadratic reciprocity and the
supplementary laws \cite{jacobireciprocity},
\[
 \chi_G(-1)=1,\qquad
 \chi_G(b)=\chi_G(2)^{\nu_2(b)},\qquad
 \chi_G(a\pm b)=\chi_{a\pm b}(2),
\]
where \(\nu_2(b)\) is the exponent of two in \(b\).
Indeed, \(G\) is congruent to \(a^2\) modulo the odd part of \(b\)
and to \(2b^2\) modulo \(a\pm b\).

For \(s=1\), take \(d\mid2m-1\), so \(\eta=1\). Then
\(h+1+(\ell-1)/2\equiv m\pmod2\) because \(2m=(2h+1)\ell+1\).
As \(m\) is odd, we get \(bz^2\equiv-(a+b)\pmod G\), whence
\(\chi_G(b)\chi_G(a+b)=1\). Since \(y\equiv1\pmod4\), the first
six positive terms \(W_1,\ldots,W_6\) are \(1,2,5,4,5,6\) modulo
eight. For \(d=3\) and \(11\), the integer \(b\) is odd and
\(a+b\equiv3\pmod8\), so the product of the two symbols is \(-1\).
Thus neither \(3\) nor \(11\) divides \(2m-1\).

Now let \(s=-1\) and suppose \(y\equiv2\pmod4\). For either
choice of \(\eta\) we have \(bz^2\equiv b\pm a\pmod G\), so one
of the products \(\chi_G(b)\chi_G(a\pm b)\) must equal \(1\).
Modulo eight the sequence \(W_j\) repeats the block \(0,1,4,1\)
starting at \(j=0\), by its recurrence. For \(d=3,5,13\) the pair
\((a,b)\) therefore has residues \((4,1)\) or \((1,4)\).
Thus \(G\equiv1\pmod8\) and both \(a+b\) and \(a-b\) are \(3\)
or \(5\) modulo eight, giving \(-1\) for both products. Neither
neighbor \(2m\pm1\) can be divisible by \(3,5\) or \(13\).

\medskip
\noindent\textit{Reduction modulo \(T_d/y\) for odd \(y\).}
For odd \(y\) we seek a restriction on divisors of both
\(2m-1\) and \(2m+1\). We will show that every odd divisor
\(d>1\) of either number satisfies \(\chi_d(-2s)=1\).
Write \(2m=\ell d+\eta\) as above, allowing either shift. Set \(C=T_d/y\), \(B=W_d\) and \(U=yB\).
Since \(u^2+u^{-2}=4y^2+2\), each of the sequences
\(T_{2j+1}/y\), \(W_{2j+1}\) and \(T_{2j}\) satisfies the recurrence
for \(V_j\). Their initial pairs are \((1,4y^2+3)\),
\((1,4y^2+1)\) and \((1,2y^2+1)\), respectively. Thus \(C\) is
an odd integer and
\[
 C\equiv d,\qquad W_{2j+1}\equiv1,\qquad
 T_{2j}\equiv(-1)^j\pmod4.
\]
Modulo \(C\), we have \(u^d\equiv B\sqrt D\) and \(DB^2\equiv1\).
Since \(\ell\) is odd and \(T_\eta=\eta y\), we obtain
\[
 z^2\equiv-s(1-s\eta U),\qquad U^2+B^2\equiv1\pmod C.
\]
Both \(1+U\) and \(1-U\) are units modulo \(C\) because their
product is congruent to the unit \(B^2\). If a prime divided both
\(C\) and \(1+B\), the congruence \(DB^2\equiv1\) would force
that prime to divide \(y\). The recurrence would then give
\(W_d\equiv1\) modulo that prime, contradicting \(B\equiv-1\)
since \(C\) is odd. Taking Jacobi symbols in
\[
 (1\pm U+B)^2\equiv2(1\pm U)(1+B)\pmod C
\]
now gives \(\chi_C(1\pm U)=\chi_C(2(1+B))\).

Choose \(\sigma=\pm1\) with \(\sigma\equiv d\pmod4\) and write
\(d=2r+\sigma\). Then \(r\ge2\) is even and \(t=d-r=r+\sigma\)
is positive and odd. Comparing coefficients in
\((u^r+u^{-r})u^t=u^d+u^\sigma\) gives \(1+B=2T_rW_t\).
Thus
\[
 \chi_C(1\pm U)=\chi_C(T_r)\chi_C(W_t).
\]
The norm identities give \(u^{2r}\equiv-1\pmod{T_r}\) and
\(u^{2t}\equiv-1\pmod{W_t}\). Using \(d=2r+\sigma=2t-\sigma\)
and comparing constant terms gives \(T_d\equiv-\sigma y\pmod{T_r}\)
and \(T_d\equiv\sigma y\pmod{W_t}\). Both \(T_r\) and \(W_t\)
are \(1\) modulo \(y\) by the recurrences, so we may cancel \(y\)
to obtain
\[
 C\equiv-\sigma\pmod{T_r},\qquad C\equiv\sigma\pmod{W_t}.
\]
Since \(W_t\equiv1\pmod4\), quadratic reciprocity
\cite{jacobireciprocity} gives
\(\chi_C(W_t)=\chi_{W_t}(\sigma)=1\), including \(t=1\).
When \(\sigma=1\), we have \(C\equiv1\pmod4\), so
\(\chi_C(T_r)=\chi_{T_r}(-1)\). When \(\sigma=-1\), we have
\(C\equiv3\pmod4\) and \(C\equiv1\pmod{T_r}\), so the reciprocity
sign gives the same answer. Consequently
\[
 \chi_C(1\pm U)=\chi_{T_r}(-1)=(-1)^{r/2}=\chi_d(2),
\]
where the last equality uses \(d=2r\pm1\). Applying this identity
to \(z^2\equiv-s(1-s\eta U)\pmod C\) and using \(C\equiv d\pmod4\)
gives
\[
 1=\chi_C(z^2)=\chi_C(-s)\chi_C(1-s\eta U)
   =\chi_d(-s)\chi_d(2)=\chi_d(-2s).
\]

\medskip
\noindent\textit{The positive shift.}
We have \(3\nmid m\) and \(3\nmid2m-1\), hence \(m\equiv1\pmod3\).
Together with \(m\equiv1\pmod4\), this gives \(m\equiv1\pmod{12}\).
Since \(\chi_5(-2)=\chi_7(-2)=-1\), neither \(5\) nor \(7\)
divides either neighbor. We also know that \(11\nmid2m-1\)
and \(7\nmid m\). The following table excludes every remaining
index in \(1<m\le69\) by exhibiting a forbidden divisor.
\[
 \begin{array}{c|rrrrr}
 m & 13 & 25 & 37 & 49 & 61\\ \hline
 \text{Integer} & 2m-1 & 2m-1 & 2m+1 & m & 2m-1\\
 \text{Value} & 25 & 49 & 75 & 49 & 121\\
 \text{Forbidden divisor} & 5 & 7 & 5 & 7 & 11
 \end{array}
\]
At \(m=1\) we have \(z^2+1=2y\) and \(x=2y^2+1\), and every
positive odd \(z\) gives a solution.

\medskip
\noindent\textit{The negative shift.}
Suppose first that \(y\) is odd. Since
\(\chi_3(2)=\chi_5(2)=-1\), neither neighbor is divisible by
\(3\) or \(5\). It follows that \(3\mid m\), while \(4\mid my\)
gives \(4\mid m\). The only multiple of twelve in \(1\le m\le23\)
is \(m=12\), which is impossible since \(5\mid2m+1=25\).

If \(y\equiv2\pmod4\), the reduction modulo \(W_d\) excludes
\(3,5,13\) from both neighbors. Again \(3\mid m\), and \(4\mid my\)
gives \(2\mid m\). The possibilities \(m=6,12,18\) all fail, since
respectively \(2m+1=13\), \(2m+1=25\) and \(2m-1=35\).
This proves \(4\mid y\).

\subsection{Completion of the negative shift}\label{sub:hw-negative}

At index one we have \(z^2-1=2y\) and \(x=2y^2+1\).
Thus \(z=2r+1\) for an integer \(r\ge1\), and \(y=2r(r+1)\).
Conversely these formulas give a solution for every such \(r\).
At index two, Appendix~\ref{app:index-four} leaves only Walsh's point. Indeed, at \(y=4\) we have
\[
 (4+\sqrt{17})^4=(33+8\sqrt{17})^2=2177+528\sqrt{17},
 \qquad 528=23^2-1 .
\]

By Theorem~\ref{thm:hwbound} it remains to consider \(3\le m\le23\).
Put \(t=2y\) and define the polynomials
\[
 F_0(X)=0,\qquad F_1(X)=1,\qquad
 F_{j+2}(X)=XF_{j+1}(X)+F_j(X).
\]
Since \(u=y+\sqrt{y^2+1}\) satisfies \(u^2=tu+1\), the coefficient
of \(\sqrt{y^2+1}\) in \(u^j\) is \(F_j(t)\). The equation and the
divisibility just proved imply
\[
 z^2=1+F_{2m}(t),\qquad t>0,\qquad 8\mid t.
\]
It suffices to show that \(t=0\) is the only multiple of eight
at which the polynomial is a square. This would contradict \(t>0\).
For each fixed index here, the polynomial is squarefree by
Lemma~\ref{lem:hw-fields}. General bounds for integral points
are available from \cite[Theorem~2.1(i), (2.8)]{berczes}.
We use the restriction \(8\mid t\) to work on a single residue disk.
For nineteen of the twenty-one indices we prove the stronger
statement allowing rational abscissae on the same two-adic disk.

\begin{lemma}\label{lem:hw-disk}
Let \(3\le m\le23\). If \(t\in8\mathbb Z\) and \(1+F_{2m}(t)\)
is a square, then \(t=0\). For \(m\notin\{3,6\}\) the same conclusion
holds for \(t\in\mathbb Q\cap8\mathbb Z_2\) if the value is a
rational square.
\end{lemma}

\begin{proof}
Choose the sign of the square root so that \(z\equiv1\pmod4\).
The point lies on the branch through \((0,1)\).
Lemma~\ref{lem:hw-fields} in Appendix~\ref{app:hw-fields} gives the
class numbers used in the two-adic descent of
Appendix~\ref{app:hw-descent}. For \(m\notin\{3,6\}\),
Lemma~\ref{lem:hw-divisions}(i) forces \(t=0\). At \(m=3,6\),
part (ii) gives divisibility in the Jacobian. Using this divisibility,
Lemma~\ref{lem:hw-six} in Appendix~\ref{app:hw-six} forces \(t=0\)
for integral \(t\).
\end{proof}

Since \(t=2y>0\), this finishes the proof of
Theorem~\ref{thm:hw-signs}.

\begin{corollary}\label{cor:hw-unique}
For each positive integer \(y\ne4\), there is at most one integer triple
\((x,z,s)\) with \(x>1\), \(z>0\) and \(s\in\{-1,1\}\) satisfying
\[
 x^2-1=(y^2+1)(z^2+s)^2.
\]
For \(y=4\) the triples are \((33,3,-1)\) and \((2177,23,-1)\).
\end{corollary}

\begin{proof}
In the two families of Theorem~\ref{thm:hw-signs} the positive shift
requires odd \(y\), while the negative shift requires \(4\mid y\).
For a given \(y\) the sign then fixes \(z\) and \(x\).
Walsh's point adds exactly one triple at \(y=4\), where the family
gives \(z=3\) and \(x=33\).
\end{proof}

\begin{corollary}\label{cor:hw-even}
Let \(k\ge2\) be even, let \(\varepsilon,s\in\{-1,1\}\), and let
\(x>1\), \(y,z\ge1\) be integers with \(y^2+\varepsilon>0\).
Every solution of
\[
 x^2-1=(y^2+\varepsilon)(z^k+s)^2
\]
satisfies \(z^k+s=2y\) and \(x=2y^2+\varepsilon\), with two exceptions
to this description. When \(\varepsilon=s=-1\), there is also the
family \(z^k=4y^2\), \(x=4y^3-3y\). When \(k=2\) and
\((\varepsilon,s)=(1,-1)\), there is also the point
\((x,y,z)=(2177,4,23)\).
\end{corollary}

\begin{proof}
Put \(Z=z^{k/2}\). For \(\varepsilon=1\), apply
Theorem~\ref{thm:hw-signs} with \(Z\) in place of \(z\).
Walsh's point requires \(Z=23\). Since \(23\) is prime, this forces
\(k=2\) and \(z=23\). For \(\varepsilon=-1\), Hai and Walsh
\cite[Theorem 1.1]{hai-walsh} give \(Z^2+s=2y\) or
\(s=-1\) and \(Z=2y\). In the latter case the first coordinate of
\((y+\sqrt{y^2-1})^3\) is \(4y^3-3y\). We use the coefficient
statement in their Theorem~1.1 here, since the first triple in
\cite[Corollary~1.1, p.~130]{hai-walsh} prints \(4t^3-2t\) for
this coordinate. Expanding the cube gives
\(y^3+3y(y^2-1)=4y^3-3y\). Substitution verifies both families.
\end{proof}

Lean verifies the two index-one families, Walsh's point, the
Jacobi symbol arguments and the complete calculation at index two.
For both signs, Lean takes as hypotheses the spectral upper
bound, the lower bound from the local estimates and the numerical
bound on the spectral cost. For the negative shift, Lean also
assumes the outcome of the finite sieve in
Theorem~\ref{thm:hwbound} and the rational and integral point
exclusions of Lemma~\ref{lem:hw-disk}. Lean deduces
Corollary~\ref{cor:hw-unique} from the classification.
For Corollary~\ref{cor:hw-even}, Lean checks the reduction to
squares and the resulting lists given the square classification
for \(y^2+1\) and the coefficient classification of Hai and Walsh
\cite[Theorem~1.1]{hai-walsh} for \(y^2-1\).

\section{The complete classification for both unit offsets}
\label{sec:all-powers}

Corollary~\ref{cor:hw-even} settles every even exponent. For odd
exponents the main distinction is between the discriminants.
Below a square we can factor the shifted Pell coordinate.
Above a square we show that the two shifts lead to the same
polynomial equation.

\begin{theorem}\label{thm:all-powers}
Let \(x>1\), \(y,z\ge1\) and \(k\ge2\) be integers, and let
\(\varepsilon,s\in\{-1,1\}\) with \(y^2+\varepsilon>0\).
The solutions of
\[
 x^2-1=(y^2+\varepsilon)(z^k+s)^2
\]
are exactly the following.
\begin{enumerate}
\item[(i)] For all four sign choices,
\(z^k+s=2y\) and \(x=2y^2+\varepsilon\).
\item[(ii)] When \(\varepsilon=s=-1\), there is also the family
\(z^k=4y^2\) and \(x=4y^3-3y\).
\item[(iii)] When \((\varepsilon,s)=(1,-1)\) and \(k=2\), there is
one further solution, \((x,y,z)=(2177,4,23)\).
\end{enumerate}
\end{theorem}

\begin{proof}
Substitution verifies (i) and (iii). For (ii), the identity
\[
 (4y^3-3y)^2-1=(y^2-1)(4y^2-1)^2
\]
gives the assertion. Corollary~\ref{cor:hw-even} proves completeness
for even \(k\). If \(z=1\) the equation is independent of \(k\), and
the classification at \(k=2\) gives only (i) with
\((x,y,\varepsilon,s)=(3,1,1,1)\). We may therefore take \(z\ge2\)
and \(k\ge3\) odd. If \(p\mid k\) is prime, put \(Z=z^{k/p}\).
Both the equation and membership in the families depend only on
\(Z^p=z^k\). Thus it suffices to classify the odd prime exponents.

\smallskip\noindent\textit{The discriminant \(y^2-1\).}
Here \(y\ge2\). Define the Pell coordinates by
\[
 x_j+v_j\sqrt{y^2-1}=(y+\sqrt{y^2-1})^j \qquad (j\ge0).
\]
By Section~\ref{sec:coeff} we have \(x=x_m\) and \(Z^p+s=v_m\)
for some \(m\ge1\). At \(m=2n+1\) we have \(n\ge1\) since
\(v_1=1<Z^p+s\). The identities of Walsh \cite[pp.~14--15]{walsh2003}
and Hai and Walsh \cite[Lemma~2.1(6)]{hai-walsh} give
\[
 v_{2n+1}+1=2x_n v_{n+1},\qquad v_{2n+1}-1=2x_{n+1}v_n .
\]
The \(v\)-factor has even index, since otherwise the right side has
2-adic valuation one. Lemma~\ref{lem:odd-pell-minus} factors this
coordinate again to isolate a \(p\)th power and obtains \(m=3\),
giving (ii). At even indices \(m=2n\),
Lemma~\ref{lem:minus-bound} gives \(m\le18\). By
\cite[Lemma~2.1(7)]{hai-walsh} we have
\[
 Z^p=v_{2n}-s=(v_n+sv_{n-1})(v_{n+1}-sv_n).
\]
The two factors are coprime, so each would have to be a \(p\)th
power. Lemma~\ref{lem:even-pell-minus} rules this out for
\(2\le n\le9\). This leaves
\(m=2\), for which \(Z^p+s=2y\) and \(x=2y^2-1\).

\smallskip\noindent\textit{The discriminant \(y^2+1\).}
As in Section~\ref{sec:coeff}, define \(m\) by
\[
 x+(Z^p+s)\sqrt{y^2+1}=(y+\sqrt{y^2+1})^{2m}.
\]
Lemma~\ref{lem:odd-bound} gives \(m\le16\), and \(m=1\) gives (i).
Suppose \(2\le m\le16\). Write \(F_0=0\), \(F_1=1\),
\(F_{j+2}=XF_{j+1}+F_j\). The recurrence in
Section~\ref{sub:hw-negative} gives \(F_{2m}(2y)=W_{2m}(y)\)
for every \(m\), including \(m=2\).
Lemma~\ref{lem:odd-plus-degree} gives \(p\nmid 2m-1\).
The two signs can now be treated together. Since \(F_{2m}\)
is an odd polynomial and \(p\) is odd, we have
\[
 1+F_{2m}(-2sy)=1-s(Z^p+s)=-sZ^p=(-sZ)^p.
\]
Put \(f=1+F_{2m}\), \(a=-2sy\) and \(w=-sZ\). We must exclude
\(f(a)=w^p\) at every nonzero even integer \(a\). As
\(F_{2m}(2y)\) is even, \(Z\ge2\) is odd and \(|w|=Z\ge3\).

For fixed \(m\), the polynomial \(f\) has simple roots by
Appendices~\ref{app:index-four} and~\ref{app:hw-fields}.
Since \(|w|>1\), the general bounds of B\'erczes et al.\
\cite[Theorems~2.1(ii) and~2.2]{berczes} apply to the height
and exponent. For the sieve we need a small numerical bound.
For \(p\ge5\), Lemma~\ref{lem:odd-height} uses two roots of \(f\)
to give \(\log|a|<(p/(2m-1))\log|w|<120\).
Thus \(p<120\cdot31/\log3<3500\). For each remaining pair
\((m,p)\) the unit calculation and congruences in
Appendix~\ref{app:odd-residues} exclude every nonzero even \(a\)
in the height range (Lemma~\ref{lem:odd-sieve}). For \(m\ge3\),
in \(6\,804\) of the \(6\,806\) cases the congruences force
\(a\) to be divisible by an integer larger than the bound on
\(|a|\). The other two pairs in this range, \((3,7)\) and \((4,5)\),
require combining several possible residues at a prime.
Appendix~\ref{app:odd-residues} treats \(m=2\) separately.

It remains to consider \(p=3\). The condition \(3\nmid 2m-1\)
excludes \(m=2,5,8,11,14\). For the remaining indices, we can use the known point
\((0,1)\) on \(w^3=f(a)\). We show that the necessary local
conditions force a rational point to have the same abscissa.
At \(m=3\) the genus-four curve
\(w^3=f(a)\) has just one rational point with abscissa in
\(2\mathbb Z_2\), namely \((0,1)\), by
Lemma~\ref{lem:odd-cube-three}. The remaining indices are
\[
 4,\ 6,\ 7,\ 9,\ 10,\ 12,\ 13,\ 15,\ 16 .
\]
For each of them Lemma~\ref{lem:odd-cubes} proves that any rational
point with abscissa in \(\mathbb Z_3\) has abscissa zero.
In every case this contradicts \(|a|=2y\ge2\).
\end{proof}

For odd \(k\) one can write both families with a single free integer
parameter once the signs and \(k\) are specified. In (i) take \(z\)
odd and \(y=(z^k+s)/2\), subject to \(y\ge1\) and
\(y^2+\varepsilon>0\). In (ii) the equation \(z^k=(2y)^2\) forces
\(z=u^2\), since \(k\) is odd. Then \(2y=u^k\), so \(u\) is even.
Every positive even \(u\) gives a solution.

The proof of Theorem~\ref{thm:all-powers} uses the explicit spectral
inequalities and the arithmetic arguments in the appendices.
It does not use the unspecified exponent in
Theorem~\ref{thm:weighted}.

Lean checks that every listed solution works, handles \(z=1\)
and reduces completeness to the two square classifications in
Corollary~\ref{cor:hw-even} and the two odd prime cases.
For \(y^2-1\), Lean checks the factorizations and excludes \(m=4\).
At odd indices it assumes the consequences of Bennett's results
\cite[Theorems~1.4, 2.1 and Proposition~3.2]{bennett2005}
and the Bennett--Skinner theorem \cite[Theorem~1.1]{bennett-skinner}
used in Lemma~\ref{lem:odd-pell-minus}.
At even indices, Lean deduces \(m\le18\) from the spectral estimates
and the finite exclusion in Lemma~\ref{lem:minus-bound}.
For \(m=6,8,\ldots,18\), Lean proves the large-prime estimate in
Lemma~\ref{lem:even-pell-minus}. For smaller primes it derives the
approximation from the coefficient bounds for the \(68\) pairs.
Those bounds and the results of the \(67\,864\) tests for
\(2\le y\le500\) remain inputs.

For \(y^2+1\), Lean combines the signs. It deduces \(m\le16\)
from the spectral inequalities, the bound \(\mathcal C<1.589\)
and the finite exclusion in Lemma~\ref{lem:odd-bound}.
It proves \(p\nmid 2m-1\) given the coefficient bounds for the
\(17\) pairs and the \(2\,686\) tests in Lemma~\ref{lem:odd-plus-degree}.
For \(p\ge5\), the spectral and local estimates and discriminant
bounds in Lemma~\ref{lem:odd-height} are inputs. Lean derives the
height bound and \(p<3500\), then applies the unit representations
and finite residue tests supplied by Lemmas~\ref{lem:odd-unit-class}
and~\ref{lem:odd-sieve}.

For \(p=3\), Lean deduces Lemma~\ref{lem:odd-cube-three} from the
vanishing of the local integral at rational points and the stated
conditions on its first two coefficients. At the other nine indices
Lean deduces Lemma~\ref{lem:odd-cubes} from the initial local
restriction, compatibility of division by three and the final
local exclusion. Verifying these inputs for the curves remains
outside the formal proof.

\appendix
\section{The zero-shift proof from ordinary \texorpdfstring{\(abc\)}{abc}}
\label{app:zeroshift}

The proof of Theorem~\ref{thm:rad} uses the moving form estimate
first to bound the Pell index and then to bound \(y\). When \(s=0\)
we can obtain the first bound by applying ordinary \(abc\) directly
to the Pell equation. For the second bound we will move the
squarefree part of \(q\) from the coefficients of a polynomial
into its argument. Then only finitely many forms are needed as
\(q\) varies.

\begin{corollary}\label{cor:zeroshift}
Assume the ordinary \(abc\) conjecture over \(\mathbb Q\). Then
Theorems~\ref{thm:rad} and~\ref{thm:weighted} hold for \(s=0\),
with the same parameter dependence of the bounds.
\end{corollary}

\begin{proof}
Take \(B,\theta\) as in Theorem~\ref{thm:rad} and put
\(D=y^2+\varepsilon q\) and \(M=2+q+B\). The advantage of \(v=w\)
is that the factor whose radical we control now occurs in the
coprime sum \(1+Dw^2=x^2\). For any \(\delta>0\),
the ordinary \(abc\) conjecture \cite[Appendix A, eq.~(A.1)]{rsz}
gives a constant \(K_\delta\) with
\[
 x^2\le K_\delta\rad(Dw^2x^2)^{1+\delta}
     \le K_\delta(D x B w^\theta)^{1+\delta}.
\]
After division by \(x^{1+\delta}\), we have
\(x^{1-\delta}\le K_\delta(DB)^{1+\delta}w^{\theta(1+\delta)}\).
To retain a positive coefficient of \(\log w\) after using \(x>w\),
we need \(1-\delta>\theta(1+\delta)\). Choose
\(0<\delta<(1-\theta)/(1+\theta)\). Taking logarithms gives
\[
 \bigl(1-\delta-(1+\delta)\theta\bigr)\log w
 \le \log K_\delta+(1+\delta)(\log D+\log B).
\]
Using \(D\le(y+q+1)^2\) now gives \eqref{eq:logv} with \(v=w\).
The elementary arguments of Sections~\ref{sec:quartic}
and~\ref{sec:coeff} then bound the
solutions with \(y<M\) or \(q\nmid4y^2\), and bound the degree
in the remaining range \(y\ge M\), \(q\mid4y^2\).

For each remaining degree we must bound \(y\) uniformly in \(q\).
Granville \cite[Theorem~5 and \S3]{granville} and Rudnick, Sarnak
and Zaharescu \cite[Appendix A, (A.2)]{rsz} attribute the fixed-form
estimate to Elkies \cite{elkies} and Langevin \cite{langevin-caen}.
The deduction uses ordinary \(abc\) and Belyi's theorem
\cite[Theorem~4]{belyi}. See also Langevin
\cite[\S\S2 and~4]{langevin}. Let \(G\) be a fixed squarefree
integral binary form of degree \(R\ge3\). For any \(\eta>0\) there
is a constant \(C_{G,\eta}\) such that at any integer \(t\ge1\) with
\(G(t,1)\ne0\),
\begin{equation}\label{eq:fixedform}
 (R-2-\eta)\log t\le \log\rad(|G(t,1)|)+C_{G,\eta}.
\end{equation}
For \(s=0\) the polynomials of positive degree are all squarefree
by Lemma~\ref{lem:roots}. Thus we need to bound the solutions with
\(d-1>\theta d\). For \(q=1\) and for the first case of
\eqref{eq:coeff}, the polynomial \(P_d\) depends only on the
degree and the choice of recurrence. Apply \eqref{eq:fixedform}
to its homogenization with infinity added, of degree \(d+1\).
As \(P_d(t)=hw\), we obtain
\[
 (d-1-\eta)\log t
 \le \log h+\log B+\theta\log w+O_{\theta,\eta}(1).
\]
Only finitely many fixed forms occur for a given \(\theta\), which
justifies the constant here. Using \eqref{eq:polyheight} and
choosing \(\eta\) smaller than half the least positive margin
\(d-1-\theta d\) gives \(\log t\ll_\theta\log M\).

In the second case of \eqref{eq:coeff}, the degree alone does
not determine \(P_d\). We have \(hw=tS_{n-1}(at^2+2\varepsilon)\),
where \(q=ah^2\). Put \(L=at^2\). We could evaluate the fixed
polynomial \(S_{n-1}(T+2\varepsilon)\) at \(L\), but this would lose
the root of \(P_d\) at zero. Since \(t\mid hw\), including a factor
of \(L\) can add only primes dividing \(a\) to the primes of \(hw\).
We therefore use
\[
 H(T)=T S_{n-1}(T+2\varepsilon),\qquad d=2n-1.
\]
The \(n-1\) roots of \(S_{n-1}\) are simple and lie in \((-2,2)\),
so the factor \(T\) has a distinct root. Since \(d-1>\theta d\),
we have \(n\ge2\), and the homogenization of \(H\) with infinity
added is squarefree of degree \(n+1\ge3\). Its value at \([L:1]\)
is \(H(L)=a t^2 S_{n-1}(L+2\varepsilon)=a t h w\ne0\).
Thus the extra factor \(t\) introduces no new prime divisor and
\(\rad(|H(L)|)\le a\rad(hw)\).
Use \(\log L\ge 2\log t\) in \eqref{eq:fixedform} with
\(0<\eta<n-1\) to get
\[
 2(n-1-\eta)\log t
 \le \log a+\log h+\log B+\theta\log w+O_{\theta,\eta}(1).
\]
Again there are finitely many fixed forms for each \(\theta\).
Substituting the bound on \(\log w\) from \eqref{eq:polyheight}
leaves the coefficient \(2(n-1)-\theta(2n-1)-2\eta\), equal to
\(d-1-\theta d-2\eta\). Choose \(\eta\) smaller than one quarter
of every positive margin \(d-1-\theta d\). This yields
\(\log t\ll_\theta\log M\) uniformly in \(a\).

The bounds for \(y,x,w\) follow as in Theorem~\ref{thm:rad}. All
steps in Section~\ref{sec:weighted-proof} after the radical bound
are elementary and give the weighted-power claim with \(s=0\).
\end{proof}

\section{Walsh's solution at the second Pell index}\label{app:index-four}

At index two the second Pell coordinate is \(4y(2y^2+1)\). Thus
\(T=2y\) satisfies \(z^2=T^3+2T-s\). Put \(f(X)=X^3+2X+1\).
We obtain \(f(t)=\sigma z^2\) by taking \((t,\sigma)=(T,1)\)
for \(s=-1\) and \((-T,-1)\) for \(s=1\). We prove that every
integral solution of \(f(t)=\sigma z^2\), \(\sigma=\pm1\), has \(\sigma=1\) and
\(t\in\{0,1,8\}\), leaving only Walsh's point
\cite[problem 017:17, part~2]{walsh2017} in the required range.
Cremona's tables \cite{cremona-intpts} record these abscissae for
\(472\mathrm{a}1\). For \(\sigma=-1\), putting \(X=-t\) gives
\(z^2=X^3+2X-1\). The entry for \(944\mathrm{d}1\) lists no
integral points. We give a direct proof for both signs.

Let \(\theta\) be a root of \(f\). Since \(f(t)\) is the norm
of \(t-\theta\) \cite[Corollary~2.20]{hw-milne-ant}, the valuations of \(f(t)\) will show that
\((t-\theta)\) is the square of an ideal. To recover \(t-\theta\)
itself, we need to know that this ideal has a generator and which
units can occur modulo squares.

The cubic has no rational root and has
squarefree discriminant \(-59\), so \(\mathbb Z[\theta]\)
is the full ring of integers \cite[p.~38, (8)]{hw-milne-ant}. The Minkowski bound
\cite[Theorem~4.3]{hw-milne-ant} is \(8\sqrt{59}/(9\pi)<3\).
The only ideal of norm two is \((1+\theta)\), since \(f\) has only
one root modulo two and \(N(1+\theta)=2\)
\cite[Theorem~3.41]{hw-milne-ant}. Hence every ideal is
principal.

The units of norm one form an infinite cyclic group by
Dirichlet's theorem \cite[Theorem~5.1]{hw-milne-ant}, since the field
has one real embedding and \(N(-1)=-1\). As \(f(1)=4\), the map
\(\theta\mapsto1\) to \(\mathbb Z/4\mathbb Z\) takes the norm-one
unit \(-\theta\) to a nonsquare. Thus \(1,-\theta\) represent the
two square classes of norm-one units.

For each prime \(\ell\mid f(t)\) the quotient by \((\ell,t-\theta)\)
is \(\mathbb F_\ell\). Thus only one prime above \(\ell\) divides
\((t-\theta)\), and its residue degree is one. Its exponent in the
ideal therefore equals that of \(\ell\) in \(N(t-\theta)=\sigma z^2\)
\cite[Theorem~3.7 and Propositions~4.1(c), 4.2(a)]{hw-milne-ant}.
The ideal is a square, so principality and the two unit classes give
\[
 t-\theta=\sigma v^2\quad\text{or}\quad
 1-t/\theta=\sigma v^2,\qquad v=d+b\theta-c/\theta
 \quad(b,c,d\in\mathbb Z).
\]
In the second case we divided by \(-\theta\). Since
\(-1/\theta=\theta^2+2\), the indicated basis is integral and
\[
 v^2=d^2-2b(b+c)+(2bd-c^2)\theta-(b^2+2c^2+2dc)/\theta.
\]
In the first case the coefficient of \(1/\theta\) vanishes, so
\(b^2+2c^2+2dc=0\) and \(b\) is even. Then
\(2bd-c^2=-\sigma\) forces \(c\) odd and gives
\(-\sigma\equiv-1\pmod4\), so \(\sigma=1\).
As \(c\mid b^2\) and \(\gcd(b,c)=1\), we have \(c=\pm1\) and
\(bd=0\). The first equation excludes \(d=0\), leaving \(b=0\),
\(d=-c\) and \(t=1\).

In the second case the coefficient of \(\theta\) vanishes, giving
\[
 c^2=2bd,\qquad d^2-2b(b+c)=\sigma,\qquad
 \sigma t=b^2+2c^2+2dc.
\]
The middle equation forces \(d\) to be odd and \(\gcd(b,d)=1\).
Negating \(v\) if necessary, take \(d>0\). Now \(2b,d\) are
coprime and their product is a square. We can therefore write
\(d=p^2\), \(b=2q^2\), \(c=-2pq\), with \(p>0\) odd and
\(q\in\mathbb Z\). Substituting in the middle equation gives
\[
 p^4+8pq^3-8q^4=\sigma,
\]
so \(\sigma=1\) by reduction modulo eight.

To express the quartic as a norm we need a root of \(X^4+8X-8\).
For the calculation modulo powers of two we first choose a
generator with an Eisenstein polynomial. Let \(\gamma\) satisfy
\(\gamma(\gamma+2)^3=2\) and put
\(\beta=\gamma(\gamma+2)\), \(\alpha=\gamma(\gamma+2)^2\).
The polynomial for \(\gamma\) is Eisenstein at two
\cite[p.~66]{hw-milne-ant}. Replacing the
higher powers of \(\gamma\) by the monic polynomials just defined
gives the basis \(1,\alpha,\beta,\gamma\) of \(R=\mathbb Z[\gamma]\).
Since \(\gamma=2/\alpha-2\), the two generators give the same
field. Substitution gives \(\alpha^4+8\alpha-8=0\), hence the
minimal polynomial of \(\alpha\) has the required form.
In particular \(p-q\alpha\) is a unit of norm one,
as are \(e=1-\alpha\) and \(h=3+\gamma\).

The key restriction on this unit is that its \(\beta\) and
\(\gamma\) coefficients both vanish. We test this modulo successive
powers of two. For related uses of Skolem's method with independent
units in quartic fields, see Ljunggren \cite[\S\S1--2]{ljunggren}
and Stroeker and Tzanakis \cite[\S II.2]{stroeker}.
For a quartic unit calculation in the solution of \(X^2+1=2Y^4\),
see Steiner and Tzanakis \cite[\S3.1]{steiner-tzanakis}.
We check directly that two units suffice at the prime two.
The quartic has two real roots, so Dirichlet's theorem
\cite[Theorem~5.1]{hw-milne-ant} for the full ring of integers
implies that \(R^\times/\{\pm1\}\)
is free abelian of rank at most two. In
\(R/2R=\mathbb F_2[\gamma]/(\gamma^4)\) we have
\(\alpha=\gamma^3\), \(\beta=\gamma^2\). The reductions of \(e,h\)
are \(1+\gamma^3,1+\gamma\), independent modulo squares since squares
have no odd powers of \(\gamma\). Thus \(e,h\) form a basis modulo
two of the free abelian group, so \(-1,e,h\) generate a subgroup of
odd index in \(R^\times\). The index of the reductions divides both
this odd index and the order \(8\cdot 2^{4(k-1)}\) of
\((R/2^kR)^\times\) by Lagrange's theorem
\cite[Theorem~1.26]{milne-gt}. Hence the two images coincide for every \(k\).

Fix \(k\ge1\). In a representation \(p-q\alpha\equiv\pm e^i h^j\)
modulo \(2^k R\), reduction modulo two forces \(4\mid j\). Indeed,
\(p-q\alpha\) reduces to \(1\) or \(e\), whereas \(h\) has order
four and \(h^2\) reduces to \(1+\gamma^2\). We combine \(e^2\)
and \(h^4\) so that the first nonscalar terms detect different
basis coefficients. Put
\[
 E=e^2=1+2(\beta-\alpha),\qquad
 V=-e^2h^4=5+8(\gamma-\alpha).
\]
Thus \(p-q\alpha\equiv\pm e^r E^A V^B\pmod{2^kR}\) with
\(r=0\) or \(1\). We may take \(A,B>0\) by finiteness of the group.

For either \(U=E\) or \(U=V\), write \(U=a+2^j H\) as above.
For \(n>0\) we have
\[
 U^n\equiv a^n+2^{j+v_2(n)}H\pmod{2^{j+v_2(n)+1}R}.
\]
To see this, expand first for odd \(n\), then square repeatedly.
At the first squaring for \(E\), the inclusion
\((\beta-\alpha)^2\in2R\) supplies the extra factor of two needed
to discard the quadratic term.
Put \(L=\min\{1+v_2(A),3+v_2(B)\}\). Modulo two,
\((E^A V^B-5^B)/2^L\) equals \(\beta-\alpha\) if the first entry
is smaller, \(\gamma-\alpha\) if the second is smaller, and their
sum in case of equality. Multiplication by \(e^r\) fixes each of
these elements modulo two since \(\alpha=\gamma^3\) there. Thus if
\(L<k\), the \(\beta\) or \(\gamma\) coefficient of \(e^r E^A V^B\)
is nonzero modulo \(2^{L+1}\), contradicting the representation
of \(p-q\alpha\). Hence \(L\ge k\) and
\(p-q\alpha\equiv\pm 5^B e^r\pmod{2^k R}\).
Comparing the constant and \(\alpha\) coefficients shows that
\(2^k\) divides \(q\) when \(r=0\) and \(p-q\) when \(r=1\).
In either case \(2^k\mid q(p-q)\).

Since \(k\) was arbitrary, \(q=0\) or \(q=p\). Both give \(p=1\),
hence \(t=0\) or \(8\), respectively. Indeed,
\(f(0)=1\), \(f(1)=4\) and \(f(8)=529\).
Since \(T=2y\) is positive and even, only \(t=T=8\) remains.
This gives \((x,y,z,s)=(2177,4,23,-1)\).

\section{A numerical bound for the Hai--Walsh index}\label{app:hw-spectral}

To prove Theorem~\ref{thm:hwbound} we must exclude \(m\ge24\)
for every \(y\). We compare the growth of the second Pell coordinate
with the restrictions imposed by the square in that coordinate.

Let \(D=y^2+1\), \(v=z^2+s\), \(r=\sqrt D\), \(a=\sqrt{D+1}\),
\(T=\log(2y)\), and
\[
 u=x+vr=(y+r)^{2m},\qquad b=sr+a,\qquad b'=sr-a.
\]
Putting \(v=s\) in \(u-u^{-1}=2rv\) gives the two roots \(b,b'\).
All three numbers \(u,b,b'\) are algebraic units. Since
\(bb'=-1\), subtracting the shift gives
\begin{equation}\label{eq:hw-split}
 (u-b)(u-b')=u(u-u^{-1}-2sr)=2ru z^2.
\end{equation}
The recurrence for \(W_j\) gives \(v=W_{2m}(y)\ge(2y)^{2m-1}\)
by induction from \(W_1=1\). It also gives \(2\mid v\), so \(z\)
is odd. Since \(v\ge2y\), we have
\(u/v=\sqrt{D+v^{-2}}+\sqrt D\le2y+1/y\).
Thus, for \(m\ge24\),
\begin{equation}\label{eq:hw-growth}
 \begin{aligned}
 \log v&\ge(2m-1)T\ge47T,\\
 \log u&\le\log v+T+\log(1+1/(2y^2)),\\
 \log z&\ge\tfrac12\log(v-1)\ge\tfrac12\log v-1/v .
 \end{aligned}
\end{equation}

The first line of \eqref{eq:hw-growth} gives a precise target.
If we can prove \(\log v\le cT+C_0\) with absolute constants
\(c<47\) and \(C_0>0\), then \((2m-1-c)T\le C_0\). Since
\(T\ge\log2\), this bounds \(m\), and even at \(m=24\) it bounds
\(y\). Only a finite calculation will remain.

To obtain such an inequality we measure how close \(u\) is to
\(b\) or \(b'\) at the primes dividing \(z\).
The factor \(z^2\) in \eqref{eq:hw-split} gives a lower bound
in terms of \(\log z\), and the spectral inequality gives an
upper bound in terms of \(\log u\). Expressing both in terms
of \(\log v\) and \(T\), we need the coefficient of \(\log v\)
to be larger in the lower bound. We make this comparison in
\eqref{eq:hw-index-cost} and exclude \(m\ge24\) for \(y\ge10^8\).

\subsection{Thirty directions and four embeddings}\label{sub:hw-setup}

Since the two factors of \(2ruz^2\) are conjugate over
\(\mathbb Q(r)\), we can work with \(u/b\) alone. Taking a
thirtieth root divides the ordinary logarithmic height by thirty
and replaces proximity to \(1\) by proximity to a thirtieth root
of unity. We use the independent orders
of \cite[Theorem~10.2]{abspectral} to test these directions at four
embeddings.

Put \(B=r+a\) and take \(t=(u/b)^{1/30}>0\). Since \(B<4y\),
\(u>2yv\) and \(v\ge 2^{47}\), we have \(u>B\) and \(t>1\).
Set
\[
 \zeta=e^{2\pi i/30},\qquad F=\mathbb Q(\zeta+\zeta^{-1}),\qquad
 M=\begin{pmatrix}1&\zeta\\1&\zeta^{-1}\end{pmatrix}.
\]
Let \(E\) be the Galois closure of \(\mathbb Q(r,a,\zeta,t)\) over
\(\mathbb Q\). It is totally imaginary. The field \(F\) is the
maximal real subfield of \(\mathbb Q(\mu_{15})\). Its embeddings
are the restrictions of the automorphisms
\(\sigma_k(\zeta)=\zeta^k\) for \(k\in\mathcal K=\{1,7,11,13\}\).
The determinant of \(M\) is a unit
since \(\zeta^2\) has order \(15\) and \(\Phi_{15}(1)=1\).
Thus \(M\) preserves the local valuations of determinants.
Following \cite[Section~15.2]{emwopenai}, we use it to put the
flag lines over \(F\) and write the evaluated marks in the same
coordinates. We take
\[
 P(\eta)=[(\eta,1)M]\quad(\eta\in\mu_{30}),\qquad
 P_k=[(t^k,1)\sigma_k(M)]\quad(k\in\mathcal K).
\]
Conjugation multiplies the row for \(P(\eta)\) by \(\eta^{-1}\),
so each flag is defined over \(F\). The ratio of
the second coordinate of \(P_k\) to the first has imaginary part
\((t^k-1)\sin(2\pi k/30)/(t^k+1)\ne0\). For each
\(g\in\operatorname{Gal}(E/\mathbb Q)\) restricting to \(\sigma_k\)
on \(F\), the line used for height and stability is \(g^{-1}P_k\).
It lies outside \(\mathbb P^1(F)\), since \(g(F)=F\).

For the metric and height calculation we follow
\cite[Definition~15.7 and Lemma~15.8]{emwopenai}.
To compute heights in the original coordinates we undo \(M\) at
each embedding \(\iota:E\hookrightarrow\mathbb C\), using the row norm
\[
 \|X\|_\iota=|\det\iota(M)|^{1/2}\|X\iota(M)^{-1}\|_2.
\]
These Hermitian metrics have determinant one and respect conjugation.
At a finite place \(w\mid p\) put \(n_w=[E_w:\mathbb Q_p]/[E:\mathbb Q]\)
and normalize \(\nu_w(p)=\log p\). For a nonzero row \(X\) the height is
\[
 h([X])=\frac1{[E:\mathbb Q]}\sum_\iota\log\|\iota(X)\|_\iota
       -\sum_w n_w\min_i\nu_w(X_i).
\]
The determinant factors sum to zero after taking logarithms, by the
product formula. The finite terms vanish on the indicated rows for
flags and marks, since \(M\) is unimodular and \(t\) is a unit.
Thus \(h(P(\eta))=(\log2)/2\). The matrix \(g^{-1}\sigma_k(M)\)
is \(M\) up to an exchange of rows. The four sign choices for \(r,a\)
occur equally often among the embeddings of \(E\), since \(D,D+1\)
are coprime nonsquares. The moduli of the conjugates of \(t\) are
therefore the thirtieth roots of \(uB,u/B,B/u,1/(uB)\) in equal
proportions. The sup norm gives the term \(k\log u/60\). Replacing it
by the Euclidean norm gives
\[
 h(g^{-1}P_k)\le \frac{k\log u}{60}+\frac12(B/u)^{k/15}
 \le \frac{k\log u}{60}+\frac12(2/v)^{k/15}.
\]

At frequency \(f>0\) the order \(A_k(f)\) specifies whether to
test the value alone or also the first coefficient of a local
expansion. The latter can incur a loss at ramified primes.
We use order two only at \(k=1\), where the height term is
smallest. Each \(g\) above \(\sigma_k\) uses the following orders
and order zero elsewhere. All decimal endpoints are exact.
\[
\begin{array}{c|l|c}
 k&\text{Successive endpoints}&\text{Orders}\\ \hline
 1 &0.135,\ 0.49,\ 1.49,\ 2.53,\ 3.49,\ 3.865&1,2,1,2,1\\
 7 &0.945,\ 3.065&1\\
 11&1.485,\ 2.53&1\\
 13&1.755,\ 2.26&1
\end{array}
\]
With \(dR(f)=df/f^2\), put
\[
 R_k=\int A_k\,dR,\qquad R_H=\sum_k kR_k,\qquad
 R_2^*=\int_{A_1=2}dR,\qquad R=\sum_k R_k .
\]
Here and below sums over embedding indices run over \(\mathcal K\).
The term \(R_H\) measures the height contribution and \(R_2^*\)
the cost of estimating first coefficients.

At \(w\) we will choose a flag of weight \(\omega_w\ge0\), with only
finitely many positive weights. Each positive weight will be attached
to a line \(P(\eta)\) and will satisfy \(2\omega_w\le\nu_w(t-\eta)\).
For the moment suppose that the total weight \(W=\sum_w n_w\omega_w\)
satisfies
\begin{equation}\label{hw:mass}
 2W\ge \log z-\log3-\tfrac14\log5.
\end{equation}
At zero weight we can use a coordinate flag. The stability condition
in \cite[Section~10.1]{abspectral} limits the mass on any one
line to \((W+R/4)/2\). We can bound the mass of a flag and that
of a marked line separately, since no marked line is a flag.
By the product formula a single flag has mass at most
\[
 \tfrac12\sum_w n_w\nu_w(t-\eta)
 \le \tfrac12(\log u/60+\log2).
\]
The last bound uses \(|\iota(t)-\iota(\eta)|\le2\max(1,|\iota(t)|)\)
and the conjugate moduli above. The total mark mass is \(R/4<2.5\)
by the table. Both bounds are less than \(W/2\), since
\(\log u\le(48/47)\log v+\log(3/2)\),
\(\log z\ge(\log v)/2-1/v\) and \(\log v\ge47\log2\).

\subsection{The spectral inequality and its constant terms}

Fix \(w\mid p\) and an embedding \(\iota_w:E\hookrightarrow\mathbb C_p\)
inducing \(w\). Write \(e_p\) for the ramification index in \(F\) and
\(\delta_p\) for the valuation of the local different over
\(\mathbb Q_p\). Only \(3,5\) ramify, and
\[
 e_3=2,\qquad e_5=4,\qquad
 \delta_3=\tfrac12\log3,\qquad\delta_5=\tfrac34\log5.
\]
Indeed, at \(p=3,5\) the roots of order \(15/p\) give an unramified
extension, and \(\Phi_p(X+1)\) is Eisenstein. Inversion acts
nontrivially on the roots of order \(15/p\), so passing to the real
subfield preserves the ramification index \(p-1\)
\cite[Theorem~6.4(b)--(c)]{hw-milne-ant}. The different then has
valuation \((1-1/e_p)\log p\) by tameness
\cite[Theorem~12.26]{suth-different}.

Since the flags are defined over \(F\), the relative frame of
\cite[Section~10.2, pp.~196--197]{abspectral} lets us work with
its four embeddings. We group frequencies whose ratios are powers
of \(p\) so that vanishing at one can improve the estimate at another.

Let
\(A_{\mathrm{inf}}=W(\mathcal O_{\mathbb C_p}^{\flat})\) be the Witt
ring of the tilt, with evaluation \(\theta\) and Frobenius \(\varphi\).
Here \(W(\cdot)\) denotes Witt vectors. A bracket \([d^\flat]\) is
the multiplicative lift of a compatible sequence of \(p\)-power
roots of \(d\), so \(\theta([d^\flat])=d\). At base frequency
\(1\le f_0<p\), a slot \(\tau=(k,j)\) with \(j\in\mathbb Z\) means
the evaluation at \(f=p^j f_0\) given on
\(S_F=A_{\mathrm{inf}}\otimes_{\mathbb Z}\mathcal O_F\) by
\[
 \theta_\tau(X\otimes Y)=\theta(\varphi^j X)\,\iota_w\sigma_k(Y).
\]
Only slots of positive order \(A_k(f)\) are used. On the local
component selected by this evaluation its kernel is generated by
a parameter \(\xi_\tau\). After translation by Frobenius we can
take it to be the local uniformizer minus its bracket.

At each factor of \(\mathcal O_F\otimes\mathbb Z_p\) scale a row for
the chosen flag by dividing by a coordinate of largest absolute
value. Adjoin the other coordinate row to form an integral basis
matrix \(U_w\) of determinant \(\pm1\).
In slot \(\tau\) take a primitive row for \(P_k\) and let
\(\widetilde P_\tau\) denote its algebraic lift modulo
\(\xi_\tau^{A_k(f)}\) after inverting \(p\). This lift is unique by
separability. For \(h=0,\ldots,A_k(f)-1\), in order, the reading
on a column \(Y\in S_F^2\) is
\[
 \theta_\tau\left(
 \frac{\widetilde P_\tau U_w^{-1}
       \operatorname{diag}(T_\beta,T_{-\beta})Y}{\xi_\tau^h}
 \right),\qquad \beta=f_0\omega_w/2 .
\]
Here \(T_\beta\) is a bracket of valuation \(\beta\) and
\(T_{-\beta}=T_\beta^{-1}\) in the indicated quotient after
inverting \(p\). The two entries have valuations
\(\pm f\omega_w/2\) after evaluation. We start with \(\beta\)
in the value group and extend the pivot sums by continuity.
Each reading is made on the kernel of all previous readings,
which permits division by \(\xi_\tau^h\). Scaling a primitive
row by a local unit from \(E\) leaves the volume unchanged by
\cite[Lemma~6.18(b)]{abspectral}. In the second reading, the
derivative of this unit multiplies the first reading, which is
already zero.

The pivot of a reading is the least valuation of a nonzero output
on this kernel. We may interleave different slots in any order.
Summing their pivots with factors \(p^{-j}\) and
integrating against \(dR(f_0)\) gives \(V_w^F\). Equivalently each
pivot is integrated against \(dR(f)\), since
\(dR(p^j f_0)=p^{-j}dR(f_0)\).

\par\vskip 0pt plus 12pt
Write \(C_w^F\) for the scalar contact term. We compute this
term and the two archimedean terms \(C,D_+\) below. Under
\eqref{hw:mass} the spectral inequality takes the form
\begin{equation}\label{hw:spectral}
\begin{aligned}
 &\sum_w n_w\left(V_w^F-\tfrac12 C_w^F
      -\tfrac{\delta_p}4(R+2R_2^*)-2\omega_w\log2\right)\\
 &\hspace{9mm}\le \frac{R_H}{60}\log u
      +\frac12\sum_k R_k(2/v)^{k/15}+\frac12(C+D_+).
\end{aligned}
\end{equation}
To obtain it, apply \cite[Theorem~10.2 and Lemma~10.3]{abspectral}
and multiply by \([F:\mathbb Q]=4\). The evaluated lines and orders
depend only on \(g|_F\), as required for the change of coefficients.
Each of the four embeddings of \(F\) now has weight one.
The flag term becomes
\(4\omega_w h(P(\eta))=2\omega_w\log2\), and the different
contributes \(\delta_p\sum_k\int A_k^2\,dR/4\), where
\(\sum_k\int A_k^2\,dR=R+2R_2^*\). For the archimedean term we
take the order profiles themselves as envelopes. Every complex
conjugation fixes \(F\), so the envelopes satisfy the invariance
condition. Keep the marked intervals of each \(g\) in one class,
with different automorphisms in separate classes. The terms at the
same automorphism give the constant-mark kernel. Reflection joins
\(g\) to a conjugation times \(g\), with the same profile, so we may
use the positive reflection sign. Each \(k\) occurs
\([E:\mathbb Q]/4\) times. This gives the two terms \(C,D_+\)
as in the proof of \cite[Theorem~10.9]{abspectral}.

To integrate against \(dR\) using ordinary interval lengths, let
\(\mathcal I_k\) be the intervals in the variable \(1/f\), with their orders. For each \(k\) write
\(I=(a_0,b_0,n)\), \(J=(c_0,d_0,h)\) in this list. Put
\(j(x)=x\log x\) for \(x>0\), \(j(0)=0\), and
\(\Gamma_0=\gamma+\log(2\pi)\), where \(\gamma\) is Euler's constant.
We use the reciprocal frequency calculation of
\cite[\S4.2]{beal}. Integrating the kernels in
\cite[(2.3)--(2.4)]{abspectral} gives
\[
\begin{aligned}
 C={}&\tfrac12\sum_k\sum_I n^2
  \big(j(b_0)-j(a_0)-j(b_0-a_0)-(b_0-a_0)\Gamma_0\big)\\
 &-\tfrac12\sum_k\sum_{b_0\le c_0}nh
  \big(j(d_0-a_0)+j(c_0-b_0)-j(d_0-b_0)-j(c_0-a_0)\big),\\
 D_+={}&\tfrac14\sum_k\sum_{I,J}nh
  \big(j(b_0+d_0)+j(a_0+c_0)-j(b_0+c_0)-j(a_0+d_0)\big).
\end{aligned}
\]
Indeed the substitution \(x=1/f\) gives the kernels
\(1/|x-x'|\) on disjoint intervals and \(1/(x+x')\) for reflection.
The first sum in \(C\) is the diagonal term.

Only slots on the same local component contribute to the scalar
contact. We will also use this criterion to pair readings. Consider
frequencies \(p^d f,f\), \(d\ge0\), with respective embedding
indices \(k,l\). Put
\(N_p=15/p^{\operatorname{ord}_p15}\). The slots use the same local
component precisely when
\begin{equation}\label{hw:component}
 k\equiv\pm p^d l\pmod{N_p}.
\end{equation}
In fact the component at \((k,j)\) is specified by the residue map
\(\operatorname{Fr}^{-j}\overline{\iota_w\sigma_k}\), with
\(\operatorname{Fr}\) arithmetic Frobenius. The ring of integers
of \(F\) is generated by \(\zeta^2+\zeta^{-2}\). To see this,
\(\mathbb Z[\zeta^2]\) is maximal locally by separability away from
\(15\) and the unramified and Eisenstein steps above at \(3,5\)
\cite[Theorem~6.4]{hw-milne-ant}.
It is free on \(1,\zeta^2\) over
\(\mathbb Z[\zeta^2+\zeta^{-2}]\), so taking invariants under inversion
gives the assertion. The reduction of \(\zeta^2\) has order \(N_p\),
and equality of two sums of a root and its inverse identifies the
roots up to inversion. This proves \eqref{hw:component}.

By \cite[(6.3), (6.17) and Section~10.2]{abspectral}, each such
pair contributes \((\log p)/e_p\) per pair of layers against the
measure at the higher frequency. For unequal shifts this follows by
taking the smaller of the two scaled uniformizer valuations. For
equal shifts the two distinct embeddings differ by nonidentity tame
inertia. For a primitive \(p\)th root \(\zeta_p\), this inertia
element acts on the cyclotomic uniformizer \(\zeta_p-1\) modulo
its square by a nontrivial residue multiplier.
The extension over \(F\) is unramified there, so the same holds for
a uniformizer of the completion of \(F\), since the ratio is a unit.
The contribution is integrated over the overlap of the two
intervals after scaling to the higher frequency. With
\([x]_+=\max(x,0)\), we obtain
\[
\begin{aligned}
 S&=\sum_w n_w C_w^F\\
  &=\sum_{p,d,k,l}\frac{\log p}{e_p}
  \sum_{\substack{(a_0,b_0,n)\in\mathcal I_k\\
                  (c_0,d_0,h)\in\mathcal I_l}}
 nh\,[\min(b_0,d_0/p^d)-\max(a_0,c_0/p^d)]_+ .
\end{aligned}
\]
We impose \eqref{hw:component}, counting only \(k>l\) when \(d=0\).
Equal shifts occur only at \(3,5\). For \(d>0\), the frequency ratio
is less than \(29\), so it suffices to take \(p^d<29\).

\subsection{Local coefficients and the first two pivots}

To bound \(V_w^F\) from below we compare the algebraic lift of a
coordinate with its bracket. Both have the same evaluation. At
order two we must also control their difference after division
by the local parameter.

For a finite extension \(K/\mathbb Q_p\) inside \(\mathbb C_p\),
use its ramified Witt ring \(A_K\) as in
\cite[Lemma~2.7 and Definition~2.8]{emwopenai}. After translating a
slot by Frobenius, its component of \(S_F\) is this ring for the
corresponding completion of \(F\), by decomposition over the maximal
unramified subfield. With uniformizer \(\pi_K\) let
\(\xi_K=\pi_K-[\pi_K^\flat]\). For an integral algebraic element
\(q\in\mathbb C_p\) define
\[
 \partial_K q=\theta_K\left(
       \frac{\widetilde q-[q^\flat]}{\xi_K}\right).
\]
Here \(\theta_K\) is evaluation and \(\widetilde q\) is the
algebraic lift modulo \(\xi_K^2\) after inverting \(p\). We write
\(\partial_{\mathbb Q}\) for \(K=\mathbb Q_p\), and \(\partial_F\)
for the completion given by the identity embedding of \(F\) at \(w\).
We estimate \(\partial_{\mathbb Q}\) and convert to the parameter
used in the readings. With the same bracket in both expansions,
\cite[(2.2) and the paragraph after Definition~2.8]{emwopenai} gives
\begin{equation}\label{hw:relative}
 \nu_w(\partial_F q)=\nu_w(\partial_{\mathbb Q}q)+\delta_p,
\end{equation}
since \(\xi_{\mathbb Q_p}/\xi_K\) evaluates to an element with
valuation equal to that of the different of \(K/\mathbb Q_p\).

We need one estimate that improves with the valuation of \(q\)
and another that works even for a unit. Compare the tame case in
\cite[Lemma~4.1]{beal} and the relative estimates over
\(\mathbb Q_p(i)\) in \cite[Lemma~B.4]{pineda-three}.
Let \(J/\mathbb Q_p\)
be any finite extension containing \(q\), with ramification
index \(e\). We claim
\begin{equation}\label{hw:uniformizer}
\begin{aligned}
 \nu_w(\partial_{\mathbb Q}q)&\ge
    \nu_w(q)-(1+\operatorname{ord}_p e)\log p,\\
 \nu_w(\partial_{\mathbb Q}q)&\ge
    -(1-1/e+\operatorname{ord}_p e)\log p.
\end{aligned}
\end{equation}
In \(A_J\) the scalar \(q\) and its bracket both have Gauss valuation
\(\nu_w(q)\). Their difference is integrally divisible by \(\xi_J\),
whose Gauss valuation is \((\log p)/e\). Evaluation can only increase
the valuation, giving
\[
 \nu_w(\partial_J q)\ge \max\{0,\nu_w(q)-(\log p)/e\}.
\]
Over the maximal unramified subextension a uniformizer satisfies an
Eisenstein polynomial of degree \(e\), whose derivative at the
uniformizer generates the different
\cite[p.~12]{emwopenai}. See also \cite[Proposition~12.23 and
Theorem~12.26]{suth-different}. Its nonzero derivative terms have distinct
valuations modulo \(\log p\), so the valuation of the derivative
is at most that of its leading term,
\((1-1/e+\operatorname{ord}_p e)\log p\).
The change of parameter from \(\mathbb Q_p\) to \(J\) proves
\eqref{hw:uniformizer}.

We also use \cite[Lemma~15.12]{emwopenai} for operations on these
coefficients. Changing an integral lift to another integral lift adds
an integral element to the coefficient. Thus a common nonpositive
lower bound for coefficient valuations persists under sums, products
and division by units. For powers we can use the bracket of \(q\)
raised to the same power. Expansion modulo \(\xi_K^2\) then gives
\(\partial_K(q^n)=nq^{n-1}\partial_K q\) for \(n\ge1\).

Write the flag basis at the identity embedding as
\((\alpha_w,\beta_w)\) and suppose that
\(P_1=[\alpha_w+q\beta_w]\) with \(q\) integral. Put
\(X=f\omega_w\). For this slot alone, denote the pivots of the two
successive readings by \(r_0,r_1\) when the order is two, retaining
only \(r_0\) at order one. Then
\begin{equation}\label{hw:isolated}
\begin{aligned}
 r_0&=\min\{X/2,\nu_w(q)-X/2\},\\
 r_0+r_1&\ge\min\{X,2\nu_w(q)-X,\nu_w(\partial_F q)\}.
\end{aligned}
\end{equation}
To see why the first coefficient enters the second minimum, we
follow \cite[Lemma~2.4]{abspectral}.
After translation to the chosen slot, the two entries in the first
reading have valuations \(X/2,\nu_w(q)-X/2\), giving the formula
for \(r_0\). Replace the lift of \(q\) by its bracket. One of the
two resulting entries is an integral bracket multiple of the
other. On the kernel of the first reading the row applied to the
column is therefore the entry of valuation \(r_0\) times an integral
multiple of the evaluation parameter. Its second reading has
valuation at least \(r_0\). In the first reading the two terms
cancel. Since the first input is integral, the evaluated second
input must have valuation at least \(\max(0,X-\nu_w(q))\).
Restoring the algebraic lift adds a term of valuation at least
\[
 \nu_w(\partial_F q)-X/2+\max(0,X-\nu_w(q))
 =\nu_w(\partial_F q)-r_0 .
\]
This proves \eqref{hw:isolated}. The calculation first applies to
shifts in the value group and then by continuity. The first formula
also applies in the corresponding chart at any other embedding.
At zero weight every primitive row has first pivot zero in isolation.
Imposing earlier vanishing conditions from other slots can only
increase each pivot \cite[(2.7)]{abspectral}.

We integrate these bounds with two choices of weight. The square
\(z^2\) gives rise to the gain \(G\). For the weaker divisibility
coming from \(r\) alone we use a smaller weight and a separate
gain \(G_D\). Define
\[
\begin{aligned}
 g_1(f)&=\min(f/2,2-f/2),&g_2(f)&=\min(f,1,4-f),\\
 G&=\sum_k\int_{A_k>0}g_{A_k(f)}(f)\,dR-2\log2,
 &\lambda&=7/8,\\
 G_D&=\sum_k\int_{A_k=1}g_1(\lambda f)\,dR-2\lambda\log2 .
\end{aligned}
\]
Suppose \(c_w\ge0\) bounds the contact from below at all four
embeddings, meaning that the second coordinate of the normalized
mark in the flag basis has valuation at least \(c_w\) when the
first coordinate is \(1\). At \(c_w=0\) we only need this chart at
the identity embedding. Suppose also that \(L_w\log p\ge\delta_p\)
and
\[
 \nu_w(\partial_{\mathbb Q}q)\ge c_w/2-L_w\log p .
\]
For \(\omega_w=c_w/2\), equations \eqref{hw:relative}
and \eqref{hw:isolated} give
\begin{equation}\label{hw:ordinary}
 V_w^F-2\omega_w\log2\ge
   \tfrac12 c_w G-R_2^*(L_w\log p-\delta_p).
\end{equation}
Indeed, order one contributes at least \(c_w g_1(f)/2\). At
order two, the bound for the first coefficient supplies the middle
entry in \(g_2\), giving at least \(c_w g_2(f)/2-(L_w\log p-\delta_p)\).
For \(\omega_w=\lambda c_w/2\) the order-one intervals alone,
after subtraction of the full flag cost, give at least \(c_wG_D/2\).
We will estimate the order-two intervals separately in that case.

When we retain the term \(R_2^*\delta_p\) at each place, the net
coefficient of \(\delta_p\) on the cost side of \eqref{hw:spectral}
is \((R-2R_2^*)/4\). Since \(\sum_p\delta_p=(\log1125)/4\), the
combined constant from the archimedean terms, scalar contacts and
differents is
\begin{equation}\label{hw:cost}
 \mathcal C=\tfrac12(C+D_++S)+\tfrac1{16}(R-2R_2^*)\log1125 .
\end{equation}
Write \(j_p=\operatorname{ord}_p(D(D+1))\) and
\(k_p=\operatorname{ord}_p z\) for the local exponents used below.

\subsection{Contacts at primes dividing \texorpdfstring{\(z\) or \(D\)}{z or D}}

Passing from \(u-b\) to the difference between \(t\) and a single
root of unity can cost us only at primes dividing \(30\).
Since \(z\) is odd we take zero weight at two. For \(w\mid p\) put
\[
 c_w=
 \begin{cases}
 0 & p=2\ \text{or}\ (p\in\{3,5\},\ p\nmid z),\\
 \max(0,\nu_w(u-b)-\log p)&p\in\{3,5\},\ p\mid z,\\
 \nu_w(u-b)&p\ge7.
 \end{cases}
\]
Take \(\omega_w=\lambda c_w/2\) if \(p\ge7\), \(p\mid D\) and
\(p\nmid z\), and \(\omega_w=c_w/2\) otherwise.

For \(c_w>0\), choose \(\eta\in\mu_{30}\) maximizing
\(\nu_w(t-\eta)\). For every \(\eta'\ne\eta\) in \(\mu_{30}\),
the ultrametric inequality gives
\(\nu_w(t-\eta')\le\nu_w(\eta-\eta')\). The latter valuations
sum to \(\nu_w(30)\), by differentiation of \(X^{30}-1\).
Since \(t^{30}-1=(u-b)/b\) and \(b\) is a unit, we have
\(\nu_w(t-\eta)\ge c_w\). Use the flag represented by
\((\eta,1)M\). As in the calculation following (15.9) in
\cite[p.~166]{emwopenai}, at the embedding \(\sigma_k\) its determinant with
the marked row has valuation
\(\nu_w(t^k-\eta^k)\ge c_w\), since \(\det M\) is a unit.
Both rows are primitive. At the identity embedding write the
marked line in the basis of rows \(\alpha_w,\beta_w\) of \(U_w\) as
\(P_1=[\alpha_w+q\beta_w]\). The positive contact makes the first
coefficient of the primitive marked row a unit, so
\(\nu_w(q)\ge c_w\). If \(c_w=0\), order the two coordinate rows
so that \(q\) is integral.

To add the contacts we use both factors in \eqref{eq:hw-split}.
The automorphism fixing \(r\) and changing the sign of \(a\)
exchanges \(b,b'\). Thus for odd \(p\) the weighted mean of
\(\nu_w(u-b)\) above \(p\) is half the valuation of the product,
namely
\((k_p+\operatorname{ord}_p(D)/4)\log p\).
If \(p\mid D\), the difference \(b-b'=2a\) is a unit, so the positive
valuation \((2k_p+j_p/2)\log p\) occurs on a set of places of
total weight \(1/2\). In particular, if \(5\mid z\), the congruence
\(x^2\equiv y^2+2\pmod5\) forces \(y^2\equiv4\pmod5\), so \(5\mid D\).
Subtracting \(\log5\) on this half of the places leaves a mean of
at least \((k_5-1/4)\log5\). At 3 we lose at most \(\log3\).
Since \(z\) is odd and the smaller weights occur only above
primes not dividing \(z\), the stability condition \eqref{hw:mass}
follows from
\[
 2W=2\sum_w n_w\omega_w
 \ge \log z-\mathbf1_{3\mid z}\log3
            -\tfrac14\mathbf1_{5\mid z}\log5 .
\]

\subsection{The first coefficient at each prime}

At the places with \(\omega_w=c_w/2\) we choose \(L_w\) so that
\begin{equation}\label{hw:loss}
 \nu_w(\partial_{\mathbb Q}q)\ge c_w/2-L_w\log p,
 \qquad L_w\log p\ge\delta_p .
\end{equation}
This is the hypothesis needed for \eqref{hw:ordinary}.
Away from the primes of \(30D(D+1)\), the square makes a positive
contact large enough to absorb the loss of \(\log p\).
For the local estimates let \(J=\mathbb Q_p(r,a,\zeta,t)\) in the
chosen embedding, and denote its ramification index by \(e\).
The coordinate \(q\) belongs to this field.

For \(p\ge7\), take \(L_w=0\) if \(j_p=0\) and \(L_w=1/2\)
otherwise. Adjoining \(\zeta\) and taking a thirtieth root of
the unit \(u/b\) cause no ramification at \(p\), since the defining
root equations have separable reduction
\cite[Propositions~7.31 and~7.50]{hw-milne-ant}. Of the two
consecutive integers \(D,D+1\) at most one is divisible by \(p\).
Hence \(e\le2\), with ramification possible only for odd \(j_p\).
When \(j_p=0\), the difference \(2a\) is a unit and a positive
contact is at least \(2\log p\). This is also true if \(p\mid D\)
and \(p\mid z\). For \(p\mid D+1\) a positive contact is at least
\(\log p\). To check this in the ramified case, observe that
\(x^2\equiv D+1\pmod{p^{2k_p}}\) rules out odd \(j_p<2k_p\).
Thus \(j_p>2k_p\). The valuations of \(u-b,u-b'\) sum to
\(2k_p\log p\) and
\(\nu_w((u-b)-(u-b'))=j_p\log p/2>k_p\log p\).
Both valuations must equal \(k_p\log p\).
These facts and \eqref{hw:uniformizer} prove \eqref{hw:loss}
for the ordinary weights.

At \(p\ge7\) with \(p\mid D\) and \(p\nmid z\) the square
contributes nothing. Here the smaller weight lets us keep the
gain from the first readings and use \eqref{hw:isolated} directly
to control the loss at order two.
For an order-two frequency \(f\), the two terms
\(X=f\lambda c_w/2\) and \(2c_w-X\) are nonnegative, since
\(\lambda f<4\). The first coefficient has valuation at least
\(-\tfrac12\log p\) by \eqref{hw:uniformizer}, and \(\delta_p=0\).
Combining this loss with the order-one terms and subtracting the
flag cost gives
\[
 V_w^F-2\omega_w\log2\ge
 \tfrac12 c_w G_D-\tfrac12 R_2^*\log p .
\]
Taking the mean above \(p\) contributes \(G_Dj_p\log p/8\)
from the contact. If \(p\mid D\) and \(p\mid z\),
\eqref{hw:ordinary} already gives \(Gj_p\log p/8\)
in addition to \(Gk_p\log p/2\). We shall use \(0<G_D<G\).

At the primes dividing \(30\) we also use the equation for
\(t\) to control the effect of adjoining the thirtieth root.
At 2 take \(L_w=5/2\). Precisely one of \(D,D+1\) has valuation
\(\log2\) and the other is odd. Using \(r^2=D\) and \(a^2=D+1\)
gives first coefficients of valuation at least \(-\tfrac32\log2\)
for \(r,a\), hence also for the unit \(u/b\). Differentiating
\(t^{30}=u/b\) costs at most another \(\log2\). The cyclotomic
field is unramified at 2, so the same estimate holds for \(q\).

At \(p=3,5\) put \(\epsilon_p=0\) for even \(j_p\) and
\(\epsilon_p=1/2\) for odd \(j_p\). The field of \(r,a\) is
unramified in the first case and at worst tamely quadratic in
the second. The first coefficient of \(u/b\) thus has valuation
at least \(-\epsilon_p\log p\). The coefficients of the flag
basis and the entries of \(M\) belong locally to the tame cyclotomic
field. Applying \eqref{hw:uniformizer} to them and differentiating
the thirtieth power gives
\[
 \nu_w(\partial_{\mathbb Q}q)\ge-(1+\epsilon_p)\log p .
\]
Also \(\operatorname{ord}_p e\le1\), since the degree before
adjoining \(t\) is a power of two and the final degree divides 30.
Consequently \eqref{hw:uniformizer} gives the second lower bound
\(c_w-2\log p\). When \(p\nmid z\) we use \(L_w=1+\epsilon_p\).
When \(p\mid z\) we need a sharper estimate to compensate for
the subtraction of \(\log p\) in the definition of \(c_w\).

If \(3\mid z\), then \(3\nmid y\), since \(y\mid v\) by the Pell
expansion. Thus \(3\mid D+1\), and \(x^2\equiv D+1\pmod9\)
implies \(j_3\ge2\). For \(j_3=2\) the element \(a\) belongs to
an unramified extension. For \(j_3\ge3\), apply
\eqref{hw:uniformizer} to \(a\) in its own field of degree at most
two. Its first coefficient has valuation at least
\((j_3/2-1)\log3\). Thus in both cases the first coefficient of
\(a\) is integral. The preceding calculation for \(q\) now gives
the lower bound \(-\log3\). Averaging with \(c_w-2\log3\)
allows \(L_w=3/2\) when \(j_3\ge3\). For \(j_3=2\), the valuations
of \(u-b,u-b'\) in units of \(\log3\) sum to \(2k_3\), and the
valuation of their difference is one. The two values are either
both one or, in some order, \(1,2k_3-1\). Hence \(c_w=0\) or
\(c_w\ge2\log3\). Taking the better of the two lower bounds
allows \(L_w=1\) in this case.

If \(5\mid z\), consider first the places where
\(\nu_w(u-b)>0\). The contact here is strong enough to show
that adjoining \(t\) does not enlarge the local field.
For \(H(X)=X^{30}-u/b\) we have
\[
 \nu_w(H(1))=(2k_5+j_5/2)\log5>2\nu_w(H'(1)).
\]
The polynomial \(H(1+5X)/25\) has coefficients in the valuation
ring of \(\mathbb Q_5(r,a,\zeta)\). Its constant term has positive
valuation, and its linear coefficient is \(6\). Thus zero is a simple root
modulo the maximal ideal. Hensel's lemma \cite[Theorem~10.5]{conradhensel}
lifts it, giving a root of \(H\) in \(\mathbb Q_5(r,a,\zeta)\).
Since this field contains the thirtieth roots of unity, it contains
\(t\). Its degree is a power of two, so \eqref{hw:uniformizer}
gives \(\nu_w(\partial_{\mathbb Q}q)\ge c_w-\log5\).
Here \(c_w\ge\tfrac32\log5\), so \(L_w=3/4\) suffices and
also covers the relative different. At the other half of the
places take \(L_w=3/2\).

\subsection{Combining two frequencies at the primes 2, 3 and 5}

We adapt the two-frequency argument of
\cite[Lemmas~4.2(i) and~5.2]{beal} to components over \(F\).
Here the order-one frequency can lie on either side of the
order-two frequency. For \(p\in\{2,3,5\}\) with \(p\nmid z\)
the weight is zero.
An isolated order-one slot then gives a pivot of zero. We improve
this bound by first imposing both vanishing conditions at an
order-two slot on the same component. A larger loss from the first
coefficient forces greater divisibility of both inputs.
Put
\[
 h=\max(0,-\nu_w(\partial_F q)),\qquad B_p=L_w\log p-\delta_p .
\]
The choices above give \(0\le h\le B_p\) and
\(B_p\ge(\log p)/e_p\). The isolated order-two sum is at least
\(-h\), saving \(B_p-h\) over the estimate in \eqref{hw:ordinary}.

Read the order-two slots first. For a column in the kernel of
both readings, each input has valuation at least \(h\) after
evaluation. Indeed, replace \(q\) in the marked row \((1,q)\)
by its bracket. The product of this row and the column still
vanishes under evaluation, so division by the slot parameter
gives an integral element. As the actual second reading vanishes,
\(\partial_F q\) times the evaluated second input must be integral.
This gives the assertion for that input, and the first vanishing
gives it for the other.

Pair this slot at \(f\) with an order-one slot at \(\rho f\)
on the same component, where \(\rho=p^j\) and \(j\) may be negative.
From either input entry subtract a bracket for its evaluation at
\(f\). The difference is divisible by the parameter at \(f\).
At \(\rho f\) the bracket has valuation at least \(\rho h\) and
the parameter has valuation \(\min(1,\rho)(\log p)/e_p\)
by the scalar contact formula \cite[eq.~(6.3)]{abspectral}.
As the order-one row is integral, its pivot is at least the minimum
of these two bounds. Since \(dR(\rho f)=dR(f)/\rho\), the saving
from the two slots, against \(dR(f)\), is at least
\[
 B_p-h+\min\{h,\min(1,1/\rho)(\log p)/e_p\}
 \ge \min(1,1/\rho)(\log p)/e_p .
\]

The saving is now independent of \(h\). To sum it we choose
intervals where the two required orders occur together. The
table gives the interval of \(f\), the multiplier \(\rho\)
and the embedding \(k\) of the order-one slot.
\[
\begin{array}{c|c|c|c}
 p& f & \rho & k\\ \hline
 2 &[2.53,3.49]&1/16&1\\
 2 &[0.49,2.53/4]&4&11\\
 2 &[1.755/2,2.26/2]&2&13\\
 3 &[1.215,1.49]\ \text{and}\ [2.53,3.49]&1/9&1\\
 3 &[0.49,3.065/3]&3&7\\
 5 &[0.675,1.49]&1/5&1
\end{array}
\]
The component criterion \eqref{hw:component} takes the form
\(k\equiv\pm\rho\pmod{N_p}\) and holds in every row.
Negative powers are interpreted by inversion modulo \(N_p\).
For each prime the chosen order-two intervals are disjoint up to
endpoints, and each order-one slot occurs at most once.
The resulting saving is
\[
 J_p=\frac{\log p}{e_p}
 \sum_{([a_0,b_0],\rho,k)}\min(1,1/\rho)(1/a_0-1/b_0),
\]
where we sum the entries for \(p\) and count each interval in
the fourth row. This calculation leaves the scalar subtraction unchanged.

\subsection{The total loss at the small primes}

To obtain one bound for all \(z\), we compare the losses at each
prime with a common upper bound. Put
\(\overline L_p=\sum_{w\mid p}n_wL_w\). We allow \(j_p/2\)
at each prime, with an additional \(2\) at 2 and \(1\) at each of
3 and 5, in units of \(\log p\). The allowance at 2 is exact
since \(j_2=1\). When \(p=3,5\) and \(p\nmid z\) we have
\(\overline L_p-j_p/2\le1\), and the preceding pairs save \(J_p\).
When \(p\mid z\), our stronger coefficient bounds give the same
saving even after accounting for the loss in contact.

Indeed, for \(3\mid z\) we proved \(\overline L_3-j_3/2\le0\).
The possible loss of \(\log3\) in contact leaves a net improvement
of at least \((R_2^*-G/2)\log3>J_3\). For \(5\mid z\) the two
choices on equal halves give
\(\overline L_5-j_5/2\le5/8-(j_5-1)/2\).
The possible loss of \((\log5)/4\) in contact leaves a saving of
at least \((3R_2^*/8-G/8)\log5>J_5\), with a further
\((j_5-1)R_2^*\log5/2\) to spare. The latter saving also holds
when \(5\mid D\) and \(5\nmid z\), since then \(L_w\le3/2\).

It remains to include the contribution of the primes of \(D\).
As \(G_D<4R_2^*\), this further saving covers
\((j_5-1)G_D\log5/8\) whenever \(5\mid D\). Also \(3\nmid D\)
and \(\operatorname{ord}_2D\le1\). Combining this with the
additional contacts at \(p\ge7\), we need omit at most one
factor of two and one of five from \(D\). The improvement is
therefore at least
\[
 \frac{G_D}{8}\log(D/10)
 \ge \frac{G_D}{4}T-\frac{G_D}{8}\log40.
\]

\subsection{The Frobenius comparison at the primes 7, 11 and 13}

The other three embedding indices are primes. At each of these
primes, Frobenius relates two order-one readings and improves the
higher pivot. For the Frobenius comparison see
\cite[(4.12)]{beal}, and for the change of embeddings on an
unramified component see \cite[Example~10.4]{abspectral}.
For each \(p\in\{7,11,13\}\), divide the frequency interval of
\(\sigma_p\) by \(p\). The result lies in \([0.135,0.49]\),
where the identity embedding has order one. Read its slot at
\(f\) before the order-one slot of \(\sigma_p\) at \(pf\).
The two slots are on the same component by the residue criterion.
Since \(F\) is unramified at \(p\), this component is a copy of
\(A_{\mathrm{inf}}\). Translating both slots by the lower
Frobenius shift, the evaluations become
\(\theta_0=\theta\) and \(\theta_1=\theta\varphi\).
For any integral input \(Y\) on this component,
\[
 \nu_w(\theta_1Y)\ge\min\{p\nu_w(\theta_0Y),\log p\}.
\]
In fact, subtract a bracket for \(\theta_0Y\). The difference
is a multiple of the lower parameter, which has valuation
\(\log p\) at the higher slot.

First suppose \(\omega_w=0\). Absorb the unimodular change of
basis into the inputs, as both shifts of the lattice are zero.
Choose brackets \(U,Z\) for \(t,\zeta\). The integral row
\((U+1,ZU+Z^{-1})\) evaluates under \(\theta_0,\theta_1\) to
the two primitive marked rows for \(1,p\), respectively.
For a column in the kernel of the lower reading, application of
the last inequality to the row times the column gives a higher
pivot of at least \(\log p\).

Now let \(\omega_w>0\) and put \(X=f\omega_w\).
Then \(c_w\ge\tfrac12\log p\) and \(X\le fc_w/2\).
We use vanishing at the lower slot for the first input and
the improved contact after taking \(p\)th powers for the second.
The lower row in the flag basis has coordinates \((1,q)\)
up to a unit, with \(\nu_w(q)\ge c_w\). If the integral inputs
\(Y_1,Y_2\) give a zero lower reading, the two shifted terms
cancel. Their shifts are \(X/2,-X/2\), so
\(\nu_w(\theta_0Y_1)\ge c_w-X\). As \(f<1/2\),
\(p(c_w-X)>\log p\), whence
\(\nu_w(\theta_1Y_1)\ge\log p\).

The higher flag is represented by \((\eta^p,1)\sigma_p(M)\).
Its contact with \(P_p\) is at least \(c_w+\log p\), since in
the expansion of \(t^p-\eta^p\) in \(t-\eta\) the terms of
degrees \(1,\ldots,p-1\) contain \(p\) and \(pc_w\ge c_w+\log p\).
Thus the higher pivot is at least
\[
 \log p+\min\{pX/2,c_w-pX/2\}.
\]
In both cases we have gained \(\log p\) over the isolated bound.
Further kernel restrictions preserve this estimate. Each higher
slot occurs once, so integration at the higher frequency gives
\[
 J_F=\sum_{p\in\{7,11,13\}} R_p\log p.
\]

\subsection{Summing the estimates}

We can now compare the two bounds for the sum of the pivots.
The losses at order two depend on \(y\) through \(D(D+1)\).
The sum of the allowances for the first coefficients is
\[
 \tfrac12\log(D(D+1))+2\log2+\log15
 =2T+\log15+e_y,\qquad
 e_y=\tfrac12\log\big((1+y^{-2})(1+2y^{-2})\big).
\]
The contacts above the primes of \(z\) and \(D\) give the two
logarithmic terms below. The comparisons between frequencies
improve the constant term. Together the local estimates give
\[
\begin{aligned}
 \sum_w n_w(V_w^F-2\omega_w\log2)
 &\ge \tfrac G2\log z+\tfrac{G_D}8\log(D/10)
      +J_F+J_2+J_3+J_5\\
 &\quad-R_2^*\bigg(2T+\log15+e_y-\sum_p\delta_p\bigg).
\end{aligned}
\]
To compare this with the height term we express \(\log z\)
and \(\log u\) in terms of \(\log v\) and \(T\).
Substituting in \eqref{hw:spectral} and applying
\eqref{hw:cost} and \eqref{eq:hw-growth} gives
\begin{equation}\label{eq:hw-index-cost}
\begin{aligned}
 \left(\frac G4-\frac{R_H}{60}\right)\log v
 &\le \left(2R_2^*+\frac{R_H}{60}-\frac{G_D}{4}\right)T
   +\mathcal C+R_2^*\log15\\
 &\quad+\frac{G_D}{8}\log40-J_F-J_2-J_3-J_5+E_y,
\end{aligned}
\end{equation}
where we can use
\[
\begin{aligned}
 E_y={}&R_2^*e_y+\frac G4\log\frac v{v-1}
  +\frac{R_H}{60}\log\left(1+\frac1{2y^2}\right)
  +\frac12\sum_k R_k(2/v)^{k/15}.
\end{aligned}
\]
The last two terms use \(u/v\le2y+1/y\) and
\((\sqrt D+\sqrt{D+1})/u\le2/v\).

At \(m=24\) we can replace \(\log v\) by \(47T\) on the left of
\eqref{eq:hw-index-cost}. After moving the term in \(T\) to the
left, the contribution \(G_D/4\) raises its coefficient from
about \(0.025\) to about \(0.127\). This allows us to stop the
finite check at \(y=10^8\). On each linear
piece \(Af+B\) of a local gain, the integral from \(c\) to \(d\)
against \(dR\) equals \(A\log(d/c)+B(1/c-1/d)\). For \(G_D\)
one can instead substitute \(x=\lambda f\) in the order-one
integrals, multiplying the result by \(\lambda\). This gives
\[
\begin{gathered}
 1.51099<G<1.51100,\qquad 0.40913<G_D<0.40914,\\
 9.76447<R<9.76448,\qquad 18.46540<R_H<18.46541,\\
 1.47839<R_2^*<1.47840,\\
 0.243<J_2<0.244,\qquad 0.337<J_3<0.338,\\
 0.326<J_5<0.327,\qquad J_F>2.417 .
\end{gathered}
\]
The finite sums for the archimedean and scalar terms give
\[
 C<-14.38,\qquad D_+<3.767,\qquad S<7.761,\qquad
 \mathcal C<1.559.
\]
For the last comparison evaluate \eqref{hw:cost} before rounding
the individual terms. Use \(\gamma+\log(2\pi)>2.414\), which follows
from \(\gamma>\sum_{j=1}^{1000}1/j-\log1001\) and \(\pi>3.14\).
We use the logarithm estimate in \cite[(4.7)]{beal}.
To bound each logarithm by rational arithmetic, scale its argument
by a power of two into \([1,2]\). For the scaled argument \(x\) put
\(h=(x-1)/(x+1)\) and use
\[
 0\le\log x-2\sum_{j=0}^{19}\frac{h^{2j+1}}{2j+1}
 \le\frac{2h^{41}}{41(1-h^2)}.
\]
Thus \(G/4-R_H/60>0.06999\) and
\(2R_2^*+R_H/60-G_D/4<3.1623\). The constant term on the right
of \eqref{eq:hw-index-cost}, excluding \(E_y\), is less than \(2.43\).
Since \(\log v\ge(2m-1)T\), we obtain
\[
 \big(0.06999(2m-1)-3.1623\big)\log(2y)<2.43+E_y.
\]

We use this inequality twice, first to bound the index uniformly
and then to bound \(y\) at the remaining indices. For \(y\ge1\)
we have \(e_y\le(\log6)/2\). Using \(R<10\),
\(v\ge2^{47}\) and \(2^{-46/15}<1/8\) gives
\[
 E_y<0.74\log6+\frac1{2^{47}-1}+0.31\log(3/2)+\frac58<2.1.
\]
At \(m=70\) the left side is at least
\((139\cdot0.06999-3.1623)\log2>4.53\), so \(m\le69\).
For \(y\ge5000\), using \(\log(1+x)\le x\) for \(x\ge0\)
and \(v\ge(2y)^{47}\) gives \(E_y<0.001\). Now
\[
 \begin{aligned}
 (49\cdot0.06999-3.1623)\log(10^4)&>2.431,\\
 (47\cdot0.06999-3.1623)\log(2\cdot10^8)&>2.431.
 \end{aligned}
\]
Thus \(y<5000\) for \(25\le m\le69\), and \(y<10^8\) for \(m=24\).

Only a finite test remains. Because the coefficient is a
polynomial in \(y\), we can test whole residue classes at once.
Write \(V_j(y)=W_{2j}(y)\), so
\(V_0=0\), \(V_1=2y\) and \(V_{j+2}=(4y^2+2)V_{j+1}-V_j\).
For each sign \(s\) test \(1\le y\le10^8\) at \(m=24\) and
\(1\le y\le5000\) at \(25\le m\le69\), including the upper
endpoints for convenience. Retain only those \(y\) for which
\(V_m(y)-s\) is a square modulo \(8\) and every odd integer
from \(101\) through \(199\). None of the \(200\,450\,000\)
triples survives.
For instance, at \(m=24,\ s=-1\), the numbers of survivors through
moduli \(121,141,161,181,191,197\) are
\(424006,4605,71,2,1,0\), respectively.

For each modulus \(h\) it suffices to compute \(V_m\) on
\(0,\ldots,h-1\). Repeat the resulting block of allowed residues
up to the indicated bound for \(y\), intersecting with the preceding
blocks. This excludes every index \(m\ge24\) and proves
Theorem~\ref{thm:hwbound}.

\section{Class numbers of the shifted Pell fields}\label{app:hw-fields}

In Appendices~\ref{app:hw-descent} and~\ref{app:odd-residues},
valuations show that certain principal ideals are \(p\)th powers.
For example, if \((a)=\mathfrak a^p\) and the class number is one,
we may write \(\mathfrak a=(b)\). Then \(a/b^p\) is a unit.
This reduces the search for \(a\) modulo \(p\)th powers to a
calculation with units. The cubic descent in Appendix~\ref{app:odd-three}
also uses class number one to rule out unramified cyclic cubic
extensions \cite[Chapter~V, Example~3.9]{odd-milne-cft}.

\begin{lemma}\label{lem:hw-fields}
Put \(F_0=0\), \(F_1=1\), \(F_{j+2}=XF_{j+1}+F_j\). For
\(3\le m\le23\) put \(g=m-1\), \(n=2g+1\) and
\[
 f(X)=1+F_{2m}(X)
     =1+\sum_{j=0}^{m-1}\binom{n-j}{j}X^{n-2j}.
\]
The polynomial \(f\) is irreducible over \(\mathbb Q\). For a root
\(\theta\), the field \(K=\mathbb Q(\theta)\) has signature
\((1,g)\), ring of integers \(\mathbb Z[\theta]\) and class number one.
\end{lemma}

Pascal's identity gives the displayed formula for \(f\), and the
recurrence gives \(f(2y)=1+W_{2m}(y)\). Since \(f\) has odd degree
and its derivative is positive on the real line, it has exactly one
real root. We verify irreducibility and squarefreeness of
\(d=|\operatorname{disc}f|\) in the calculation below. The identity
\[
 d=|\operatorname{disc}K|\,[\mathcal O_K:\mathbb Z[\theta]]^2
\]
forces the index to be one \cite[p.~38, (8)]{hw-milne-ant}.

\subsection{A bound for the generating prime ideals}

Fix an integer \(B\ge2\). If the classes of the prime ideals of
norm at most \(B\) generate the ordinary ideal class group, it
suffices to prove that these finitely many ideals are principal.

We specialize the criterion of Greni\'e and Molteni
\cite[Theorem~5, (20)]{hw-gm} to the triangular weight in
\cite[(9), (11)]{hw-bdf}. We include the character argument to
specify the contribution from prime ideals of norm greater than \(B\).
Suppose that the prime ideals of norm at most \(B\) generate a
proper subgroup of the class group. The class
group is finite \cite[Theorem~4.4]{hw-milne-ant}. A nontrivial
character of the quotient gives a nontrivial ideal class character
\(\chi\) that is trivial on every prime ideal of norm at most \(B\).
Composing the finite id\`ele valuations with the ideal class map
and taking the trivial character at infinity gives a finite-order
Hecke character, since principal id\`eles give principal ideals
\cite[Chapter~V, (4.1)--(4.2)]{odd-milne-cft}.
By OpenAI's theorem for finite-order Hecke
characters \cite[Corollary~1.2]{hw-erh}, every zero of \(L(s,\chi)\)
in the open critical strip has real part \(1/2\).

We apply the Weil--Poitou explicit formula in the form of Belabas,
Diaz y Diaz and Friedman \cite[(3)--(4)]{hw-bdf}. Following
Greni\'e and Molteni we extend the support of the triangular
weight past \(\log B\) so that prime ideals near the
cutoff still receive positive weight. Take \(L=\log(4B)\) and
\(W(x)=\max(0,L-x)\)
for \(x\ge0\). This weight is continuous, piecewise linear and
compactly supported, and \((W(0)-W(x))/x=\min(1,L/x)\) has bounded
variation. At a zero \(1/2+it\) its transform is
\[
 2\int_0^L (L-x)\cos(tx)\,dx
   =\frac{2(1-\cos(Lt))}{t^2}\ge0,
\]
with value \(L^2\) at \(t=0\). Thus we can discard the nonnegative
sum over the zeros to obtain an upper bound for the prime sum.
There is no pole term because \(\chi\) is nontrivial.
Write \(q=N\mathfrak p\) and let \(\gamma\) denote Euler's constant.
Since \(K\) has one real place, the bound is
\[
\begin{aligned}
 &2\sum_{\mathfrak p}\sum_{j\ge1}
   \frac{\log q}{q^{j/2}}W(j\log q)
              \operatorname{Re}\big(\chi(\mathfrak p)^j\big)\\
 &\quad\le L\big(\log d-n(\gamma+\log(8\pi))-\pi/2\big)\\
 &\qquad+\int_0^\infty\min(x,L)
        \left(\frac{n}{2\sinh(x/2)}+\frac{1}{2\cosh(x/2)}\right)dx .
\end{aligned}
\]
The integral is at most \(n\pi^2/2+4\), as we now verify.
For the first kernel, compare \cite[Corollary~2.2]{hw-bdf}. Replace
\(\min(x,L)\) by \(x\). A geometric series gives
\[
 \int_0^\infty\frac{x}{2\sinh(x/2)}\,dx
 =\sum_{i\ge0}\int_0^\infty x e^{-(i+1/2)x}\,dx
 =\sum_{i\ge0}(i+1/2)^{-2}=\pi^2/2.
\]
The second kernel is bounded by \(e^{-x/2}\).

For the lower bound, every power of \(\mathfrak p\) has character
value one when \(q\le B\), even if its own norm exceeds \(B\).
Put \(\epsilon(q)=1\) for \(q\le B\) and \(-1\) otherwise. Then
\(\operatorname{Re}(\chi(\mathfrak p)^j)\ge\epsilon(q)\) for every
\(j\), since the values outside the chosen set have modulus one.
Comparing the two bounds and using \(\gamma+\log(8\pi)>3.8\),
\(\pi/2>1.57\) and \(\pi^2/2<4.935\) gives
\begin{equation}\label{eq:hw-field-margin}
\begin{aligned}
 M={}&2\sum_{\mathfrak p}\ \sum_{\substack{j\ge1\\q^j<4B}}
 \frac{\epsilon(q)\log q}{\sqrt{q^j}}(L-j\log q)\\
 &+L(3.8n+1.57-\log d)-4.935n-4<0 .
\end{aligned}
\end{equation}
We can now test each bound without knowing \(\chi\). In the table,
\(c\) counts the prime ideals of norm at most \(B\), and \(\mu\)
is a lower bound for \(M/L\) in \eqref{eq:hw-field-margin}.
\[
\setlength{\arraycolsep}{3.5pt}
\begin{array}{r|rrr@{\quad}r|rrr@{\quad}r|rrr}
 m&B&c&\mu &m&B&c&\mu &m&B&c&\mu\\ \hline
   3&  10&  4&5.201 & 10& 200& 43&3.021 & 17& 850&135&1.898\\
   4&  10&  4&3.015 & 11& 150& 43&4.431 & 18&1600&265&1.801\\
   5&  10&  4&1.528 & 12& 400& 83&3.612 & 19&1300&215&1.930\\
   6&  64& 12&5.106 & 13& 320& 70&3.037 & 20&2400&371&3.473\\
   7&  64& 15&5.909 & 14& 500& 89&1.417 & 21&2200&348&2.714\\
   8&  64& 16&4.132 & 15& 700&130&3.459 & 22&3200&438&0.835\\
   9&  96& 26&4.212 & 16& 750&133&3.466 & 23&3500&493&2.263
\end{array}
\]
Every entry in the \(\mu\) columns is positive, contradicting the
strict upper bound. Thus the table proves generation once verified.

\subsection{Reproducing the bound}

For each pair \(m,B\) form \(f\) by the binomial sum in
Lemma~\ref{lem:hw-fields}. In PARI/GP 2.17.4 \cite{pari}, check
irreducibility with \texttt{polisirreducible(f)} and verify that
\(\texttt{polsturm(f)}=1\). Factor
\(d=|\texttt{poldisc(f)}|\) over the integers and check that all
exponents are one, that \texttt{isprime} holds for each distinct
factor, and that their product is \(d\). For the three smallest
indices the absolute discriminants are
\[
 d_3=79\cdot251,\quad d_4=18001271,\quad
 d_5=13\cdot47\cdot53115299.
\]

The same enumeration gives both the prime sum and the list of ideals
to test for principality. Since
\(\mathcal O_K/p\mathcal O_K=\mathbb F_p[X]/(f)\), each distinct
monic irreducible factor \(h\) of \(f\bmod p\) contributes one
prime ideal \((p,h(\theta))\) of norm \(p^{\deg h}\), regardless
of multiplicity \cite[Theorem~3.41]{hw-milne-ant}.
For \(p^2>4B\) only linear factors can contribute,
so \texttt{polrootsmod} suffices. The pseudocode retains in \(S\)
only the pairs \((p,h)\) of norm at most \(B\). Each decimal
constant denotes an exact rational.
\par\medskip\noindent\begin{minipage}{\linewidth}\small
\begin{verbatim}
S = empty set
M = L*(3.8*n + 1.57 - log(d)) - 4.935*n - 4
for each prime p <= 4*B:
    for each distinct monic irreducible factor h of f mod p:
        q = p^degree(h)
        if q <= B: insert (p,h) into S
        sign = 1 if q <= B else -1
        v = q
        j = 1
        while v < 4*B:
            M = M + 2*sign*log(q)*(L-j*log(q))/sqrt(v)
            v = v*q
            j = j+1
check size(S) = c and M/L >= mu
\end{verbatim}
\end{minipage}\par\vskip 6pt plus 26pt minus 2pt

For exact comparisons, scale logarithm arguments by powers of two
into \([1,2]\). For \(u\) in this interval put \(h=(u-1)/(u+1)\)
and use the logarithm series \cite[(4.6.4)]{dlmf} with the geometric tail bound
\[
 0\le \log u-2\sum_{j=0}^{11}\frac{h^{2j+1}}{2j+1}
 \le \frac{2h^{25}}{25(1-h^2)}.
\]
We round logarithm intervals outwards to multiples of \(10^{-10}\).
For \(\sqrt v\) use the interval with endpoints
\(10^{-10}r,10^{-10}(r+1)\) for \(r=\lfloor\sqrt{10^{20}v}\rfloor\).
For each summand, take the lower endpoint of the interval for its
magnitude when the sign is positive and the negative of the upper
endpoint otherwise. Use zero as a lower bound for \(L-j\log q\)
if necessary, and round each signed lower bound down to a multiple
of \(10^{-10}\). For the term involving the discriminant, multiply
the lower bound for \(3.8n+1.57-\log d\) by each endpoint of the
interval for \(L\) and take the smaller product. The resulting lower
bound for \(M\) is positive in every case. Dividing by the upper bound for \(L\)
and rounding down to thousandths gives \(\mu\).
The three inequalities for \(\gamma,\pi\) follow using
\(\gamma>\sum_{i=1}^{1000}1/i-\log(1001)\)
\cite[(5.2.3)]{dlmf} and Machin's identity
\(\pi=16\arctan(1/5)-4\arctan(1/239)\) \cite[(12)]{machin}.
We bound each arctangent by its alternating partial sums through
degrees \(15\) and \(17\) \cite[(4.24.3)]{dlmf}.

\subsection{Verifying principality and finding the units}

For each \((p,h)\in S\) we seek a polynomial \(b\in\mathbb Z[X]\)
such that \(h\) divides \(b\bmod p\) and
\[
  |\operatorname{Res}(f,b)|=p^{\deg h}.
\]
Divisibility gives \((b(\theta))\subseteq\mathfrak p=(p,h(\theta))\).
Since \(f\) is monic, its resultant with \(b\) is the
product of the conjugates of \(b(\theta)\)
\cite[Theorem~2.2]{resultant}. Its absolute value is the norm
of the principal ideal \((b(\theta))\)
\cite[Propositions~4.1(c), 4.2]{hw-milne-ant}.
The second condition therefore says that the
two ideals have the same norm, proving equality.
For example, when \(m=6\) and \(p=5\), the polynomial \(b=X^4+3X^2+1\)
has monic greatest common divisor \(X-1\) with \(f\) modulo five
and \(\operatorname{Res}(f,b)=5\). Thus \(b(\theta)\) generates
the prime ideal \((5,\theta-1)\).

These two polynomial checks suffice to verify a list of proposed
generators. Start with the set \(S\) from the prime sum. For each
candidate remove the matching pair \((p,h)\) only after both checks
pass. If \(S\) is empty at the end, every required prime ideal
has been accounted for.

To find the candidates we used the following procedure in PARI/GP \cite{pari}.
Here \texttt{K} denotes the data returned by \texttt{bnfinit}, and
\texttt{P.f} is the residue degree of the prime ideal \texttt{P}.
The third argument of \texttt{idealprimedec} limits that degree.
The flag \(3\) in \texttt{bnfisprincipal} requests a generator and
allows an increase of precision. As an additional check we compare
the Hermite normal forms of the two ideals.
\par\medskip\noindent\begin{minipage}{\linewidth}\small
\begin{verbatim}
K = bnfinit(f,1)
for each prime p <= B:
    r = largest integer with p^r <= B
    for P in idealprimedec(K,p,r):
        a = bnfisprincipal(K,P,3)[2]
        b = lift(nfbasistoalg(K,a))
        check b has integer coefficients
        check idealhnf(K,P) = idealhnf(K,a)
        h = monic gcd of f and b modulo p
        check (p,h) belongs to S and degree(h) = P.f
        check abs(polresultant(f,b)) = p^(P.f)
        remove (p,h) from S
check S is empty
\end{verbatim}
\end{minipage}\par\vskip 6pt plus 26pt minus 2pt
All \(2\,937\) ideals pass. The polynomial checks and exhaustion of
\(S\) establish principality independently of the class group
reported by \texttt{bnfinit}. This proves Lemma~\ref{lem:hw-fields}.

The descent in Appendix~\ref{app:hw-descent} also requires explicit units.
Since the field degree is odd, multiplying a unit by its norm
adjusts its sign to give norm one. For each of the \(g\) entries
\(v\) of \texttt{K.fu}, use \(\texttt{lift(v*norm(v))}\) to
obtain a polynomial \(b_v\) representing \(vN_{K/\mathbb Q}(v)\).
Check that its coefficients are integers and
\(\operatorname{Res}(f,b_v)=1\). To fix the order of the unit columns in the
Kummer calculations of Appendix~\ref{app:hw-descent}, use the
following polynomials in the displayed order for \(m=3,4\).
\[
\begin{array}{c|l}
m & \text{Polynomials representing the norm-one units}\\ \hline
3 & -X^3-3X,\quad -X\\
4 & X^2+2,\quad X^4+4X^2+2,\quad X^6+5X^4+7X^2-X+3
\end{array}
\]
All \(252\) polynomials across the twenty-one fields pass the
resultant check.

For the square descent it remains to show that the computed
units span the norm-one unit classes modulo squares.
Dirichlet's unit theorem
\cite[Theorem~5.1]{hw-milne-ant} gives unit rank \(g\). The real
embedding implies that the only roots of unity are \(\pm1\), and
\(-1\) has norm \(-1\) since \(n\) is odd. Hence the image of the
norm-one units in \(K^\times/K^{\times2}\) has dimension \(g\)
over \(\mathbb F_2\). Indeed a unit that is a square in \(K\)
is the square of a unit, and its square root can be given norm one
by changing the sign. The independence check in
Appendix~\ref{app:hw-descent} therefore proves that the computed
classes span this image.

\section{Two-adic descent on the shifted Pell curves}\label{app:hw-descent}

For \(3\le m\le23\) put \(g=m-1\), \(n=2g+1\), and
\[
 F_0=0,\qquad F_1=1,\qquad F_{j+2}=XF_{j+1}+F_j,\qquad f=1+F_{2m}.
\]
Write \(C\) for the smooth projective curve with equation \(z^2=f(x)\),
\(J\) for its Jacobian and \(\infty\) for its unique point at infinity.
For \(t\in8\mathbb Z_2\), we have \(f(t)\equiv1\bmod8\). Let \(P_t\)
denote the point with abscissa \(t\) and ordinate congruent to \(1\)
modulo \(4\), and put \(D(t)=[P_t-P_0]\). In particular \(P_0=(0,1)\).
When \(f(t)\) is a rational square and \(t\) is rational, the choice of
sign makes \(P_t\) one of the two rational points above \(t\).

\begin{lemma}\label{lem:hw-divisions}
Suppose \(t\in\mathbb Q\cap8\mathbb Z_2\) and \(f(t)\) is a rational
square.
\begin{enumerate}
\item[(i)] For \(m=4,5\) and for \(7\le m\le23\) we have \(t=0\).
\item[(ii)] Suppose \(m=3\) or \(6\) and \(t\ne0\). Put \(a=v_2(t)\),
\(A_0=P_0-\infty\), and define the degree-zero divisor
\[
 W=\sum_{v_m(\alpha)=0}(\alpha,1)-(\deg v_m)\infty,\qquad
 v_3=X^2+3,\qquad v_6=(X^2+1)(X^2+3).
\]
Set \(\nu=a-1\) for \(m=3\) and \(\nu=a-2\) for \(m=6\). Then
\(D(t)+2^\nu[W]\in2^{\nu+1}J(\mathbb Q)\). In particular, if
\(t\) is integral, then
\begin{align}
 D(t)+(t/2)[W]&\in2^aJ(\mathbb Q) &&(m=3),\label{eq:hw-third-division}\\
 D(t)+(t/4)[W]&\in2^{a-1}J(\mathbb Q) &&(m=6).\label{eq:hw-sixth-division}
\end{align}
If \(m=3\) and \(a=3\), then for some \(b\in\{4,12\}\) we have
\begin{equation}\label{eq:hw-third-sixteen}
 [P_t-\infty]\equiv9[A_0]+b[W]\pmod{16J(\mathbb Q)}.
\end{equation}
\end{enumerate}
\end{lemma}

We use Stoll's method of repeated division and translation by known
classes \cite[Theorem~2.1 and Lemma~2.4]{stoll-selmer}. For \(t\)
close to zero, \(D(t)\) is locally divisible by a high power of two.
Its image modulo doubles is therefore zero, just as at \(t=0\).
To distinguish the two cases, we first divide by a power of two
depending on \(v_2(t)\). The resulting local class has the same
Kummer image for every nonzero \(t\) in the disk. We test whether
this image is compatible with rationality up to local two-torsion,
then translate by a known rational class and test one more half.
Both tests can be made at \(8\). Only \(m=3,4,6\) pass both.
For \(m=4\) we continue at \(8\) and \(16\). For \(m=3,6\) the
translations give the congruences in (ii).

\subsection{The global units and the local two-torsion}

Use the field \(K=\mathbb Q[\theta]\), \(f(\theta)=0\), of
Appendix~\ref{app:hw-fields}. For \(k=\mathbb Q\) or \(\mathbb Q_2\)
put \(K_k=K\otimes_{\mathbb Q}k\). The odd-degree descent map of
Schaefer \cite{schaefer-descent} is described in
\cite[Theorem~2.3 and Propositions~3.2--3.4]{odd-schaefer}.
It gives an injection
\[
 \delta_k:J(k)/2J(k)\hookrightarrow
             K_k^\times/K_k^{\times2}.
\]
We write \(\delta\) when the ground field is clear and use additive
notation for the vector space of square classes. For an effective
affine divisor of degree \(b\) away from the branch points, subtract
\(b\infty\) and write \(U\) for its abscissa polynomial, with
multiplicities. Its image is represented by
\begin{equation}\label{eq:hw-kummer-value}
 (-1)^b U(\theta)/\operatorname{lc}(U),
\end{equation}
where \(\operatorname{lc}\) denotes the leading coefficient.

To verify this normalization, consider the two-torsion. For the
roots \(\theta_i\) of \(f\), the classes of
\(W_i=(\theta_i,0)-\infty\) generate the geometric two-torsion,
with sole relation \(\sum_i[W_i]=0\) from the divisor of \(z\).
Indeed, any further relation would give a nonempty principal subsum
of at most \(g\) terms, after taking the complement if necessary.
A function with only a pole at infinity of order at most \(g\) is a
polynomial in \(x\), hence has even order at every branch point.
This proves independence of any \(2g\) of the classes. The Weil
pairing with them identifies \(J[2]\) with the kernel of the product
on the \(n\) copies of \(\mu_2\) indexed by the roots. The diagonal
splits the product since \(n\) is odd. The resulting inclusion on
first Galois cohomology is therefore injective. For a degree-zero
divisor \(B\), take \(2A-B=\operatorname{div}(h)\) geometrically,
moving the supports away from the \(W_i\).
For the reciprocity formula we may embed a finitely generated
field of definition in \(\mathbb C\), as in Appendix~\ref{app:hw-six}.
Weil reciprocity \cite[Theorem~1.9]{hw-horozov} with
\(x-\theta_i\), of divisor \(2W_i\), gives the square root
\((x-\theta_i)(A)/h(W_i)\) of \((x-\theta_i)(B)\). Its Galois
ratios give the pairings of the Kummer cocycle with the \([W_i]\).
For the component indexed by \(\theta_i\), the affine support need
only avoid \((\theta_i,0)\). At infinity the leading coefficient of
\(x-\theta_i\) in the uniformizer \(x^g/z\) is one. All signs in
the tame symbol formula are positive since the orders of
\(x-\theta_i\) are even. Thus adding \(\operatorname{div}(r)\),
with \(r\in k(C)^\times\), multiplies the evaluation by
\((r(\theta_i,0)/\operatorname{lc}_\infty(r))^2\) in \(k(\theta_i)\)
when both affine supports avoid \((\theta_i,0)\). This proves
\eqref{eq:hw-kummer-value} component by component.

To describe the local two-torsion, we use the doubling formula
\[
 F_{2m}=F_m(F_{m+1}+F_{m-1})=XF_m^2+2F_mF_{m-1}
\]
to obtain \(\bar f=1+XH^2\) and \(\bar f'=H^2\), where a bar
denotes reduction modulo \(2\) and \(H=\overline{F_m}\).
Thus \(\bar f\) is separable and \(K_{\mathbb Q_2}\) is a product
of unramified fields. For a monic factor \(p\) of \(f\) over
\(\mathbb Q_2\) put \(q=f/p\) and
\(T_p=\sum_{p(\theta_i)=0}[W_i]\). Since \(T_p=T_q\), on each
component we can use the complementary support as in
\cite[\S5, p.~18]{stoll-selmer} to obtain
\begin{equation}\label{eq:hw-torsion-value}
 \delta T_p=
 \begin{cases}
  (-1)^{\deg p}p(\theta)&\text{on the factors of }q,\\
  (-1)^{\deg p-1}q(\theta)&\text{on the factors of }p.
 \end{cases}
\end{equation}
Indeed, the second exponent has the parity of \(\deg q\).
The \(T_p\) for the irreducible factors, with any one omitted, form
a basis of \(J(\mathbb Q_2)[2]\). Indeed, of the two complementary
subsets representing a two-torsion class, exactly one has even
cardinality. For a class defined over \(\mathbb Q_2\) this subset
is Galois-stable, hence a union of root sets of irreducible factors.
Write \(\mathcal T\) for the span of the Kummer images of the \(T_p\).

We next show that each global Kummer class has a representative
which is a unit of norm one. Appendix~\ref{app:hw-fields} gives
\(\mathcal O_K=\mathbb Z[\theta]\) and class number one.
The local unit assertion is a case of
\cite[Definition~3.2(i) and Theorem~3.4]{bpt-hyper}.
We include the valuation argument.
Represent a rational class by a rational divisor
\cite[Corollary~4.14]{stollhyperelliptic}. To move its support away
from the branch points and infinity, add a sufficiently large multiple
of a closed point outside this set, choose a section nonzero on the
set by \cite[Tag~0E3A]{hw-regular-ufd}, and subtract the same multiple.
At a prime \(\ell\), each closed point over \(\mathbb Q_\ell\) with
field of definition \(M\) and abscissa \(x\) contributes the norm of
\(x-\theta\) from \(K_M\) to \(K_{\mathbb Q_\ell}\), where
\(K_M=K\otimes_{\mathbb Q}M\). Normalize \(v_M\) to have value group
\(\mathbb Z\). The norm of \(x-\theta\) down to \(M\) is \(f(x)\),
a square. If \(v_M(x)<0\), then \(v_M(f(x))=n v_M(x)\) is even,
so \(v_M(x)\) is even. Factoring out \(x\) leaves a unit everywhere,
and its scalar norm \(N_{M/\mathbb Q_\ell}(x)\) has even valuation.

If \(x\) is integral and \(f(x)\) is a unit, then \(x-\theta\)
is a unit in every component. If \(x\) is integral and \(f(x)\)
has positive valuation, take the unramified subextension \(M_0\)
of \(M/\mathbb Q_\ell\) with residue field generated by \(\bar x\)
\cite[Proposition~7.50]{hw-milne-ant}.
The integral closure over \(M_0\) is still generated by \(\theta\),
since unramified base change of a product of discrete valuation rings
is finite \'etale over that product and hence normal
\cite[Tag~033C]{odd-stacks}. The norm from
\(K_M\) to \(K_{M_0}\) can have positive valuation only at the prime
with \(\theta\equiv\bar x\), since all conjugates over \(M_0\)
have this residue. There is just one such prime, of residue degree one,
as is seen by reducing the power basis modulo \(\ell\).
The norm down to \(M_0\) is \(N_{M/M_0}(f(x))\), a square, so the
valuation at that prime is even. Taking the remaining norm to
\(K_{\mathbb Q_\ell}\) preserves even valuations. Thus the global
ideal is a square. Its square root is principal, and removing the
square of a generator leaves a unit of norm one since the total
norm is a square.

There is one real place and \(g\) complex pairs. As explained in
Appendix~\ref{app:hw-fields}, the norm-one unit classes modulo
squares have dimension \(g\). Use the \(g\) units generated there
and denote their local span by \(\mathcal U\). The binary calculation
below verifies that their images and those of the selected
two-torsion generators are jointly linearly
independent. Thus the units span all global norm-one unit classes and
localization is injective on the global Kummer image.
This lets us pass from a local half to a rational half. If a
rational class has a half over \(\mathbb Q_2\), its local Kummer
image is zero. Injectivity forces its global image to be zero,
so the class has a half over \(\mathbb Q\). We obtain
\begin{equation}\label{eq:hw-local-inject}
 \begin{gathered}
 J(\mathbb Q)\cap 2J(\mathbb Q_2)=2J(\mathbb Q),\qquad
 \mathcal U\cap\mathcal T=0,\\
 \delta\ \text{is injective on }J(\mathbb Q_2)[2].
 \end{gathered}
\end{equation}
The last assertion rules out local points of order four, since
the double of such a point would have trivial Kummer image.
Put \(\mathcal S=\mathcal U+\mathcal T\). This space contains the
local images of rational classes translated by local two-torsion.

\subsection{An additive parametrization and its Kummer image}

An additive map \(E:2\mathbb Z_2^g\to J(\mathbb Q_2)\) will let us
halve \(D(t)\) by halving a vector of integrals. Since \((0,1)\)
can be singular on the given model modulo \(2\), we construct \(E\)
using conjugate smooth points. For the use of the formal logarithm
on smaller disks, compare \cite[\S3, (3.1)--(3.3)]{stoll-selmer}.

Identify the invariant differentials on \(J\) with the
differentials on \(C\) by Abel--Jacobi pullback
\cite[Proposition~2.2]{milne-jacobians}. We use the basis
of \cite[Lemma~6.3]{stollhyperelliptic}, rescaled by a constant,
\[
 \omega_j=x^j\,\frac{dx}{2z},\qquad 0\le j<g.
\]

Put \(d=\max(5,g)\) and let \(\mathcal O\) be the ring of integers
of the unramified extension of \(\mathbb Q_2\) of degree \(d\)
\cite[Example~7.54]{hw-milne-ant}.
Choose a generator \(\xi\) of its residue field over \(\mathbb F_2\)
with \(H(\xi)\bar f(\xi)\ne0\). Such a generator exists since
\[
 2^d>\sum_{b=1}^{\lfloor d/2\rfloor}2^b+3g+1.
\]
The sum bounds the number of elements in proper subfields and
\(3g+1=\deg(H\bar f)\). Let \(\xi_i\) be the \(d\) conjugates
of \(\xi\). Choose conjugate lifts \(z_i\in\mathcal O\) of the
square roots of \(\bar f(\xi_i)\). Since \(\bar f'(\xi_i)\ne0\),
Hensel lifting \cite[Tag~04GM]{odd-stacks} gives integral power series \(x_i(s)\) with
\(x_i(0)\equiv\xi_i\bmod2\) and \(f(x_i(s))=(z_i+s)^2\).
For \(s=(s_i)_{1\le i\le d}\in(2\mathcal O)^d\) and \(0\le j<d\)
define
\[
 \begin{aligned}
 \Phi(s)&=\sum_i[(x_i(s_i),z_i+s_i)-(x_i(0),z_i)],\\
 L_j(s)&=\sum_i\int_0^{s_i}\frac{x_i(v)^j}{f'(x_i(v))}\,dv .
 \end{aligned}
\]
All integrals in this appendix are evaluations of termwise
primitives. To use \(L=(L_j)\) as coordinates, we invert it on
the product of the disks. The matrix \(M\) of its linear
terms reduces to a Vandermonde matrix with nonzero column factors.
The linear coefficient of each integrand is even since
\(x_i'(v)=2(z_i+v)/f'(x_i(v))\). The quadratic coefficients of
the primitives are therefore integral. In degree \(k\ge3\) the
coefficient valuations are at least \(-v_2(k)\). Since
\(k-1-v_2(k)\ge1\) for \(k\ge3\) and tends to infinity, we have
\[
 L(2w)/2=Mw+2R(w)
\]
with \(R\) a vector of restricted integral series, meaning that
their coefficients tend to zero. Iteration of
\(w\mapsto M^{-1}(y-2R(w))\) starting at zero is a contraction
in the Gauss norm on the unit ball of the ring of restricted
series in \(y\) \cite[Proposition~41]{hw-heuer}. It gives an inverse on the whole closed disk.

Only the first \(g\) integrals correspond to invariant differentials.
The extra coordinates allow the same choice of branches in small genera.
For \(v\in(2\mathcal O)^g\) let \(\iota(v)\) append \(d-g\) zeros
to \(v\), and put \(E(v)=\Phi(L^{-1}(\iota(v)))\). Galois conjugation
permutes the branches, so \(E\) takes \(2\mathbb Z_2^g\) into
\(J(\mathbb Q_2)\). Since \(\Phi^*\omega_j=dL_j\) for \(0\le j<g\),
the pullback of \(\omega_j\) under \(E\) is the \(j\)-th coordinate
differential. All invariant differentials therefore pull back to
zero under the map
\(E(v+w)-E(v)-E(w)\). This map is zero near the origin by
differentiating its coordinate series in characteristic zero and
using its value at zero.

We extend the addition law to the whole disk as follows.
Let \(R_0\) be the ring of restricted series over the unramified
field in the variables \(v/2,w/2\). The coordinates used in \(\Phi\)
after substitution lie in \(R_0\) and satisfy the curve equation in
that ring. They give points of \(C(R_0)\), and the algebraic
Abel--Jacobi and group maps give points of \(J(R_0)\).
The equalizer of the two sides of the addition law is closed in
\(\operatorname{Spec}R_0\) since \(J\) is separated
\cite[Tag~01KM]{odd-stacks}. Every series
in its defining ideal vanishes on a neighborhood of the origin,
so all its coefficients vanish. Thus \(E\) is additive throughout
its domain.

We now return to the branch through \(P_0\). For \(0\ne t\in8\mathbb Z_2\)
write \(a=v_2(t)\) and put
\[
 I_j(t)=\int_0^t\frac{x^j}{2\sqrt{f(x)}}\,dx,\qquad
 I(t)=(I_0(t),\ldots,I_{g-1}(t)).
\]
The coefficient of degree \(r\ge1\) in \(1/\sqrt f\) has valuation
at least \(1-2r\). Indeed, expand in \(f-1\) using
\(\binom{-1/2}{i}=(-1)^i\binom{2i}{i}/4^i\), with
\(\binom{2i}{i}\) even for \(i\ge1\).
The integrated term of index \(r\ge1\) has valuation at least
\[
 a(j+r+1)-2r-v_2(j+r+1).
\]
The constant term contributes \(t^{j+1}/(2(j+1))\).
Using \(v_2(b)\le b-1\) and \(a\ge3\) gives
\begin{equation}\label{eq:hw-integral-bounds}
 v_2(I_0(t))=a-1,\qquad v_2(I_j(t))\ge2a-2\quad(j\ge1).
\end{equation}
For \(j=0,r\ge1\) the bound is at least \(a\), so \(t/2\) is the
unique term of lowest valuation in \(I_0(t)\). The bounds
also tend to infinity with \(r\) on the disk \(a\ge3\).
Thus the integrals define restricted series in \(t/8\) with
values in the domain of \(E\). Their differentials and initial
values give \(D(t)=E(I(t))\) near zero, and the same closed
equalizer argument in the variable \(t/8\) gives this identity
throughout the disk.

\medskip
\noindent\textit{The trace calculation.}
By additivity the Kummer image of \(E(2v)\) depends only on
\(v\) modulo two. We compute this dependence one factor at a time.
Let \(Q\) be an irreducible factor of \(\bar f\) and
\(S=\bar f/Q\). On the corresponding unramified component,
a unit \(1+4u\) is a square precisely when the trace of
\(\bar u\) to \(\mathbb F_2\) is zero
\cite[Lemma~1.10(1)]{bpt-ell}. Indeed, a square root
reduces to one, and writing it as \(1+2w\) gives \(w+w^2=u\).
Over the residue field the image of \(w\mapsto w+w^2\) is the
trace-zero subspace by additive Hilbert 90
\cite[Chapter~II, Example~1.20 and Proposition~1.24]{odd-milne-cft},
and the derivative is a unit for lifting.

For \(v\in\mathbb Z_2^g\) the image \(\delta E(2v)\) is represented
on each component by such a unit, with trace
\begin{equation}\label{eq:hw-trace-vector}
 \operatorname{Tr}(\bar u)
 =\sum_{j=0}^{g-1}\bar v_j[X^{2j}](Q'S').
\end{equation}
To verify this, put \(L^{-1}(\iota(2v))=2b\). The linear term of \(L\)
and the equation for \(x_i\) give
\[
 \bar v_j=\sum_i\frac{\xi_i^j\bar b_i}{H(\xi_i)^2},
 \qquad
 \frac{x_i(2b_i)-x_i(0)}4\bmod2
    =\frac{\bar z_i\bar b_i+\bar b_i^2}{H(\xi_i)^2}.
\]
In the second formula the difference is divisible by four since
the difference of the two \(f\)-values is
\(4(z_i b_i+b_i^2)\) and the difference quotient is a unit.
For a root \(\eta\) of \(Q\), formula~\eqref{eq:hw-kummer-value}
applied to the abscissa ratios in \(\Phi\) gives
\[
 \bar u(\eta)=
 \sum_i\frac{\bar z_i\bar b_i+\bar b_i^2}
                 {H(\xi_i)^2(\xi_i-\eta)}.
\]
Our choice of \(\xi\) ensures the denominators are nonzero.
The branches indexed by \(i\) are conjugate, so to take the trace
we may sum this expression over the roots \(\eta\) of \(Q\),
keeping the whole set of branches fixed. The sum replaces
\(1/(\xi_i-\eta)\) by \(Q'(\xi_i)/Q(\xi_i)\).
The sum of the terms involving
\(\bar b_i^2\) belongs to \(\mathbb F_2\) by conjugacy, hence
equals its square root. After taking that root the coefficient
of \(\bar b_i/H(\xi_i)^2\) is
\[
 \bar z_i\,\frac{Q'(\xi_i)}{Q(\xi_i)}
   +H(\xi_i)\sqrt{\frac{Q'(\xi_i)}{Q(\xi_i)}}
 =\sqrt{Q'(\xi_i)S'(\xi_i)}.
\]
Squaring proves the equality using
\(\bar z_i^2=(QS)(\xi_i)\) and \(H^2=Q'S+QS'\).
The polynomial \(Q'S'\) has only even powers and degree at most
\(2g-2\). Expanding its square root and using the first formula
for \(\bar v_j\) proves \eqref{eq:hw-trace-vector}.

\subsection{Two necessary conditions at a single abscissa}

We first choose a local division \(K_8\in J(\mathbb Q_2)\) of
\(D(8)\) to which we can compare the divisions of \(D(t)\).
Write \(Q_0=[P_0-\infty]\) and let \(e_j\) be the coordinate
vectors indexed from zero.

For even \(m\) take \(K_8=E(I(8)/2)\), so \(2K_8=D(8)\).
The argument is \(2e_0\) modulo four by \eqref{eq:hw-integral-bounds}.
For odd \(m\) we want \(4K_8=D(8)\). Direct division of
\(I(8)\) by four would take its first coordinate outside the domain
of \(E\). We use \(Q_0\) to correct this coordinate. Since
\(f'(0)=m\) is a unit, we can solve \(f(x(z))=z^2\) with \(x(\pm1)=0\)
on \(1+2\mathbb Z_2\) and put
\[
 J_j^*=\int_{-1}^{1}\frac{x(z)^j}{f'(x(z))}\,dz.
\]
In the variable \((z+1)/2\) the primitive from \(-1\) has
degree-\(k\) coefficient of valuation at least \(k-v_2(k)\)
for \(k\ge1\). This is positive and tends to infinity. Thus the
same differential and equalizer argument works on a single disk
containing both endpoints. Since \([(0,-1)-\infty]=-Q_0\), it gives
\(2Q_0=E(J^*)\). More precisely,
\[
 J^*\equiv(2/m,4,0,\ldots)\pmod8,\qquad
 I(8)\equiv(12,0,\ldots)\pmod{16}.
\]
For the first congruence, in \(w=z^2-1\) the integral series start
with \(x=w/m+O(w^3)\) and \(1/f'(x)=1/m+O(w^2)\).
The integral of \(w\) from \(-1\) to \(1\) is \(-4/3\).
Substituting \(z=-1+2s\) shows that the integral of \(w^k\)
has valuation at least
\(2k+1-\lfloor\log_2(2k+1)\rfloor\ge3\) for \(k\ge2\).
For the second congruence the first two terms of \(I_0(t)\)
are \(t/2-mt^2/8\), and the remaining terms vanish modulo \(16\)
at \(8\) by the integrated coefficient bounds.

Thus \(I(8)-2J^*\) is divisible by eight, so for odd \(m\) we may take
\[
 K_8=Q_0+E\big((I(8)-2J^*)/4\big).
\]
The argument of \(E\) is \(2(\alpha e_0+e_1)\) modulo four,
where \(\alpha=(3-m)/2\bmod2\). Here \(Q'(0)S'(0)=0\),
since \(Q(0)=S(0)=1\) and \(Q'(0)+S'(0)=1\).
As a result, \eqref{eq:hw-trace-vector} describes \(\delta K_8\)
by one bit per component, together with a known class. For even
\(m\) the bits are \([X^0]Q'S'\). For odd \(m\) the bits are
\([X^2]Q'S'\) and one adds \(\delta Q_0\), represented by
\(-\theta\).

\medskip
\noindent\textit{Reduction of the disk.}
To compare \(I(t)\) and \(2^{a-3}I(8)\), we need only match their
first coordinates, both of valuation \(a-1\).
Let \(\nu=a-2\) for even \(m\) and \(\nu=a-1\) for odd \(m\).
Choose an odd integer \(u\) congruent modulo four to the unit
\(I_0(t)/(2^{a-3} I_0(8))\). Put
\[
 h=\frac{I(t)-u2^{a-3}I(8)}{2^\nu},\qquad
 K(t)=uK_8+E(h).
\]
The numerator in coordinate zero has valuation at least \(a+1\)
by the choice of \(u\). In the other coordinates the bound is
\(\min(2a-2,a-3+4)=a+1\) by
\eqref{eq:hw-integral-bounds}. Thus \(h\) is divisible by eight
in the even case and by four in the odd case. In either case
\(E(h)=2E(h/2)\). Since \(u\) is odd, additivity gives
\[
 2^\nu K(t)=D(t),\qquad \delta K(t)=\delta K_8 .
\]

\medskip
\noindent\textit{The first test.}
Suppose \(D(t)\) is rational. Since it is locally even,
\eqref{eq:hw-local-inject} gives a half in \(J(\mathbb Q)\).
At step \(i\) before the last, the local half \(2^{\nu-i}K(t)\),
\(1\le i<\nu\), is itself even. A rational half differs from it
by local two-torsion, so its Kummer image lies in
\(\mathcal U\cap\mathcal T\). By \eqref{eq:hw-local-inject} the image vanishes,
the two halves coincide and we may divide again over \(\mathbb Q\).
At the last step we must allow for a difference of two-torsion.
Thus induction gives a rational class \(Y\) with
\[
 2^\nu Y=D(t),\qquad Y=K(t)+T\quad\text{over }\mathbb Q_2,
 \qquad T\in J(\mathbb Q_2)[2].
\]
Since \(\delta Y\in\mathcal U\) and \(\delta K(t)=\delta K_8\),
we obtain the first necessary condition
\begin{equation}\label{eq:hw-test-one}
 \delta K_8\in\mathcal S .
\end{equation}

\medskip
\noindent\textit{The second test.}
To divide once more, we need a rational class \(V\) whose image
is the \(\mathcal U\)-component of \(\delta K_8\). We exhibit such
a class below in every case where \eqref{eq:hw-test-one} holds.
For the \(\mathcal T\)-component take the corresponding local
two-torsion class \(T_0\). Then \(K_8+T_0+V\) is even and the
uniqueness in \eqref{eq:hw-local-inject} forces \(T=T_0\).
Choose any \(G\in J(\mathbb Q_2)\) with
\(2G=K_8+T_0+V\). The rational class \(Y+uV\) equals
\(2(uG+E(h/2))\) locally, so it has a rational half. This time
we must account for the image of \(E(h/2)\). For even \(m\) it
vanishes because \(h\) is divisible by eight. For odd \(m\)
the only possible contributions in
\eqref{eq:hw-trace-vector} have \(j\le1\) because
\(v_2(I_j(t))\ge a+2\) for \(j\ge2\), by the integrated bounds.
The term with \(j=0\) vanishes, and the vector with \(j=1\)
represents \(\delta K_8+\delta Q_0\in\mathcal S\).
Thus \(\delta E(h/2)\in\mathcal S\) in both cases. The rational
half differs from \(uG+E(h/2)\) by local two-torsion. Since \(u\)
is odd, we obtain the second necessary condition
\begin{equation}\label{eq:hw-test-two}
 \delta G\in\mathcal S .
\end{equation}

It suffices to compute one representative at each division.
In particular, two quarters of \(D(8)\) differ by two-torsion
since \eqref{eq:hw-local-inject} rules out order four. A
two-torsion shift of \(K_8\) changes \(T_0\) by the same shift.
Negating \(K_8\) replaces \(G\) by \(V-G\) up to two-torsion,
and negating \(V\) replaces \(G\) by \(G-V\). None of these
choices changes either test.

\subsection{Divisor calculations for the two tests}

For the second test we compute \(G\) by halving a translate
of \(K_8\). We always subtract the degree of a divisor times
\(\infty\) before taking its class. The factors of \(f-1\) supply
the rational translates. For each index passing the first test
we use the class \(V\) given by \(v(x)=0,\ z=1\), where
\begin{equation}\label{eq:hw-matching-polynomials}
 v(X)=
 \begin{cases}
  X^2+3 & m=3,\\
  F_m(X)/X & m\ \text{even},\\
  X & m=9,\\
  (F_{m+1}(X)+F_{m-1}(X))/X & m=11,15,23 .
 \end{cases}
\end{equation}
Each polynomial divides \(f-1\) by the doubling formula.
We verify the choice of \(V\) by expressing \(\delta K_8+\delta V\)
in the torsion basis, which also determines \(T_0\).

\medskip
\noindent\textit{An explicit half.}
For a related construction of a half of a difference of two points,
see \cite[Corollary~5.4(2)]{stoll-selmer}.
To halve \(D(8)\) up to sign we seek a function whose finite
zero divisor consists of two points over \(0\) and \(8\) plus
twice another divisor.
For each root \(\theta_i\) take the square root
\(h_i=\sqrt{1-8/\theta_i}\) congruent to one modulo four. This is
possible since \(\theta_i\) is a unit. Put
\[
 P(s)=(s-1)\prod_i(s-h_i),\qquad
 C_0=\frac{8^{g+1}}{\prod_i(1+h_i)}.
\]
The even and odd powers of \(s\) determine polynomials \(a_0,c_0\)
over \(\mathbb Q_2\) by
\begin{equation}\label{eq:hw-half-substitution}
 (1-s^2)^{g+1}\big(a_0(x)-xs\,c_0(x)\big)=C_0P(s),
 \qquad x=\frac8{1-s^2}.
\end{equation}
Indeed, substitute \(s^2=1-8/x\) in each part. Evaluation after
clearing denominators at \(s=1,-1\) shows that the leading
coefficients of \(a_0,c_0\) are equal and that their sum is two,
in degrees \(g+1,g\), respectively. The highest power of \(s\)
and the value at zero give
\[
 a_0(0)=(-1)^{g+1}C_0,\qquad
 a_0(8)=C_0\prod_i h_i=C_0\sqrt{f(8)}.
\]
Here \(\prod_i(1-8/\theta_i)=f(8)/f(0)\) and the product of the
\(h_i\) is one modulo four. At \(s=h_i\) we obtain
\(a_0(\theta_i)=\theta_i h_i c_0(\theta_i)\).
Thus \(f\) divides \(a_0^2-X(X-8)c_0^2\), of degree at most \(n\).
The value at zero yields
\begin{equation}\label{eq:hw-half-norm}
 a_0^2-C_0^2 f=X(X-8)c_0^2 .
\end{equation}
Evaluation at \(-h_i\) in \eqref{eq:hw-half-substitution} gives
\[
 c_0(\theta_i)=\theta_i^g
     \prod_{j\ne i}\frac{h_i+h_j}{1+h_j}\ne0.
\]
Let \(R\) be the class given by \(c_0(x)=0,\ z=a_0(x)/C_0\).
The zeros of \(a_0-C_0z\) consist of twice this finite divisor
and the two points \(P_8\) and \((0,(-1)^{g+1})\), counting
multiplicities. This follows from \eqref{eq:hw-half-norm} since
the second factor \(a_0+C_0z\) is nonzero at those points.
Taking classes gives
\[
 D(8)=-2\big(R+(g\bmod2)Q_0\big).
\]
For even \(m\) we may use the divisor with polynomial \(Xc_0\)
and ordinate \(a_0/C_0\) in place of \(K_8\) up to sign. For
odd \(m\) we divide \(R\) once more by the procedure below.

\medskip
\noindent\textit{A linear system for division by two.}
For the remaining divisions we adapt the calculation of Stoll
\cite[Proposition~5.1 and Remark~5.2]{stoll-selmer}. Our degree bounds
allow us to work directly with the unreduced sum of divisors.

The input consists of a divisor with polynomial \(U\) and ordinate
\(A_*/B_*\), the divisor with polynomial \(v\) and ordinate one,
and \(T_p\) with \(f=pq\). Put \(v=1\) or \(p=1\) to omit a
summand. We require \(U,v\) to be relatively prime to one another
and to \(f\), and \(B_*\) to be invertible modulo \(U\).
We take \(v,p\) monic. The prescribed ordinates satisfy
\(v\mid f-1\) and \(U\mid A_*^2-fB_*^2\), including multiplicities.
The latter divisibility follows initially from \eqref{eq:hw-half-norm}
and thereafter from the factor \(c^2\) in \eqref{eq:hw-next-norm}
at the preceding step. Write
\[
 k=\deg(Uvp),\quad \lambda=\operatorname{lc}(U),\quad
 w=\lambda/2^{v_2(\lambda)},\qquad M=(-1)^k wUv.
\]
The valuation \(v_2(\lambda)\) is even in every application,
so \(w\lambda\) is a square. If the input class is even,
\eqref{eq:hw-kummer-value} and \eqref{eq:hw-torsion-value} imply
that \(Mp\) modulo \(q\) and \(-M/q\) modulo \(p\) are squares.
Choose roots \(r,s\), respectively, omitting the second if \(p=1\).
These roots let us impose linear conditions on the coefficients
of \(A-Bz\) that force its norm to have the required factors.
Solve for \(A,B,c\) subject to
\begin{equation}\label{eq:hw-halving-system}
 \begin{aligned}
 A&\equiv rc\pmod q,&\quad A&\equiv0\pmod p,&\quad
 B&\equiv sc\pmod p,\\
 AB_*&\equiv BA_*\pmod U,& A&\equiv B\pmod v,
 \end{aligned}
\end{equation}
with
\[
 \deg A\le d_A=g+\lfloor k/2\rfloor,\quad
 \deg B\le d_B=\lfloor(k-1)/2\rfloor,\quad \deg c\le g.
\]
There are \(n+k+1\) unknown coefficients and \(n+k\) equations.
The first row controls the norm at the branch points, while the
second fixes the ordinates above the roots of \(U\) and \(v\).
For any solution \(A^2-fB^2-Mpc^2\) is divisible by \(q,U,v\).
It is also divisible by \(p^2\), since \(p\mid A\) and
\(qB^2+Mc^2\equiv0\bmod p\). The combined degree of these
coprime factors is \(n+k\), while the polynomial has degree at
most \(2g+k\). Hence
\begin{equation}\label{eq:hw-next-norm}
 A^2-fB^2=Mpc^2.
\end{equation}
In every computation \(A,B\) are coprime, \(c\) has degree \(g\)
and \(c,f\) are coprime. At a nonbranch abscissa in
\eqref{eq:hw-next-norm}, the zeros of \(A-Bz\) lie on a single
sheet since \(A,B\) have no common root. The congruences select
the prescribed ordinates, and the factor \(c^2\) adds twice the
multiplicity of \(c\), even at a shared abscissa. Each root of
\(p\) contributes one simple zero at its branch point.
Thus the divisor given by \(c(x)=0,\ z=A/B\) represents the
negative of a half of the sum. The output class has Kummer image
\((-1)^g c(\theta)/\operatorname{lc}(c)\).

\subsection{Reproducing the finite calculations}

Both tests use the same binary matrix, formed from the units of
Appendix~\ref{app:hw-fields} and the local two-torsion. In a power basis
we record coefficients in increasing order of degree, starting
with the constant term. Order the irreducible factors of \(\bar f\)
by degree, breaking ties lexicographically on coefficients read
from highest to lowest, with \(0<1\). Lift these monic factors by
Hensel's lemma \cite[Theorem~7.33]{hw-milne-ant} and check their product against \(f\). The lifts
are unique since the factors are pairwise coprime.

\medskip
\noindent\textit{Square classes modulo eight.}
For a component of degree \(d\) with residue polynomial \(Q\),
raise a unit to the odd power \(2^d-1\). This preserves its square
class and gives a unit \(b\equiv1\bmod2\). Take the \(d\) bits
\(b_i=[X^i]((b-1)/2\bmod2)\) in the power basis and put
\[
 w_0=\prod_{i=0}^{d-1}(1+2\theta^i)^{b_i}.
\]
The quotient \(b/w_0\) is one modulo four. Since \(w_0\equiv1\bmod2\),
the reduction of \((b/w_0-1)/4\) is \(c=(b-w_0)/4\bmod2\).
The remaining bit of the square class is the trace of \(c\).
Lagrange interpolation \cite[Theorem~7.15 and p.~516]{shoup}
expresses \(cQ'\bmod Q\) as
\(\sum_{Q(\eta)=0}c(\eta)Q(X)/(X-\eta)\).
Taking the leading degree \(d-1\) coefficient gives
\[
 \operatorname{Tr}(c\bmod Q)=[X^{d-1}](cQ'\bmod Q).
\]
These \(d+1\) bits give linear coordinates on unit square classes.
Indeed the first \(d\) bits add under multiplication. When two
chosen representatives have a common factor \(1+2\theta^i\),
removing both copies from their product removes a square. The
trace adds on the remaining units congruent to one modulo four.

Concatenate the component vectors in factor order, reading the
bits from least to most significant when writing a column as an
integer. Form a matrix from the \(g\) units of
Appendix~\ref{app:hw-fields} and the columns \eqref{eq:hw-torsion-value}
for all but the last factor. For each \(m\) binary elimination gives
rank \(g+l-1\), where \(l\) is the number of factors. Thus all the
columns are independent, proving \eqref{eq:hw-local-inject}.
We also check that \(-\theta\) belongs to the unit span.

For \eqref{eq:hw-test-one}, form a column from the trace bits in
\eqref{eq:hw-trace-vector}, putting zeros in the first \(d\)
entries of each component. For odd \(m\) add the column of
\(-\theta\) as above. If appending the resulting column of
\(\delta K_8\) increases the rank, the index is excluded. As a
check we compute the divisor at eight for every index and verify
that its column differs from the predicted one by an element
of \(\mathcal T\).

\medskip
\noindent\textit{Polynomials at eight.}
Work initially modulo \(2^b\) for \(b=1024\), using \(2n\) extra
digits for \eqref{eq:hw-half-substitution}. In the quotient by
\(f\), solve
\[
 u+2u^2=-1/X,\qquad h=1+4u.
\]
The derivative is odd, so start with \(u=-1/X\bmod2\) and lift by
Newton iteration. Compute \(\prod_i(s-h_i)\) by Newton's identities
\cite[Exercises~16.27--16.28]{shoup} from the power sums
\([X^{n-1}](h^j f'\bmod f)\), \(1\le j\le n\).
The trace formula again follows by interpolation. Dividing by
\(j\) in the \(j\)-th identity costs \(v_2(j)\) digits, at most
\(n-1\) in total. Put \(P_i=[s^i]P(s)\) and \(D_0=P(-1)/2\).
Then \(v_2(D_0)=n\). For \(\epsilon=0,1\), the coefficient of
\(X^{g+1-\epsilon-j}\) in \(a_0,c_0\), respectively, is
\[
 \frac{(-1)^\epsilon(-8)^j}{D_0}
       \sum_{r=j}^{g+1-\epsilon}\binom rj P_{2r+\epsilon},
 \qquad 0\le j\le g+1-\epsilon .
\]
This follows by expanding \eqref{eq:hw-half-substitution}.
Check divisibility of each numerator by \(2^n\) before removing
that factor, and use \(C_0=8^{g+1}/D_0\). The denominator costs
at most \(n+1\) digits including the division by two.
Check \eqref{eq:hw-half-norm}, the two leading coefficients and
\(c_0\equiv X^g\bmod2\). At the abscissae \(b_*=16,32\) used below,
replace \(8\) by \(b_*\) in the substitution and coefficient formulas
and use \(u+2u^2=-b_*/(8X)\).

For odd \(m\) use \eqref{eq:hw-halving-system} first with
\(U=c_0,\ A_*=a_0,\ B_*=C_0,\ v=p=1\).
Write \(j=g/2\). For the square root modulo \(f\), use
\(r=X^j(1+2y)\) with
\[
 y+y^2=(c_0 X^{-g}-1)/4,\qquad y\equiv X^{-1}\pmod2 .
\]
Check the indicated division and the residue solution directly
in the quotient ring before lifting. Here \(A=rc\bmod f\)
with remainder of degree less than \(n\). In the unknown
coefficients of \(c,B\), impose vanishing of the coefficients
of \(A\) above \(g+j\), followed by
\(C_0A-a_0B\equiv0\bmod c_0\).

\medskip
\noindent\textit{Division after translation.}
For each index passing the first test, let \(U,A_*,B_*\) describe
the divisor just obtained, using \(Xc_0,a_0,C_0\) for even \(m\).
Take \(v\) from \eqref{eq:hw-matching-polynomials}. To obtain
the translate that we must halve, express the sum of the Kummer
columns of \(U,v\) in the torsion columns. This determines
\(T_p\) for every index requiring the second test. Replace \(p\)
by its complement if \(\deg p>g\).

For a square root modulo \(p\) or \(q\) in
\eqref{eq:hw-halving-system}, let \(F\) be that modulus reduced
modulo two. For each irreducible factor \(Q\) of \(F\), take
the unique residue root by raising to \(2^{\deg Q-1}\). Multiply
by the inverse of \(F/Q\) modulo \(Q\), take the remainder modulo
\(Q\), then multiply by \(F/Q\), as in the polynomial Chinese
remainder theorem \cite[Theorem~16.18]{shoup}. Lift the coefficients of each
such summand to \(0,1\) before adding them to obtain \(b_0\).
Divide the given unit by \(b_0^2\), check the result is \(1+4z\)
and solve \(y+y^2=z\bmod2\). To specify the choice of solution,
scan the columns \(X^i+X^{2i}\bmod F\) for \(i=0,\ldots,\deg F-1\)
in order. Retain the first independent columns and express the
target in that basis, setting unused
coordinates to zero. Newton lifting gives a root \(b_0(1+2y)\).
Extracting a square root this way costs one digit of absolute
precision, since division by four loses two and multiplication
by two restores one. The two roots in the system use the same
input precision. Before taking them deduct \(v_2(\lambda)\)
digits for the computation of \(w\).

Construct \(r_0\) of degree less than \(n\) with \(r_0=r\bmod q\)
and \(r_0=0\bmod p\). Use
\[
 A=(r_0 c\bmod f)+f B_1,\qquad AB_*-BA_*=U B_2.
\]
The auxiliary polynomial \(B_2\) avoids division by \(U\) when
it is nonmonic. Order the unknowns by \(c,B_1,B,B_2\), with
respective degree bounds
\[
 g,\qquad d_A-n,\qquad d_B,\qquad
 \max(d_A+\deg B_*,d_B+\deg A_*)-\deg U .
\]
A negative bound omits that polynomial. Use as rows the coefficients
of \(A\) above \(d_A\), the remainders of \(B-sc\) modulo \(p\)
and \(A-B\) modulo \(v\), and the coefficients of
\(AB_*-BA_*-UB_2\), in this order.

\medskip
\noindent\textit{Precision and final checks.}
Both systems have one more column than rows. At each step choose
an entry of least valuation in the remaining submatrix, taking the first
in row order and then column order in a tie. Divide the submatrix
by this power of two and subtract its exponent from the precision.
Move the chosen entry to the first position of the submatrix by
row and column swaps, normalize the pivot by its unit inverse and
eliminate the entries below it. Each row gives a unit pivot after
the stated divisions. Set the last free coordinate to one and
back-substitute, undoing the column permutation. These operations
also prove full row rank over \(\mathbb Q_2\). The exact kernel
vector with that normalization reduces to the computed vector
because every inversion after removing the common powers of two
is an inversion of a unit.

Check \eqref{eq:hw-halving-system}, \eqref{eq:hw-next-norm} and
the degree bounds at the entire retained precision. For a required
coprimality check, lift the coefficients to integers, verify the
degrees and require the resultant to be nonzero modulo the retained
power of two. Check in particular \(U,v\) against each other and
against \(f\), and check \(A,B\) against each other and \(c\)
against \(f\) at each output. The norm equations and coprimality
then also give the required invertibility of each ordinate
denominator. For each component subtract the valuation of
\(\operatorname{lc}(c)\) from that of \(c(\theta)\). The latter
is the minimum valuation of the coefficients of the remainder
at the lifted factor. Check that the difference is even and that
both valuations leave at least three digits. Strip the two powers
of two and take the signed ratio of the unit parts modulo eight
as in \eqref{eq:hw-kummer-value}. After division of the translate
this gives the column of \(\delta G\). The second test excludes
the index if appending this column increases the rank.

We used Python~3.11.16 with python-flint~0.8.0 and SymPy~1.14.0
\cite{flint,sympy}. Repeating the calculation with \(2048\) initial
digits gave the same divisor coefficients throughout the precision
retained in the first run. The smallest remaining precision in the
second test was \(931\) binary digits. The first test excludes six
indices and the second excludes twelve more.
\begin{center}
\begin{tabular}{cl}
\hline
Outcome & Indices \(m\)\\ \hline
\eqref{eq:hw-test-one} fails & \(5,7,13,17,19,21\)\\
\eqref{eq:hw-test-two} fails & \(8,9,10,11,12,14,15,16,18,20,22,23\)\\
Both tests pass & \(3,4,6\)\\ \hline
\end{tabular}
\end{center}

\subsection{Two representative points for the fourth index}\label{sub:hw-four}

For \(m=4\) we need four successive divisions after translation.
To keep track of the resulting Kummer image we work modulo \(32\)
and use two abscissae to match the first two coordinates of the
integral vector. Put \(a=v_2(t)\ge3\), \(w(t)=I(t)/2^{a-2}\), and
\(K(t)=E(w(t))\), as in the even case above.
The integrated coefficient bounds used in
\eqref{eq:hw-integral-bounds} give
\[
 v_2(I_0(t))=a-1,\qquad v_2(I_1(t))=2a-2,\qquad
 v_2(I_2(t))\ge3a-1.
\]
Indeed the term \(t^2/4\) in \(I_1\) has strictly smaller valuation
than every later term since \(v_2(r+2)\le r+1\) for \(r\ge1\).
For \(I_2\) use \(v_2(r+3)\le r+1\) for \(r\ge1\).
Thus the first two coordinates of \(w(t)\) belong to
\(2\mathbb Z_2\times8\mathbb Z_2\), and the third belongs to
\(64\mathbb Z_2\). After dividing the first two coordinates by
\(2,8\), respectively, the vectors at \(8,16\) reduce to
\((1,1),(1,0)\) modulo two. The scaled pairs form a basis of
\(\mathbb Z_2^2\), so we can choose integers \(r,s\) to match the
scaled coordinates of \(w(t)\) modulo 32. Its scaled first coordinate
is odd. Thus
\[
 K(t)\equiv rK(8)+sK(16)\pmod{32J(\mathbb Q_2)},\qquad r+s\ \text{odd}.
\]
Indeed the unscaled difference lies in \(64\mathbb Z_2^3\), and
additivity of \(E\) on \(2\mathbb Z_2^3\) makes its image divisible
by \(32\).

To compute representatives of \(K(8)\) and \(K(16)\), we need
a half of \(D(8)\) and a quarter of \(D(16)\). For \(j=8,16\)
start with the half of \(D(j)\) up to sign, using
\eqref{eq:hw-half-substitution} with \(8\) replaced by \(j\) and
\(h_i=\sqrt{1-j/\theta_i}\equiv1\bmod4\). Thus the equation for
the root \(1+4u\) is \(u+2u^2=-j/(8X)\) modulo \(f\).
For \(j=16\) the column of the initial half
is zero. Divide once by \eqref{eq:hw-halving-system} with \(v=p=1\),
changing the sign of the computed square root only on the linear
factor of \(f\). The resulting starting classes \(B_1\) at \(8,16\)
agree with \(K(j)\) up to sign and two-torsion, since there is no
local point of order four.

Put \(V=X^2+2\), \(M=f-1\). At each of four steps use the indicated
polynomial \(v_i\) to define the rational class \(V_i\) with
ordinate one. Choose the unique two-torsion class \(T_i\) making
\(B_i+V_i+T_i\) even and compute \(2B_{i+1}=-(B_i+V_i+T_i)\)
as above.
The units \(X^2+2,\ X^4+4X^2+2,\ X^6+5X^4+7X^2-X+3\) and the
two torsion generators give columns \(253,335,486,439,360\).
Starting with 1024 binary digits, the calculation gives
\[
\begin{array}{c|c|c|c}
 j &(v_1,v_2,v_3,v_4)&(\delta B_1,\ldots,\delta B_5)&
 \text{final precision}\\ \hline
 8 &(V,X,M/X,X)&(34,218,365,5,519)&991\\
 16&(M/V,X,V,X)&(34,365,405,218,919)&961
\end{array}.
\]
The abscissa polynomials of the computed halves \(B_i\) and the
rational translates \(V_i\) all have odd resultant with \(f\).
The two-torsion terms \(T_i\) use \eqref{eq:hw-torsion-value}. Repeating
at 2048 digits gives the same coefficients to the stated precisions.
We need a single obstruction that works for every allowed pair
\(r,s\). The bit of weight \(512\) vanishes on all five generators
of \(\mathcal S\) and is one in both final columns.

Expanding the four divisions, we collect the rational translates
in \(R_j\). All torsion terms except the first disappear under
doubling. We obtain
\[
 K(j)=R_j+T_j^*+16H_j,\qquad
 R_j\in J(\mathbb Q),\quad T_j^*\in J(\mathbb Q_2)[2],
 \quad\delta H_j\notin\mathcal S,
\]
where \(H_j=\pm B_5\). If \(D(t)=2^{a-2}K(t)\) were rational,
the division argument using \eqref{eq:hw-local-inject} would make
\(K(t)\) rational up to two-torsion. Substituting in the congruence
modulo \(32\) and subtracting \(rR_8+sR_{16}\), we find that
\(16(rH_8+sH_{16}+2Z)\) would be rational up to two-torsion for
some \(Z\in J(\mathbb Q_2)\). Since this multiple is even, its
torsion discrepancy vanishes by \eqref{eq:hw-local-inject}.
Four further rational divisions would give
\(\delta(rH_8+sH_{16})\in\mathcal S\), contradicting the bit of
weight \(512\) because \(r+s\) is odd.

\subsection{The two remaining indices}

\begin{proof}[Conclusion of the proof of Lemma~\ref{lem:hw-divisions}]
The first two tests and Section~\ref{sub:hw-four} prove (i).
For \(m=3,6\) the second test uses \(v_m\) from the statement,
so \(V=[W]\). The rational class \(Y\) satisfies \(D(t)=2^\nu Y\),
and \(Y+u[W]\) has a rational half for some odd integer \(u\).
Multiplication by \(2^\nu\) gives the asserted divisibility because
we may change \(2^\nu u\) by any multiple of \(2^{\nu+1}\).
For integral \(t\), the coefficient \(t/2\) at \(m=3\) or \(t/4\)
at \(m=6\) is an odd multiple of \(2^\nu\).

To obtain the stronger congruence \eqref{eq:hw-third-sixteen}
we determine the class of a rational half of \(Y+u[W]\) modulo
two. Suppose \(m=3\) and \(a=3\), so \(\nu=2\). Here \(\delta Q_0=59\),
\(\delta[W]=38\), and the single torsion column is \(89\).
For the computed representative of \(G\) in
\eqref{eq:hw-test-two} the column is \(68\), the binary sum of
\(59,38,89\). Changing the signs or the choice of half can only
add \(\delta[W]\) or a torsion column, as shown above.

To use this column for an arbitrary \(t\) with \(v_2(t)=3\),
we check that the correction \(E(h/2)\) has trivial Kummer image.
The integrated coefficient bounds give
\[
 I_1(t)\equiv t^2/4\equiv16\pmod{32}.
\]
Indeed the terms with \(r\ge1\) have valuation at least
\(3(r+2)-2r-v_2(r+2)\ge5\).
Hence \(h_1=(I_1(t)-uI_1(8))/4\) is divisible by eight.
The \(j=0\) term of \eqref{eq:hw-trace-vector} vanishes for odd
\(m\), so \(\delta E(h/2)=0\). A rational half \(Z\) of
\(Y+u[W]\) thus has the image of \(Q_0\) or \(Q_0+[W]\)
up to local two-torsion. All three global images belong to
\(\mathcal U\), so the torsion discrepancy vanishes by
\eqref{eq:hw-local-inject}. Global injectivity modulo two gives
\(Z\equiv Q_0+c[W]\bmod 2J(\mathbb Q)\) for \(c=0\) or \(1\).
Since \(Q_0=[A_0]\), we conclude that
\[
 [P_t-\infty]=Q_0+4Y=Q_0+8Z-4u[W]
 \equiv9[A_0]+(8c-4u)[W]\pmod{16J(\mathbb Q)}.
\]
The coefficient \(8c-4u\) is \(4\) or \(12\) modulo sixteen.
\end{proof}

\section{Using integrality at the third and sixth indices}\label{app:hw-six}

After the two tests and the extra divisions at index four in
Appendix~\ref{app:hw-descent}, only indices three and six remain.
Here we use the integrality of the abscissa. It ensures that the
point reduces away from infinity at every odd prime.

We will evaluate a rational function so that the unknown abscissa
disappears from the odd prime valuations modulo a power of two.
Those valuations determine a congruence for the two-adic logarithm
of the value. Computing the same logarithm directly at two will
contradict that congruence.

\begin{lemma}\label{lem:hw-six}
Let \(m=3\) or \(6\) and put \(f=1+F_{2m}\). If \(t,z\in\mathbb Z\),
\(8\mid t\) and \(z^2=f(t)\), then \((t,z)=(0,\pm1)\).
\end{lemma}

Keep the notation \(C,J,P_r=(r,z_r)\) of Appendix~\ref{app:hw-descent}.
Suppose \(t\ne0\) and put \(a=v_2(t)\ge3\).
We choose the sign so that \(z_t\equiv1\pmod4\). Define
\[
 P=P_t-\infty,\qquad A_0=P_0-\infty,\qquad
 A_j=\sum_{\xi^2=-j}(\xi,1)-2\infty\quad(j=1,3).
\]
Both quadratics divide \(f-1\). We use the same letters for divisors
and their classes. We choose \(W,\alpha,N\) to write the two
conclusions of Lemma~\ref{lem:hw-divisions}(ii) in a common form
\[
 \begin{array}{c|ccc}
 m&W&\alpha&N\\ \hline
 3&A_3&-t/2&2^a\\
 6&A_1+A_3&-t/4&2^{a-1}
 \end{array}
 \qquad Q=A_0+\alpha W,\qquad [P-Q]\in N J(\mathbb Q).
\]

The exponent of two in \(N\) increases with \(a\). For the smallest
values of \(a\) we will exclude a few possible residue classes of
\([P]\) by reduction at odd primes. At \(m=3\) and \(a=3\) we use
the stronger congruence modulo sixteen in \eqref{eq:hw-third-sixteen}.
This leaves \(32\mid t\) at \(m=3\) and \(16\mid t\) at \(m=6\).
These divisibilities let us carry out one local calculation for
all the remaining \(t\) on each curve.

\subsection{Finite reductions at indices three and six}\label{sub:hw-thirteen}

We use the Mordell--Weil sieve at primes of good reduction
\cite[\S2, p.~4]{bruin-stoll}. Bugeaud et al.\ \cite[\S\S10--11]{bmsst}
combine this sieve with a height bound for integral points.
Here the preceding divisions give the congruences to test.
For \(m=3\) we treat \(a=3,4\), and for \(m=6\) we treat \(a=3\).
A useful prime is one at which we can distinguish the required
class from the reductions of all affine points. Since the modulus
is a power of two, multiplying by the odd part of the order of the
reduced Jacobian preserves the information we need.

Use \(C_1=A_0,C_2=W\) for \(m=3\) and
\(C_1=W,C_2=A_1\) for \(m=6\).
We exclude \(P\equiv rA_0+sW\bmod eJ(\mathbb Q)\) for the pairs
\((r,s)\) in the table. In each row \(\gcd(f,f')=1\bmod p\), so the curve has good reduction. Write
\(n_p=\#J(\mathbb F_p)\) and let \(h\) be its odd part. In each row
\(G=\langle hC_1,hC_2\rangle\) is killed by \(e\) and has order \(n_p/h\),
so \(hJ(\mathbb F_p)=G\). Reduction of the congruence would give
\(hP=h(rA_0+sW)\) by \cite[Lemma~4.20]{stollhyperelliptic}.
The integral point \(P_t\) reduces to an affine point, but none of
the indicated targets belongs to the set \(I\) of classes
\(h[(c,d)-\infty]\) obtained from affine points.
\[
\begin{array}{c|r|r|r|r|r|r|l}
 m&p&e&n_p&h&\#G&\#I&(r,s)\\ \hline
 3&17&16&400&25&16&11&(9,12),\ (1,8)\\
 3&71&16&5056&79&64&40&(9,4)\\
 6&13&4&612752&38297&16&8&(1,2)
\end{array}
\]
For \(m=3\) the two possibilities for \(a=3\) in
\eqref{eq:hw-third-sixteen} give \((9,4)\) and \((9,12)\).
At \(a=4\), \(-t/2\equiv8\pmod{16}\) gives \((1,8)\).
For \(m=6\) and \(a=3\), \(-t/4\equiv2\pmod4\) gives \((1,2)\).
It remains to verify the finite calculations in the table.

For the curve \(C_m\colon z^2=f(X)\), the values of
\(\#C_m(\mathbb F_{p^j})-1-p^j\), \(1\le j\le g=m-1\), are
\((5,15)\), \((0,28)\), and \((6,18,-90,-34,-914)\), respectively.
Write \(S_j\) for these differences and \(P(T)=\sum a_jT^j\)
for the zeta numerator, normalized by \(a_0=1\). Equating coefficients
in its logarithmic derivative gives \(j a_j=\sum_{i=1}^j S_i a_{j-i}\)
for \(1\le j\le g\). The functional equation gives
\(a_{2g-j}=p^{g-j}a_j\) for \(0\le j<g\)
\cite[p.~1]{suth-zeta}. Then \(n_p=P(1)\)
\cite[slide~14, PDF p.~24]{kedlayazeta}. For each row apply
the following operations in Mumford coordinates using Cantor's
algorithm \cite{cantor} as described in
\cite[Theorem~4.18]{stollhyperelliptic}.
\begin{verbatim}
Check that e(hC1) = e(hC2) = 0.
G = { i(hC1) + j(hC2) : 0 <= i,j < e }
I = { h[X-c,d] : c,d in F_p and d^2 = f(c) }
Check that #G = n_p/h and that h(rA_0+sW) is outside I
for every pair (r,s) in the row.
\end{verbatim}

\subsection{The congruence forced by an integral point}\label{sub:hw-height}

We can now assume \(32\mid t\) for \(m=3\) and \(16\mid t\) for
\(m=6\). Put \(g=m-1\). The divisibility of \([P-Q]\) gives a
rational function whose divisor is \(P-Q\) up to a multiple of \(N\).
To use it we must choose a divisor on which to evaluate it. At each
odd prime the valuation will be given modulo \(N\) by a symmetric
bilinear pairing. We therefore evaluate on
\[
 E=P+Q.
\]
Pairing the difference with the sum cancels the two mixed terms.
The term involving \(P\) alone vanishes because an integral point
stays away from infinity on reduction. Only the known divisors in
\(Q\) remain.

The price of this cancellation is that the two divisors share
points. At a zero or pole we use the leading coefficient in a
local parameter. We use the tangent-vector normalization of
Balakrishnan and Besser \cite[\S2, before Definition~2.3]{bb-tangent}.
At each finite geometric point \(R\) take a local parameter \(s_R\)
whose differential at \(R\) is \(dx/(2z)\). Equivalently,
\[
 (2z\partial_x+f'(x)\partial_z)s_R\big|_R=1.
\]
At a branch point one reads \(dx/(2z)\) as \(dz/f'(x)\).
At infinity take \(s_\infty=x^g/z\). For a nonzero rational function
\(h\) and a divisor \(H=\sum_R n_R R\), define
\[
 h[R]=\left(hs_R^{-\operatorname{ord}_R h}\right)(R),
 \qquad h(H)=\prod_R h[R]^{n_R}.
\]
Only the first-order term of each parameter matters. These evaluations
are multiplicative in the function and in the divisor, and they respect
Galois conjugation.

Write \(\ell\) for the usual \(2\)-adic logarithm on \(1+4\mathbf Z_2\),
extended to \(\mathbf Q_2^\times\) by \(\ell(2)=\ell(-1)=0\).
In particular, \(\ell(\mathbf Q_2^\times)\subseteq4\mathbf Z_2\)
\cite[Theorems~8.5 and~8.7]{conrad-series}.

The logarithm ignores the sign and the power of two in a rational
number. Its value modulo \(4N\) is therefore determined by the odd
prime valuations modulo \(N\). We shall first exploit this for a
division defined over \(\mathbf Q\). We will need the conclusion
for any division defined over \(\mathbf Q_2\), since that is where
we can construct the function explicitly.

\begin{lemma}\label{lem:hw-height}
For every degree-zero divisor \(D\) over \(\mathbf Q_2\) and every
\(h\in\mathbf Q_2(C)^\times\) with
\(\operatorname{div}h=P-Q-ND\), we have
\begin{equation}\label{eq:hw-height}
 \ell(h(E))\equiv0\pmod{4N}.
\end{equation}
\end{lemma}

\begin{proof}
Put \(U=P-Q\).
By Lemma~\ref{lem:hw-divisions}, \([U]\in NJ(\mathbf Q)\).
Since \(\infty\) is rational, we can represent a rational point of
the Jacobian by a rational divisor
\cite[Corollary~4.14]{stollhyperelliptic}. Thus there are a degree-zero
divisor \(D'\) over \(\mathbf Q\) and a function \(h'\in\mathbf Q(C)^\times\)
such that
\[
 \operatorname{div}h'=U-ND'.
\]
Indeed, a function with this divisor becomes Galois invariant upon
normalizing its leading coefficient at infinity to one.

\smallskip
\noindent\emph{Smoothness at the points of evaluation.}
The local pairing will measure how closely two points approach
each other in a smooth coordinate. Even at a prime of bad reduction
we need such coordinates only at the points in \(P\) and \(Q\).
Fix an odd prime \(p\). Over \(\mathbf Z_p\) use the affine equation
\(z^2=f(x)\) together with the chart
\[
 r=1/x,\qquad s=z/x^{g+1},\qquad s^2=r^{2g+2}f(1/r).
\]
The special fiber is geometrically integral, since the monic polynomial
\(f\) has odd degree and so cannot be a square in
\(\overline{\mathbf F}_p(x)\). The second chart adds a single smooth
point \(r=s=0\), where \(s_\infty=r/s\) is \(s\) times a unit.
The finite points of \(A_0,A_1,A_3\) have ordinate one and therefore
reduce to smooth points.

The integrality of \(P_t\) also forces its reduction to be smooth.
Indeed, the discriminant of \(f\) is squarefree in both cases by
Lemma~\ref{lem:hw-fields} and its computation.
A singular reduction would give \(p\mid z_t\) and \(p\mid f'(t)\).
Since \(p^2\mid f(t)\), replacing the constant term of \(f(t+X)\)
by zero would preserve its discriminant modulo \(p^2\).
The resulting polynomial \(Xq(X)\) has discriminant
\(q(0)^2\operatorname{disc}q\), where \(q(0)=f'(t)\). This would give
\(p^2\mid\operatorname{disc}f\), a contradiction.

\smallskip
\noindent\emph{The valuation at an odd prime.}
Work in a finite extension of \(\mathbf Q_p\) splitting the supports
of \(P\) and \(Q\), with valuation ring \(\mathcal O\) and
\(v_p(p)=1\). For distinct points \(R,S\) in these supports with the
same reduction, put
\[
 i_p(R,S)=v_p(w(R)-w(S)),
\]
where \(w\) is a smooth coordinate at their reduction. At a finite
point take \(w=x\) if \(2z\) is a unit and \(w=z\) otherwise, since
then \(f'(x)\) is a unit. At infinity take \(w=s_\infty\).
In these coordinates the completed local ring after base change is
\(\mathcal O[[w-w(S)]]\), by solving the equation for the other
coordinate using its unit derivative. A change of smooth coordinate
multiplies the difference by a unit. If the reductions differ, put
\(i_p(R,S)=0\). Put \(i_p(R,R)=0\) as well, since the leading
coefficient of \(w-w(R)\) in our parameter at \(R\) is a unit.
For the analogous calculation of self-intersections, compare
\cite[proof of Proposition~3.3 and Lemma~3.4]{bbm}.
Extend \(i_p\) bilinearly to divisors on these supports.

We claim that
\[
 v_p(h'(E))\equiv i_p(U,E)\pmod N.
\]
Divide \(h'\) by the power of \(p\) given by its order along the
unique special fiber. This leaves \(h'(E)\) unchanged because
\(\deg E=0\). At each closed point to which a point of \(E\) reduces,
the original local ring over \(\mathbf Z_p\) is regular and hence
factorial \cite[Tag~0AG0]{hw-regular-ufd}. Choose local equations
\(u,d\) there for the horizontal closures of \(U,D'\), respectively.
The quotient \(h'/(ud^{-N})\) is a unit, since we have removed the
vertical part of the divisor of \(h'\).

In the completed ring after splitting, the local equation \(u\)
at the reduction of \(R\) is a unit times
\[
 \prod_{S\,:\,\overline S=\overline R}
 (w-w(S))^{\operatorname{ord}_S U}.
\]
Indeed, the factors are equations for the individual sections.
Base change introduces no vertical component, since the special fiber
is geometrically integral and \(u\) is a unit at its generic point.
Taking the leading coefficient at \(R\) now gives
\(v_p(u[R])=i_p(U,R)\), including when \(R\) occurs in \(U\).
For \(d\), take the product of the leading coefficients over each
\(\mathbf Q_p\)-orbit in \(E\). This product is a norm to
\(\mathbf Q_p\), since we chose \(d\) over the original local ring.
Its valuation is an integer even if the points lie in a ramified
extension or occur in \(D'\). Thus \(d^{-N}\) contributes a multiple
of \(N\) to the valuation, proving the claim.

Symmetry gives
\[
 i_p(U,E)=i_p(P,P)-i_p(Q,Q).
\]
The first term vanishes because \(P_t\) and \(\infty\) have distinct
reductions. For \(j=1,3\) the two roots of \(x^2+j\) differ by
\(2\sqrt{-j}\). Counting both orders of the pair gives
\(i_p(A_j,A_j)=v_p(4j)\), while the product of the two roots gives
\(i_p(A_0,A_j)=v_p(j)\). The resultant of \(x^2+1\) and \(x^2+3\)
is \(4\), so \(i_p(A_1,A_3)=v_p(4)=0\). Consequently
\[
 v_p(h'(E))\equiv-(\alpha^2+2\alpha)v_p(3)\pmod N.
\]
This holds at every odd prime. Factoring the rational number
\(h'(E)3^{\alpha^2+2\alpha}\) therefore writes it as an \(N\)th power
times a sign and a power of two. Taking logarithms gives
\[
 \ell(h'(E))+(\alpha^2+2\alpha)\ell(3)\equiv0\pmod{4N}.
\]
Since \(v_2(\alpha)=v_2(N)-1\ge2\) and \(v_2(\alpha+2)=1\), we have
\(N\mid\alpha^2+2\alpha\). Hence \(\ell(h'(E))\equiv0\pmod{4N}\).

\smallskip
\noindent\emph{Independence of the local division.}
We can compute \(h\) locally, but the divisor \(D\) used for that
calculation might differ from \(D'\) by a torsion class. We show
that this ambiguity contributes zero to the logarithm modulo \(4N\).
The class \([D-D']\) in \(J(\mathbf Q_2)\) is killed by \(N\).
By \eqref{eq:hw-local-inject}, the local Kummer map is injective
on \(J(\mathbf Q_2)[2]\) for both indices. Thus a point of order four
cannot exist, since its double would be a nonzero point of order two
with trivial Kummer image. As \(N\) is a power of two, this proves
\(2[D-D']=0\). Choose \(b\in\mathbf Q_2(C)^\times\) such that
\[
 \operatorname{div}b=2(D-D'),\qquad h/h'=c\,b^{-N/2}
 \quad(c\in\mathbf Q_2^\times).
\]
The exponent \(N/2\) makes divisibility of \(\ell(b(E))\) by
\(4\) insufficient. We need divisibility by \(8\), which will follow
if \(b(E)\) is a square. Here the same choice of \(E\) helps again.
Using \(E=2Q+\operatorname{div}h'+ND'\), we obtain
\[
 \begin{aligned}
 b(E)&=b(Q)^2 b(D')^N b(\operatorname{div}h')\\
     &=b(Q)^2 b(D')^N h'(D-D')^2.
 \end{aligned}
\]
The second equality follows from Weil reciprocity in tame-symbol form
\cite[Theorem~1.9]{hw-horozov}. This formula uses the leading
coefficients even at common zeros or poles. At each point \(R\) its
sign is \((-1)^{\operatorname{ord}_R b\,\operatorname{ord}_R h'}=1\)
because \(\operatorname{ord}_R b\) is even. The complex form of the
identity applies here by embedding a finitely generated field of
definition of the functions and their divisor supports into
\(\mathbf C\).

All the evaluations on the right lie in \(\mathbf Q_2^\times\).
Thus \(b(E)\) is a square and \(\ell(b(E))\in8\mathbf Z_2\).
Since \(\deg E=0\), the constant \(c\) cancels, giving
\[
 \ell(h(E))=\ell(h'(E))-\tfrac{N}{2}\ell(b(E))
 \equiv0\pmod{4N}.
\]
This proves \eqref{eq:hw-height}.
\end{proof}

\subsection{The auxiliary function at the third index}\label{sub:hw-fixed-three}

We next compute the logarithm at two. The modulus \(4N\) grows
with \(v_2(t)\), so a fixed precision calculation at arbitrary
\(t\) would not suffice. Instead, choose the smallest positive
abscissa \(b\) still allowed by the divisibility of \(t\), and
construct a function \(h_b\) at that one abscissa. The point \(P_b\)
exists over \(\mathbb Q_2\) by the choice of branch in
Appendix~\ref{app:hw-descent}. We do not need \(P_b\) to be rational.
For \(t=bk\), raising \(h_b\) to the power \(k\) multiplies its
logarithm by \(k\), providing exactly the extra precision required
by the increase in \(N\). Section~\ref{sub:hw-gluing} will correct
the divisor of this power to put its zero at \(P_t\).

The local parameter determines which term will give the contradiction.
At \(m=3\) the contribution from the change of parameter vanishes
modulo \(4N\), leaving the logarithm of the remaining factor.
At \(m=6\) this logarithm vanishes and the change of parameter
contributes the logarithm of \(z_t\). In both cases the term at
\(W\) has a multiplier divisible by \(N/2\), so we only need its
logarithm modulo eight.

For \(m=3\) take \(b=32\), \(T=z-1\), \(\tau_r=z_r-1\) and
\(L_r=P_r-P_0\). We construct \(h_{32}\) over \(\mathbb Q_2\) with
\[
 \operatorname{div}h_{32}=L_{32}+16W+32D_0,\qquad
 h_{32}[\infty]=1,\qquad \ell(h_{32}(W))\equiv0\pmod8 ,
\]
where \(D_0\) has degree zero. On the branch through \(P_0\) we need
\begin{equation}\label{eq:hw-local-three}
 h_{32}=\frac{T-\tau_{32}}{T}\,g_{32}(T),\qquad
 2^{-32}g_{32}(16S)\equiv33\pmod{128}
\end{equation}
as a series in \(S\). The quotient \((T-\tau_{32})/T\) records
the zero at \(P_{32}\) and the pole at \(P_0\). After translation
we will need the remaining factor at both \(P_t\) and \(P_0\).
The residue \(33\) in \eqref{eq:hw-local-three} matters because
\(2\ell(33)\) is nonzero modulo \(4\cdot32\).

Start with the half in \eqref{eq:hw-half-substitution}, replacing
\(8\) by \(32\) throughout. Denote the resulting \(a_0,C_0,c_0\)
by \(a_1,b_1,c_1\) and put \(H_1=a_1-zb_1\). Let \(R_1\) denote
the degree-zero divisor with finite part \(c_1=0,\ z=a_1/b_1\).
Since \(g=2\), we have
\(\operatorname{div}(H_1/x)=L_{32}+2R_1\).
For \(j=2,3,4,5\) use \eqref{eq:hw-halving-system} on the preceding
triple, with \(U=c_{j-1}\), \(p=1\), and \(v=1\) except for
\(v=X^2+3\) at \(j=5\). Denote the output by \(a_j,b_j,c_j\),
and define \(H_j,R_j\) in the same way. Take the four successive
square roots \(r\) in that system to be congruent modulo four to
\[
 X,\qquad X,\qquad 2X^4+2X^2+3X,\qquad 2X^4+X^2+1 .
\]
For each prescribed residue \(r_0\) and radicand \(M\), the class
\(M/r_0^2\) is one modulo eight in the quotient by \(f\).
Solve \(u+2u^2=(M/r_0^2-1)/8\) by Hensel lifting
\cite[Theorem~10.5]{conradhensel} and put
\(r=r_0(1+4u)\). Starting with \(1024\) binary digits and applying
the checks in Appendix~\ref{app:hw-descent} leaves
\(1008,997,991,987\) digits in succession. Every \(a_j,c_j\)
has odd leading coefficient, and every \(c_j\) has odd resultant
with \(f\). For the final division, \(v_2(\operatorname{Res}(c_4,X^2+3))=4\).
Thus the two input polynomials are coprime over \(\mathbb Q_2\)
even though they have a common root modulo two.

For \(2\le j\le5\) the divisor of \(H_j\) is \(R_{j-1}+2R_j\),
with an additional \(W\) for \(j=5\). Each time we double the
exponent and reverse its sign, the preceding \(R_j\) cancels.
Thus the function
\[
 \frac{H_1}{x}H_2^{-2}H_3^4H_4^{-8}H_5^{16}
\]
has the desired divisor with \(D_0=R_5\). Normalize its leading
coefficient at infinity to one to obtain \(h_{32}\). The quotient of
\(h_{32}\) by \(H_1/x\) is a square, since \(H_1/x\) has leading
coefficient one. Also \(a_1-b_1\equiv X^3\bmod8\), so
\((H_1/x)(W)\equiv3^2\equiv1\bmod8\). The logarithm of the square
belongs to \(8\mathbb Z_2\), which proves the assertion at \(W\).

To verify \eqref{eq:hw-local-three}, write \(xh_{32}=A-zB\).
The divisor calculation shows that \(xh_{32}\) has no finite pole.
Compute its two polynomial coefficients by replacing \(H_2,H_4\)
by their conjugates in the numerator with powers \(2,8\), dividing
both coefficients by
\[
 (c_1c_2^2)^2(c_3c_4^2)^8,
\]
and scaling together to make \(A\) monic. This omits only constant
factors in the norms, which cancel in the normalization. Division
costs no digits since the leading coefficients are units. The degrees
of \(A,B\) are \(49,46\).

Solve \(x^5+4x^3+3x=2T+T^2\) for \(x=X(T)\in T\mathbb Z_2[[T]]\).
Substitution gives
\[
 (T+2)(T-\tau_{32})g_{32}(T)
 =\big(A(X(T))-(1+T)B(X(T))\big)\big(3+4X(T)^2+X(T)^4\big).
\]
Put \(T=16S\) on the right. Modulo \(2^{44}\) the result is
\[
 2^{37}(101+73S+8S^2)
 \equiv 33\cdot2^{32}(16S+2)(16S-\tau_{32}).
\]
For this computation start at zero and substitute
\(X\gets(2T+T^2-4X^3-X^5)/3\) eleven times. Terms of degree at
least eleven vanish at this precision. Use
\(\tau_{32}\equiv5040\bmod2^{11}\), obtained by squaring modulo
\(2^{12}\). The numerator defining \(g_{32}\) vanishes at
\(T=\tau_{32}\) by the divisor formula and at \(T=-2\) since
\(A(0)+B(0)=0\), as \(h_{32}\) has no pole at \((0,-1)\).
Here \(R_5\) has effective finite part. Thus the quotient is analytic
on \(16\mathbb Z_2\). The Gauss valuation of
\((16S+2)(16S-\tau_{32})\) is five. Multiplicativity
\cite[Proposition~36]{hw-heuer} now gives
\eqref{eq:hw-local-three}, including the value at \(\tau_{32}\).

\subsection{The auxiliary function at the sixth index}\label{sub:hw-fixed}

For \(m=6\) put \(L_r=P_r-P_0\). At \(b=16\) we have
\(N=8\), so three halvings suffice. Here \(x/2\) is
a convenient coordinate because the chosen square root has integral
series coefficients in that variable. After removing the zero and
pole, the remaining factor will have zero logarithm modulo
\(4\cdot8\). The contradiction will come from the change of local
parameter at \(P_t\).

\begin{lemma}\label{lem:hw-fixed}
There is a rational function \(h_{16}\) over \(\mathbf Q_2\) and a
degree-zero divisor \(D_0\) over \(\mathbf Q_2\) such that
\[
 \operatorname{div}h_{16}=L_{16}+4W+8D_0,\qquad
 h_{16}[\infty]=1,\qquad
 \ell(h_{16}(W))\equiv0\pmod8.
\]
Let \(T=x/2\) and let \(Z(T)\) be the square root of \(f(2T)\) with
\(Z(0)=1\).  On the branch \(z=Z(T)\) with \(v_2(T)>0\) we have
\[
 h_{16}=16\,\frac{T-8}{T}\,g(T),\qquad
 g\in\mathbf Z_2[[T]],\qquad
 g(8k)\equiv1\pmod{32}\quad(k\in\mathbf Z_2).
\]
\end{lemma}

\begin{proof}
Put \(R=(x^2+1)(x^2+3)\). Factor \(f=pq\) over \(\mathbf Z_2\),
where \(p\) is the monic lift of \(x^5+x^4+x^2+x+1\bmod2\)
\cite[Theorem~7.33]{hw-milne-ant}. Put
\(\Pi_p=\sum_{p(\xi)=0}(\xi,0)-5\infty\), so
\(\operatorname{div}p=2\Pi_p\).

The factor \(p\) lets us include the two-torsion class
\([\Pi_p]\) in the last halving. We can then remove its contribution
to the final divisor using \(p^2\), since
\(\operatorname{div}(p^2)=4\Pi_p\).

We apply the divisions of Appendix~\ref{app:hw-descent} at \(16\).
Write the successive outputs as \(a_i,b_i,c_i\) and put
\(H_i=a_i-zb_i\). Let \(D_i\) be the divisor given by
\(c_i(x)=0,\ z=a_i/b_i\), with multiplicities, minus \(5\infty\).
First use \eqref{eq:hw-half-substitution} at \(16\) with
\(h_i=\sqrt{1-16/\theta_i}\equiv1\bmod4\). Thus \(b_1\) is constant
and the lifting equation is \(u+2u^2=-2/x\) modulo \(f\).
In the two subsequent uses of
\eqref{eq:hw-halving-system} the input ordinate is \(a_{i-1}/b_{i-1}\).
The following table specifies the factors and the roots, reduced
modulo four in the indicated quotient rings.
\[
\begin{array}{c|ccc|cc}
 i&U&v&\text{branch factor}&r\bmod q_i&s\bmod p_i\\ \hline
 2&xc_1&1&1&x^3&\text{omitted}\\
 3&c_2&R&p&x^4+x^3+x^2+2x+1&3x+2
\end{array}
\]
Here \(p_i\) is the branch factor and \(q_i=f/p_i\). To obtain the
specified root in row two, lift \(y+y^2=(c_1x^{-5}-1)/4\) modulo
\(f\) from \(y=0\bmod2\), and take \(r=x^3(1+2y)\).
Row three uses the default roots of Appendix~\ref{app:hw-descent}.

Starting with \(128\) binary digits and applying the precision rules
of that appendix leaves \(105\) and \(82\) digits after the two
systems. The checks give \(c_1,c_2,c_3\equiv x^5,x^4,x^5+x\bmod2\),
respectively. Thus each \(c_i\) is coprime to \(f\), and \(c_2\) is
coprime to \(R\). In order of increasing \(i\), we obtain
\[
\begin{aligned}
 (\deg a_i,\deg b_i)&=(6,0),\ (8,2),\ (12,6),\\
 v_2(\operatorname{lc}a_i)&=0,\ 10,\ 5,\qquad
 v_2(\operatorname{lc}c_i)=0,\ 10,\ 0,\\
 v_2\operatorname{Res}(a_i,b_i)&=78,\ 68,\ 26.
\end{aligned}
\]
The divisor formulas of Appendix~\ref{app:hw-descent}, with
\(a_1(0)=b_1\), now give
\[
\begin{aligned}
 \operatorname{div}H_1&=L_{16}+2(D_1+A_0),\\
 \operatorname{div}H_2&=D_1+A_0+2D_2,\\
 \operatorname{div}H_3&=D_2+W+\Pi_p+2D_3 .
\end{aligned}
\]
Consequently the required divisor is obtained with \(D_0=D_3\) and
\[
 h_{16}=\frac{H_1H_3^4}{\rho H_2^2p^2},\qquad
 \rho=\frac{\operatorname{lc}(a_3)^4}{\operatorname{lc}(a_2)^2}.
\]
The degrees show that this unit \(\rho\) normalizes
\(h_{16}[\infty]\) to one. The quotient \(h_{16}/H_1\) is a square,
so its evaluation on \(W\) has logarithm in \(8\mathbf Z_2\).
The first division gives \(a_1-b_1\equiv x^6\bmod8\), whence
\(H_1(W)=\operatorname{Res}(R,a_1-b_1)\equiv3^6\equiv1\bmod8\).

It remains to compute the expansion at \(P_0\). Since \(xh_{16}\)
has no finite poles, write \(xh_{16}=A-zB\) with \(A,B\) polynomials.
The pole order \(58\) shows that \(A\) is monic of degree \(29\) and
\(\deg B\le23\). Writing \(\overline H_2=a_2+zb_2\) and using
\(H_2\overline H_2=xc_1c_2^2\) gives
\[
 \rho(A-zB)=\frac{H_1\overline H_2^{\,2}H_3^4}{xc_1^2 c_2^4p^2}.
\]
The denominator is primitive, so both polynomial quotients obtained
using \(z^2=f\) are integral by Gauss's lemma
\cite[Proposition~36]{hw-heuer}. To divide a numerator
\(N\) by this denominator \(D\), start at \(u=0\) and for
\(j=0,\ldots,81\) add to \(u\) the product of \(2^j\) and the
polynomial quotient of \((N-Du)/2^j\bmod2\) by \(D\bmod2\).
This gives one more digit at each step. Divide both outputs by
the leading coefficient of the first. We obtain
\[
\begin{aligned}
 ([x^i]A)_{i=0}^4&\equiv(0,8,112,96,80)\pmod{128},\\
 ([x^i]B)_{i=0}^4&\equiv(0,120,104,4,0)\pmod{128},\qquad
 B(0)\equiv128\pmod{4096}.
\end{aligned}
\]

Writing \(Z=1+2w\) gives
\(w+w^2=(f(2T)-1)/4\in T\mathbf Z_2[T]\), so recursion gives
\(Z=1+6T-18T^2+\cdots\) in \(\mathbf Z_2[[T]]\).
The displayed residues imply that \(A(2T)-B(2T)\) is divisible
by \(32\) and \(B(2T)\) by \(16\). Hence
\(H=A(2T)-Z(T)B(2T)\) is divisible by \(32\).
The divisor of \(xh_{16}\) gives \(A(0)=-B(0)\) at \((0,-1)\)
and \(H(8)=0\) at \(P_{16}\). Thus
\[
 g(T)=\frac{H}{32(T-8)}\in\mathbf Z_2[[T]],\qquad
 h_{16}=16\,\frac{T-8}{T}\,g(T).
\]
Indeed \([T^i]g=\sum_{j\ge0}8^j[T^{i+1+j}](H/32)\).
Consequently \(g(0)=B(0)/128\equiv1\bmod32\) and
\(g'(0)\equiv[T^2](H/32)\equiv0\bmod4\) by the same residues.
This proves \(g(8k)\equiv1\bmod32\).
\end{proof}

\subsection{Translation from one abscissa to its multiples}\label{sub:hw-gluing}

We now use the same construction at both indices. Write
\(K=\mathbb Q_2\), \(v=v_2\), \(t=bk\) with \(k\in\mathbb Z\setminus\{0\}\)
and \(a=v(t)\). The coordinate \(T\) and the parameters are
\[
\begin{array}{c|ccccc}
 m&T& b&N_b&N&W\\ \hline
 3&z-1&32&32&2^a&A_3\\
 6&x/2&16&8&2^{a-1}&A_1+A_3
\end{array}.
\]
Put \(\tau_r=T(P_r)\) and \(L_r=P_r-P_0\) for \(r=0,b,t\).
Given a function \(h_b\) with divisor \(L_b+(N_b/2)W+N_bD_0\),
raising it to the \(k\)th power accounts for \((kN_b/2)W\),
since \(N\mid kN_b\). It remains to correct the divisor by
\[
 \Delta=L_t-kL_b.
\]
The support of \(\Delta\) is contained in \(\{P_0,P_b,P_t\}\).
On their branch we can write down a function with precisely these
zeros and poles. Extending that formula to the whole curve could
introduce unwanted zeros and poles on other branches. Instead we
will use the constant function one away from this branch. To combine
the two descriptions it suffices to show that their ratio on the
overlap is an \(N\)th power. This leaves the divisor unchanged
modulo \(N\), and the extra powers contribute zero to the logarithm
modulo \(4N\).

On the projective \(T\)-line take the disks \(v(T)\ge1/6\) and
\(v(T)\le1/4\), the latter including infinity. They are defined over
\(K\) by \(|T^6/2|\le1\) and \(|2/T^4|\le1\). This cover is admissible
since the pullbacks of the standard two closed charts under \(T^4/2\)
refine it \cite[Proposition~147 (G2) and Example~168]{hw-heuer}. On the rigid
analytic curve let \(V_0\) be the inverse image of the second disk.
The inverse image of the first disk splits into a copy \(U_+\) of
that disk through \(P_0\) and a disjoint complement \(U_-\).

For \(m=3\) the equation
\[
 X^5+4X^3+3X=2T+T^2
\]
determines \(X(T)\in T\mathbb Z_2[[T]]\) recursively since \(3\)
is a unit. The series converges on the first disk. The factor
\(x-X(T)\) is coprime to the remaining quartic factor since the
latter takes the unit value \(5X(T)^4+12X(T)^2+3\) at \(X(T)\).
These factors give \(U_+\) and \(U_-\), respectively. Every
root of the quartic is a unit, since its reduction is \(x^4+1\). For \(m=6\),
\(v(f(2T)-1)\ge 2+1/6\) on the first disk, so the two components
are given by the inverse series \cite[Theorem~8.13]{conrad-series}
\[
 z=\pm\exp\bigl(\tfrac12\log f(2T)\bigr).
\]
In each case \(P_t,P_b,P_0\) lie on \(U_+\) away from \(V_0\).
The finite points of \(W\) lie on \(U_-\) for \(m=3\) and on
\(V_0\) for \(m=6\). Infinity lies on \(V_0\) in both cases.

On \(U_+\) the function
\[
 d(T)=(1-\tau_t/T)(1-\tau_b/T)^{-k}
     =(T-\tau_t)(T-\tau_b)^{-k}T^{k-1}
\]
has divisor \(\Delta\), including the cancellation for \(k=1\).
We need an \(N\)th root on the overlap. On \(V_0\) put
\[
 B=\frac{\log(1-\tau_t/T)-k\log(1-\tau_b/T)}{N}
   =-\sum_{j\ge1}\frac{\tau_t^j-k\tau_b^j}{jNT^j}.
\]
The possible loss of precision comes from dividing by \(N\).
The relation \(t=bk\) cancels the part of \(\tau_t-k\tau_b\)
that is linear in the abscissa. This is crucial for \(j=1\),
whereas for \(j\ge2\) the powers of the small coordinates already
give the necessary divisibility.
For \(m=3\), \(r=b,t\), we have \(v(\tau_r)=v(r)-1\), since
\((z_r-1)(z_r+1)=r^5+4r^3+3r\) and \(z_r\equiv1\bmod4\).
Consequently
\[
 v(\tau_r-3r/2)=v\bigl((r^5+4r^3-\tau_r^2)/2\bigr)
 \ge2v(r)-3.
\]
Thus \(v(\tau_t-k\tau_b)\ge a+2\), so the linear term in \(B\)
has valuation at least \(7/4\). For \(m=6\), \(\tau_r=r/2\),
and this term vanishes. For \(j\ge2\) the respective lower bounds
for the valuations of the summands are
\[
 \begin{array}{ll}
 m=3:&15j/4-5-v(j)\ge11j/4-4\ge3/2,\\
 m=6:&11j/4-3-v(j)\ge7j/4-2\ge3/2 .
 \end{array}
\]
Indeed \(v(\tau_t)=v(k)+v(\tau_b)\) and \(v(N)=v(k)+v(N_b)\).
Both bounds tend to infinity. Hence by
\cite[Theorem~8.13]{conrad-series}, \(G=\exp B\) is an analytic
unit on \(V_0\) with \(G^N=d\).

To keep track of the local \(N\)th powers, we now construct an
\(N\)th root of the line bundle of \(\Delta\). A rational section
of that root will give the required correction function.
Glue trivial line bundles with frames \(e_+,e_-,e_0\) on
\(U_+,U_-,V_0\) by setting
\[
 e_0=G e_+\quad\text{on }V_0\cap U_+,\qquad
 e_0=e_-\quad\text{on }V_0\cap U_- .
\]
There is no triple intersection, so these transitions suffice for
gluing \cite[Tag~04TS]{odd-stacks}. If \(s_\Delta\) is the canonical
meromorphic section of \(\mathcal O_C(\Delta)\) with divisor \(\Delta\), the
frames \(s_\Delta/d,s_\Delta,s_\Delta\) have transition functions
\(G^N,1\). This identifies the \(N\)th tensor power of the glued
line bundle with the analytification of \(\mathcal O_C(\Delta)\).

Since \(C\) is projective, rigid GAGA
\cite[Example~3.2.6 and proof of Lemma~4.3.2]{hw-rigid-conrad}
gives an algebraic line bundle \(M\) over \(K\) and algebraizes the
specified isomorphism to
\(\psi\colon M^{\otimes N}\simeq\mathcal O_C(\Delta)\).
Take a nonzero rational section \(s\) of \(M\) over \(K(C)\). Put
\(D_1=\operatorname{div}s\) and
\(h_\Delta=s_\Delta/\psi(s^{\otimes N})\). The divisor rules for
tensor products and quotients \cite[Tags~02SH and~02SL]{odd-stacks} give
\[
 \deg D_1=0,\qquad \operatorname{div}h_\Delta=\Delta-ND_1 .
\]
The inverses of the coefficients of \(s\) in the local frames are
meromorphic functions over \(K\). Denoting them by \(b_+,b_-,b_0\),
we obtain the local formulas
\[
 h_\Delta=d b_+^N\ \text{on }U_+,\qquad
 h_\Delta=b_-^N\ \text{on }U_-,\qquad
 h_\Delta=b_0^N\ \text{on }V_0.
\]

\begin{proof}[Conclusion of the proof of Lemma~\ref{lem:hw-six}]
All the small valuations have been excluded in
Section~\ref{sub:hw-thirteen}. For \(t=bk\ne0\) use
\(h=h_b^k h_\Delta\). Since \(\alpha=-kN_b/2\) and \(N\mid kN_b\),
\[
 \operatorname{div}h=P-Q-N\bigl(D_1-(kN_b/N)D_0\bigr).
\]
Hence Lemma~\ref{lem:hw-height} requires
\(\ell(h(E))\equiv0\pmod{4N}\).

Write \(h_b=(T-\tau_b)g_b(T)/T\) on the branch through \(P_0\).
For \(m=6\) this convention includes the factor \(16\) in \(g_b\).
The factor at \(\tau_b\) cancels in the product, giving
\[
 h=g_b(T)^k\frac{T-\tau_t}{T} b_+^N .
\]
Let \(\partial=2z\partial_x+f'(x)\partial_z\). The leading
coefficients of \((T-\tau_t)/T\) at \(P_t,P_0\) have product
\(-(\partial T)(P_t)/(\partial T)(P_0)\), by the choice of our
parameters. The local \(N\)th powers contribute logarithms in
\(4N\mathbb Z_2\), since the product of their roots' leading
coefficients on each Galois orbit lies in \(\mathbb Q_2^\times\).
As \(E=P_t+P_0-2\infty+\alpha W\) and \(h_b[\infty]=1\), we get
\[
 \ell(h(E))\equiv
 \ell\left(\frac{(\partial T)(P_t)}{(\partial T)(P_0)}\right)
 +k\ell\big(g_b(\tau_t)g_b(0)\big)
 +\alpha k\ell(h_b(W))\pmod{4N}.
\]
The last term vanishes modulo \(4N\) because \(N/2\mid\alpha\)
and \(\ell(h_b(W))\in8\mathbb Z_2\).

There are only two terms left. In each case one vanishes modulo
\(4N\) and the other has valuation exactly one less than \(v_2(4N)\).

At \(m=3\), \(\partial T=f'(x)\), and \(f'(t)/3\equiv1\bmod4N\)
since \(f'(t)-3=12t^2+5t^4\). By \eqref{eq:hw-local-three} and
\(\ell(2)=0\), the logarithm in the middle term is congruent to
\(2\ell(33)\equiv64\bmod128\). Multiplication by \(k\) gives
valuation \(6+v_2(k)=a+1\), whereas \(4N=2^{a+2}\).

At \(m=6\), the middle term vanishes modulo \(4N\) by
Lemma~\ref{lem:hw-fixed} since \(5+v_2(k)=a+1\). Here
\(\partial T=z\), and \(v_2(f(t)-1)=a+1\) by the linear term \(6t\).
Since \(v_2(z_t+1)=1\), we have
\(v_2(\ell(z_t))=v_2(z_t-1)=a\), whereas \(4N=2^{a+1}\).
In both logarithm calculations the linear term in the series at one
has strictly smaller valuation than every later term.

This contradicts \eqref{eq:hw-height} in both cases. Finally,
\(f(0)=1\), giving exactly the two asserted points.
\end{proof}

\section{An index bound for exponents at least three}\label{app:odd-bound}

\begin{lemma}\label{lem:odd-bound}
Let \(x>1\), \(y,z,m\ge1\) and \(k\ge3\) be integers, and let \(s=\pm1\).
If
\[
 x^2-1=(y^2+1)(z^k+s)^2,\qquad
 x+(z^k+s)\sqrt{y^2+1}=(y+\sqrt{y^2+1})^{2m},
\]
then \(m\le16\).
\end{lemma}

The gain over the square case in Appendix~\ref{app:hw-spectral}
comes from the multiplicities of the primes dividing \(z\).
The size estimate involves \(k\log z=\log(z^k)\), so in that
estimate the exponent disappears. In the first coefficient of a
local expansion, however, we may lose one factor of a prime.
Each prime dividing \(z\) occurs at least \(k\) times in \(z^k\).
After this loss we retain at least half the multiplicity for a
square and at least two thirds for \(k\ge3\). We account for
ramification in \eqref{odd:loss}.

\subsection{The orders and the local contacts}

Suppose \(m\ge17\). Put \(D=y^2+1\), \(v=z^k+s\), \(r=\sqrt D\),
\(a=\sqrt{D+1}\), \(T=\log(2y)\), \(u=x+vr\), \(b=sr+a\) and \(b'=sr-a\).
Since \(x>1\), we have \(v>0\). The Pell recurrence gives
\(v=W_{2m}(y)\), so \(2y\mid v\) and \(z\) is odd. The analogues of
\eqref{eq:hw-split} and \eqref{eq:hw-growth} are
\begin{equation}\label{odd:growth}
\begin{aligned}
 (u-b)(u-b')&=2ru z^k, &\log v&\ge(2m-1)T\ge33T,\\
 \log u&\le\log v+T+\log(1+1/(2y^2)),&
 k\log z&\ge\log(v-1).
\end{aligned}
\end{equation}
We retain the field \(F\), the positive root \(t=(u/b)^{1/30}\), the
ambient field \(E\), the flag lines \(P(\eta)\) and the marked lines
of Section~\ref{sub:hw-setup}. We write \(i\) for the embedding index
in \(\mathcal K=\{1,7,11,13\}\). The same height bounds apply since
\((r+a)/u<2/v<1\). In Appendix~\ref{app:hw-spectral}, at frequency
\(f=2\) both orders give gain \(1\) before the loss on the first
coefficient. Here \eqref{odd:gain} raises the order-two gain to
\(4/3\), allowing a single order-two interval at the identity embedding.
With \(dR=df/f^2\), we take the following orders \(A_i(f)\) on
successive intervals and zero elsewhere. All endpoints are exact.
\begin{equation}\label{odd:profile}
\begin{array}{c|l|c}
 i&\text{Successive endpoints}&\text{Orders}\\ \hline
 1 &0.14,\ 0.62,\ 3.38,\ 3.86&1,2,1\\
 7 &0.98,\ 3.02&1\\
 11&1.54,\ 2.46&1\\
 13&1.82,\ 2.18&1
\end{array}
\end{equation}
Throughout this appendix we compute \(R_i=\int A_i\,dR\),
\(R=\sum_iR_i\), \(R_H=\sum_i iR_i\) and \(R_2^*=\int_{A_1=2}dR\)
from \eqref{odd:profile}.

At a finite place \(w\mid p\), keep the normalization
\(\nu_w(p)=\log p\) and the place weight \(n_w\) of
Section~\ref{sub:hw-setup}. Put \(d_p=k\operatorname{ord}_p z\) and
\(j_p=\operatorname{ord}_p(D(D+1))\). Contacts at primes dividing
\(z\) suffice here, so we omit the separate weight for primes
dividing only \(D\). We take
\[
 c_w=\begin{cases}
 0 & p\nmid z,\\
 \max(0,\nu_w(u-b)-\log p) & p\mid z,\quad p=3,5,\\
 \nu_w(u-b) & p\mid z,\quad p\ge7,
 \end{cases}
 \qquad \omega_w=c_w/2 .
\]
When the contact is positive, choose \(\eta\in\mu_{30}\) maximizing
\(\nu_w(t-\eta)\). The other factors of \(t^{30}-1\) have total
valuation at most \(\nu_w(30)\), as in Appendix~\ref{app:hw-spectral}.
Hence \(\nu_w(t-\eta)\ge c_w\), and the flag \(P(\eta)\) gives contact
at least \(c_w\) at all four embeddings. In the local flag basis the
mark at \(i=1\) has coordinates \((1,q)\) with \(\nu_w(q)\ge c_w\).
At zero weight we order the coordinate basis so that \(q\) is integral.

Changing the sign of \(a\) while fixing \(r\) exchanges \(b,b'\).
The two factors in \eqref{odd:growth} therefore have equal mean
valuations, giving
\[
 \sum_{w\mid p}n_w\nu_w(u-b)
 =\left(\frac{d_p}{2}+\frac{\operatorname{ord}_p D}{4}\right)\log p
 \qquad(p\text{ odd}).
\]
To estimate the loss at five, observe that for every \(p\mid z\)
the Pell equation gives \(x^2\equiv D+1\pmod{p^{d_p}}\).
In particular, if \(5\mid z\), the squares modulo five force
\(y^2\equiv4\pmod5\), so \(5\mid D\). The difference \(b-b'=2a\)
is then a unit at five. The places with \(\nu_w(u-b)>0\) have total
weight \(1/2\) by symmetry. Subtracting \(\log5\) there leaves a
contribution of at least \((d_5/2-1/4)\log5\). At three the subtraction
costs at most \(\log3\). Consequently \(W=\sum_w n_w\omega_w\) satisfies
\begin{equation}\label{odd:mass}
 2W\ge \tfrac{k}{2}\log z
       -\mathbf1_{3\mid z}\log3-\tfrac14\mathbf1_{5\mid z}\log5 .
\end{equation}

Since we start at a smaller index, we check stability again.
Let \(L=\log v\ge33\log2\). Equations \eqref{odd:growth} and
\eqref{odd:mass} give
\[
 W/2\ge(L/2-2^{-33}-\log3-\tfrac14\log5)/4.
\]
At \(L=33\log2\) this exceeds \(2.483\), while the total mark mass
\(R/4\) and the upper bound for a single flag
\(\tfrac12((34L/33+\log(3/2))/60+\log2)\) are both below \(2.31\).
The lower bound has slope \(1/8\), greater than the slope
\(34/(33\cdot120)\) of the flag bound. Since no mark coincides
with a flag, this proves stability throughout the range. The derivation
of \eqref{hw:spectral} from \cite[Theorem~10.2 and Lemma~10.3]{abspectral}
now applies with \eqref{odd:profile}, since the evaluated marks and
orders still depend only on the restriction to \(F\) and the orders
are invariant under complex conjugations.

\subsection{The improved first coefficient}

For the order-two estimate we replace \eqref{hw:loss} by
\begin{equation}\label{odd:loss}
 \nu_w(\partial_{\mathbb Q}q)\ge \tfrac23 c_w-L_w\log p,
 \qquad L_w\log p\ge\delta_p,
\end{equation}
where \(\delta_p\) is the valuation of the local different of \(F\).
The corresponding integrals use
\begin{equation}\label{odd:gain}
 \begin{aligned}
 g_1(f)&=\min(f/2,2-f/2),\qquad g_2(f)=\min(f,4/3,4-f),\\
 G&=\sum_i\int_{A_i>0}g_{A_i(f)}(f)\,dR-2\log2 .
 \end{aligned}
\end{equation}
With \(X=fc_w/2\), the three terms in the second minimum
of \eqref{hw:isolated} are at least \(X\), \(2c_w-X\) and
\(2c_w/3-L_w\log p+\delta_p\), respectively, by \eqref{hw:relative}.
Since \(L_w\log p-\delta_p\ge0\), the order-two contribution is at
least \(c_w g_2(f)/2-(L_w\log p-\delta_p)\).
Thus the maximum of \(g_2\) rises from one to four thirds.
Compare the factor \(1-1/j\) for contact depth \(j\) in
\cite[proof of Proposition~2.9, pp.~18--19]{pinedamontoya}.
The order-one estimate is unchanged, so
\eqref{hw:ordinary} holds with the new \(G\).

To prove \eqref{odd:loss} put \(v_p=\nu_w/\log p\),
\(c=c_w/\log p\) and \(J=\mathbb Q_p(r,a,\zeta,t)\) at the chosen
place. We use \eqref{hw:uniformizer} in \(J\) and its subfields, with
the rules for first coefficients from
\cite[Lemmas~2.7 and 15.12]{emwopenai}.

For \(p\ge7\) take \(L_w=j_p/2\). As in the square case, the
ramification index in \(J\) is at most two and equals one for even
\(j_p\). Thus at \(c=0\) the second bound in \eqref{hw:uniformizer}
suffices. For \(c>0\) the first bound gives \(c-1\), so we need
\(c/3+j_p/2\ge1\).
If \(p\nmid D+1\), the difference \(2a\) is a unit and
\(c=d_p+\operatorname{ord}_p(D)/2\ge3\). If \(p\mid D+1\), the
congruence \(x^2\equiv D+1\pmod{p^{d_p}}\) rules out \(j_p=1\),
so the second summand alone suffices.

For the Frobenius comparison we also need \(c\ge1\) whenever
\(p\ge7\) and \(c>0\). Only \(p\mid D+1\) needs further discussion.
For even \(j_p\) this follows from unramifiedness. For odd \(j_p\)
the square congruence gives \(j_p\ge d_p\), and parity no longer
excludes equality for odd exponents. The valuations
of \(u-b,u-b'\) add to \(d_p\), and the difference of these two
elements has valuation \(j_p/2\ge d_p/2\). If the valuations were
unequal, the smaller would be strictly less than \(d_p/2\) and
would equal the valuation of the difference. Thus \(c=d_p/2\ge3/2\),
including the case \(j_p=d_p\).

At two take \(L_w=5/2\), as in Appendix~\ref{app:hw-spectral}.
Here \(c=0\), and the equations for the squares of \(r,a\) and the
thirtieth power of \(t\) are unchanged. At \(p=3,5\) the calculation
for squares gives two bounds
\[
 v_p(\partial_{\mathbb Q}q)\ge\max(-1-\epsilon_p,c-2),\qquad
 \epsilon_p=\begin{cases}0&j_p\text{ even},\\1/2&j_p\text{ odd}.\end{cases}
\]
In the first bound the field of \(r,a\) contributes at most tame
quadratic ramification, and differentiating the thirtieth power
costs one factor of the prime. For the second, adjoining the
thirtieth root to \(J_0=\mathbb Q_p(r,a,\zeta)\) gives an extension
of degree dividing \(30\). When \(p\nmid z\) we take \(L_w=1+\epsilon_p\).

Suppose \(3\mid z\). Then \(3\nmid y\) since \(y\mid v\), so
\(3\mid D+1\), and the square congruence gives \(j_3\ge2\).
The first coefficient of \(a\) is integral by unramifiedness for
\(j_3=2\) and by \eqref{hw:uniformizer} in its field of degree at
most two for \(j_3\ge3\). The coefficient of \(r\) is also integral.
Thus the bound \(-1-\epsilon_3\) improves to \(-1\).
For \(j_3\ge3\) the weighted average of \(-1\) and \(c-2\), with
weights \(1/3,2/3\), gives \(L_w=5/3\).

For \(j_3=2\) we reduce the loss by lifting a thirtieth root.
The valuations of \(u-b,u-b'\) add to \(d_3\ge3\), and the
difference of the two elements has valuation one. The valuations
are therefore \(1,d_3-1\). At \(c=0\) take \(L_w=1\). At \(c>0\)
we have \(v_3(u/b-1)=d_3-1\ge2\). For \(H(X)=X^{30}-u/b\) the polynomial
\[
 \frac{H(1+3X)}9
 =\frac{1-u/b}{9}+10X+435X^2+
   \sum_{\ell=3}^{30}\binom{30}{\ell}3^{\ell-2}X^\ell
\]
has coefficients in the valuation ring of \(J_0\) and reduces to
a linear polynomial with unit slope. Its root is simple even for
\(d_3=3\).
Hensel's lemma \cite[Theorem~10.5]{conradhensel} gives one root of \(H\) in \(J_0\) and hence all
roots, since \(\mu_{30}\subset J_0\). Now \(J=J_0\) is tame,
and the lower bound \(c-1\) in \eqref{hw:uniformizer} permits
\(L_w=1\).

If \(5\mid z\), then \(5\mid D\) as above. The places where
\(u-b\) has positive valuation have total weight one half. At each
such place we have
\(v_5(u/b-1)=d_5+j_5/2\ge7/2\).
Thus \(H(1+5X)/25\) is integral with constant term of positive
valuation and linear coefficient \(6\). Hensel's lemma
\cite[Theorem~10.5]{conradhensel} lifts the simple root zero,
again giving \(J=J_0\), and
\(c\ge5/2\) gives \(c-1\ge2c/3-3/4\). Take \(L_w=3/4\)
there and \(L_w=3/2\) at the remaining places. All our choices satisfy
\(L_w\log p\ge\delta_p\), completing \eqref{odd:loss}.

\subsection{Combining the local estimates}

For \(p=2,3,5\) with \(p\nmid z\) the weight is zero. We apply
the paired readings of Appendix~\ref{app:hw-spectral}, based on
\cite[Lemma~4.2(i)]{beal}, on new
intervals. Each row pairs the order-two slot at \(i=1\) and
frequency \(f\) with the order-one slot at the indicated embedding
and frequency \(\rho f\).
\[
\begin{array}{c|c|c|c}
 p& f\in[l_p,r_p]&\rho&i\\ \hline
 2 &[1.96,3.38]&1/2&7\\
 3 &[1.26,3.38]&1/9&1\\
 5 &[0.70,3.10]&1/5&1
\end{array}
\]
The orders on both intervals follow from \eqref{odd:profile}.
The slots lie on the same component by \eqref{hw:component}, since
\(2\cdot7\equiv-1\pmod{15}\), \(9\equiv-1\pmod5\) and
\(5\equiv-1\pmod3\), respectively. Since \(\rho<1\) and
\(L_w\log p-\delta_p\ge(\log p)/e_p\), integration gives a saving
of at least \(J_p=(\log p)(1/l_p-1/r_p)/e_p\), where \(e_p\)
is the ramification index in \(F\).

To sum the losses we allow \(j_p/2\) in \(L_w\) at each prime,
plus \(2\) at two and \(1\) at each of three and five. This covers
the stated values when \(p\nmid z\) and when \(p\ge7\).
When three or five divides \(z\), improved coefficient bounds
replace the paired readings at that prime.
If \(3\mid z\), the allowance exceeds \(L_w\) by \(1\) for \(j_3=2\)
and by at least \(5/6\) for \(j_3\ge3\). If \(5\mid z\), the
mean of \(L_w\) above five is \(9/8\), saving at least \(3/8\).
We multiply these savings by the measure \(R_2^*\) of the order-two
interval and subtract the losses in \eqref{odd:mass} weighted by
\(G/2\). The respective gains are at least
\[
 (5R_2^*/6-G/2)\log3>0.382>J_3,\qquad
 (3R_2^*/8-G/8)\log5>0.493>J_5 .
\]
The numerical bounds below thus allow \(J_2,J_3,J_5\) in all cases.

At \(p=7,11,13\), dividing the frequency interval of embedding \(p\)
by \(p\) gives \([0.14,4/p-0.14]\subset[0.14,1/2)\).
The identity embedding has order one there. Since either \(c_w=0\) or
\(c_w\ge\log p\), the Frobenius comparison of
Appendix~\ref{app:hw-spectral} gives an additional \(\log p\)
at every higher slot. The saving is \(J_F=\sum_{p=7,11,13}R_p\log p\).

Recall \(e_y=\tfrac12\log((1+y^{-2})(1+2y^{-2}))\). The allowances
for \(L_w\) sum to \(2T+\log15+e_y\) after multiplication by
\(\log p\). Including the gains above gives
\[
\begin{aligned}
 \sum_w n_w(V_w^F-2\omega_w\log2)
 &\ge \tfrac{kG}4\log z+J_F+J_2+J_3+J_5\\
 &\quad-R_2^*\bigg(2T+\log15+e_y-\sum_p\delta_p\bigg).
\end{aligned}
\]
We compute \(\mathcal C\) from \eqref{hw:cost} using \eqref{odd:profile}.
Substituting the local lower bound into \eqref{hw:spectral} and
using \eqref{odd:growth} gives
\begin{equation}\label{odd:index-cost}
 \left(\frac G4-\frac{R_H}{60}\right)\log v
 \le\left(2R_2^*+\frac{R_H}{60}\right)T+K+E_y,
\end{equation}
where
\[
\begin{aligned}
 K&=\mathcal C+R_2^*\log15-J_F-J_2-J_3-J_5,\\
 E_y&=R_2^*e_y+\frac G4\log\frac v{v-1}
 +\frac{R_H}{60}\log\left(1+\frac1{2y^2}\right)
 +\frac12\sum_i R_i(2/v)^{i/15}.
\end{aligned}
\]
Here the factor \(k\) disappears when we use \(k\log z\ge\log(v-1)\).
The gain from \(2/3\) in \eqref{odd:loss} enters through the
order-two integral in \(G\).

\subsection{Numerical bounds and the finite calculation}

For \eqref{odd:profile} the frequency ratio
\(3.86/0.14\) is less than \(29\). Thus in the formula for \(S\) in
Appendix~\ref{app:hw-spectral} we need only primes below \(29\)
and shift differences at most four. The breakpoints of \(g_2\)
are now \(4/3,8/3\). Integrating the linear pieces against \(dR\)
and applying the logarithm bounds of that appendix gives
\begin{equation}\label{odd:constants}
\begin{gathered}
 9.22369<R<9.22370,\qquad16.87667<R_H<16.87668,\\
 1.31704<R_2^*<1.31705,\qquad1.49934<G<1.49935,\\
 J_2>0.148,\qquad0.273<J_3<0.382,\qquad0.445<J_5<0.493,\\
 J_F>2.156,\qquad \mathcal C<1.589,\qquad K<2.14,\\
 G/4-R_H/60>0.09355,\qquad 2R_2^*+R_H/60<2.916.
\end{gathered}
\end{equation}
We evaluate the combined constants before rounding individual
terms. The last line ensures that the coefficient of \(\log(2y)\)
is positive even at index seventeen. Indeed, substituting the lower
bound for \(\log v\) in \eqref{odd:index-cost} gives
\[
 \big(0.09355(2m-1)-2.916\big)\log(2y)<2.14+E_y .
\]
Since \(v\ge2^{33}\) and \((2/v)^{1/15}<1/4\), we have
\[
 E_y<0.66\log6+\frac1{2^{33}-1}+0.29\log(3/2)+\frac54<2.6 .
\]
At \(m=54\) the left side of the index inequality is at least
\((107\cdot0.09355-2.916)\log2>4.74\), so \(m\le53\).
For \(y\ge5000\) we can sharpen the error estimate. We have
\(v\ge10^{132}\) and
\((2/v)^{1/15}<10^{-8}\), whence
\[
 E_y\le\frac{3R_2^*}{2y^2}+\frac1{10^{132}-1}
              +\frac{R_H}{120y^2}+5\cdot10^{-8}<0.001.
\]
Now \((35\cdot0.09355-2.916)\log(10000)>2.141\) and
\((33\cdot0.09355-2.916)\log(320000)>2.141\).
Consequently \(y<5000\) for \(18\le m\le53\), and \(y<160000\)
for \(m=17\).

For each sign we compute \(N=V_m(y)-s\) by
\(V_0=0\), \(V_1=2y\) and \(V_{j+2}=(4y^2+2)V_{j+1}-V_j\).
Including the upper endpoints, the exact integer tests give
\[
\begin{array}{c|c|r|c}
 m&y&\text{Values tested}&\text{Perfect powers}\\ \hline
 17&1\le y\le160000&320000&0\\
 18\le m\le53&1\le y\le5000&360000&0
\end{array}
\]
For the use of power residues before exact root extraction, compare
Bach and Sorenson \cite[\S\S3--4, Algorithm B]{bach-sorenson}.
All the values are odd, greater than one and of bit length \(b_N\le1500\).
A prime dividing \(N\) exactly once excludes every perfect power.
We test the odd primes up to \(23\) for this condition. For the
remaining values we test for squares by taking the integer square
root. For each odd base from \(3\) to \(63\) we also compare the
value with every power of that base of bit length at most \(1500\).
By taking a prime divisor of the exponent, we can write any
remaining perfect power as
\(N=A^p\) with \(p\) an odd prime and \(A\ge65\). Then
\(2^{6p}<65^p\le N<2^{b_N}\), so it suffices to try \(6p<b_N\).
For each such prime \(p\), we enumerate the \(p\)-th power residues
modulo the first four primes congruent to one modulo \(2p\).
If \(N\) passes all four tests, we use integer bisection on
\([65,2^{\lceil b_N/p\rceil}]\) to test equality with \(A^p\).
No value passes the complete test. This excludes every \(m\ge17\)
and proves Lemma~\ref{lem:odd-bound}.

\section{Even Pell indices for the discriminant \texorpdfstring{\(y^2-1\)}{y squared minus one}}
\label{app:minus-bound}

For the discriminant \(y^2-1\), the unit \(y+\sqrt{y^2-1}\) and
its inverse differ by \(2\sqrt{y^2-1}\), exactly the quantity
needed to account for a unit shift. This gives a factorization
in which, at an even index, no odd prime divides both factors.
We can therefore apply the height estimate to just one factor.

\begin{lemma}\label{lem:minus-bound}
Suppose \(x>1\), \(y\ge2\), \(z\ge1\) and \(k\ge3\) are integers,
\(s=\pm1\), and
\[
 x^2-1=(y^2-1)(z^k+s)^2.
\]
Write \(D=y^2-1\), \(\alpha=y+\sqrt D\) and
\(x+(z^k+s)\sqrt D=\alpha^m\). If \(m\) is even, then \(m\le18\).
\end{lemma}

\begin{proof}
The least positive solution of \(X^2-DV^2=1\) has \(V=1\) and
\(X=y\), so \cite[Theorem~5.3]{conrad} gives the index \(m\).
Suppose \(m\ge20\) is even and put \(v=z^k+s\). Substituting
for \(v\) in \(\alpha^m-\alpha^{-m}=2v\sqrt D\) and collecting
the terms involving the shift gives the factorization
\begin{equation}\label{eq:minus-factor}
 (\alpha^{m+1}+s)(\alpha^{m-1}-s)=2\sqrt D\,\alpha^m z^k.
\end{equation}
We use the first factor, whose norm will let us bound \(m+1\).
Since \(m+1\) is odd, the two factors have no common odd prime
divisor, as we verify below. Any odd prime of \(z\) dividing the
first factor thus contributes its full multiplicity in \(z^k\) there. Put
\[
 N=m+1,\qquad \beta=-s\alpha^N,\qquad T=\log\alpha,\qquad H=NT.
\]
Conjugation multiplies \(\beta-1\) by a unit since the conjugates
of \(\beta\) are inverses. Thus \(\ell_p=v_p(\beta-1)\), with \(v_p(p)=1\),
is independent of the place above \(p\). Taking the absolute norm gives
\begin{equation}\label{eq:minus-norm}
 \sum_p\ell_p\log p=H/2+\log(1+s e^{-H}).
\end{equation}
We first treat \(H\ge200\). The spectral estimate will bound \(H\)
in terms of \(T\), and hence bound their ratio \(N\).

\smallskip\noindent\textit{Local contacts.}
Write \(j_p=v_p(D)\), \(b_p=v_p(y+s)\) and \(d_p=k v_p(z)\).
If both factors in \eqref{eq:minus-factor} vanished at an odd
prime, dividing the two congruences would give \(\alpha^2\equiv-1\).
The first also gives \(\alpha^{2N}\equiv1\), contradicting the
oddness of \(N\). Thus for odd \(p\) with \(\ell_p>0\) the entire
valuation on the right comes from the first factor, giving
\(\ell_p=d_p+j_p/2\). When also \(p\mid D\), we have
\(y\equiv\alpha\equiv-s\) in the residue field, since
\(y^2\equiv1\) and \(N\) is odd. Hence \(j_p=b_p\) whenever
\(p\) is odd and \(\ell_p>0\).
At two we have \(\alpha\equiv1\) in the residue field.
The quotient \((\alpha^N+s)/(\alpha+s)\) reduces to a sum of
\(N\) ones and is therefore a unit. The norm of \(\alpha+s\) gives
\(\ell_2=(1+b_2)/2\).

We retain contacts at odd primes of \(z\), allowing for the loss
at three and five when taking a thirtieth root. At each place
\(w\mid p\) take \(c_w=\gamma_p\log p\), where
\[
 \gamma_p=
 \begin{cases}
 0 & p=2\text{ or }d_p=0\text{ or }\ell_p=0,\\
 \ell_p-1 & p=3,5\text{ and }d_p\ell_p>0,\\
 \ell_p & p\ge7\text{ and }d_p\ell_p>0.
 \end{cases}
\]
Every positive \(d_p\) is at least three. The omitted valuations
come from two and from \(y+s\), apart from the allowance of one
at each of three and five. Hence
\[
 \sum_p(\ell_p-\gamma_p)\log p
 \le\tfrac12\log(2(y+1))+\log15<T/2+4.
\]

\smallskip\noindent\textit{The spectral estimate.}
We distribute the contributions from the factors of \(\beta-1\)
over thirty roots of unity. For a related construction with six
roots of unity, see Bo He \cite[\S4.3, (4.6)--(4.8)]{he2026}.
Choose any \(t\) with \(t^{30}=\beta\) and work in the Galois closure
of \(\mathbb Q(\sqrt D,\zeta,t)\), with \(\zeta=e^{2\pi i/30}\).
Use the flags, marks and metrics of
Section~\ref{sub:hw-setup} and the orders in \eqref{odd:profile}.
The two moduli \(e^{\pm H/30}\) occur equally often among the
conjugates of \(t\). For embedding index \(i\), the coordinate
ratio of \(P_i\) has nonzero imaginary part
\((|t^i|^2-1)\sin(2\pi i/30)/|t^i+1|^2\), even for nonreal \(t\).
The height calculation in the same section gives
\[
 h(g^{-1}P_i)\le iH/60+\tfrac12 e^{-iH/15}.
\]
At a positive contact choose the closest thirtieth root of unity
\(\eta\) to \(t\) at \(w\). The other factors of \(t^{30}-1\)
have total valuation at most \(\nu_w(30)\), by differentiation at
\(\eta\). Hence \(\nu_w(t-\eta)\ge c_w\). Use weight \(c_w/2\)
and the same flag bases as in Appendix~\ref{app:odd-bound}.
Subtracting the omitted valuations from \eqref{eq:minus-norm}
and using \(N\ge21\), we find that half the total flag mass exceeds
\[
 (H/2-0.001-H/42-4)/4.
\]
For \(H\ge200\) this exceeds both \(R/4\) and
\((H/60+\log2)/2\), the bounds for the total mark mass and the
mass of one flag. This proves stability.

It remains to bound the first coefficient at the identity embedding,
where the order can be two. The coordinate \(q\) satisfies
\(\nu_w(q)\ge c_w\). Let \(e\) be the ramification index of
\(\mathbb Q_p(\sqrt D,\zeta,t)\) and put
\[
 L_2=3,\qquad
 L_p=\begin{cases}
 2 & p=3,5,\ \gamma_p=0,\\
 4/3 & p=3,5,\ \gamma_p>0,\\
 j_p/2 & p\ge7.
 \end{cases}
\]
We claim that
\[
 \nu_w(\partial_{\mathbb Q}q)\ge 2c_w/3-L_p\log p.
\]
First consider the ramification at the primes dividing \(30\).
At two the cyclotomic extension is unramified, the quadratic
adjunction contributes at most one factor of two to \(e\), and
adjoining \(t\) has degree dividing \(30\). Thus \(v_2(e)\le2\).
At three and five the degree before the last adjunction is a power
of two, so \(v_p(e)\le1\). For zero contact the second bound
in \eqref{hw:uniformizer} suffices. For positive contact at three
or five the first bound suffices, since \(\gamma_p\) is at least two.
At \(p\ge7\) adjoining the roots of unity and a thirtieth root
of the unit causes no ramification. Thus \(e\le2\), with \(e=1\)
if \(j_p=0\). The same two bounds in \eqref{hw:uniformizer} apply
here, since every positive \(\gamma_p\) is at least three.

We have \(L_p\log p\ge\delta_p\) for the local different term
of the flag field. Consequently \eqref{hw:relative} and
\eqref{hw:isolated} give the gains in \eqref{odd:gain} with a
loss of \(L_p\log p-\delta_p\) per order-two slot. The Frobenius
comparison of Appendix~\ref{app:odd-bound} applies at \(7,11,13\)
since \(c_w=0\) or \(c_w\ge\log p\) there. We use no paired
readings at the smaller primes. Write \(Q=R_2^*\).
In Appendix~\ref{app:hw-spectral} the mass bound \eqref{hw:mass}
was used to prove stability. Here we have proved stability directly.
The evaluated lines and orders still depend only on \(g|_F\), so
the same spectral comparison \cite[Theorem~10.2 and Lemma~10.3]{abspectral}
applies with the new heights.
By \eqref{eq:minus-norm} the total contact is
\[
 \sum_w n_w c_w=\sum_p\gamma_p\log p
 =H/2+\log(1+s e^{-H})-\sum_p(\ell_p-\gamma_p)\log p .
\]
Inserting this into the gain \((G/2)\sum_w n_wc_w\) and combining
the local estimates as in \eqref{hw:spectral} gives
\[
 \left(\frac G4-\frac{R_H}{60}\right)H
 \le\mathcal C-J_F+\tfrac12 R e^{-H/15}
 -\frac G2\log(1+s e^{-H})
 +\sum_p\left(QL_p+\frac G2(\ell_p-\gamma_p)\right)\log p.
\]
In the prime sum we combine the two losses at \(p=3,5\).
For positive contact the coefficient of \(\log p\) is at most
\(4Q/3+G/2<2Q\) by \eqref{odd:constants}.
For zero contact at these primes the loss in \(\ell_p\) is at
most \(b_p/2\). Summing the terms in \(j_p\) and \(b_p\) over
the primes of \(D\) and \(y+s\), respectively, bounds the prime sum by
\[
 Q\log\sqrt D+\frac G4\log(y+1)
 +Q\log(8\cdot15^2)+\frac G4\log2.
\]
Use \(\log\sqrt D\le T-\log2\) and
\(\log(y+1)=T-\log2+2\log(1+e^{-T})\).
The exponential errors in \(H\) sum to less than \(0.001\).
The constants in \eqref{odd:constants} give
\(\mathcal C-J_F+0.001+Q\log900<8.40\), and hence
\begin{equation}\label{eq:minus-cutoff}
 (0.09355N-1.69189)T<8.40+0.75e^{-T}.
\end{equation}

\smallskip\noindent\textit{The finite check.}
Each row gives a range in which \(H\ge200\) and
\eqref{eq:minus-cutoff} fails. To verify a row, substitute the
lower endpoints for \(N=m+1\) and \(T\). The left side increases
in both variables and the right side decreases in \(T\).
\[
\begin{array}{c|r|c}
 \text{Even indices} & \text{Lower bound for }y &
 \text{Lower bound for }T\\ \hline
 m\ge200&2&1.31\\
 40\le m\le198&1000&7.60\\
 26\le m\le38&20000&10.5\\
 24&300000&13.3\\
 22&10^8&19\\
 20&3\cdot10^{13}&31
\end{array}
\]
To check the remaining ranges, define \(G_0(X)=0\), \(G_1(X)=1\)
and \(G_{j+2}(X)=XG_{j+1}(X)-G_j(X)\). Then
\(G_m(2y)-s=z^k\). In the two largest ranges for \(y\), a linear
factor restricts the search. Take \(a=s\) for \(m=20\) and
\(a=-s\) for \(m=22\). The recurrence and its derivative give
\(G_m(a)=s\) and \(G'_m(a)=7\) in both cases. Thus
\[
 G_m(2y)-s=(2y-a)B,\qquad B\equiv7\pmod{2y-a}.
\]
Only seven can divide both factors. Every other prime dividing
\(2y-a\) therefore occurs with exponent divisible by \(k\).
We need only enumerate
\(2y-a=7^e A^k\) with \(e\ge0\), \(A\) positive and odd,
\(7\nmid A\) and \(k\ge3\), up to the stated endpoint for \(y\).
For \(A=1\) a single test suffices at each \(e\).
At the other indices we test every \(y\) from two through the
endpoint. The table gives the results for both choices of sign.
\[
\begin{array}{c|r|r}
 \text{Even indices}&\text{Tests for both signs, with repetitions}
 &\text{Perfect powers}\\ \hline
 40\le m\le198&159840&0\\
 26\le m\le38&279986&0\\
 24&599998&0\\
 22&1568&0\\
 20&79536&0
\end{array}
\]
All tests use integer arithmetic. Each value is odd and greater
than one, with bit length \(b\le2300\). A prime occurring once
rules out a perfect power. For the other values we test squares
and powers of odd bases from three through \(63\). Any remaining
perfect power can be written as \(A^p\) with \(A\ge65\)
and \(p\) an odd prime. The lower bound on the base gives
\(6p<b\). For each such \(p\) we test for a \(p\)th power modulo
each of the first four primes congruent to one modulo \(2p\).
We check survivors by bisection on the integers from two through
\(2^{\lceil b/p\rceil}\). A separate check with
\texttt{gmpy2.is\_power} using GMP \cite{gmp} gives the same counts.
\end{proof}

\section{Factorizations and power gaps at small indices}\label{app:odd-arith}

For \(y^2-1\) the parity of the Pell index determines how we can
factor the shifted coordinate. At an odd index we isolate a
perfect power in a shorter Pell sequence. At an even index we
obtain two coprime factors that must be powers simultaneously.
The comparison of their roots also suggests how to treat \(y^2+1\)
when the exponent and the polynomial degree have a common factor.

\subsection*{Odd Pell indices when the discriminant is one below a square}

Let \(y\ge2\) be an integer and put \(D=y^2-1\).
As in Section~\ref{sec:coeff}, write
\[
 \alpha=y+\sqrt D,\qquad
 x_j+v_j\sqrt D=\alpha^j\qquad(j\ge0).
\]
Here \(\alpha\) is the fundamental unit of norm one. Both coordinates
increase strictly for \(j\ge1\) and satisfy the same recurrence
\(C_{j+2}=2yC_{j+1}-C_j\), with \(x_0=1\), \(x_1=y\),
\(v_0=0\) and \(v_1=1\).

\begin{lemma}\label{lem:odd-pell-minus}
For every odd index \(m\ge1\), integer \(k\ge3\), positive integer
\(z\) and sign \(s=\pm1\), the equality \(v_m=z^k+s\) holds if and
only if \(m=3\), \(s=-1\) and \(z^k=4y^2\). In this case
\(x_m=4y^3-3y\).
\end{lemma}

\begin{proof}
At \(m=1\) we would have \(z^k=0\) or \(2\). For \(m=2n+1\)
with \(n\ge1\), the indices \(n+1,n\) have sum \(m\) and
difference one. Adding and subtracting the second coordinates
of \(\alpha^{n+1}\alpha^n\) and \(\alpha^{n+1}\alpha^{-n}\) gives
\[
 v_{2n+1}+1=2x_n v_{n+1},\qquad
 v_{2n+1}-1=2x_{n+1}v_n
\]
as in Hai and Walsh \cite[Lemma~2.1(6)]{hai-walsh}.
Thus \(z^k=2x_hv_\ell\), where \((h,\ell)=(n,n+1)\) if \(s=-1\)
and \((h,\ell)=(n+1,n)\) if \(s=1\).
If \(\ell\) is odd, then \(h\) is even and the recurrence shows
that \(v_\ell\) and \(x_h\) are both odd. This would give
\(\operatorname{ord}_2(z^k)=1\).
Hence \(\ell=2r\) with \(r\ge1\), \(h=2r\pm1\), and
\[
 z^k=4x_hx_rv_r.
\]
The norm identity gives \(\gcd(x_r,v_r)=1\). To isolate a
\(k\)-th power we compare \(x_h\) with both coordinates. Using
\(v_{2r}=2x_rv_r\) and \(x_{2r}=1+2Dv_r^2=2x_r^2-1\), we have
\[
 x_h=yx_{2r}\pm Dv_{2r}\equiv y\pmod{v_r},\qquad
 x_h\equiv-y\pmod{x_r}.
\]

Suppose first that \(r\) is odd. The recurrence gives
\(v_r\equiv(-1)^{(r-1)/2}\pmod{2y}\). The first congruence
above now shows that \(v_r\) is coprime to
\(4x_hx_r\). Consequently \(v_r=a^k\) for a positive integer \(a\).
If \(r>1\), then \(a>1\) and
\(X^2-DY^{2k}=1\) has the distinct positive solutions
\((y,1)\) and \((x_r,a)\). Bennett's theorem
\cite[Theorem~1.4]{bennett2005} places these at indices one and two.
This contradicts the oddness of \(r\), so \(r=1\).

If \(r\) is even, then \(x_r\equiv(-1)^{r/2}\pmod{2y}\).
The second congruence shows that \(x_r\) is coprime to
\(4x_hv_r\), so \(x_r\) is a \(k\)-th power.
Bennett \cite[Proposition~3.2]{bennett2005} gives \(r=2\),
\(D=6083\), \(y=78\) and \(k=3\). Now \(v_2=156\) and \(x_2\)
is odd. For \(h=3,5\) the quotient \(x_h/y\) is respectively
\(4y^2-3\) or \(16y^4-20y^2+5\), both odd. Hence
\(\operatorname{ord}_2(4x_hx_2v_2)=2+1+2=5\), which excludes a cube.

It remains to consider \(r=1\). For \(h=1\) we get \(m=3\) and
\(s=-1\). The identities \(v_3=4y^2-1\) and \(x_3=4y^3-3y\)
give both directions of the assertion in this case.
For \(h=3\) we get \(m=5\) and \(s=1\). Writing \(a=2y\), we have
\[
 z^k=a^2(a^2-3).
\]
The factors differ by three. If \(3\nmid a\), they are coprime
and hence both positive \(k\)-th powers. This is impossible since
the smallest gap between distinct positive \(k\)-th powers is
\(2^k-1>3\). If \(3\mid a\), then
\(\operatorname{ord}_3(a^2-3)=1\) and no other prime divides both
factors. Removing the single factor of three leaves a \(k\)-th
power, so \(a^2-3=3w^k\) for a positive integer \(w\), and
\[
 w^k+1=3(a/3)^2.
\]
Since \(a\ge6\), we have \(w>1\). The equation gives \(3\nmid w\)
and \(\gcd(w,a/3)=1\), so \(w\) is coprime to \(3(a/3)\).
For \(k\ge4\), Bennett and Skinner
\cite[Theorem~1.1 with \(C=3\)]{bennett-skinner} exclude this equation.
For \(k=3\), we also need the prime exponents in the first
factor \(a^2\). The original product gives
\(2\operatorname{ord}_3(a)+1\equiv0\pmod3\) and
\(2\operatorname{ord}_q(a)\equiv0\pmod3\) at each prime \(q\ne3\).
Hence \(a/3=u^3\) for a positive integer \(u\), giving
\(3(u^2)^3-w^3=1\).
By Bennett \cite[Theorem~2.1]{bennett2005} the inequality
\(\lvert3A^3-B^3\rvert\le2\) has at most one solution in positive
integers. The pair \((1,1)\) already gives the value \(2\), so
\((u^2,w)\) cannot give the value one. The cubic case also follows
from Bennett, Pink and R\'abai \cite[Theorem~1.4]{bpr}, whose
additional pair \((2,3)\) at bound three gives absolute value three.
\end{proof}

\subsection*{Even Pell indices when the discriminant is one below a square}

\begin{lemma}\label{lem:even-pell-minus}
Let \(y\ge2\) be an integer and \(m\) an even integer with
\(4\le m\le18\). For either sign \(s=\pm1\),
the integer \(v_m-s\) is never a \(k\)-th power for odd \(k\ge3\).
\end{lemma}

\begin{proof}
Write \(m=2n\) and \(a=2y\). We use the factorization of Hai and
Walsh \cite[Lemma~2.1(7)]{hai-walsh} in the form
\[
 v_{2n}-s=AB,\qquad A=v_n+sv_{n-1},\qquad B=v_{n+1}-sv_n.
\]
Indeed, \(v_n(v_{n+1}-v_{n-1})=v_{2n}\) and
\(v_{n-1}v_{n+1}-v_n^2=-1\), as follows from
\(v_j=(\alpha^j-\alpha^{-j})/(\alpha-\alpha^{-1})\).
Both factors are positive. Since \(B+sA=av_n\), any common prime
divisor divides \(a\) or \(v_n\).
The recurrence gives \(\gcd(v_n,v_{n-1})=1\) and the cycle
\(0,1,0,-1\) for \(v_j\bmod a\). Thus \(\gcd(A,v_n)=1\)
and \(A\equiv\pm1\pmod a\), proving \(\gcd(A,B)=1\).
If \(v_{2n}-s=z^k\), both \(A\) and \(B\) must be \(k\)-th powers.

For \(2\le n\le9\), choose any prime \(p\mid k\). Then \(p\ge3\)
and \(A,B\) are both \(p\)-th powers. Put \(t=1/\alpha<1/3\).
The formula for \(v_j\) gives
\[
 A=\alpha^{n-1}\frac{1-st^{2n-1}}{1-st},\qquad
 B=\alpha^n\frac{1+st^{2n+1}}{1+st}.
\]
The two fractions lie on opposite sides of \(1\), both between
\((1+t)^{-1}\) and \((1-t)^{-1}\).
For \(p\ge n(n-1)\), compare the integers \(A^{n/p}\) and
\(B^{(n-1)/p}\). They lie on opposite sides of the same power
of \(\alpha\), yet their distance is less than one.
Put \(u=n/p\) and \(b=n(n-1)/p\le1\). Since \((n-1)/p\le u\),
dividing both integers by \(\alpha^b\) places them in
\([(1+t)^{-u},(1-t)^{-u}]\). Hence
\[
 0<\big|A^{n/p}-B^{(n-1)/p}\big|
 \le\alpha^b\big((1-t)^{-u}-(1+t)^{-u}\big)
 \le\frac{2u\alpha^b t}{1-t^2}<1.
\]
Indeed, every nonconstant coefficient of \((1-t)^{-u}\) is at most
\(u\) by the binomial series \cite[(4.6.7)]{dlmf}, and only the odd powers contribute
to the difference. For \(n\ge3\) we have \(\alpha^bt\le1\) and \(u\le3/7\),
since \(p\ge7\) for \(n=3\) and \(u\le1/(n-1)\) for \(n\ge4\).
The bound is therefore at most \((6/7)(9/8)<1\).
For \(n=2\) we have \(u=b=2/p\le2/3\) and
\(t\le2-\sqrt3<8/27\). Hence \(\alpha^bt=t^{1-b}<2/3\),
and the bound is strictly below \((4/3)(2/3)(9/8)=1\).

The remaining primes \(3\le p<n(n-1)\) occur only for \(n\ge3\).
We now combine powers of \(A\) and \(B\) so that taking a
\(p\)-th root leaves an integral power of \(\alpha\) as the leading
term. We can then use traces to approximate the root by a rational
number with denominator independent of \(y\).
The approximation follows the idea of Runge's method \cite{runge}.
For related arguments using the polynomial part at infinity and
a gap between powers, see
\cite[\S6, pp.~344--345]{hlt} and the treatment of Lehmer terms
in \cite[Theorem~7.3]{gheisari}.
For \(h=i+j\) the leading exponent of \(A^iB^j\) is
\((n-1)i+nj=nh-i\), so we want \(i\equiv nh\pmod p\).
Choose the least \(h\) in \(1,\ldots,p-1\) for which the least
nonnegative residue \(i\) of \(nh\bmod p\) satisfies \(i\le h\).
The choice \(h=p-1\) always works. Set \(j=h-i\) and \(r=(nh-i)/p\).
Then \(1\le r<n\), and
\[
 Q=(A^iB^j)^{1/p}\in\mathbb Z,\qquad
 rp=(n-1)i+nj.
\]
The denominators in \(A,B\) contribute the factor \(F(st)\)
to \(Q\). Define its rational coefficients \(c_\ell\) by
\[
 F(X)=(1-X)^{-i/p}(1+X)^{-j/p}
     =\sum_{\ell\ge0}c_\ell X^\ell.
\]
Taking absolute values in the two binomial series bounds
\(\lvert c_\ell\rvert\) by the corresponding coefficient of
\((1-X)^{-h/p}\), which is at most one.
Write \(H\) for the least common denominator of \(c_0,\dots,c_r\)
and put \(\delta=\lvert c_{r+1}-c_{r-1}\rvert\).
In the expansion of \(\alpha^r F(st)\), replace each positive
power of \(\alpha\) by its trace and keep the constant term.
Since \(\alpha^b+\alpha^{-b}=2x_b\) for every positive integer \(b\),
the resulting rational number
\[
 R=s^rc_r+\sum_{\ell=0}^{r-1}s^\ell c_\ell
     (\alpha^{r-\ell}+\alpha^{\ell-r})
\]
satisfies \(HR\in\mathbb Z\). To show that the distance from
\(Q\) to \(R\) is positive but less than \(1/H\), we retain the
linear term in the error. We claim that
\[
 \big|Q-R-s^{r+1}(c_{r+1}-c_{r-1})t\big|<4t^2.
\]
Indeed,
\[
 Q=\alpha^rF(st)(1-st^{2n-1})^{i/p}(1+st^{2n+1})^{j/p}.
\]
Of the last two factors, one is at most one and the other at
least one, so their product lies between them. Each differs from
one by at most \(t^{2n-1}\) since the exponents lie between zero
and one. Hence
\[
 \big|Q-\alpha^r F(st)\big|
 \le t^{2n-1-r}/(1-t)\le t^3/(1-t).
\]
In \(\alpha^r F(st)-R\) the constant and negative powers of \(t\)
cancel. The first omitted term of the series and the conjugate
of the term in \(\alpha\) give the coefficient
\(s^{r+1}(c_{r+1}-c_{r-1})\) of \(t\).
All higher coefficients have absolute value at most two, giving
a remaining error at most \(2t^2/(1-t)\). The claim follows from
\(t<1/3\).

Differentiating \(F\) gives a recurrence for computing the
coefficients exactly. Starting at \(c_0=1\), \(c_1=(i-j)/p\), compute
\[
 p(\ell+1)c_{\ell+1}=(i-j)c_\ell+
     \big(p(\ell-1)+h\big)c_{\ell-1}\qquad(1\le\ell\le r).
\]
Over the \(68\) pairs \((n,p)\) in the ranges above we obtain
\[
 \max H=16807,\qquad
 \min\delta=\frac{1214}{103823}>\frac1{100},\qquad
 \max H\delta=\frac{20270}{23}<882.
\]
If \(y>500\), then \(\alpha>2y-1>1000\). Since \(\delta>4t\),
the linear term dominates the error. The two bounds involving
\(H\) now give
\[
 0<H\lvert Q-R\rvert<882/1000+4\cdot16807/10^6<1,
\]
contradicting \(H(Q-R)\in\mathbb Z\).

Finally, for each of the same \(68\) pairs \((n,p)\), each integer
\(2\le y\le500\) and both signs \(s\), we compute \(N=v_{2n}-s\)
by the recurrence for \(v_j\). Integer bisection gives the largest
\(b\) with \(b^p\le N\). None of the \(68\cdot499\cdot2=67864\)
tests gives \(b^p=N\).
\end{proof}

\subsection*{Common prime divisors of the exponent and the polynomial degree}

For \(D=y^2+1\) the second Pell coordinate at index \(m\) is
\(W_{2m}(y)\), a polynomial of degree \(2m-1\) by
Section~\ref{sec:coeff}. When a prime divides both the degree and
the exponent, the corresponding root already has an integral
power of \(y+\sqrt D\) as its leading term. We can apply the
trace argument directly.

\begin{lemma}\label{lem:odd-plus-degree}
Let \(2\le m\le16\), \(y,z\ge1\) and \(k\ge2\) be integers.
If \(W_{2m}(y)=z^k+s\) for \(s=\pm1\), then
\(\gcd(k,2m-1)=1\).
\end{lemma}

\begin{proof}
Suppose that a prime \(p\) divides both \(k\) and \(d=2m-1\).
Write \(d=pr\) and \(r=2h+1\). Put \(\alpha=y+\sqrt{y^2+1}\)
and \(t=1/\alpha<1/2\). Since the conjugate of \(\alpha\) is
\(-\alpha^{-1}\), we have
\(W_{2m}(y)=(\alpha^{2m}-\alpha^{-2m})/(\alpha+\alpha^{-1})\).
Thus the positive integer \(Q=z^{k/p}\) satisfies
\[
 Q=\alpha^r(1+t^2)^{-1/p}
   \big(1-st^d(1+t^2)-t^{2d+2}\big)^{1/p}.
\]
The shift occurs only in the last factor. Replacing that factor
by one changes \(Q\) by less than
\(3t^2/2\). Indeed, \(\lvert v^{1/p}-1\rvert\le\lvert v-1\rvert\)
for \(v>0\), and \(t^{d-r}(1+t^2+t^{d+2})<3t^2/2\)
since \(d-r\ge2\).

Let \((1+X)^{-1/p}=\sum_{\ell\ge0}c_\ell X^\ell\), so that
\[
 c_0=1,\qquad c_{\ell+1}=-\frac{p\ell+1}{p(\ell+1)}c_\ell.
\]
The absolute values decrease strictly. The positive powers
of \(\alpha\) in the expansion all have odd exponents, since
the expansion proceeds in powers of \(t^2\) and \(r\) is odd.
For odd positive integers \(b\), the trace
\(\alpha^b-\alpha^{-b}\) is an integer.
Consequently, if \(H\) is the least common denominator of
\(c_0,\dots,c_h\), then \(HR\in\mathbb Z\) for
\[
 R=\sum_{\ell=0}^h c_\ell(\alpha^{r-2\ell}-\alpha^{2\ell-r}).
\]
The minus sign in the trace makes the two contributions to
the linear term add. Thus \(\alpha^r(1+t^2)^{-1/p}-R\) begins
with \((c_h+c_{h+1})t\). The remaining terms involve only odd powers
of \(t\), with coefficients of absolute value at most two.
Their sum has absolute value at most
\(2t^3/(1-t^2)<4t^2/3\). Combining the estimates gives
\[
 \big|Q-R-(c_h+c_{h+1})t\big|<3t^2.
\]

Put \(\delta=\lvert c_h+c_{h+1}\rvert\).
For each of the \(17\) pairs \((m,p)\) with \(2\le m\le16\)
and \(p\) a prime divisor of \(2m-1\), we compute \(c_0,\dots,c_{h+1}\)
by the displayed recurrence. The extrema are
\[
 \max H=243,\qquad \min\delta=\frac{14}{729},\qquad
 \max H\delta=\frac{14}{3}.
\]
If \(y\ge80\), then \(t<1/160\). Once again the linear term
dominates the error, since \(\delta>3t\), and
\[
 0<H\lvert Q-R\rvert
 <\frac{14}{3\cdot160}+\frac{3\cdot243}{160^2}<1.
\]
This contradicts \(H(Q-R)\in\mathbb Z\).
For each of the same \(17\) pairs, each \(1\le y\le79\) and each
sign \(s\), we evaluate \(W_{2m}(y)-s\) by the recurrence in
Section~\ref{sec:coeff}. Integer bisection gives the floor of
its \(p\)-th root. Raising this integer to the power \(p\) gives
a strictly smaller value in all \(17\cdot79\cdot2=2686\) cases.
\end{proof}

\section{An explicit height bound for the shifted Pell polynomials}
\label{app:odd-height}

After Appendix~\ref{app:odd-bound} we have only fifteen polynomials
to consider at indices \(m\ge2\). For the sieve in
Appendix~\ref{app:odd-residues} we still need bounds on the argument
and on the prime exponent. We obtain both from a single estimate
for the logarithm of the absolute value of the polynomial divided
by its degree.

\begin{lemma}\label{lem:odd-height}
Let \(2\le m\le16\), \(d=2m-1\), and \(f=1+F_{2m}\), with
\(F_0=0\), \(F_1=1\) and \(F_{j+2}=XF_{j+1}+F_j\).
Let \(a\) be a nonzero even integer and \(p\ge5\) a prime.
If \(f(a)=w^p\) for an integer \(w\), then
\[
 \log|a|<L:=\frac{p}{d}\log|w|<120.
\]
At \(m=2\) we have \(L<60\) for \(p=5\) and \(L<40\) for \(p\ge7\).
\end{lemma}

\begin{proof}
The first two terms of \(F_{2m}\) are \(X^d+(d-1)X^{d-2}\).
All its coefficients are nonnegative and only odd powers occur,
so \(|f(a)|>|a|^d\) and \(w\) is odd. Every root of \(f\) has
modulus less than two. Indeed, for \(|X|\ge2\) the recurrence gives
\(|F_{j+1}(X)|>|F_j(X)|\) by induction from \(j=0\).
Factoring \(f(a)\) over the roots thus gives \(|a|\ge e^L-2\).
Since \(|w|\ge3\), an upper bound on \(L\) bounds \(p\) as well.
It remains to consider \(L\ge40\).

We use the comparison of local divisibility and height from
Appendix~\ref{app:hw-spectral}. Here we have the factorization of
\(f(a)\) into differences between \(a\) and the roots of \(f\).
We will take a ratio involving two roots. One root determines the
origin of the new coordinate and the other the point at which to
measure divisibility. Averaging over the conjugates will recover
the contribution of every prime dividing \(w\).

\smallskip
\noindent\textit{The two roots.}
We first show that each prime divisor of \(w\) comes from a
single simple root.
By Appendices~\ref{app:index-four} and~\ref{app:hw-fields},
\(f\) is irreducible and \(\Delta=|\operatorname{disc}f|\) is
squarefree. In this range \(\Delta>1\) and \(\gcd(\Delta,6)=1\),
as checked below. For a finite place above \(\ell\), normalize
\(v_\ell(\ell)=1\). At \(\ell\mid\Delta\), the Sylvester matrix
of \(f,f'\) has determinant of valuation one, hence corank one
modulo \(\ell\). Its image consists of multiples of the common
divisor, so \(\gcd(f,f')\) modulo \(\ell\) has degree one.
Over the algebraic closure of the residue field there is just one
double root. All the simple roots lift over an unramified
extension. The difference of the remaining two roots has valuation
\(1/2\) by the discriminant formula. They therefore generate a
ramified quadratic extension of that unramified field, and inertia
exchanges them. Outside \(\Delta\) all roots are unramified
\cite[Propositions~7.31, 7.50 and Theorem~7.58(a)]{hw-milne-ant}.

Put \(d_\ell=p\operatorname{ord}_\ell|w|\). If \(a\) reduced
to the double root, inertia would give equal valuations for the
differences between \(a\) and the two roots above it. These
positive half-integers must equal \(1/2\) since the roots differ
by an element of valuation \(1/2\).
Their sum would give \(d_\ell=1\), impossible for a multiple of \(p\).
Thus for \(\ell\mid w\) exactly one root reduces to \(a\).
This root is simple, and its difference from \(a\) has valuation
\(d_\ell\).

To average over pairs of roots we determine the Galois group of
the splitting field \(K\) of \(f\).
The subgroup generated by the inertia groups at finite
primes is normal. Its fixed field is unramified at all finite
primes, hence is \(\mathbb Q\) by \cite[Theorem~4.9]{hw-milne-ant}.
Thus the group is generated by transpositions and is transitive
by irreducibility. It is therefore \(S_d\), since the graph of the
transpositions is connected and those along a path generate the
transposition of its endpoints
\cite[proof of Theorem~2.1, Steps~1--2]{conrad-inertia}.

Normalize two distinct roots \(\alpha_1,\alpha_2\) to zero and
one. Where \(\alpha_2\) reduces to \(a\), a sixth root of the
normalized value of \(a\) approximates a sixth root of unity. Put
\[
 Q=\frac{a-\alpha_1}{\alpha_2-\alpha_1},\qquad
 Q-1=\frac{a-\alpha_2}{\alpha_2-\alpha_1},\qquad
 t^6=Q,\qquad \zeta=e^{2\pi i/6}.
\]
Taking the sixth root divides the main term in the height by six.
At a prime away from two and three the six roots of unity are
distinct modulo the prime, so whenever \(Q-1\) has positive
valuation, a single factor of \(t^6-1\) retains all of it.
Take a finite Galois closure \(E\) of \(K(\zeta,t)\). At a finite
place \(v\mid\ell\) put \(n_v=[E_v:\mathbb Q_\ell]/[E:\mathbb Q]\)
and \(\nu_v=v_\ell\log\ell\). Averaging over \(v\mid\ell\) with
weights \(n_v\) is the same as averaging over the Galois action on
one such place. In particular, every ordered pair of distinct roots
occurs equally often.

Where the selected roots coalesce, the numerator of \(Q\)
is a unit by the exclusion of the double root. Thus
\(v_\ell(Q)=-1/2\). Since \(K(\zeta)\) has ramification index two
there, \(Q\) is not a square in \(K(\zeta)\). An automorphism over
\(K(\zeta)\) negating \(t^3\) multiplies \(t\) by a sixth root of
unity whose cube is \(-1\). Cubing the automorphism takes \(t\) to \(-t\).

\smallskip
\noindent\textit{The mark and its height.}
For the change of coordinates and the metric, compare
\cite[Definitions~15.5 and~15.7]{emwopenai}. Bo He uses a related
sixth-root construction for the square condition on Lucas polynomials
\cite[\S4.3, (4.6)--(4.8)]{he2026}. Here we take the sixth root of
a ratio defined by two roots of \(f\).
To obtain rational flags from the sixth roots of unity, we apply
\cite[Theorem~2.1]{abspectral} with the constant mark
\(P(t)\), where
\[
 M=\begin{pmatrix}1&\zeta\\1&\zeta^{-1}\end{pmatrix},
 \qquad P(u)=[(u,1)M].
\]
The norm on rows is \(|\det M|^{1/2}\|X M^{-1}\|_2\).
Its Hermitian matrix is real since the rows of \(M\) are
conjugate, and its determinant is one. At any embedding the rows
of \(M\) are unchanged or exchanged. For \(\eta\in\mu_6\), the
flag \(P(\eta)\) is rational because conjugating its row multiplies
it by \(\eta^{-1}\). At a place where the roots coalesce, \(t\)
has valuation \(-1/12\), so \(t\notin\mathbb Q(\zeta)\).
Inverting the change of coordinates shows that the mark is nonrational.

Only the denominator of \(Q\) can contribute to the finite part
of the height of \((t,1)\). Since \(M\) is integral, the finite
contribution to \(h(P(t))\) is thus at most
\(\sum_v n_v\nu_v(\alpha_2-\alpha_1)/6\). At every archimedean
embedding \(\iota\) we have
\[
 |\iota(t)|^6\ge (e^L-4)/4,\qquad
 \tfrac12\log(1+|\iota(t)|^2)
 \le\log|\iota(t)|+\tfrac1{2|\iota(t)|^2}
 <\log|\iota(t)|+0.001.
\]
In the mean of \(\log|\iota(t)|\), the numerator of \(Q\)
contributes \(L/6\) by the norm formula for \(f(a)\).
By the product formula the denominator contributes exactly the
negative of the finite upper bound. Including the determinant gives
\[
 h(P(t))\le L/6+0.001+\tfrac14\log3<L/6+0.28 .
\]

\smallskip
\noindent\textit{Rational flags and contact.}
Where \(\ell\mid w\) and \(\alpha_2\) reduces to \(a\), the
denominator of \(Q-1\) is a unit, so \(v_\ell(Q-1)=d_\ell\).
Allowing for the loss at three, set
\[
 c_v=(d_\ell-\tfrac32\mathbf1_{\ell=3})\log\ell .
\]
Elsewhere put \(c_v=0\). Use flag weight \(c_v/2\).
At positive contact with \(\ell\ne3\) we have \(\ell\nmid6\)
since \(w\) is odd. Factoring \(t^6-1\) gives a unique
\(\eta\in\mu_6\) with \(v_\ell(t-\eta)=d_\ell\).
The determinant of \(M\) is then a unit.

If \(\ell=3\) and \(c_v>0\), the polynomial
\(((1+3X)^6-Q)/9\) is integral and reduces to a linear
polynomial of slope two with constant term zero. Hensel lifting
\cite[Proposition~7.31]{hw-milne-ant}
over the unramified field of the two roots gives a sixth root
\(t_0\) with \(v_3(t_0-1)=d_3-1\), by the linear term in the
expansion at one. Thus \(t=\eta t_0\) for a unique \(\eta\in\mu_6\).
The determinant of the rows of \(P(t),P(\eta)\) has valuation
\(d_3-1+1/2\). Each row has minimum coordinate valuation at most
\(1/2\) by the determinant of \(M\). Normalizing both rows
therefore leaves valuation at least \(d_3-3/2\).

In both cases take \(P(\eta)\) as the flag. Complete a primitive
integer row representing it to a basis in \(\mathrm{GL}_2(\mathbb Z)\).
The determinant estimate gives the mark coordinates \([1:q]\) with
\(\nu_v(q)\ge c_v\). At zero weight choose a coordinate flag
making \(q\) integral. Above each \(\ell\mid w\), the places
where \(\alpha_2\) reduces to \(a\) have total weight \(1/d\)
under \(n_v\). Hence the total contact is
\[
 L'=\sum_v n_v c_v=L-\tfrac{3}{2d}\mathbf1_{3\mid w}\log3 .
\]

The archimedean term for every flag \(P(\eta)\) is
\((\log2)/2+(\log3)/4\). Its row is primitive away from three.
At three its minimum coordinate valuation is zero if \(\eta\)
reduces to 1 and \(1/2\) if it reduces to \(-1\), by the row
formula and the determinant bound. The automorphism negating
\(t\) pairs the flags for \(\eta,-\eta\) at equal weights.
In each pair the finite contribution at three cancels the
archimedean terms involving \(\log3\). Thus the weighted sum of
the flag heights is \(L'(\log2)/4\).
The product formula applied to the determinant of the mark and a
fixed flag bounds the total weight on that flag by
\((h(P(t))+h(P(\eta)))/2<L'/4\).
The total mark mass computed below is \(5813/3696<L'/4\).
Since the mark and its conjugates are nonrational, no flag also
carries mark mass. This proves stability.

\smallskip
\noindent\textit{First coefficients.}
The order-two pivot also depends on the first coefficient of \(q\).
Put \(p_0=\min(p,7)\). We use
\eqref{hw:uniformizer} and the rules following it to bound the
loss \(\lambda_v\) in
\[
 \nu_v(\partial_{\mathbb Q}q)\ge
 (1-1/p_0)c_v-\lambda_v\log\ell.
\]
At positive contact away from three the field of the two roots
has ramification index at most two. Adjoining \(\zeta,t\) is
unramified over that field since \(Q\) is a unit and
\(\ell\nmid6\). Thus the first bound of \eqref{hw:uniformizer}
gives \(v_\ell(\partial_{\mathbb Q}q)\ge d_\ell-1\).
Since \(d_\ell\ge p_0\), we may take \(\lambda_v=0\).

Next suppose \(\ell\ge5\) and \(c_v=0\). If \(\alpha_1\)
reduces to \(a\), the roots remain distinct and
\(v_\ell(t)=d_\ell/6>0\). We can take
\[
 q=(\zeta t+\zeta^{-1})/(t+1).
\]
The local extension is tame, so the derivative of \(t\) has valuation
at least \(d_\ell/6-1\). The denominator is a unit and \(\zeta\)
is unramified. Thus \(\lambda_v=0\) suffices for \(p\ge7\) and
\(\lambda_v=1/6\) for \(p=5\). Above each \(\ell\mid w\) these
places have mass \(1/d\). Summing over the prime divisors of \(w\)
costs at most \(\mathbf1_{p=5}L/30\) since \(d_\ell\ge p\).

The remaining loss for \(\ell\ge5\) comes from the discriminant.
If \(Q\) is a unit, adjoining \(t\) is unramified over the field
of the two roots and \(\zeta\). The derivative is integral unless
a selected root belongs to the coalescing pair, in which case
\(\lambda_v=1/2\) suffices. If the selected roots themselves
coalesce, use \(11/12\), since the ramification index is at most
twelve. For \(\ell\mid\Delta\), precisely \(2(d-2)\) of the
\(\binom d2\) possible coalescing pairs meet the selected pair in
one root, and one pair meets it in two. Their combined allowance
averages at most
\[
 \frac{2(d-2)/2+11/12}{\binom d2}
 =\frac{2d-13/6}{d(d-1)} .
\]

At two and three take \(\lambda_v=1\).
If \(Q,Q-1\) are units, then \(t+1\) is a unit and we use the
same formula for \(q\). The identity \(t^6=Q\) gives
\(v_\ell(\partial_{\mathbb Q}t)\ge-1\) since \(Q\) is unramified.
The coefficients of \(\zeta,\zeta^{-1}\) have valuations at least
\(-1/2\). This covers all places above two since \(w\) is odd.
At three, if \(c_v>0\), the field of the mark is at most
tamely quadratic over an unramified field by
the construction of \(t_0\), so \eqref{hw:uniformizer} suffices.
If \(v_3(Q)>0\), work in \(J=\mathbb Q_3(\alpha_1,\alpha_2,\zeta,t)\).
The two roots generate an unramified field. Adjoining \(\zeta\)
has degree at most two, and then adjoining \(t\) has degree
dividing six since all sixth roots of unity are present
\cite[Tag~09I6]{odd-stacks}. Thus
the ramification index of \(J\) divides twelve and \eqref{hw:uniformizer} gives
\(v_3(\partial_{\mathbb Q}t)\ge d_3/6-2\). Write
\(\partial=\partial_{\mathbb Q}\). Expanding the quotient for \(q\)
to first order using \cite[Lemma~15.12]{emwopenai} gives, up to
an integral summand,
\[
 \partial q=\frac{\zeta-\zeta^{-1}}{(1+t)^2}\,\partial t
       +\frac{t\,\partial\zeta+\partial(\zeta^{-1})}{1+t}.
\]
Since \(1+t\) is a unit and \(v_3(\zeta-\zeta^{-1})=1/2\),
the two terms have valuations at least \(d_3/6-3/2\ge-2/3\)
and \(-1/2\), respectively. This proves the required bound.
Summing the losses gives
\[
 \sum_v n_v\lambda_v\log\ell\le
 \mathbf1_{p=5}L/30+\log6+B_d,\qquad
 B_d=\frac{2d-13/6}{d(d-1)}\log\Delta .
\]

\smallskip
\noindent\textit{The spectral estimate.}
Take orders \(1,2,1\) on the successive frequency intervals with
endpoints \(3/4,11/10,14/5,16/5\) and zero elsewhere.
Write \(A(u)\) for the order and \(dR=du/u^2\).
The total mass \(R=\int A\,dR\) is \(5813/3696\), and the measure
\(R_2\) of the order-two interval is \(85/154\). Put
\[
 \begin{aligned}
 g_1(u)&=\min(u/2,2-u/2),\qquad
 g_2(u)=\min(u,2-2/p_0,4-u),\\
 H&=\tfrac12\int_{A>0}g_{A(u)}(u)\,dR-\tfrac14\log2 .
 \end{aligned}
\]
By \eqref{hw:isolated} with the rational frame
\cite[Lemma~2.4]{abspectral}, the isolated pivot sum at order one
is at least \(c_v g_1(u)/2\), and at order two it is at least
\(c_v g_2(u)/2-\lambda_v\log\ell\). Restricting the input to the
kernel of previous slots can only increase the pivots.
The subtraction in \(H\) accounts for the flag heights, and only
the order-two interval incurs the loss \(\lambda_v\log\ell\).
Theorem~2.1 of \cite{abspectral} therefore gives
\[
 H L'\le R(L/6+0.28)
 +R_2\big(\mathbf1_{p=5}L/30+\log6+B_d\big)
 +\tfrac12(C+D_++S).
\]

Here \(C,D_+\) are the archimedean sums from
\cite[(2.3)--(2.4)]{abspectral} evaluated as in
Appendix~\ref{app:hw-spectral} for a single list of intervals in
reciprocal frequency. Writing \(I=(a_0,b_0,n)\),
\(J=(c_0,d_0,h)\) in that list, the scalar term
\cite[(2.2)]{abspectral} is
\[
 S=\sum_{\ell^j\in\{2,3,4\}}\log\ell
 \sum_{I,J}nh
 [\min(b_0,d_0/\ell^j)-\max(a_0,c_0/\ell^j)]_+ .
\]
The frequency ratio is below five, so no other prime powers enter.
On a linear piece \(A_0u+B_0\), the integral from \(c\) to \(b\)
against \(dR\) equals \(A_0\log(b/c)+B_0(1/c-1/b)\).
Using the logarithm bounds of Appendix~\ref{app:hw-spectral} gives
\[
 \begin{gathered}
 C<-2.36755,\qquad D_+<0.43782,\qquad S<0.88132,\\
 0.32970<H<0.32971\quad(p=5),\qquad
 0.33980<H<0.33981\quad(p\ge7).
 \end{gathered}
\]
For \(m=2,\ldots,16\), compute \(\Delta\) as the absolute
determinant of multiplication by \(f'\) in the power basis
modulo \(f\). This gives \(\Delta>1\), \(\gcd(\Delta,6)=1\)
and \(B_d<8.24\) in all fifteen cases, with \(B_3<2.61\) from
\(\Delta=59\). Substituting for \(L'\) and collecting the terms
proportional to \(L\) gives
\[
 (H-R/6-\mathbf1_{p=5}R_2/30)L
 < -0.524+0.28R+R_2(\log6+B_d)+0.51(\log3)/d .
\]
The coefficient of \(L\) exceeds \(0.0491\) for \(p=5\) and
\(0.0776\) for \(p\ge7\). The right hand side is below \(5.6\)
for \(d\ge5\) and below \(2.55\) for \(d=3\), as required.
\end{proof}

\section{Prime powers in the shifted Pell polynomials}\label{app:odd-residues}

\subsection{The unit class of an odd prime power}

Put \(F_0=0\), \(F_1=1\), \(F_{j+2}=XF_{j+1}+F_j\) and
\(f=1+F_{2m}\), as in Appendix~\ref{app:hw-fields}.
Since \(F_{2m}\) is odd and \(F_{2m}(2y)=W_{2m}(y)\), the equation
\(W_{2m}(y)=z^p+s\) with \(s=\pm1\) and \(p\) odd gives
\(f(a)=w^p\) for \(a=-2sy\) and \(w=-sz\).

For \(m\ge3\) the next lemma makes \((a-\theta)/(-\theta)\)
a \(p\)th power, where \(\theta\) is a root of \(f\).
At \(a=0\) this quotient equals one, so zero passes every local
test. Whenever a test leaves a single residue modulo a prime,
that prime must divide \(a\). We can then compare the product of
these primes with the bound on \(|a|\). The lemma imposes no
sign or parity condition on \(a\).

\begin{lemma}\label{lem:odd-unit-class}
Let \(3\le m\le16\), let \(5\le p\le3500\) be a prime with
\(p\nmid 2m-1\), and let \(\theta\) be a root of \(f\).
If \(a,w\in\mathbb Z\) satisfy \(f(a)=w^p\), then \(p^2\mid a\) and
\[
 a-\theta=(-\theta)\gamma^p
 \qquad\text{for some }\gamma\in\mathbb Z[\theta].
\]
\end{lemma}

\begin{proof}
Put \(g=m-1\), \(K=\mathbb Q(\theta)\) and \(\mathcal O=\mathcal O_K\).
Lemma~\ref{lem:hw-fields} gives \(\mathcal O=\mathbb Z[\theta]\),
class number one and signature \((1,g)\). Since
\(\mathcal O/(a-\theta)\simeq\mathbb Z/(f(a))\), at most one prime
ideal above each rational prime divides \((a-\theta)\), and its
residue degree is one. Thus the ideal norm \(|w|^p\) forces each
valuation to be a multiple of \(p\)
\cite[Propositions~4.1(c) and~4.2]{hw-milne-ant}. Since the ideals are principal
and \(f(0)=1\) makes \(-\theta\) a unit, we obtain
\[
 a-\theta=(-\theta)u\rho^p,\qquad
 u\in\mathcal O^\times,\quad \rho\in\mathcal O.
\]
We need to prove that \(u\) is a \(p\)th power.
Dirichlet's unit theorem \cite[Theorem~5.1]{hw-milne-ant} gives
\(\dim_{\mathbb F_p}\mathcal O^\times/\mathcal O^{\times p}=g\),
since the only roots of unity are \(\pm1\).

We use the \(g\) unit polynomials \(u_i\) of Appendix~\ref{app:hw-fields}.
To reproduce them in PARI/GP \cite{pari}, take
\(\texttt{K = bnfinit(f,1)}\) and use \(\texttt{lift(v*norm(v))}\)
for each entry \(v\) of \(\texttt{K.fu}\). Check that the coefficients
are integers and \(\operatorname{Res}(f,u_i)=1\). For \(m=3\) use
\(u_1=-X^3-3X\), \(u_2=-X\) in this order.

We detect unit classes by comparing the \(p\)th power map with
a lift of Frobenius modulo \(p^2\). To lift Frobenius in one
Newton step, first remove any repeated factor modulo \(p\).
We use exact arithmetic in python-flint 0.8.0 \cite{flint}
for each pair \((m,p)\). Over \(\mathbb F_p\) put
\(G=\gcd(\bar f,\bar f')^2\) and
\(h=\bar f/G\), where a bar denotes reduction modulo \(p\).
We check that \(G\) divides \(\bar f\), that \(h\) is squarefree and
that \(\gcd(h,G)=1\). Let \(H\) be the monic factor of \(f\) modulo
\(p^2\) lifting \(h\) \cite[Theorem~7.33]{hw-milne-ant}.
For monic lifts \(h_0,G_0\) of \(h,G\), write
\(H=h_0+pE\), where \(\deg E<\deg h\) and
\[
 E\equiv\frac{f-h_0G_0}{p}\,G^{-1}\pmod{p,h}.
\]
We check \(H\mid f\) modulo \(p^2\) by division.
Set \(R=(\mathbb Z/p^2\mathbb Z)[X]/(H)\) and \(A=R/pR\).
In \(R\) put
\[
 S=X^p-H(X^p)H'(X^p)^{-1}.
\]
The derivative is a unit by squarefreeness. Since \(H(X^p)\in pR\),
the quadratic and higher terms in the Newton correction vanish
in \(R\), giving \(H(S)=0\). Hence \(X\mapsto S\) defines an endomorphism
\(\sigma\) of \(R\) lifting Frobenius on \(A\).

For \(v\in R\) put
\[
 \partial v=\frac{v^p-\sigma(v)}p\pmod p\in A,\qquad
 L(v)=\frac{\partial v}{\overline{\sigma(v)}}\quad(v\in R^\times).
\]
This difference uses the opposite sign from the Frobenius formula
for a \(p\)-derivation \cite[Definition~2.1 and Remark~2.2]{bhatt-scholze}.
Here we only need the quotient modulo \(p\).
The numerator vanishes modulo \(p\), so we can divide by \(p\)
coefficientwise in the power basis of \(R\). Multiplication gives
\(\partial(vt)=\overline{\sigma(v)}\partial t+
\overline{\sigma(t)}\partial v\), so \(\partial(t^p)=0\) for every
\(t\) and \(L\) is additive on products of units. Under the map
\(\mathcal O\to R\) defined by \(\theta\mapsto X\), we check that
the columns \(L(u_i)\) in the power basis of \(A\) have rank \(g\).
Since the space of unit classes has dimension \(g\), the \(u_i\)
represent a basis. We may replace \(u\) by \(\prod_i u_i(\theta)^{e_i}\) for
\(0\le e_i<p\), absorbing a \(p\)th power of a unit into \(\rho^p\).

Applying \(\partial\) to the factorization of \(a-\theta\)
eliminates the \(p\)th power. With \(B=\bar a-\bar S\), the
reduction of the Frobenius lift of \(a-X\), the product rule gives
the linear system over \(\mathbb F_p\)
\begin{equation}\label{eq:odd-unit-system}
 \sum_i e_i B L(u_i)=\partial(a-X)-B L(-X).
\end{equation}
We have avoided dividing by \(B\), so this works even when \(p\mid f(a)\).

Write \(a=b+pj\pmod{p^2}\) with \(0\le b<p\).
Raising \(w^p\equiv w\pmod p\) to the
\(p\)th power gives \((w^p)^p\equiv w^p\pmod{p^2}\).
Expanding \(f(b+pj)\) modulo \(p^2\) therefore requires \(j\) to satisfy
\[
 j f'(b)\equiv\frac{f(b)^p-f(b)}p\pmod p .
\]
If \(f'(b)\equiv0\pmod p\), we discard \(b\) when the right side is
nonzero modulo \(p\) and retain all \(p\) residues \(j\) otherwise.
For each such \(j\) we solve \eqref{eq:odd-unit-system} by row
reduction. When \(B\) is invertible, division by \(B\) lets us
reuse the row reduction of the matrix with columns \(L(u_i)\).
The calculation checks \(10\,997\,462\) residues over \(6\,806\)
pairs \((m,p)\), confirming rank \(g\) for the columns \(L(u_i)\)
in every case. The solution \(a\equiv0\pmod{p^2}\) with
\(e_i=0\) for all \(i\) always occurs. The only other solutions are at
\(m=3\) and are
\[
\begin{array}{c|r|rr}
 p & a\bmod p^2 & e_1 & e_2 \\ \hline
 67  & 1062  &33&36\\
 79  & 2895  &62&71\\
 251 & 25198 &67&103
\end{array}.
\]

For \(p=79,251\) we now use the double root of \(f\) at \(c=71,33\),
respectively, omitted in constructing \(h\).
The map \(V\mapsto V'(c)/V(c)\)
is well defined on elements of \(\mathcal O\) nonzero at \(c\),
since \(f(c)=f'(c)=0\) modulo \(p\). It is additive on products and
vanishes on \(p\)th powers. It must therefore agree on
\((a-X)/(-X)\) and the corresponding unit product. The quotient
gives \(14,177\), respectively, and the products give \(43,179\),
excluding both rows.

For \(p=67\) reduce modulo the irreducible cubic factor
\(X^3+32X^2+11X+35\) of \(f\) over \(\mathbb F_{37}\), and write
\(r\) for the image of \(X\). Since \(a-r\) is nonzero and
\(37^3-1=67\cdot756\), raising to the power \(756\) eliminates
the unknown \(67\)th power. This would give
\[
 (a-r)^{756}
 =\bigl((-r)u_1(r)^{33}u_2(r)^{36}\bigr)^{756}
 =33r^2+26r+28 .
\]
Successive squaring for \(a=0,\ldots,36\) gives no match. This leaves
only \(a\equiv0\pmod{p^2}\) and the trivial unit class, proving the lemma.
\end{proof}

\subsection{Excluding all nonzero even abscissae by congruences}

\begin{lemma}\label{lem:odd-sieve}
Let \(2\le m\le16\) and \(p\ge5\) be a prime with \(p\nmid 2m-1\).
For \(f=1+F_{2m}\), there is no nonzero even integer \(a\) for which
\(f(a)\) is a \(p\)th power in \(\mathbb Z\).
\end{lemma}

\begin{proof}
Suppose \(f(a)=w^p\). The coefficients of \(f\) show that \(w\)
is odd and \(|w|\ge3\). Let \(d=2m-1\) and let \(\theta\) be a
root of \(f\). We will use the factorization
\begin{equation}\label{eq:odd-class}
 a-\theta=(-\theta)^i\gamma^p,\qquad \gamma\in\mathbb Z[\theta].
\end{equation}
We sieve separately for each \(i\). The height bound limits \(p\)
and determines how large a modulus we need to recover \(a\).

For \(m\ge3\), Lemma~\ref{lem:odd-height} gives
\(p<120d/\log3<3500\) and \(|a|<e^{120}<2^{174}\).
Lemma~\ref{lem:odd-unit-class} gives \eqref{eq:odd-class} with
\(i=1\) and \(a\equiv0\pmod{2p^2}\), using the parity of \(a\).

For \(m=2\), where \(f=X^3+2X+1\), Lemma~\ref{lem:odd-height} gives
\[
 \begin{array}{c|c|c}
  p& \text{Bound on }p& \text{Bound on }|a|\\ \hline
 5 & p=5 & e^{60}<2^{87}\\
 p\ge7 & p<120/\log3<110 & e^{40}<2^{58}
 \end{array}
\]
where the entries in the last column are strict upper bounds.
As in Appendix~\ref{app:index-four}, \(\mathbb Z[\theta]\) is
the full ring of integers, its ideals are principal and its unit
group modulo signs has rank one. For each prime dividing \(w\)
there is just one prime ideal dividing \(a-\theta\) above it,
of residue degree one. The norm \(w^p\) therefore makes
\((a-\theta)\) a \(p\)th power of an ideal
\cite[Proposition~4.1(c)]{hw-milne-ant}. Since the unit rank is one and \(p\) is odd,
the quotient of the unit group by its \(p\)th powers has order
\(p\). Any nontrivial class generates it. For each of the
\(27\) primes \(5\le p\le109\) we verify that \(-\theta\) is
not a \(p\)th power. We find a prime \(q=hp+1\) with
\(2\le h\le2000\) and a linear factor \(X+c\) of \(f\bmod q\)
for which \(c^h\ne1\bmod q\). Reduction at that factor proves the
claim. Since signs are \(p\)th powers, \eqref{eq:odd-class}
follows with \(0\le i<p\).

At \(m=2,p=5\), write \(\gamma=v_0+v_1\theta+v_2\theta^2\).
Its fifth power modulo \(25\) depends only on the \(v_j\bmod5\).
For \(0\le i,v_0,v_1,v_2<5\), reduce
\(X+(-X)^i(v_0+v_1X+v_2X^2)^5\) modulo \(25\) and \(f\).
Only two choices give a constant polynomial, whose value must
be \(a\) modulo \(25\). They are
\[
 \begin{array}{c|ccc|c}
 i&v_0&v_1&v_2&a\bmod25\\ \hline
 0&4&0&4&22\\
 1&1&0&0&0
 \end{array}.
\]
The even lifts of \(22\) and \(0\) modulo \(25\) are respectively
\(22\) and \(0\) modulo \(50\).
For \(m=2,p\ge7\), we start with \(a\equiv0\bmod2\).

\smallskip\noindent\textit{The local test.}
For auxiliary-prime tests of power values of polynomials, see
\cite[\S5, p.~343]{hlt} and \cite[\S1.5]{coppola-powers}.
We choose primes \(q=hp+1\) because the nonzero \(p\)th powers
then form a subgroup of order \(h\) in \(\mathbb F_q^\times\).
Indeed, each value has at most \(p\) preimages, and every nonzero
value is an \(h\)th root of unity.
Each factor of \(f\bmod q\) gives a separate test for membership
in this subgroup when the value being tested is nonzero.
For any monic factor \(G\) of \(f\bmod q\),
reduce \eqref{eq:odd-class} in \(\mathbb F_q[X]/(G)\) by replacing
\(\theta\) with the class of \(X\). The determinants of multiplication
by \(a-X\) and \(-X\) are \(G(a)\) and \(G(0)\ne0\), respectively.
Hence \(G(a)/G(0)^i\) is a \(p\)th power, possibly zero.
Raising to the power \(h\) gives
\begin{equation}\label{eq:odd-residue}
 G(a)^h\in\{0,G(0)^{ih}\}\pmod q .
\end{equation}
This holds even at factors that occur with multiplicity.

We use the primes \(q=hp+1\) in increasing order for even \(h\)
between two and \(2000\) if \(m=2\), or between two and \(5000\)
if \(m\ge3\). We skip primes at which \(f\) has no linear factor.
A single linear factor \(X+c\) restricts the search to the
\(h+1\) residues
\[
 a\equiv -c+c^i u\pmod q,\qquad
 u\in\{0\}\cup\{v\in\mathbb F_q^\times:v^h=1\}.
\]
We test \eqref{eq:odd-residue} at each other distinct irreducible
factor of \(f\bmod q\) and denote the surviving set by \(S_q\).
An empty set eliminates the row \((m,p,i)\). If \(S_q\) consists
of one residue, we combine it with the current congruence by the
Chinese remainder theorem \cite[Theorem~1.14]{hw-milne-ant}. In particular, when \(i=1\) this residue
must be zero, so each such prime divides \(a\).

Let \(B\) be the power of two bounding \(|a|\) in the case at hand.
Once the modulus exceeds \(2B\), at most one representative lies
in \([-B,B]\). We discard zero and stop if none remains.
When the single residues do not suffice, we process the remaining
primes in increasing order of \(|S_q|\), breaking ties by decreasing
\(q\). For each representative \(r\bmod M\), the possible lifts are
\[
 r+M\big((b-r)M^{-1}\bmod q\big),\qquad b\in S_q,
\]
modulo \(Mq\), with residues taken between zero and \(q-1\).
We stop combining as soon as the modulus exceeds \(2B\).
We then center the representatives, retain only \(0<|a|\le B\)
and test the unused conditions on these integers.

For \(3\le m\le16\) the \(6\,806\) pairs in
Lemma~\ref{lem:odd-unit-class} give one row each. For \(m=2\)
we get \(1\,472\) rows by taking two at \(p=5\) and all \(p\)
values of \(i\) for each prime \(7\le p\le109\).
The results are
\[
\begin{array}{c|r|r|r|r}
 m & S_q=\varnothing & \text{Single residues suffice}
   & \text{Several residues needed} & \text{Survivors}\\ \hline
 2 & 1442&23&7&0\\
 3\text{ through }16 &0&6804&2&0 .
\end{array}
\]
As a check, the nine rows requiring combinations with several
residues give the following counts just before centering
\[
\begin{array}{rrr|r@{\qquad}rrr|r}
 m&p&i&\text{Count}&m&p&i&\text{Count}\\ \hline
 2&5&0&5953500&2&11&5&8\\
 2&5&1&2903040&2&13&1&2\\
 2&7&1&27&3&7&1&64\\
 2&7&6&24&4&5&1&192\\
 2&11&1&72&&&&
\end{array}.
\]
Every test is necessary for a solution of \eqref{eq:odd-class}.
No nonzero even \(a\) remains, proving the lemma.
\end{proof}

\section{Cubic descent and the third Pell index}\label{app:odd-three}

Suppose \(3\le m\le16\) and \(3\nmid 2m-1\). For the polynomials of
Lemma~\ref{lem:hw-fields}, the substitution \(t=-2sy\), \(w=-sz\)
turns \(F_{2m}(2y)=z^3+s\) into \(w^3=1+F_{2m}(t)\).
Thus \(t\) is an even integer. At \(m=3\) descent bounds the rational
rank of the Jacobian by three, one less than the genus. We exploit
this rank bound by integrating on the disk of \((0,1)\) at two.
At the other nine indices we use descent to study division by three
on the Jacobian. There it suffices to assume that \(t\) is integral
at three (Appendix~\ref{app:odd-cubes}).

\subsection{The two eigenspaces of conjugation}\label{sub:odd-global}

Write \(d=2m-1\), \(f=1+F_{2m}\), and \(K=\mathbb Q(\theta)\)
with \(f(\theta)=0\). Let \(C\) be the smooth projective curve
\(w^3=f(t)\) and \(J\) its Jacobian. The map to the \(t\)-line has
degree three. It is totally ramified at the \(d\) simple roots of
\(f\) and, since \(3\nmid d\), also at infinity. The unique point
\(\infty\) above infinity is therefore rational. Riemann--Hurwitz
gives the genus \(g=d-1\) \cite[\S3]{odd-schaefer}.

To use the automorphisms of the cover, fix a primitive cube root
of unity \(\zeta\). Put \(\pi=\zeta-\zeta^2\), \(L=\mathbb Q(\zeta)\)
and \(L_3=\mathbb Q_3(\zeta)\). Write \(c\) for conjugation in either
quadratic extension. On \(J\) let \(\rho\) be induced by
\((t,w)\mapsto(t,\zeta w)\) and put \(\lambda=\rho-\rho^2\).
Each fiber is linearly equivalent to \(3\infty\), so
\(1+\rho+\rho^2\) acts as zero. Hence \(\lambda^2=-3\),
\(c\lambda=-\lambda c\), and \(\lambda\) differs from \(1-\rho\) by
an automorphism. Thus division by three over \(L\) amounts, up to
sign, to two divisions by \(\lambda\). Each application of
\(\lambda\) reverses the sign under conjugation.

For \(M=L\), \(L_3\) or a finite extension of \(L_3\),
Schaefer's cyclic cover descent
\cite[Theorem~2.3 and Propositions~3.1--3.5]{odd-schaefer}
detects divisibility by \(\lambda\) through the injection
\[
 \delta\colon J(M)/\lambda J(M)\hookrightarrow
   (M[X]/f)^\times/\big((M[X]/f)^\times\big)^3 .
\]
Indeed \(M\) contains \(\zeta\), and \(f\) is monic and separable of
degree prime to three. A power of the diagonal splits the product
map on \(d\) copies of \(\mu_3\), so the cohomological injection
applies also over the completion and its finite extensions
\cite[remark following Theorem~2.3]{odd-schaefer}.
For \(w\ne0\) the class of \((t,w)-\infty\) maps to \(t-\theta\),
where \(\theta\) denotes the class of \(X\). For a sum of conjugate
points we take the product of these values. Each image has cube
norm because \(f(t)=w^3\). We write cube classes additively.
For \(M=L,L_3\) the involution \(c\) acts on the coefficients and
fixes the class of \(X\), so the divisor formula commutes with \(c\).

The kernel measures the ambiguity in local division by \(\lambda\).
The geometric kernel of \(\lambda\) is generated over \(\mathbb F_3\)
by the classes of \((\alpha,0)-\infty\) at the roots of \(f\), with
their sum as the sole relation \cite[Proposition~3.2]{odd-schaefer}.
By the discriminant check in
Appendix~\ref{app:odd-height}, \(\bar f=f\bmod3\) is squarefree.
Its roots lift to unramified extensions of \(\mathbb Q_3\), whereas
\(L_3/\mathbb Q_3\) is totally ramified
\cite[Propositions~7.31, 7.50 and~7.55]{hw-milne-ant}. Thus \(c\) fixes
\(J(L_3)[\lambda]\) pointwise. Conversely, for \(T\in J(\mathbb Q_3)[3]\),
the class \(\lambda T\) lies in this kernel and is negated by \(c\).
It follows that \(\lambda T=0\), and hence
\[
 J(\mathbb Q_3)[3]=J(L_3)[\lambda].
\]
This space is generated by the sums of branch classes over the
roots of each irreducible factor over \(\mathbb Q_3\). Indeed, since
\(3\nmid d\), we can identify the permutation representation modulo
constant vectors with the kernel of the sum of the coordinates.

We next show that every finite valuation of a descent class in
\(KL\) is divisible by three. The same argument applies to the local
images. To include primes of bad reduction, we use the equality
\(\mathcal O_{KL}=\mathcal O_L[\theta]\). Indeed,
Lemma~\ref{lem:hw-fields} gives \(\mathcal O_K=\mathbb Z[\theta]\),
and the field discriminants are coprime since \(K\) is unramified
at three. Locally at least one of the two integer algebras is
unramified, so their tensor product is normal \cite[Tag~033C]{odd-stacks}.

Represent the class by a divisor away from the branch points and
infinity \cite[Proposition~3.3]{odd-schaefer}. Over a completion of
\(L\), a closed point contributes the norm of \(t-\theta\) from the
tensor product with its field \(N\) of definition. If \(v_N(t)<0\),
then \(d v_N(t)=3v_N(w)\), so \(3\mid v_N(t)\). Factoring out \(t\)
leaves a unit in every component.

For integral \(t\), let \(N_0\) be the maximal unramified subextension
of \(N\) over the completion \cite[Corollary~7.51]{hw-milne-ant}.
The integer algebra generated by
\(\theta\) remains normal over \(N_0\). Since \(N\) and \(N_0\) have the
same residue field, the residue of \(t\) selects at most one prime of
this algebra, of residue degree one over \(N_0\). Put
\(A_F=F[X]/(f)\) for \(F=N,N_0\). All conjugates of \(t\) over
\(N_0\) have the same residue because \(N/N_0\) is totally ramified.
Thus the norm \(N_{A_N/A_{N_0}}(t-\theta)\) can have a nonzero
valuation only at the selected prime, if such a prime exists.
Taking the norm in the \(\theta\) direction now gives
\(N_{N/N_0}(f(t))\), a cube, by transitivity of norms
\cite[Tag~0BIJ]{odd-stacks}. The residue degree is one, so the
valuation at the selected prime is divisible by three
\cite[Proposition~4.1(c)]{hw-milne-ant}. The remaining
norm preserves this divisibility.

We now use the class number of \(K\) in two ways. A class in
\(\delta J(L)\) fixed by \(c\), in particular the image of any
\(D\in J(\mathbb Q)\), comes from \(K^\times/K^{\times3}\).
Restriction is injective on cube classes since the extension is
quadratic, and a fixed class is the restriction of the square of its
norm. Its valuations in \(K\) are multiples of three. By
Lemma~\ref{lem:hw-fields}, \(K\) has class number one, so we can
divide out a cube to obtain a unit. The field \(K\) has one real
place and \(m-1\) complex pairs. Its roots of unity are \(\pm1\), so
the unit classes have dimension \(m-1\) by Dirichlet's theorem
\cite[Theorem~5.1]{hw-milne-ant}.

For the other eigenspace let \([b]\in\delta J(L)\) satisfy
\(c[b]=-[b]\). If \([b]\) has a representative in \(1+\pi^3\mathcal O\)
at every prime above three, where \(\mathcal O\) is the local
integer ring, we claim that \([b]=0\) globally.
Indeed, adjoining a cube root of \(b\) to \(KL\) gives an extension
unramified away from three. Indeed, the valuation argument allows
us to remove a cube locally and leave a unit, whose cube roots
have separable reduction away from three. At three
we seek a cube root of \(1+\pi^3a\) in the form \(1+\pi v\), where
\begin{equation}\label{eq:cubic-unit}
 v^3-\pi v^2-v=a .
\end{equation}
The reduction is separable, so its roots lift in an unramified
extension \cite[Propositions~7.31 and~7.50]{hw-milne-ant}.

If \(b\) were a noncube, \(KL(\sqrt[3]{b})/K\) would be Galois of
order six. Indeed \(c(b)=u^3/b\) for some \(u\in KL\), so a lift
of \(c\) takes \(\sqrt[3]{b}\) to \(u/\sqrt[3]{b}\). This lift commutes
with the cubic automorphism since \(c(\zeta)=\zeta^{-1}\).
The resulting abelian group of order six has a cubic quotient.
Every inertia subgroup has order dividing two because the extension
over \(KL\) is unramified \cite[Theorem~7.58(a)]{hw-milne-ant}. Thus all inertia groups map trivially
to the cubic quotient. Real places cannot ramify in a cyclic cubic
extension either. This would give an unramified abelian cubic
extension of \(K\), contrary to the Hilbert class field theorem
\cite[Theorem~0.4 and Ch.~V, Example~3.9]{odd-milne-cft}.

\subsection{The rank at the third Pell index}

For \(m=3\) we have
\[
 f(t)=1+t(t^2+1)(t^2+3)=t^5+4t^3+3t+1.
\]
We determine the rational points in the residue disk of \((0,1)\)
at two.

\begin{lemma}\label{lem:odd-cube-three}
If \(t,w\in\mathbb Q\), \(t\in2\mathbb Z_2\) and \(w^3=f(t)\),
then \((t,w)=(0,1)\). Consequently neither shift admits a solution at
index three when the exponent is divisible by three.
\end{lemma}

\begin{proof}
We use the Chabauty--Coleman method \cite{chabauty,coleman-effective}
in the form described by Stoll \cite[\S3.2, pp.~13--14]{odd-stoll-integrals}.
For the calculation within a residue disk in genus three, see also
\cite[\S\S2.1 and~2.2.1]{bbce}. Here \(J\) has dimension four. We bound its rational rank by three
and compute the logarithms of three independent rational classes.
A differential annihilating their span integrates to zero between
rational points. On the disk of \((0,1)\) we show that its integral
from the center vanishes only there.

Put \(V=\delta J(L)\) and write \(V=V^+\oplus V^-\) for the two
eigenspaces of \(c\). Since \([K:\mathbb Q]=5\) and
\([L:\mathbb Q]=2\), the polynomial \(f\) remains irreducible
over \(L\). The branch classes in Appendix~\ref{sub:odd-global}
therefore give \(J(L)[\lambda]=0\). Schaefer's rank formulas
\cite[Corollary~3.7 and Proposition~3.8]{odd-schaefer} give
\(\operatorname{rank}J(\mathbb Q)=\dim_{\mathbb F_3}V\).
The unit bound in Appendix~\ref{sub:odd-global} gives
\(\dim V^+\le m-1=2\). It remains to bound the dimension of
the anti-invariant part by one.

\medskip\noindent\textit{The anti-invariant part.}
At three we can detect anti-invariant classes in a single residue
field. Indeed \(KL\otimes_L L_3\) is \(L_3\times E\), with \(E/L_3\)
unramified of degree four, since
\[
 f(X)\equiv(X-1)(X^4+X^3+5X^2+5X+8)\pmod9,
\]
and the quartic is irreducible modulo three. Write \(\eta\) for the
image of \(\theta\) in \(E\). The uniformizer is \(\pi\) and the
residue field is \(k=\mathbb F_{81}\). The two factors give one
independent \(\lambda\)-torsion class over \(L_3\). Thus
\cite[Corollary~3.6]{odd-schaefer} gives
\(\dim J(L_3)/\lambda J(L_3)=4+1=5\).

By the valuation argument, each local descent class has a unit
representative \(b_E\) in the \(E\) component. Since the residue
multiplicative group has order eighty, put
\[
 \tau(b)=(b_E^{80}-1)/\pi\bmod\pi\in k .
\]
This map is additive under multiplication and vanishes on cubes.
We show that localization followed by \(\tau\) is injective on
\(V^-\).

Suppose \([b]\in V^-\) has \(\tau(b)=0\).
Then \(b_E^{80}\in1+\pi^2\mathcal O_E\).
Conjugation fixes \(\eta\) and changes the sign of \(\pi\), so it
acts trivially on this group modulo \(1+\pi^3\mathcal O_E\).
Since the class is anti-invariant and \(160\equiv1\pmod3\),
\(b_E^{80}/c(b_E^{80})\) represents the original class in \(E\).
We have thus found a representative in \(1+\pi^3\mathcal O_E\).
The norm condition gives one in \(1+\pi^3\mathcal O_{L_3}\) in the
first component as well. The anti-invariant assertion in
Appendix~\ref{sub:odd-global} now gives \([b]=0\), as claimed.

It now suffices to find four independent elements in the kernel of
\(\tau\) on the five-dimensional local image. Take points with
\(t=0,r,3,3\pi\), where \(f(r)=27\) and \(r\equiv1\pmod9\).
Hensel lifting \cite[Theorem~2.1]{conradhensel} gives \(r\)
since \(f(1)=9\) and \(f'(1)=20\).
For a cube root of \(f(3)=361\), lift the simple root modulo three of
\(X+3X^2+3X^3=40\) and take \(1+3X\). Finally
\(f(3\pi)\equiv1\pmod{\pi^5}\), so \eqref{eq:cubic-unit} with
\(a=(f(3\pi)-1)/\pi^3\) has a simple root modulo \(\pi\).
All four classes have \(\tau=0\).

To separate the first three classes, reduce \((b_E^{80}-1)/3\)
modulo \(\pi\). Their representatives lie in the unramified
subfield, so we may reduce modulo three. In the basis
\(1,\eta,\eta^2,\eta^3\), reduction of \(((t-\eta)^{80}-1)/3\)
by the quartic above gives the matrix
\[
 \begin{pmatrix}2&1&2&1\\0&0&2&2\\1&0&0&2\end{pmatrix}.
\]
These rows are independent. In a cube relation the product of the
corresponding \(80\)th powers would be a cube congruent to one modulo
\(\pi\), hence one modulo \(\pi^3\). The same linear combination of
the rows would then vanish.

The ratio of the fourth and first representatives in \(E\) is
\(1+\pi^3/\eta\). Its row is zero, but a
cube root would require \(v^3-v=1/\eta\) in \(k\). The left side has
trace zero, whereas the quartic gives
\(\operatorname{Tr}_{k/\mathbb F_3}(1/\eta)=-5/8\ne0\).
Thus the kernel of \(\tau\) contains four independent classes.
Injectivity on \(V^-\) gives \(\dim V^-\le1\), proving the rank bound.

\medskip\noindent\textit{Integration on two residue disks.}
We now work at two, where evenness specifies the residue disk.
To verify good reduction, adjoin the chart \(u=w/t^2\), \(v=1/t\)
with \(u^3=v+4v^3+3v^5+v^6\). The resulting map to
\(\mathbb P^1_{\mathbb Z_2}\) is finite on both affine charts.
The partial derivatives have no common zero on the affine curve
since \(f\) has odd discriminant, and the derivative in \(v\) is a
unit at the added point. Thus the model over \(\mathbb Z_2\) is
smooth \cite[Tags~00T6 and~00T7]{odd-stacks}. It is proper
because the map to the projective line is finite
\cite[Tags~01WN, 01WC and~01W3]{odd-stacks}.

For the general differential basis on a superelliptic curve,
compare \cite[Proposition~3.8]{molin-neurohr}. Here we use the
ordered basis of regular differentials
\[
 \boldsymbol\omega=(dt/w,\ dt/w^2,\ t\,dt/w^2,\ t^2\,dt/w^2).
\]
At \(w=0\) the differential \(dt\) has a double zero, and at
\(\infty\) the pole orders of \(t,w,dt\) are \(3,5,4\).
These checks give regularity, and the four forms are independent since
\(w\notin\mathbb Q(t)\). Write \(\ell(P)=\int_\infty^P\boldsymbol\omega\)
and extend by additivity to degree-zero divisors. Good reduction allows
us to use Coleman's integral \cite{odd-coleman} in the form of
\cite[Theorem~3.2]{odd-stoll-integrals}. It vanishes on principal
divisors and is computed termwise on each residue disk, including
points over finite extensions.

For the two disks let \(R_c=(c,\sqrt[3]{f(c)})\) for \(c=0,1\),
using the unique cube root in \(\mathbb Q_2\). Put
\(Q_\pm=(\pm\pi,1)\). We will compute the logarithms of the three
rational classes
\[
 A=[R_0-\infty],\qquad B=[Q_++Q_--2\infty],\qquad
 D=\lambda[Q_+-Q_-].
\]
Conjugation changes the signs of both factors in \(D\), proving
rationality. We use \(R_1\) only as a center for integration on
the disk containing \(Q_\pm\).

On the disk of \(R_c\) put \(U=t-c\), \(g=f(c+U)\) and
\(w_c(U)^3=g\) with \(w_c(0)\equiv1\pmod2\).
Write \(\boldsymbol\omega=\boldsymbol b_c(U)\,dU\).
To compute the integral from infinity to \(R_c\) using only this
local expansion, we choose a function \(H_c=a+bw+ew^2\) whose
zeros all lie on the disk and whose only pole is at infinity.
To find such a function we try successive pole bounds \(n\).
The pole orders of \(U,w\) are \(3,5\), so we use the monomials
\(U^iw^j\) with \(0\le j\le2\) and \(3i+5j\le n\). Substituting
\(w_c(U)\) modulo two and setting the first \(n\) coefficients to
zero gives a linear system over \(\mathbb F_2\). For both centers
\(n=33\) works. We lift the coefficients to zero and one.
The entries below list the exponents of \(U\) with coefficient
one in each polynomial. All other coefficients vanish.
\[
\begin{array}{c|lll}
 c&a&b&e\\ \hline
 0&1,2,3,4,6,8,11&0,4,5,8&0,2,5,6\\
 1&1,6,9,10,11&0,1,2,4,6,7,8,9&0,2
\end{array}
\]
The pole at infinity has order \(33\). To locate the zeros, multiply
the three conjugates of \(H_c\) to obtain the monic norm
\[
 N_c(U)=a^3+b^3g+e^3g^2-3abeg\equiv U^{33}\pmod2 .
\]
Thus every zero has \(U\equiv0\) in the residue field. At \(U=0\)
the reduction of \(H_c\) is \(w+w^2\), so only \(w=1\) is possible
among the cube roots of unity. The derivative \(3w^2\) is a unit there,
so the \(33\) roots \(u_j\) of \(N_c\), counted with multiplicity,
are the parameters of the zeros of \(H_c\) on this disk.

Put \(L_c=N_c-U^{33}\). We can sum the integrals to the zeros
without finding the individual roots, using
\begin{equation}\label{eq:odd-three-centers}
 33\ell(R_c)=\sum_{k\ge1}\frac{(-1)^{k+1}}{k}
 [U^{33k-1}]\, L_c(U)^k\boldsymbol b_c(U).
\end{equation}
Indeed, writing \(b_j=[U^j]\boldsymbol b_c\), the principal divisor of
\(H_c\) gives
\[
 33\ell(R_c)=-\sum_{n\ge1} b_{n-1}\frac{\sum_j u_j^n}{n}.
\]
The formal logarithm of \(\prod_j(1-u_j X)=1+X^{33}L_c(1/X)\)
has coefficient \(-\sum_j u_j^n/n\) at \(X^n\). Expanding the
logarithm and collecting coefficients gives \eqref{eq:odd-three-centers}.
This regrouping is valid because \(L_c\) has even coefficients and
the \(k\)th power contributes only finitely many terms, each of
valuation at least \(k-v_2(k)\).

Thus only the terms with \(1\le k\le4\) contribute modulo eight.
To allow for division by \(k\), solve \(w_c^3=g\) coefficientwise
modulo \((32,U^{132})\), starting with \(w_0(0)=1\) and
\(w_1(0)\equiv25\pmod{32}\). At each step the new coefficient is
multiplied by the unit \(3w_c(0)^2\). Substituting the reciprocal
series in the four differentials and using
\eqref{eq:odd-three-centers} gives
\[
 \ell(R_0)\equiv\ell(R_1)\equiv(0,4,6,4)\pmod8 .
\]

For \(Q_\pm\) the parameters \(u_\pm=\pm\pi-1\) satisfy
\(u_\pm^2+2u_\pm+4=0\) and have valuation one.
Set \(T_k=u_+^k+u_-^k\), \(S_k=(u_+^k-u_-^k)/\pi\) and now
\(b_j=[U^j]\boldsymbol b_1\). Both sequences satisfy
\(V_{k+2}=-2V_{k+1}-4V_k\), starting with \((2,-2)\) and \((0,2)\),
respectively. Integration gives
\[
 \begin{aligned}
 \ell(B)&=2\ell(R_1)+\sum_{k\ge1}b_{k-1}T_k/k,\\
 \ell(D)&=\operatorname{diag}(3,-3,-3,-3)
                 \sum_{k\ge1} b_{k-1}S_k/k .
 \end{aligned}
\]
For the second identity integrate between the conjugate points on
each translated disk. Replacing \(w\) by \(\zeta w\) multiplies the
first form by \(\zeta^{-1}\) and the other three by \(\zeta\).
Subtracting the second translate and using \(\pi^2=-3\) gives the
diagonal factors. Again the first four terms suffice modulo eight.

\medskip\noindent\textit{The vanishing integral.}
The logarithms just computed satisfy
\[
 \begin{pmatrix}\ell(A)\\\ell(B)\\\ell(D)\end{pmatrix}
 \equiv
 \begin{pmatrix}0&4&6&4\\6&6&0&2\\6&2&0&6\end{pmatrix}\pmod8.
\]
All entries are even, so changing one entry by a multiple of eight
changes every maximal minor by a multiple of \(32\). The signed
minors have residues \((0,16,0,16)\). Thus the three rows are
independent and, by the rank bound, span the rational logarithms
over \(\mathbb Q_2\). The vector of exact signed minors divided by
\(16\) annihilates this span and reduces to \((0,1,0,1)\) modulo two.

Every rational point with \(t\in2\mathbb Z_2\) reduces to \(R_0\)
because \(w^3\equiv1\pmod2\). On this disk the differential specified
by the annihilating vector has an integral expansion
\(\sum_{j\ge0} c_jt^j\,dt\). Its reduction is
\((1+t^2)\,dt/w_0(t)^2\), so \(c_0\) is odd and \(c_1\) is even.
For nonzero \(t\) on the disk the first term \(c_0t\) of the primitive
has strictly smaller valuation than all the others. This uses
\(2\mid c_1\) for the quadratic term and
\((n-1)v_2(t)>v_2(n)\) for \(n\ge3\). Thus the primitive is nonzero
away from the center. Its value at a rational point must vanish,
since it is the integral from \(R_0\) of the annihilating differential.
Hence \(t=0\) and \(w=1\). For an exponent divisible by three, replace
\(z\) by \(z^{k/3}\) in the substitution at the start of this appendix.
Since \(y>0\), the resulting \(t\) cannot be zero.
\end{proof}

\section{Cubes at the remaining Pell indices}\label{app:odd-cubes}

We retain the notation of Appendix~\ref{sub:odd-global}. For the
nine remaining indices we work locally at three. For the strategy
of repeated division and comparison with local images, see
\cite[Theorem~2.1 and Lemma~2.4]{stoll-selmer}.

\begin{lemma}\label{lem:odd-cubes}
Let \(4\le m\le16\) and \(3\nmid 2m-1\). If
\(t\in\mathbb Q\cap\mathbb Z_3\) and \(1+F_{2m}(t)\) is a rational
cube, then \(t=0\).
\end{lemma}

The global units first restrict \(t\) to \(9\mathbb Z_3\).
The closer a point lies to \((0,1)\) on this disk, the more times
we can divide its divisor class by three over the rationals. We
use the two eigenspaces of conjugation over \(\mathbb Q(\sqrt{-3})\)
to justify each division. The class numbers needed in both
eigenspaces are those of Lemma~\ref{lem:hw-fields}.

\subsection{The first restriction on the abscissa}

Let \(R=\mathbb Z_3[X]/(f)\), with \(\theta\) denoting the class
of \(X\) in this product of integer rings. Write \(\sigma\) for its
unramified Frobenius. For \(a\in R^\times\) put
\[
 \Phi(a)=\frac{a^3-\sigma(a)}{3a^3}\pmod3\quad\text{in }R/3R.
\]
The map is additive on products, and its kernel consists of the
cubes. Indeed the residue multiplicative groups have order prime
to three, so we may divide out a Teichm\"uller unit. On \(1+3b\)
the expression is \(-\sigma(b)\) modulo three. The cubes of
\(1+3R\) are exactly \(1+9R\), since
\((1+3v)^3=1+9(v+3v^2+3v^3)\) and Hensel's lemma applies to the
last polynomial \cite[Proposition~7.31]{hw-milne-ant}.
The norm shows that restriction to \(L_3\) is
injective on these classes.

For \(D\in J(\mathbb Q_3)\) the class \(\delta D\) is fixed by \(c\).
It therefore comes from a unique cube class over
\(\mathbb Q_3[X]/(f)\), represented by the square of the norm of
any representative over \(L_3\). By Appendix~\ref{sub:odd-global}
its valuations are divisible by three. Dividing out cubes of
uniformizers gives a representative in \(R^\times\), so
\(\Phi(\delta D)\) is well defined.

Let \(\mathcal U\) be the span of the images under \(\Phi\) of the
\(m-1\) units from Appendix~\ref{app:hw-fields}. Let \(\mathcal T\)
be the corresponding span for the local three-torsion. We compute
the latter using the sums of branch classes as in
\cite[Proposition~3.3]{odd-schaefer}. For a lifted irreducible
factor \(H\), put \(B=f/H\). On the components of \(B\), the sum at
the roots of \(H\) has class represented by \(H(\theta)\).
On the component of \(H\), use the negative of the complementary
sum to obtain \(B(\theta)^{-1}\). Since signs are cubes, the single
expression \(H(\theta)+B(\theta)^2\) represents both classes.

Write \(r\) for the number of irreducible factors modulo three. The
calculation at the end of this appendix gives
\[
 \dim(\mathcal U+\mathcal T)=(m-1)+(r-1).
\]
The two summands are the dimensions of the global unit classes
and the local three-torsion. Hence localization is injective on
global unit classes and their images span \(\mathcal U\). Also
\(\mathcal U\cap\mathcal T=0\), and \(\delta\) is injective on
the local three-torsion.

Now suppose \(t\in\mathbb Q\cap\mathbb Z_3\) gives a rational point.
Its descent class comes from a global unit, so its image under
\(\Phi\) must lie in \(\mathcal U\). Since \(f(t)\) is a cube,
\(f(t)\equiv0,1,-1\pmod9\). For a unit value, \(\Phi(t-\theta)\)
depends only on \(t\bmod9\).

Otherwise \(t\) reduces to a simple linear root with lift \(\alpha\).
Writing \(f=(X-\alpha)B\), we see that \(B(t)\) is a unit, so
\(t\equiv\alpha\pmod{27}\) since \(f(t)\) is a cube. The component
\(t-\alpha\) has the class of \(B(t)^{-1}\), hence of
\(B(\alpha)^{-1}\). On the other components \(t-\theta\) has the
class of \(\alpha-\theta\), giving the torsion formula for the
linear factor. At every index the test for membership in
\(\mathcal U\) leaves precisely
\begin{equation}\label{eq:cubic-disk}
 t\equiv0\pmod9 .
\end{equation}

\subsection{An additive parametrization over the ramified quadratic extension}

To follow the successive divisions, we use coordinates in which
\(\lambda\) acts diagonally. We identify the invariant differentials
on \(J\) by Abel--Jacobi pullback
\cite[Proposition~2.2]{milne-jacobians}. As in
\cite[Proposition~3.8]{molin-neurohr}, we use the basis
\[
 \omega_{ij}=\frac{t^i\,dt}{3w^j},\qquad
 j=1,2,\qquad 0\le i<\lfloor(jd-1)/3\rfloor .
\]
Indeed \(t,w\) have pole orders \(3,d\) at infinity, and \(dt\)
has a double zero at each affine branch point. The two values of
\(j\) give different eigenvalues for \(\rho\), and the list has
\(g\) elements. Put \(\epsilon_1=-1\), \(\epsilon_2=1\) and let
\(S\) multiply the \((i,j)\) coordinate by \(\epsilon_j\). Then
\(\lambda^*\omega_{ij}=\pi\epsilon_j\omega_{ij}\).

Take the unramified extension \(M/L_3\) of degree \(20\), with
integer ring \(\mathcal O\) \cite[Example~7.54]{hw-milne-ant}.
The centers of all the auxiliary disks
below are defined over unramified extensions of \(\mathbb Q_3\) of
degrees dividing \(20\). The degree is prime to three, so the norm
recovers cube classes over \(L_3\). We construct an additive map
\[
 E\colon (\pi\mathcal O)^g\longrightarrow J(M)
\]
with \(E^*\omega_{ij}=dv_{ij}\), equivariant under Galois and satisfying
\(\lambda E(v)=E(\pi S v)\). For the two successive divisions by
\(\lambda\) we will use the estimates
\begin{equation}\label{eq:cubic-exponential}
 \delta E(\pi^2 v)=0,\qquad
 \delta E(\pi v)\ \text{has a representative in }1+\pi^3\mathcal O[\theta]
       \quad(v\in\mathcal O^g).
\end{equation}

We construct these coordinates by varying the ordinates on \(g\)
disks. Choose residue points \((x_b,z_b)\) with
\(\bar f(x_b)=z_b^3\), \(\bar f(x_b)\bar f'(x_b)\ne0\), such that
the columns \((x_b^i z_b^{2-j}/\bar f'(x_b))_{ij}\) form an
invertible matrix. A linear relation valid at all admissible
points would give \(A(x)z+B(x)=0\).
Cubing gives \(A(x)^3\bar f(x)+B(x)^3=0\) on more than \(2d\)
abscissae, since \(3^{20}-(2d-1)>2d\). The polynomial has degree
less than \(2d\), so it vanishes identically. Differentiation and
\(\bar f'\ne0\) force \(A=B=0\).

Lift \(z_b\) to an unramified integer \(Z_b\) and solve
\(f(X_b(u))=(Z_b+u)^3\) with \(X_b(0)\equiv x_b\bmod\pi\).
The implicit series has integral coefficients by Hensel's lemma
\cite[Tag~04GM]{odd-stacks}. For
\(u\in(\pi\mathcal O)^g\) put
\[
 \begin{aligned}
 \Psi(u)&=\sum_b[(X_b(u_b),Z_b+u_b)-(X_b(0),Z_b)],\\
 H_{ij}(u)&=\sum_b\int_0^{u_b}
          \frac{X_b(v)^i(Z_b+v)^{2-j}}{f'(X_b(v))}\,dv .
 \end{aligned}
\]
Thus \(\Psi^*\omega_{ij}=dH_{ij}\), and the columns chosen above
give the linear part of \(H\) on reduction. To invert \(H\) on the
whole disk we check the denominators introduced by integration.
Modulo three, \(X_b(v)\) depends only on \(v^3\), and the factor
\((Z_b+v)^{2-j}\) has degree at most one. Hence the coefficient of
\(v^2\) in each integrand is divisible by three, and the cubic
coefficient of each primitive is integral. In every other degree
\(k\ge2\) the denominator divides \(k\), and
\(k-1-2v_3(k)\ge1\) for \(k\ne3\). These lower bounds tend to
infinity. Consequently \(H(\pi u)/\pi=M_0 u+\pi R_0(u)\), where
\(M_0\) is invertible over \(\mathcal O\) and \(R_0\) consists of
restricted integral power series \cite[Proposition~41]{hw-heuer}. Inverting by contraction gives
\(E=\Psi\circ H^{-1}\) throughout the disk.

To verify the group law and equivariance, we use the argument of
Appendix~\ref{app:hw-descent}. Two maps constructed in this way
agree on the entire disk if they agree at zero and have the same
pullbacks of all invariant differentials. In local coordinates near
zero their difference has zero derivative, hence vanishes in
characteristic zero. The curve coordinates are restricted series
in the scaled variables. Since the divisor maps and group law are
algebraic and \(J\) is separated, the equalizer of the two maps to
\(J\) is closed over the spectrum of the ring of restricted series
\cite[Tag~01KM]{odd-stacks}.
Its defining series vanish on a neighborhood of zero, hence
identically. Applying this argument to addition, Galois conjugates
and \(\lambda\) gives the asserted identities for \(E\). It also
shows that a deformation at any further residue point with
\(\bar f(x)\bar f'(x)\ne0\) represents the value of \(E\) at the
corresponding vector of integrals.

The first assertion in \eqref{eq:cubic-exponential} now follows
from \(S^2=1\), since
\[
 E(\pi^2v)=\lambda E(\pi S v)
\]
lies in the kernel of \(\delta\). For the second assertion, take
\(u_b\in\pi\mathcal O\). Expanding \((Z_b+u_b)^3\) shows that the
change in \(X_b\) belongs to \(\pi^3\mathcal O\). Each initial
difference \(X_b(0)-\theta\) is a unit. Thus the product of the
ratios of the new differences to the initial ones lies in
\(1+\pi^3\mathcal O[\theta]\). Both conclusions descend to \(L_3\)
for classes defined there. The norm preserves the indicated unit
filtration, and restriction followed by norm raises cube classes
to the twentieth power \cite[Proposition~2.19]{hw-milne-ant},
which is invertible modulo three.

\subsection{Division over the rationals}

Let \(D\in J(\mathbb Q)\) equal \(E(3v)\) locally, with
\(v\in\mathbb Z_3^g\). We claim that
\begin{equation}\label{eq:cubic-division}
 D\in 3J(\mathbb Q),\qquad
 \delta E(-\pi S v)=0\ \text{over }L_3.
\end{equation}
We first choose an anti-invariant preimage under \(\lambda\).
This choice will make the global preimage agree locally with the
one to which the unramified extension argument applies.
For the first division by \(\lambda\), the class \(\delta D\) comes
from a global unit and vanishes locally by
\eqref{eq:cubic-exponential}. Injectivity on units gives
\(\delta D=0\) globally. Take \(Y\in J(L)\) with \(\lambda Y=D\).
Since \(D\) is rational, \(Y+cY\) is killed by \(\lambda\) and
hence by three. We can therefore replace \(Y\) by \(2Y+cY\),
which is anti-invariant and has the same image.

Locally, \(E(-\pi S v)\) is also anti-invariant with image \(D\)
under \(\lambda\). Their difference is anti-invariant and lies in
the local kernel, which is fixed by conjugation and killed by three.
It is therefore killed by both two and three, so the two preimages
coincide. By \eqref{eq:cubic-exponential},
\(\delta Y\) has a local representative congruent to one modulo
\(\pi^3\). The unramified extension argument now gives \(\delta Y=0\)
globally, proving the local vanishing as well.

For the second division take \(Z\in J(L)\) with \(\lambda Z=Y\).
Since \(Y\) is anti-invariant, \(Z-cZ\) is killed by \(\lambda\)
and hence by three. Thus \(2Z-cZ\) is fixed by \(c\) and still
has image \(Y\) under \(\lambda\). Applying \(\lambda\) again
gives \(D=-3(2Z-cZ)\), completing the proof of
\eqref{eq:cubic-division}.

To repeat the division, we need the local coordinates of the
quotient. If \(v\in3\mathbb Z_3^g\), any \(X\in J(\mathbb Q)\)
with \(3X=D\) equals \(E(v)\) locally. Indeed, \(X-E(v)\) lies in
\(J(\mathbb Q_3)[3]\). Its image belongs to \(\mathcal T\cap\mathcal U\)
since \(X\) is rational and \(E(v)\) has trivial descent class by
\eqref{eq:cubic-exponential}. The intersection is zero, so
injectivity on torsion proves the assertion.

We apply this division to the difference of a point on the disk
\eqref{eq:cubic-disk} and its center. The cube root of \(f(t)\)
congruent to one modulo three is the unique root in \(\mathbb Q_3\).
Write \(P_t\) for the corresponding point above \(t\), put
\(P_0=(0,1)\) and set
\[
 I_{ij}(t)=\int_0^t X^i f(X)^{-j/3}\,\frac{dX}{3}.
\]
Suppose \(t\ne0\) and write \(a=v_3(t)\ge2\). Then
\[
 I(t)\equiv(t/3)e\pmod{3^a},\qquad
 e_{ij}=\begin{cases}1&i=0,\\0&i>0.\end{cases}
\]
The constant coefficient gives the leading term. The \(n\)th
binomial coefficient has valuation at least \(-n-v_3(n!)\), so a
term of degree \(r\ge n\) in \((f(X)-1)^n\) contributes after
integration a term of valuation at least
\[
 a(i+r+1)-1-n-v_3(n!)-v_3(i+r+1).
\]
For \(b=i+r\ge1\) this is at least \(a\), since
\(b-v_3((b+1)!)\ge1\). These bounds tend to infinity with \(r\),
giving convergence in the scaled variable \(t/9\), also for the
cube root defining \(P_t\). The equalizer argument gives
\([P_t-P_0]=E(I(t))\) throughout the disk.

For rational \(P_t\), divide \([P_t-P_0]\) by three exactly
\(a-2\) times. Indeed \(I(t)\) has valuation \(a-1\), so before
each division the argument of \(E\) lies in \(9\mathbb Z_3^g\).
By \eqref{eq:cubic-division} a rational quotient exists, and the
uniqueness just proved identifies its coordinates with the previous
ones divided by three. For \(a=2\) no division is needed. The
resulting rational class is locally equal to
\begin{equation}\label{eq:cubic-last}
 E(3v),\qquad v\equiv e\pmod3 ,
\end{equation}
after negating the class if \(t/3^a\equiv-1\pmod3\).

\subsection{Two tests for the last division}

At this stage \(v\) is no longer divisible by three, so the
uniqueness argument stops. Both necessary conditions remain
available. For three indices we test local vanishing. For the
other six we test rational divisibility.

Both tests use auxiliary residue points. Write \(\operatorname{tr}\)
for the trace from the residue field of such a point to
\(\mathbb F_3\). Take one root \(x\) of each monic irreducible
polynomial over \(\mathbb F_3\) of degree \(1,2,4\), adding degree
\(5\) for \(m=12,15\). Require \(\bar f(x)\bar f'(x)\ne0\) and put
\(z^3=\bar f(x)\). Lift to a point \(P=(X,Z)\) over an unramified
extension by lifting \(z\) and solving for \(X\) by Hensel's lemma
\cite[Proposition~7.31]{hw-milne-ant}.

For \(m=7,13,16\) we test the second conclusion of
\eqref{eq:cubic-division}. Given \(b\) in the residue field of the
point, vary \(Z\) by \(\pi\) times a lift of \(b\). Sum the resulting
differences of divisor classes over the unramified conjugates,
keeping \(\pi\) fixed. The sum equals \(E(\pi V)\) with
\[
 V_{ij}\equiv\operatorname{tr}
 \left(\frac{x^i z^{2-j}b}{\bar f'(x)}\right)\pmod\pi
\]
by the linear term in the primitives. Taking \(b\) to be the powers
of \(x\) from \(1\) through \(x^{\deg(x)-1}\) gives the columns of a
matrix. For each column and each factor \(H\) of \(f\) compute
\[
 B_H=\operatorname{tr}\left(
   \frac{z^2b-b^3}{\bar f'(x)}\frac{\bar H'(x)}{\bar H(x)}
 \right).
\]
To see how these traces detect the descent class, expand the cube
of the new ordinate. Since \(\pi^2=-3\), the abscissa changes by
\(3\pi(z^2b-b^3)/\bar f'(x)\) modulo \(\pi^4\). Thus the image under
\(\delta\) is represented by \(1+3\pi A\). In the component of
\(H\), summing \(1/(x-\alpha)\) over the roots of \(\bar H\) shows
that the trace of \(\bar A\) is \(B_H\). A cube root necessarily
reduces to one. Since \(3\pi=-\pi^3\) and the image of \(v^3-v\)
on a finite field is the trace kernel
\cite[Chapter~II, Example~1.20 and Proposition~1.24]{odd-milne-cft},
\eqref{eq:cubic-unit} shows
that this unit is a cube precisely when the trace vanishes.

Express \(S e\) as a linear combination of the columns \(V\bmod\pi\).
The corresponding combination of the vectors \((B_H)_H\) is nonzero
for each of the three indices, as shown below. By
\eqref{eq:cubic-exponential}, changing the argument of \(E\) by a
vector divisible by \(\pi^2\) leaves its cube class unchanged.
Thus \(\delta E(\pi S v)\) is nonzero. Its negative must vanish
by \eqref{eq:cubic-division}, a contradiction.

For each remaining index we compare a local quotient by three
with a putative rational quotient, allowing for local three-torsion.
Let \(A\) be the trace of \([P-\infty]\) to \(\mathbb Q_3\). Then
\(3A=E(3V)\) for some \(V\in\mathbb Z_3^g\) with
\begin{equation}\label{eq:cubic-lift}
 V_{ij}\equiv\epsilon_j\operatorname{tr}
  \left(\frac{x^i z^{3-j}}{\bar f'(x)}\right)\pmod3.
\end{equation}
Indeed, \(\lambda A\) is a sum of differences of points with
ordinates \(\zeta Z\) and \(\zeta^2 Z\) and common abscissa \(X\).
Both points lie on the same implicit branch above the original
residue point. Their ordinate difference is \(\pi Z\). Thus the
two vectors of integrals from \(Z\) differ modulo \(\pi^2\) by
\(\pi\) times the vector inside the trace in \eqref{eq:cubic-lift},
before multiplication by \(\epsilon_j\). Applying \(-\lambda\)
gives the factor \(3S\). Since the integrals for \(\lambda A\)
change sign under \(c\), dividing by \(\pi\) gives a vector over
\(\mathbb Z_3\). Reduction modulo \(\pi\) is therefore reduction
modulo three.

Choose a combination of the columns \eqref{eq:cubic-lift} equal to
\(e\) and use the same coefficients to combine the classes \(A\)
into \(A_0\). Thus \(3A_0=E(3V_0)\) with \(V_0\equiv v\pmod3\).
The calculations below give \(\Phi(\delta A_0)\) outside
\(\mathcal U+\mathcal T\) in every case.

By \eqref{eq:cubic-division} there would be \(X_0\in J(\mathbb Q)\)
with \(3X_0=E(3v)\). Thus \(X_0-A_0-E(v-V_0)\) belongs to
\(J(\mathbb Q_3)[3]\). Since \(v-V_0\) is divisible by three,
\(E(v-V_0)\) has trivial cube class by \eqref{eq:cubic-exponential}.
Rationality of \(X_0\) would force \(\Phi(\delta A_0)\) into
\(\mathcal U+\mathcal T\), a contradiction.

\subsection{Finite calculations for the cubes}

All the calculations use exact arithmetic modulo three and nine.
Lift the factors of \(\bar f\) by Hensel's lemma
\cite[Theorem~7.33]{hw-milne-ant} and check their
product modulo nine. To compute \(\sigma\), lift \(\theta^3\bmod3\)
to a root of \(f\) modulo nine. For the dimension of
\(\mathcal U+\mathcal T\) use the units of
Appendix~\ref{app:hw-fields} and all but the last torsion column,
since the sum of the torsion columns vanishes. For
\eqref{eq:cubic-disk}, run through \(t=0,\ldots,8\), keep only
the cube residues \(0,1,-1\) of \(f(t)\), and test the resulting
classes against the unit columns alone.

For a residue root \(x\) of a monic polynomial \(h\), choose the
lift of \(h\) with lower coefficients in \(\{0,1,2\}\) and lift
\(x\) to a root \(x_0\) of that polynomial. Lift \(z\) by its
polynomial representative of degree below \(\deg h\). Modulo
nine the abscissa of \(P\) is \(X=x_0+3a\) with
\[
 a=\frac{Z^3-f(x_0)}{3f'(x_0)}\pmod3 .
\]
Its monic polynomial modulo nine is \(h-3(ah'\bmod h)\), as
substitution shows. Evaluating this polynomial at \(\theta\)
gives the class for the trace divisor up to a sign, sufficient for
\(\Phi\). The residue trace of \(b\) equals the coefficient of
degree \(\deg h-1\) in \(bh'\bmod h\) by the interpolation
formula used in Appendix~\ref{app:hw-descent}
\cite[Theorem~7.15 and p.~516]{shoup}.

\raggedbottom
The test column records the nonzero trace vector for the first
test. For the second test it shows how the dimension of
\(\mathcal U+\mathcal T\) increases on adjoining \(\Phi(\delta A_0)\).
The factor degrees are in increasing order. To reproduce the
linear combinations, order the auxiliary polynomials by degree
and then lexicographically by their coefficients, starting with
the constant term. Use the first independent columns in that order.

We used SymPy~\cite{sympy} to check each linear combination by
substitution and each nonmembership by a separating linear
functional over \(\mathbb F_3\).
\[
\begin{array}{c|c|c@{\qquad}c|c|c}
 m&\text{Degrees}&\text{Test}&m&\text{Degrees}&\text{Test}\\ \hline
 4 &7 &3\to4 &12&3,5,15 &13\to14\\
 6 &11 &5\to6 &13&1,11,13 &(0,1,2)\\
 7 &1,5,7 &(2,0,1)&15&1,28 &15\to16\\
 9 &1,16 &9\to10 &16&3,4,24 &(0,1,2)\\
 10&19 &9\to10 &&&
\end{array}
\]
Thus one of the two tests excludes \eqref{eq:cubic-last} at each
of the nine indices, proving Lemma~\ref{lem:odd-cubes}.

\section*{AI assistance}

We used OpenAI Codex (GPT-6) to develop the arguments, search the
literature, write and run computational checks, write Lean source,
and draft and revise the manuscript.

\end{document}